\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[american]{babel}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=14cm,vmargin=2.5cm]{geometry}
\usepackage{microtype}
\usepackage[prevent-all]{widows-and-orphans}
\usepackage{needspace,etoolbox}
\pretocmd{\part}{\needspace{19\baselineskip}}{}{}
\pretocmd{\section}{\needspace{8\baselineskip}}{}{}
\pretocmd{\subsubsection}{\needspace{6\baselineskip}}{}{}
\pretocmd{\subsection}{\needspace{7\baselineskip}}{}{}
\BeforeBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\BeforeBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\BeforeBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\BeforeBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\usepackage{booktabs,array,graphicx,tikz}
\usetikzlibrary{arrows.meta}\definecolor{descente}{HTML}{00795A}\definecolor{lumiere}{HTML}{C4500A}\definecolor{liste}{HTML}{0B5C9E}\definecolor{pale}{HTML}{D9D9D9}
\usepackage[section]{placeins}

\makeatletter
\patchcmd{\@part}{\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}}{\addcontentsline{toc}{part}{Part~\thepart\hspace{0.6em}#1}}{}{\PackageError{main}{part patch failed}{}}
\makeatother
\usepackage[hidelinks,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={An existence criterion for order-invariant measures on sprinkled causal sets in flat expanding universes},pdfauthor={Benoit Vignali},pdflang={en-US},pdfsubject={MSC2020: 60C05, 06A07, 60G55, 60K35, 83F05},pdfkeywords={causal sets, order-invariant measures, linear extensions, Poisson sprinkling, Gibbs measures, cosmological expansion, random partial orders}}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\vol}{vol}
\newcommand{\norm}[1]{\lVert#1\rVert}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\dd}{\mathop{}\!\mathrm{d}}

\title{An existence criterion for order-invariant measures\\
  on sprinkled causal sets in flat expanding universes}
\author{Benoit Vignali\\ Independent researcher, France\\
  ORCID: \href{https://orcid.org/0009-0007-3541-4077}{0009-0007-3541-4077}\\
  \href{mailto:b.vignali.research@gmail.com}{\texttt{b.vignali.research@gmail.com}}}
\date{December 30, 2026 (version 1.0)\\ \href{https://doi.org/10.5281/zenodo.25778280}{doi:10.5281/zenodo.25778280}}
\newcommand{\blur}{\mathfrak b}
\newcommand{\tabstyle}{\small\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.12}}
\newcommand{\tabgroup}[2]{\multicolumn{#1}{@{}l}{\emph{#2}}\\}
\newcommand{\tabnotes}[1]{\par\vspace{5pt}\begin{minipage}{\linewidth}\footnotesize #1\end{minipage}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newenvironment{recalled}[1]{\par\medskip\noindent\textbf{#1.}\ \itshape\ignorespaces}{\par\medskip}
\usepackage{longtable}
\usepackage{multicol}
\renewcommand{\thepart}{\arabic{part}}

\newcommand{\E}{\mathbf E}\newcommand{\Pb}{\mathbf P}\newcommand{\vr}{\varrho}
\newcommand{\cV}{\mathcal V}\newcommand{\cR}{\mathcal R}\newcommand{\cQ}{\mathcal Q}\newcommand{\cO}{\mathcal O}\newcommand{\cD}{\mathcal D}
\newcommand{\bV}{\bar V}\newcommand{\bD}{\bar D}\newcommand{\bh}{\bar\eta}\newcommand{\bvr}{\bar\varrho}
\newcommand{\one}{\mathbf 1}\newcommand{\hk}{\hat\kappa}\newcommand{\vs}{\varsigma}
\newcommand{\dv}{\operatorname{div}}\newcommand{\U}{\mathcal U}
\newcommand{\cN}{\mathcal N}\newcommand{\cK}{\mathcal K}\newcommand{\cF}{\mathcal F}\newcommand{\cP}{\mathcal P}\newcommand{\cM}{\mathcal M}
\newcommand{\bx}{\mathfrak B}\newcommand{\reg}{\mathfrak R}
\newcommand{\w}{\varpi}\newcommand{\y}{\mathsf y}\newcommand{\Yy}{\mathsf Y}\newcommand{\Ee}{\mathsf E}
\newcommand{\spr}{\Upsilon}\newcommand{\KK}{K_{\mathrm{box}}}\newcommand{\uh}{\hat u}
\DeclareMathOperator{\dens}{dens}\DeclareMathOperator{\dist}{dist}\DeclareMathOperator{\supp}{supp}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1}\ }
\begin{document}
\maketitle
\begin{abstract}
Can events scattered at random in a given infinite, spatially flat universe, as a Poisson process whose intensity is the spacetime volume (a sprinkling, as in causal set theory), be born one at a time, each after all its causes, with no other preference? In the sense of Brightwell and \L{}uczak this asks for an order-invariant measure: the law of an infinite random sequence of distinct events, each preceded by all its causes, such that, for every $n$, given the set of the first $n$ births, all orders of this set that causality allows are equally likely. We prove that in an expanding universe such a measure almost surely exists if and only if $\sum_{j\ge0}s_j^2<\infty$, where $s_j$ is the comoving distance that light travels while the volume $V$ elapsed per unit of comoving space grows from $e^j$ to $e^{j+1}$. Here the scale factor $a(t)>0$ is locally Lipschitz and nondecreasing at late times $t$, causal pasts have finite volume, and $V\to\infty$. If $t$ is unbounded above, the condition is $\int^\infty t\,a^{-2}\,\mathrm{d}t<\infty$. An event horizon requires more: $\sum_{j\ge0}s_j<\infty$. If $\sum s_j^2=\infty$, the events can still be born in parallel, at random times (a Gibbs birth): given all other times, those of finitely many events are uniform among the values that causality allows. At each constant positive rate per unit of comoving space, exactly one law of a Gibbs birth is then homogeneous in space. If $\sum s_j^2<\infty$ and there is no horizon, every probability density on space, fixed before the sprinkling, is almost surely the limit, in probability, of the empirical distribution of the births for some order-invariant measure; a stronger property, on the sets of the first births, singles out one. If $a$ may decrease at arbitrarily late times, the convergence of $\int^\infty t\,a^{-2}\,\mathrm{d}t$ is neither necessary nor sufficient, and no integral of a nonnegative Borel function of $t$, $V$, $a$ and finitely many derivatives of $a$ gives a criterion by its convergence. The criterion and the uniqueness of homogeneous Gibbs births settle two conjectures of the article \emph{How the expansion of space shapes order-invariant and Gibbs measures on sprinkled causal sets}; the case of a horizon, the existence of Gibbs births and many steps of the proofs rest on it.
\end{abstract}

\noindent{\small\emph{2020 Mathematics Subject Classification.} Primary 60C05; Secondary 06A07, 60G55, 60K35, 83F05.\par}
\clearpage
\section*{Foreword}
\addcontentsline{toc}{section}{Foreword}
Suppose that the whole history of a universe is given: its events, and which of them can influence which. Could they have been born one at a time, each after all its causes, with nothing else to favor one order over another? Precisely, we ask for a random sequence of distinct events, each after all its causes, such that, for every $n$, given the set of the first $n$, all orders of this set that respect causality are equally likely. We call it a \emph{list}. Finitely many events always have one. In infinite space there may be none: on larger and larger finite parts, the first event may escape to infinity.

\emph{The answer.} Scatter the events by a Poisson process, on average one per unit of spacetime volume, over an infinite, spatially flat universe. Distances in space are multiplied by a locally Lipschitz scale factor $a(t)>0$; without it they are \emph{comoving}. The universe is expanding if $a$ does not decrease at late times. Let the causal past of every event, the region from which signals can reach it, have finite volume, and let $V$, the spacetime volume elapsed per unit of comoving space, grow without bound. Let $s_j$ be the comoving distance that light travels while $V$ grows from $e^j$ to $e^{j+1}$.
\begin{center}
\emph{Almost surely an expanding universe has a list if and only if $\sum_{j\ge0}s_j^2<\infty$.}
\end{center}
Then there is also a list that omits no event. If $t$ is unbounded above, the condition is $\int^\infty t\,a(t)^{-2}\dd t<\infty$ (Theorem~\ref{thm:list}, Corollaries~\ref{cor:answer} and~\ref{cor:steps}). An event horizon, a bound on the comoving distance that light can still travel, requires more: $\sum_{j\ge0}s_j<\infty$. For $a=t\,(\log(e+t))^\alpha$ there is a list exactly if $\alpha>\frac12$, and a horizon exactly if $\alpha>1$. Radiation or matter alone, in dimension three, give no list; with a positive cosmological constant there is one. Why squares? In a random walk with steps $s_j$ the squares add up, and if their sum is finite (a finite \emph{birth blur}~\eqref{eq:blur}), the walk stays near its start; this is an image, not a step of the proof.

\emph{Why it matters.} In causal set theory spacetime is a discrete set of events, ordered by causality~\cite{BLMS,BLsurvey}; in models of its growth they are born one by one, and the order of the births must carry no information beyond causality~\cite{RS}. Here spacetime is given; the criterion says when it admits a history of this kind. For probability theory, it says when the first element of a uniformly random order, on larger and larger finite past-closed parts, escapes from every bounded region (Corollary~\ref{cor:equiv}).

\emph{On either side.} In an expanding universe, if the sum of the squares is finite and there is no horizon, then for every probability density on space, fixed in advance, there is almost surely a list for which the proportion of births in any given ball tends in probability to the mass of the density there; a stronger property singles out one (Theorem~\ref{thm:shape}). If the sum is infinite, events can still be born in parallel, at random times (a \emph{Gibbs birth}~\cite{I}): given all other times, those of finitely many events are uniform among the values causality allows. At each positive rate per unit of comoving space, exactly one law of a Gibbs birth is then homogeneous in space (Theorem~\ref{thm:unique}).

\emph{With contractions.} If $a$ may decrease at arbitrarily late times, the convergence of the above integral is neither necessary nor sufficient, and no integral of a nonnegative Borel function of $t$, $V$, $a$ and finitely many derivatives of $a$ gives a criterion by its convergence (Theorem~\ref{thm:limits}). Without a horizon, there is no list if the volume of causal pasts is not $O(V)$ at late times (Theorem~\ref{p1:t}), and uniform births on flat tori that grow in space and in time converge locally in law to a homogeneous Gibbs birth (Theorem~\ref{thm:tori}). Theorem~\ref{p7:t} gives a sufficient condition for a list.

\emph{What is added, and what is not claimed.} This is the sequel of~\cite{I}, which proves the criterion with a horizon or for sufficiently regular expansions. Using it, we prove two of its conjectures for all expanding universes: the criterion, and uniqueness as stated above (Theorem~\ref{thm:unique}). Curved space is not covered. A list does not create spacetime, and the rank of an event is not a time.
\clearpage

\setcounter{tocdepth}{1}
{\small\makeatletter\renewcommand{\@pnumwidth}{2em}\renewcommand{\@tocrmarg}{3em}%
\let\oldaddvspace\addvspace\renewcommand{\addvspace}[1]{\oldaddvspace{0.62\dimexpr#1\relax}}\makeatother\tableofcontents}
\clearpage
\part{The answer for expanding universes: a finite birth blur}
\section{When the events of an expanding universe can be born one at a time}\label{sec:intro}
\subsection{Events, lists of births, and the birth blur}
We consider the spatially flat universe
\begin{equation}\label{eq:frw}
-\dd t^2+a(t)^2\,\abs{\dd x}^2,\qquad x\in\R^d,\ d\ge1,
\end{equation}
with $a>0$ locally Lipschitz; where less is needed, we say so. No field equation is imposed on $a$. The speed of light is one, and the unit of volume is chosen so that it contains one event on average. \phantomsection\label{ix:eta}Conformal time $\eta$ is defined by $\dd\eta=\dd t/a$ and runs over an interval $(\eta_-,\eta_+)$; in the coordinates $(\eta,x)$ light travels at unit speed, and $x$ is the \emph{comoving} position. There is an \phantomsection\label{ix:hor}\emph{event horizon}, in short a horizon, if $\eta_+<\infty$. \phantomsection\label{ix:rho}Put $\bar d=d+1$ and $\varrho=a^{\bar d}$. The \phantomsection\label{ix:spk}\emph{sprinkling} $X$ is a Poisson process whose intensity is the spacetime volume, that is, $\varrho(\eta)\dd\eta\dd x$. Its points are the \phantomsection\label{ix:event}\emph{events}, and an event precedes another one if a signal can travel from the first to the second. Such a sprinkling is the standard way to obtain a causal set that resembles a given universe~\cite{BLMS}. In conformal time the picture is simple: light moves at speed one, whatever the expansion is, and the whole expansion is in the density $\varrho$ with which the events are scattered. Either all causal pasts have finite volume, or all have infinite volume. We assume that they have finite volume, so that almost surely every event has finitely many predecessors; otherwise no event could be the first one.

The realization of $X$, with its causal order, is given. What is drawn at random is the order in which the events are born.
\begin{definition}[{Brightwell and \L{}uczak~\cite[Section~4]{BLgeneral}, \cite[Sections~3, 5 and~6]{BLfixed}}]\label{def:list}
Let $P$ be a countably infinite ordered set in which every element has finitely many predecessors. An \phantomsection\label{ix:oim}\emph{order-invariant measure} on $P$ is the law of a random sequence $x_1,x_2,\dots$ of distinct elements of $P$ such that, for every $k$, the set $\Xi_k=\{x_1,\dots,x_k\}$ contains the predecessors of its elements and, conditionally on this set, the order $(x_1,\dots,x_k)$ is uniform among the orders of $\Xi_k$ compatible with that of $P$. It is \phantomsection\label{ix:faith}\emph{faithful} if almost surely every element of $P$ occurs, and \phantomsection\label{ix:ext}\emph{extremal} if it is not a nontrivial mixture of two others.
If $X$ carries an order-invariant measure, we call the random sequence a \phantomsection\label{ix:list}\emph{list} of births, and say that $X$ \emph{has a list}, or can be born one event at a time.
\end{definition}
If the first two births are two given events, neither of which is a cause of the other, each of them was the first with probability $\frac12$; which pair it is, the rule does not say. If more is given the chances change (Figure~\ref{fig:three}). A list may omit events; if it is faithful, all are born. The uniformity is the whole point: without it, every countable order with finite pasts can be enumerated compatibly with its order. With it there may be no measure at all. If no two elements of $P$ are related, a given element has the same probability of being the $k$-th birth for every $k$; this probability is therefore zero, and $P$ has no list. In space the first event may in the same way escape to infinity, in the limit of larger and larger finite sets. Whether it does depends on how fast the universe grows.

Two \phantomsection\label{ix:V}quantities govern the answer. The first is the spacetime volume that has elapsed per unit of comoving space,
\[
V(\eta)=\int_{\eta_-}^{\eta}\varrho\dd\eta',
\]
which is finite because pasts have finite volume. (It is not the volume of the past of a point.) The second is the length
\[
\ell=\frac V\varrho=\Bigl(\frac{\dd\log V}{\dd\eta}\Bigr)^{-1},
\]
the comoving distance that light travels while $\log V$ increases by one, to first order. It is the analogue, with $\log V$ in place of $\log a$, of the comoving Hubble radius $1/\dot a=\dd\eta/\dd\log a$, where $\dot a>0$ \cite[Section~4.1]{I}; for $a=t^s$ on $(0,\infty)$ with $s>0$ the two are proportional. With the \phantomsection\label{ix:level}\emph{level} $v=\log V$ as a clock, $\dd\eta=\ell\dd v$, and the \phantomsection\label{ix:blur}\emph{birth blur} of the expansion~\cite[Definition~1.2]{I} is
\begin{equation}\label{eq:blur}
\blur=\int^\infty\ell^2\dd v=\int^{\eta_+}\frac V\varrho\dd\eta .
\end{equation}
The two integrals agree if $V\to\infty$, and the blur is used only then. Only whether it is finite matters here, so we do not specify the lower limit, a late level. The integral $\int^\infty\ell\dd v$ is the comoving distance that light still travels, and it is finite if and only if there is a horizon; the blur integrates the square. It is a squared length. Heuristically, its square root is the scale on which the place of a birth can shift during the whole history (Section~\ref{sec:ideas}).

\begin{figure}[!ht]
\centering
\includegraphics{figures/fig1.pdf}
\caption{When all allowed orders are equally likely, two events without predecessors need not have the same chance to be born first. Left, to scale, with light at $45^\circ$: three chosen events, $A$ at position $x=0$ and conformal time $\eta=0$, $B$ at $x=\frac13$, $\eta=1$, and $C$ at $x=2$, $\eta=\frac14$. As $A$ lies in the past of $B$, it must be born before $B$; $C$ is related to neither, so it may be born before, between or after them. Shaded: the three pasts, which continue below the drawing. Green: $A$ and $C$, whose pasts contain neither of the other two events, so that each of them can be born first. Right: given that the first three births are $A$, $B$ and $C$, which requires that their pasts contain no other event, each of the three allowed orders of birth has probability $\frac13$. So $A$ is first in two orders of three, $C$ in one, and $B$ never. The example says nothing about a typical sprinkling or an infinite list.}\label{fig:three}
\end{figure}

\emph{Conventions.} Spacetime is $(\eta_-,\eta_+)\times\R^d$ with the order of Minkowski space: $(\eta,x)\preceq(\eta',x')$ if $\abs{x-x'}\le\eta'-\eta$. We extend $\varrho$ by zero below $\eta_-$. A point $z$ has the \phantomsection\label{ix:height}\emph{height} $\eta_z$, the position $x_z$ and the level $v_z=\log V(\eta_z)$, and we write $V(z)$ for $V(\eta_z)$; it lies \emph{over} its position. \phantomsection\label{ix:late}``Late'' means close to $\eta_+$; if $V\to\infty$, this is the same as at large levels. The constants $C$ and $c>0$ may depend on $d$ and on the expansion, unless we say otherwise; they may change from line to line, and other dependences are shown.

A \phantomsection\label{ix:down}\emph{down-set} of an ordered set contains the predecessors of its elements, an \emph{up-set} their successors. A subset of spacetime with the first property is called \phantomsection\label{ix:pc}\emph{past-closed}. 

\subsection{The criterion in terms of volume, age, and distance}\label{sec:whenlist}
A universe is \phantomsection\label{ix:exp}\emph{expanding}, here and in the title, if $a$ is nondecreasing at late times. So static space counts as expanding. The word ``flat'' in the title refers to space, as in~\eqref{eq:frw}; spacetime is curved in general. The scale factor may stand still for as long as it likes, and what it does early matters only for the finiteness of causal pasts.

\begin{maintheorem}[When there is a list]\label{thm:list}
Let causal pasts have finite volume, let $V\to\infty$, and let $a$ be nondecreasing at late times. Then almost surely $X$ carries an order-invariant measure if and only if the birth blur~\eqref{eq:blur} is finite, and in that case it carries a faithful one. If $t$ is unbounded above, the condition is
\begin{equation}\label{eq:tdta}
\int^\infty\frac{t\,\dd t}{a(t)^2}<\infty .
\end{equation}
\end{maintheorem}
Corollary~\ref{cor:steps} below gives the condition the form $\sum_{j\ge0}s_j^2<\infty$ of the abstract.

\emph{The simplest case.} Let $a=t\,(\log(e+t))^\alpha$ with $\alpha\ge0$. The integral in~\eqref{eq:tdta} behaves like $\int^\infty\dd t/(t\log^{2\alpha}t)$, so there is a list if and only if $\alpha>\frac12$. A horizon needs $\int^\infty\dd t/a<\infty$, that is, $\alpha>1$.

Figure~\ref{fig:first} shows the two sides on finite sets of events: where the blur is infinite, the first birth moves away.
\begin{figure}[htb]
\centering
\includegraphics{figures/fig2.pdf}
\caption{In a universe of infinite blur the first birth moves away from the chosen place $x=0$ as the set of events grows; in one of finite blur it stays near it, at the sizes computed. Here $d=1$. Universe~I: $V=e^\eta$, that is, $a=t/2$ and $\ell=1$. Universe~II: the same up to $V=1$, then $V=\exp(e^\eta-1)$, that is, $\ell=1/(1+v)$. Neither has a horizon. (a),~(b)~The causal past of a late event at $x=0$, with $32$ events on average, for the same sprinkling in the coordinates $(x,V)$, drawn against the level $v=\log V$; the pasts continue below the drawing, where this sprinkling has no event. It is not a random one: out of a hundred it was chosen because its two probabilities, written in the panels, are close to the means in~(c). Discs: the events without predecessors, with an area proportional to the exact probability of being born first in a uniformly random order; small dots: the other events; gray band: distance at most~$2$. (c)~The probability that the first birth lies in the band, for a random sprinkling, against the mean number of events on a logarithmic scale; each value is a proportion, with one standard error, among 10000 sprinklings for means up to 128 and then among fewer, down to 320 for the mean 8192, with one order drawn for each. The late event is a fixed point and not one of the sprinkling, and a sprinkling with no event in its past is replaced by a new one. The rise at the end in universe~I is within the statistical error. The orders are drawn by coupling from the past~\cite{PW}, exactly up to rounding and pseudo-random numbers; the programs and the values are archived with this article. In universe~I the probability tends to zero by Corollary~\ref{cor:equiv}; this is not read off the figure. Universe~II has a list (Theorem~\ref{thm:list}), but nothing is proved here about these particular sets. Part of the difference comes from the shape of the pasts, and the figure does not separate it from the effect of the blur.}\label{fig:first}
\end{figure}

The proof is in Section~\ref{sec:deduction}. Without a horizon, Theorem~\ref{thm:shape} constructs faithful lists when the blur is finite. For infinite blur we prove that a different object is unique, a homogeneous Gibbs birth at a fixed positive rate (Theorem~\ref{thm:unique}). By~\cite[Proposition~12.1]{I}, a positive probability of having a list would contradict this uniqueness.

If there is a horizon, the blur is finite, because $a$ is nondecreasing at late times (see~\eqref{p1:m}). And whenever there is a horizon and $V\to\infty$ there is a list, for every expansion~\cite[Theorem~B(2)]{I}; its existence also follows from~\cite[Theorem~7.1]{BLfixed}, as is explained in~\cite[Section~1.7]{I}. What we show is the case without a horizon. (With a horizon the reason is short. Almost surely, as $V\to\infty$, for every time the points of the boundary $\eta=\eta_+$ whose past has a later event in its interior form a dense open set. So by Baire's theorem some point of the boundary, which depends on the sprinkling, has infinitely many events inside its past. Each of these events precedes all but finitely many of the others, so the first births of finite down-sets of such events stay in a finite set.) The equivalence of~\eqref{eq:tdta} with $\blur<\infty$ is~\cite[Proposition~4.3(2)]{I}; the proof there concerns late times only. Up to a constant factor $t/a(t)$ bounds from below the comoving distance that light has traveled since the time $t/2$, and one adds its square each time the age is multiplied by $e$. One direction is immediate: as $a$ is nondecreasing at late times, $V\le C+t\,a^d$, so $\ell=V/a^{d+1}\le(t+C)/a$, and $\blur=\int^{\eta_+}\ell\dd\eta$ is finite if~\eqref{eq:tdta} holds.

\emph{What may surprise.} The threshold is neither a horizon nor acceleration. For $\frac12<\alpha\le1$ any two comoving observers can exchange signals forever, and yet there is a list. The expansion $a=2t-\log(1+t)$ accelerates forever, and there is none~\cite[Section~1.2]{I}. The dimension of space does not enter the integral. And a sudden rise of the expansion costs nothing: in the limit in which the rise takes no time, light does not travel during it, and births do not spread. What counts is how far light travels while the elapsed volume is multiplied by a constant, in the periods in which the universe takes its time (Section~\ref{sec:staircase}).

\emph{What the theorem does not say.} It says nothing about universes that contract at arbitrarily late times; for these the criterion fails in general (Section~\ref{sec:limits}). It does not describe the lists; Theorem~\ref{thm:shape} does so in part. Curved space and expansions that depend on the direction are not covered. And for the usual cosmological models of Table~\ref{tab:cases} the answers are immediate or follow already from~\cite[Theorem~B(2) and Corollaries~3.2 and~15.4]{I}. What the theorem adds are all the other expansions with $a$ nondecreasing at late times: no regularity beyond this is asked for.

\emph{What is verified in Lean.} For the locally Lipschitz $a$ considered here, the first statement of Theorem~\ref{thm:list}, the criterion and the faithful measure, is also proved in Lean~4~\cite{LEAN}, partly by other arguments than those given here, in each of the following cases: there is a horizon; $\ell$ is unbounded at late times; $\varrho\le V^{1+\xi}$ at late times, where $\xi>0$ depends on $d$ only; the expansion is nearly linear in the sense of~\cite[Definition~1.3]{I}. The formal proof gives no value of $\xi$. These cases contain, for $t>0$, all powers $a=t^s$ with $s\ge0$, the functions $a=t(\log(e+t))^\alpha$ with $\alpha\ge0$, and $a=e^{Ht}$ with $H>0$. They do not contain every expansion of the theorem: without a horizon and with $\ell$ bounded at late times, $\varrho$ may exceed $V^{1+\xi}$ at arbitrarily late times. That there is no list under the hypotheses of Theorem~\ref{p1:t} is proved in Lean too, for such $a$. The form~\eqref{eq:tdta} of the condition and Theorems~\ref{thm:shape}, \ref{thm:unique} and~\ref{thm:limits} are not formalized.

\emph{What monotonicity gives.} If $\varrho$ is nondecreasing on the levels in $[v',v]$, then, as $\ell=e^v/\varrho$,
\begin{equation}\label{eq:mono}
\ell(v)\le e^{v-v'}\ell(v').
\end{equation}
In conformal time, if $\varrho$ is nondecreasing on $[y',y]$, then $V(y)=V(y')+\int_{y'}^y\varrho\le V(y')+(y-y')\varrho(y)$, so that
\begin{equation}\label{p1:m}
\ell(y)\le\frac{V(y')}{\varrho(y')}+(y-y').
\end{equation}

\emph{All cases.} What if pasts are infinite, or if $V$ stays bounded? In flat infinite space, for a universe that is expanding in the above sense, no case is left open.
\begin{corollary}[All cases]\label{cor:answer}
Let $a$ be nondecreasing at late times.
\begin{enumerate}
\item If causal pasts have infinite volume, or if $V$ is bounded, then almost surely $X$ has no list.
\item In all other cases almost surely $X$ has a list if and only if $\blur<\infty$. In particular there is a list if there is a horizon.
\end{enumerate}
If $t$ is unbounded above, then $V$ is not bounded, and $X$ has a list if and only if causal pasts have finite volume and $\int^\infty t\,a^{-2}\dd t<\infty$. If $t<T$ with $T$ finite, there is a horizon, and $X$ has a list if and only if causal pasts have finite volume and $\int^Ta^d\dd t=\infty$. Part~\textup{(1)} holds for every expansion. On a flat torus instead of $\R^d$, with causal pasts of finite volume and for every expansion, there is always a list if $V\to\infty$, and if $V$ is bounded there are finitely many events.
\end{corollary}
\begin{proof}
The past of a point of height $y$ has a volume proportional to $\int_{\eta<y}\varrho(\eta)(y-\eta)^d\dd\eta$. Whether this is finite is decided near $\eta_-$ and does not depend on $y$. If it is infinite, almost surely every event has infinitely many predecessors, and none can be the first. If $V$ is bounded there is no list by~\cite[Corollary~3.2]{I}. The rest of (1) and (2) is Theorem~\ref{thm:list}; with a horizon $\blur<\infty$, because $\ell$ is bounded at late times by~\eqref{p1:m}. If $t$ is unbounded above, so is $V=\int a^d\dd t$, since $a$ is bounded below by a positive constant at late times. If $t<T$, then $\eta_+=\int^T\dd t/a<\infty$ for the same reason. The statement on the torus is~\cite[Corollary~3.6]{I}; without a horizon the existence is~\cite[Corollary~7.2]{BLfixed}, since every event is then incomparable to finitely many others.
\end{proof}

\begin{table}[ht]
\caption{The answer for the usual cosmological models in flat infinite space, with $d\ge2$ for the fluids. The answers hold almost surely, and are immediate or were known from~\cite{I}.}\label{tab:cases}
\centering\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{0.63\textwidth}p{0.31\textwidth}@{}}
\toprule
\emph{Universe} & \emph{Is there a list?}\\
\midrule
static, $a=1$, from an initial instant & no\\
in dimension $d=3$: radiation, $a=t^{1/2}$; matter, $a=t^{2/3}$ & no\\
$a=t$, $t>0$ & no\\
one fluid of constant ratio $w>-1$ of pressure to density, no other term, expanding from $a=0$ & if and only if $w<-1+\frac2d$, that is, if $\ddot a>0$\\
radiation and matter of positive density and a cosmological constant $\Lambda>0$, expanding from $a=0$ & yes, there is a horizon\\
$a=e^{Ht}$, $H>0$, from an initial instant & yes, there is a horizon\\
$a=1$ or $a=e^{Ht}$ for all $t\in\R$ & no, pasts are infinite\\
one fluid with $w<-1$, from an initial instant, up to the finite time $T$ at which $a=\infty$ & if and only if $w\ge-3$\\
\bottomrule
\end{tabular}
\end{table}
In the table, and only there, the fluids obey the Friedmann equations of flat space. For one fluid they give $a=t^s$, up to a constant factor, with $s=2/(d(1+w))$ if $w>-1$, and $a$ is a multiple of $(T-t)^{-2/(d\abs{1+w})}$ if $w<-1$; in the last case $V=\int a^d\dd t$ is unbounded if and only if $\abs{1+w}\le2$.

The exponential expansion occurs twice in the table. From an initial instant on it has a list; continued to all negative times it has none, although the horizon is the same. So a test of the future needs a hypothesis on the past. Infinite space is essential too, as the torus shows.

When are causal pasts finite? \emph{If the universe begins at $t=0$ and $a$ is nondecreasing on all of $(0,\infty)$, they are.} Indeed the past of an event at the age $T$ has the volume
\[
\omega_d\int_0^Ta(t)^d\Bigl(\int_t^T\frac{\dd s}{a(s)}\Bigr)^d\dd t\le\omega_d\int_0^T(T-t)^d\dd t=\frac{\omega_d\,T^{d+1}}{d+1},
\]
where $\omega_d$ is the volume of the unit ball. So a universe of this kind has a list if and only if $\int^\infty t\,a^{-2}\dd t<\infty$.
Finally, the condition can be read on the distances that light travels. \phantomsection\label{ix:sj}For an integer $j\ge0$ let $s_j$ be the comoving distance that light travels while $V$ grows from $e^j$ to $e^{j+1}$.
\begin{corollary}[In terms of distances]\label{cor:steps}
Let causal pasts have finite volume and $V\to\infty$. There is a horizon if and only if $\sum_{j\ge0}s_j<\infty$. If $a$ is nondecreasing at late times, almost surely $X$ has a list if and only if $\sum_{j\ge0}s_j^2<\infty$. For every expansion, if $\sup_{j\ge0}s_j=\infty$, almost surely $X$ has no list.
\end{corollary}
\begin{proof}
As $s_j=\int_j^{j+1}\ell\dd v$, the first claim is clear. We have $s_j^2\le\int_j^{j+1}\ell^2\dd v$. If $a$ is nondecreasing at late times, then by~\eqref{eq:mono} $\ell(v)\le e\int_{v-1}^v\ell\le e(s_{j-1}+s_j)$ for $v\in[j,j+1]$ and large $j$, and
\[
\int_j^{j+1}\ell^2\dd v\le e\,s_j(s_{j-1}+s_j)\le e\bigl(\tfrac12s_{j-1}^2+\tfrac32s_j^2\bigr).
\]
So $\sum s_j^2$ and $\blur$ are finite together. The last statement is Corollary~\ref{p1:c}.
\end{proof}
This is the form to remember: a horizon asks for a finite sum of the distances, a list for a finite sum of their squares. For $a=t$ all $s_j$ are equal, and there is no list. Squares are what one expects if the births shift from scale to scale like the steps of a random walk. This is an intuition and not a step of the proof, and without monotonicity it fails: then $\sum s_j^2<\infty$ is not sufficient (Section~\ref{sec:bursts}). Theorem~\ref{thm:list}, which is used in this section and the next one, is deduced from Theorems~\ref{thm:shape} and~\ref{thm:unique} in Section~\ref{sec:deduction}.

\section{Staircase universes: the squares of the plateau lengths decide}\label{sec:staircase}
Theorem~\ref{thm:list} is easy to apply when the expansion consists of plateaus and rises. We return to this example after each of the main theorems.
\emph{Definition.} A \phantomsection\label{ix:stair}\emph{staircase universe} is a locally Lipschitz $\vr>0$ with finite pasts such that, for large $j$, $\vr=\vr_j$ on a plateau of length $\delta_j\le1$ starting at $\eta_j$; then $\vr$ rises from $\vr_j$ to $\vr_{j+1}\ge\vr_j$, without decreasing, during a time $\varepsilon_j$, and $\eta_{j+1}=\eta_j+\delta_j+\varepsilon_j\uparrow\eta_+$. We suppose $\sum\varepsilon_j<\infty$, so that the rises are short, $\sum\vr_{j-1}/\vr_j<\infty$, so that they are high, and $\sum\vr_j\delta_j=\infty$, so that $V\to\infty$.

\begin{corollary}[The criterion on a staircase]\label{p4:stair}Almost surely a staircase universe carries an order-invariant measure if and only if $\sum\delta_j^2<\infty$. It has a horizon if and only if $\sum\delta_j<\infty$. In particular, for $\delta_j=j^{-p}$, $p\ge0$, there is an order-invariant measure if and only if $p>\frac12$, and a horizon if and only if $p>1$.\end{corollary}
\begin{proof}
The second assertion is clear, since $\sum\varepsilon_j<\infty$. Let $\ell=V/\vr$ and $\ell_j=\ell(\eta_j)$. On the plateau that starts at $\eta_{j-1}$ the volume grows by $\vr_{j-1}\delta_{j-1}$, and during the rise after it by at most $\vr_j\varepsilon_{j-1}$. So $\ell_j\le(\ell_{j-1}+\delta_{j-1})\vr_{j-1}/\vr_j+\varepsilon_{j-1}$. As $\delta_{j-1}\le1$ and $\vr_{j-1}/\vr_j\to0$, the $\ell_j$ are bounded. Then the right side of this inequality is summable, so $\sum\ell_j<\infty$. On the plateau $\ell=\ell_j+(\eta-\eta_j)$, whose integral is $\ell_j\delta_j+\frac12\delta_j^2$. Where $\vr$ does not decrease, $\ell$ grows at most at rate one, so $\ell\le\ell_j+\delta_j+\varepsilon_j\le C$ during the rise, which adds at most $C\varepsilon_j$. Hence $\mathfrak b=\frac12\sum\delta_j^2+O(1)$, and Theorem~\ref{thm:list} applies; $V\to\infty$ since $\sum\vr_j\delta_j=\infty$.
\end{proof}
The rises may be as steep as we like. So for $\frac12<p\le1$ there is no horizon, no bound at all on the growth rate of $\log\vr$, and yet an order-invariant measure. For $p\le\frac12$ there is none, however high the rises are.

On a plateau nothing expands, and light travels the distance $\delta_j$. A horizon adds these distances, and a list adds their squares (Figure~\ref{fig:stair}). After a high rise $\ell$ is close to zero, and it does not matter how high the rise was: $\ell$ has to grow again. Without a horizon no staircase universe satisfies the regularity conditions of~\cite[Definitions~1.3 and~1.5]{I}, which ask at least that $\log\ell$ be a Lipschitz function of $v$ at late levels. Indeed, if this function has the Lipschitz constant $C$, then $\abs{\dd\ell/\dd\eta}\le C$, because $\dd\eta=\ell\dd v$. So the rises, whose total duration is finite, lower $\ell$ by a finite amount in all, while the plateaus raise it by $\sum\delta_j=\infty$; but $\ell$ is bounded.

\begin{figure}[!ht]
\centering
\includegraphics{figures/fig3.pdf}
\caption{On a staircase a horizon adds the lengths of the plateaus, a list adds their squares. Each row shows $\ell=V/\varrho$ against conformal time for one staircase universe, with the same unit on both axes and in all rows. On a plateau of length $\delta_j$ the length $\ell$ grows at rate one; after a steep rise of $\varrho$ it starts again near zero. As $\dd\eta=\ell\dd v$, the colored area is the birth blur, and the black bar is the distance that light travels; an arrow means that it is infinite. Computed for an idealized staircase, whose rises take no time and after which $\ell$ restarts at zero. For the staircases of this section the blur is $\frac12\sum\delta_j^2+O(1)$, so the figure shows which sum decides, and not the value of the blur.}\label{fig:stair}
\end{figure}

\needspace{16\baselineskip}
\section{The two sides of the threshold, and the limits of the criterion}\label{sec:main}
\subsection{Finite blur without a horizon: every density is the shape of a list}
Let the blur be finite, and let there be no horizon. A list cannot treat all places of infinite space alike, since it has a first event. What can it look like after many births? It can be chosen so that its births fill a region prescribed in advance.
\begin{maintheorem}[The shape of a list]\label{thm:shape}
Let causal pasts have finite volume, let $V\to\infty$, and let $a$ be nondecreasing at late times. Let $\blur<\infty$, and let there be no horizon. For a probability density $p$ on $\R^d$ let \phantomsection\label{ix:Tn}$T_n(p)=\{z\in X:\ V(z)\le n\,p(x_z)\}$. There are integers $n_1<n_2<\cdots$, which depend on the expansion only, such that for every probability density $p$ on $\R^d$, almost surely, there is exactly one order-invariant measure $\nu_p$ on $X$ with
\begin{equation}\label{eq:shape}
\E_{\nu_p}\bigl|\Xi_{n_i}\triangle T_{n_i}(p)\bigr|=o(n_i)\qquad(i\to\infty),
\end{equation}
where $\Xi_n$ is the set of the first $n$ births, and the mean is taken under $\nu_p$, with $X$ fixed. This measure is faithful and extremal, and for two densities with $\norm{p-h}_1>0$ almost surely $\nu_p\ne\nu_h$. If $q_1,q_2,\dots$ are the positions of the births, then along \emph{all} integers $n$, in probability under $\nu_p$,
\begin{equation}\label{eq:positions}
\frac1n\sum_{l\le n}\delta_{q_l}\ \longrightarrow\ p(x)\dd x\quad\text{weakly}.
\end{equation}
\end{maintheorem}
A \phantomsection\label{ix:density}density is a fixed finite Borel function, chosen before $X$; if it is changed on a set of measure zero, then almost surely no point of $X$ is over this set, and nothing changes. The set $T_n(p)$ has $n$ elements in the mean over the sprinkling, since the volume per unit of space over $x$ up to the height at which $V=n\,p(x)$ is $n\,p(x)$. So~\eqref{eq:shape} says that the first $n_i$ births are, up to a small proportion, the events below this height.

\emph{The simplest case.} Take a staircase universe with $\delta_j=j^{-3/4}$, and let $p$ be the uniform density on a ball. Under $\nu_p$ all but a vanishing proportion of the first $n$ births lie over the ball, in probability. And yet every event of the universe is born, however far from the ball.

\emph{What may surprise.} The density is prescribed in the infinitely distant future, and it is felt at finite ranks: for two different densities the laws of the first $k$ births differ, for some $k$. In particular, whenever there is a list there are many faithful extremal ones, also with a horizon~\cite[Corollary~8.12]{I}.

\emph{What the theorem does not say.} The word ``one'' refers to the measures with the property~\eqref{eq:shape}. Whether another extremal measure can share with $\nu_p$ the limiting distribution~\eqref{eq:positions} alone is open even under the regularity conditions of~\cite{I}, see~\cite[Section~21, Problem~(2)]{I}. The property~\eqref{eq:shape} holds along the integers $n_i$ and may fail along others, while~\eqref{eq:positions} does not suffer from this; an example is Proposition~\ref{prop:otherintegers}. Limiting distributions without a density are not treated here. The horizon has to be excluded. Say that a place $x$ sees an event if the event lies in the past of the boundary point $(\eta_+,x)$. With a horizon some places may see only finitely many events, and the limiting distribution of the positions is carried by those that see infinitely many~\cite[Proposition~8.11]{I}. For $a=e^{e^t}$, from an initial instant, a given place sees finitely many events in mean. So the places that see infinitely many form a set of measure zero, and no density can occur.

\subsection{Infinite blur: no list, and one law of homogeneous births at each rate}
If $V\to\infty$ and there is no list, the events can still be born in parallel: each receives a random time instead of a rank. For finitely many events one takes independent uniform times in an interval, on the condition that they increase along the causal order. For infinitely many this is asked of every finite part, given the rest. These times are not the cosmic times of the events.
\begin{definition}[{Gibbs births~\cite[Definition~1.4]{I}}]\label{def:gibbs}
A \phantomsection\label{ix:gibbs}\emph{Gibbs birth} of $X$ assigns to its events random times $T_x\in(0,\infty)$, increasing along the causal order, such that for each finite $F\subset X$, conditionally on $X$ and on the times outside $F$, the times in $F$ are uniform on the set of values that the order allows. It is \phantomsection\label{ix:hom}\emph{homogeneous} if the joint law of $X$ and $T$ is invariant under translations of space and the expected number of births before time $s$ per unit of comoving volume is finite for every $s$. It has \phantomsection\label{ix:rate}\emph{rate} $c$ if, almost surely, for every $s$ the number of births before time $s$ over the ball $B(0,R)$, divided by its volume, tends to $cs$ as $R\to\infty$.
\end{definition}
If pasts have finite volume and $V\to\infty$, there is a homogeneous Gibbs birth of each rate $c>0$~\cite[Theorem~11.1]{I}. It has no first event, since infinitely many events are born before any positive time. By the law of a birth we mean the joint law of $X$ and $T$. The set of allowed values in the definition is bounded, because for $V\to\infty$ every event has infinitely many successors. We also speak of a \phantomsection\label{ix:birth}\emph{birth in parallel}. In the proofs the whole family $T=(T_x)$ is called \emph{a birth}, as in ``a birth of rate one''; ``the births before $s$'' are the events that are born before the time $s$. The question is whether there is only one.
\begin{maintheorem}[When a birth in parallel is unique]\label{thm:unique}
Let causal pasts have finite volume, let $V\to\infty$, and let $a$ be nondecreasing at late times. If $\blur=\infty$, then for every $c>0$ there is exactly one law of a homogeneous Gibbs birth of rate $c$.
\end{maintheorem}
\emph{The simplest case.} In static space, from an initial instant, there is no list, and at each rate there is one law of a homogeneous birth~\cite[Theorem~D(1) and Lemma~15.1]{I}. The theorem adds, for instance, the staircase universes with $\delta_j=j^{-1/2}$, whose rises may be as steep as we like.

\emph{What may surprise.} Under the hypotheses of Theorem~\ref{thm:list} uniqueness holds where there is no list, and only there: if $X$ has a list with positive probability, there are uncountably many laws at each rate~\cite[Proposition~12.1]{I}. This is not obvious, since a list singles out a place and a homogeneous birth does not. The idea there is to scatter many independent sources over space, with a small density, to give each of them its own list, to take a large number of first births from each list, and to give all these events new times, uniform among those that increase along the causal order. The result is homogeneous, but near a source births come unusually early. If there were only countably many ergodic laws of a given rate, one could use sources of infinitely many types and choose their densities so small that the result is no mixture of these laws. So, under the hypotheses of Theorem~\ref{thm:list}, the events of a universe can be born one at a time exactly when, at a given rate, they can be born in parallel in more than one homogeneous way.

\emph{What the theorem does not say.} One law is meant among the \emph{homogeneous} births, and \emph{at a given rate}. If the law of a homogeneous birth $T$ of rate one is unique, all homogeneous births are, in law, the $T/\Gamma$ with a random variable $\Gamma>0$ of finite mean that is independent of $(X,T)$ (Proposition~\ref{cor:all}). Births that are not homogeneous are outside this article. Some always exist for a trivial reason: divide all times of a homogeneous birth by a positive function of the sprinkling, for example by one plus the number of events in a fixed bounded region of spacetime. For the regular expansions of~\cite[Definition~1.3]{I} with $\blur=\infty$, for example for $a=t$, there are also births that advance in a direction of space and have no finite rate~\cite[Section~16]{I}. Whether a birth that is not homogeneous can have a constant positive rate is asked, for the class \textup{(W)} of Section~\ref{sec:known} and $\blur=\infty$, in~\cite[Section~21, Problem~(5)]{I}.

We say that the first births \phantomsection\label{ix:esc}\emph{escape uniformly} if for every bounded $B\subset\R^d$ the probability that the first element of a \phantomsection\label{ix:ule}uniform linear extension of $D$, that is, of an order drawn uniformly among those of $D$ that respect causality, lies over $B$ tends to zero, uniformly over the finite down-sets $D$ of $X$, as $\abs D\to\infty$.
\begin{corollary}[Five equivalent conditions]\label{cor:equiv}
Let causal pasts have finite volume, let $V\to\infty$, and let $a$ be nondecreasing at late times. The following are equivalent:
\begin{enumerate}
\item $\blur=\infty$;
\item almost surely $X$ has no list;
\item almost surely the first births escape uniformly;
\item for every $c>0$ there is exactly one law of a homogeneous Gibbs birth of rate $c$;
\item for some $c>0$ there is exactly one law of a homogeneous Gibbs birth of rate $c$.
\end{enumerate}
\end{corollary}
The proof is in Section~\ref{sec:equivproof}. Table~\ref{tab:results} collects this and what is proved without monotonicity.
\begin{table}[htb]
\caption{For expanding universes the blur decides both questions, whether there is a list and whether a homogeneous Gibbs birth of a given rate has only one law; without monotonicity the answers are partial. In every row causal pasts have finite volume and $V\to\infty$. The answers about lists hold almost surely.}\label{tab:results}
\centering\tabstyle
\begin{tabular}{@{}L{4.85cm}L{2.2cm}L{3.2cm}L{2.55cm}@{}}
\toprule
\emph{Hypothesis} & \emph{Is there a list?} & \emph{Laws at a given rate} & \emph{Statement}\\
\midrule
\tabgroup{4}{Expanding: $a$ nondecreasing at late times}
\addlinespace[2pt]
horizon (then $\blur<\infty$) & yes & uncountably many & Corollary~\ref{cor:answer}\\
no horizon, $\blur<\infty$ & yes & uncountably many & Theorems~\ref{thm:list}, \ref{thm:shape}\\
$\blur=\infty$ (then no horizon) & no & exactly one & Theorems~\ref{thm:list}, \ref{thm:unique}\\
\addlinespace[6pt]
\tabgroup{4}{Arbitrary: $a$ may also decrease at late times}
\addlinespace[2pt]
horizon & yes & uncountably many & \cite[Thm.~B(2)]{I}\\
no horizon & both occur & depends on the expansion; large tori select one & Theorems~\ref{thm:limits}(1), \ref{thm:tori}, \ref{thm:slowvol}\\
no horizon, $\liminf V/\cV=0$ & no & at least one & Theorem~\ref{p1:t}\\
no horizon, $V$ grows very slowly~\eqref{eq:slowvol} & no & exactly one & Theorem~\ref{thm:slowvol}\\
volume bursts~\eqref{p2:B}, no horizon & no & at least one & Theorem~\ref{p2:T}\\
fine-scale redistribution of an expansion of the class (R) of~\cite[Definition~1.3]{I}, of finite blur and without a horizon & yes & uncountably many & Theorem~\ref{p3:A}\\
$\int^{\eta_+}\min(1,\ell)\dd\eta<\infty$ and total variation of $\varrho$ at most $V^{1+o(1)}$~\eqref{p7:var} & yes & uncountably many & Theorem~\ref{p7:t}\\
\bottomrule
\end{tabular}
\tabnotes{\emph{Laws at a given rate}: the number of laws of a homogeneous Gibbs birth (Definition~\ref{def:gibbs}) of one fixed rate $c>0$. There is always at least one~\cite[Theorem~11.1]{I}, and there are uncountably many if there is a list~\cite[Proposition~12.1]{I}. Where the table says ``at least one'', there is no list, and we do not know in general whether there is only one law (Section~\ref{sec:open}(3)). The volume of the past of a point is $\cV$. The regularity of $\varrho$ that is needed is in the statements.}
\end{table}

Condition~(3) of Corollary~\ref{cor:equiv} concerns finite sets of events only. It says that the place of the first birth of a very large finite down-set cannot be kept in a bounded region.

If pasts are finite, $V\to\infty$ and there is no horizon, a birth of rate one in infinite space is obtained as a local limit in law of births on flat tori whose side and elapsed volume per unit of comoving space both tend to infinity (Theorem~\ref{thm:tori}, recalled in Section~\ref{sec:limits}).

\subsection{How the two sides give the criterion}\label{sec:deduction}
Theorem~\ref{thm:shape} is proved in Sections~\ref{sec:setting} to~\ref{sec:fill}, and Theorem~\ref{thm:unique} in Sections~\ref{sec:overview} to~\ref{sec:conclusion}. These proofs do not use Theorem~\ref{thm:list}.
\begin{proof}[Proof of Theorem~\ref{thm:list}, given Theorems~\ref{thm:shape} and~\ref{thm:unique}]
Let $\blur<\infty$. If there is a horizon, almost surely $X$ carries a faithful order-invariant measure by~\cite[Theorem~B(2)]{I}. If there is none, Theorem~\ref{thm:shape} gives faithful measures.

Let $\blur=\infty$. If $X$ carried an order-invariant measure with positive probability, there would be uncountably many laws of homogeneous Gibbs births of rate one by~\cite[Proposition~12.1]{I}, whose idea is recalled after Theorem~\ref{thm:unique}, in contradiction to that theorem. The form~\eqref{eq:tdta} of the condition is~\cite[Proposition~4.3(2)]{I}.
\end{proof}

\subsection{With contractions, no integral of instantaneous quantities decides}\label{sec:limits}
Is it essential that $a$ does not decrease? Contractions, however brief, can change the answer if they recur forever. That the blur may be infinite although there is a list is shown in~\cite[Section~4.3]{I} by an expansion with a horizon. That article left two questions. First, is the convergence of $\int^\infty\min(1,V/\varrho)\dd\eta$ the right condition in general? Second, is there a condition that is valid for every expansion~\cite[Section~21, Problem~(7)]{I}? Part~(1) of the next theorem shows that, even without a horizon, the convergence of this integral is not necessary for a list. By part~(2) the second question is not answered by the convergence of any integral of a nonnegative Borel function of $t$, $V$, $a$ and finitely many derivatives of $a$.
\begin{maintheorem}[Limits of the criterion]\label{thm:limits}
\leavevmode
\begin{enumerate}
\item There is a smooth $a>0$ on $(0,\infty)$ with finite pasts, $V\to\infty$ and no horizon for which almost surely $X$ carries a faithful order-invariant measure, although $\int^\infty t\,a^{-2}\dd t=\infty$, $\blur=\infty$ and even $\int^\infty\min(1,V/\varrho)\dd\eta=\infty$. There is another one for which $\int^\infty t\,a^{-2}\dd t<\infty$ and almost surely $X$ has no list.
\item Let $m\ge0$ and let $\Phi\ge0$ be a Borel function. It is false that for all smooth $a>0$ on $(0,\infty)$ with finite pasts, $V\to\infty$ and no horizon, $X$ almost surely has a list if and only if
\[
\int^\infty\Phi\bigl(t,V,a,\dot a,\dots,a^{(m)}\bigr)\dd t<\infty .
\]
\end{enumerate}
\end{maintheorem}
\emph{The simplest case.} Start from $a=t\log(e+t)$, which has a list. For the first universe of part~(1) redistribute the elapsed volume within extremely short intervals of conformal time, keeping the volume of each. These intervals are much shorter than the typical distance from an event to its neighbors. So from a certain scale on, in the windows of spacetime where births are decided at a given scale, this changes no causal relation, and the list remains (Theorem~\ref{p3:A}); but $\varrho$ is very small during a fixed proportion of the conformal time, and the integrals diverge. For the second one add a large volume suddenly, and then let comparatively little be added for a long conformal time, again and again. As $a$ never falls below $t\log(e+t)$, the first integral converges, but along a sequence of late times the volume of the past of a point becomes arbitrarily large compared with $V$ (Proposition~\ref{prop:both}).

The staircase shows the difference as well. Let the scale factor fall back after each rise, so that nearly all volume comes in bursts, separated by gaps of length $\delta_j=j^{-p}$. If the bursts are brief and grow fast enough, in the precise sense of~\eqref{p2:B}, there is a list if and only if there is a horizon (Theorem~\ref{p2:T}), that is, for $p>1$ instead of $p>\frac12$. Heuristically, on a plateau the place of a birth shifts by random steps, which partly cancel; across a gap the births spread as far as light can travel. Figure~\ref{fig:four} compares the two and shows two universes of the kinds used for part~(1), and Table~\ref{tab:tests} lists what is known of each test.

\emph{What may surprise.} It does not help to use more derivatives. Longer and longer periods, in conformal time, in which comparatively little volume is added destroy a list if they recur forever. But they can be cut into pieces each of which occurs in a redistribution that keeps one, and a quantity that is computed at each instant does not see the difference (Theorem~\ref{thm:local}).

\emph{What the theorem does not say.} Part~(2) excludes one kind of condition. It does not exclude those that use conformal time, the volume of the past of a point, or averages over an interval of time. In the first universe of part~(1), and in part~(2), $a$ varies very fast, on extremely short scales; so these examples limit what can be read off the scale factor, and not what happens in universes that vary slowly on these scales. For every expansion without a horizon Theorem~\ref{thm:escape} gives a condition that is necessary and sufficient, but it is read off the sprinkling and not off the scale factor.

\begin{table}[!ht]
\caption{If the universe may contract, the test in proper time fails in both directions, and no other test of this list is known to be both necessary and sufficient. Causal pasts have finite volume, $V\to\infty$, and there is no horizon; the answers hold almost surely.}\label{tab:tests}
\centering\tabstyle
\begin{tabular}{@{}L{4.1cm}lL{2.75cm}@{\hspace{10pt}}lL{4.1cm}@{}}
\toprule
\emph{Test} & \multicolumn{2}{@{}l}{\hspace{5pt}\emph{Necessary for a list?}} & \multicolumn{2}{@{}l@{}}{\emph{Sufficient for a list?}}\\
\midrule
$\int^\infty t\,a^{-2}\dd t<\infty$, for $t$ unbounded above & no & Proposition~\ref{p3:A'} & no & Proposition~\ref{prop:both}\\
$\blur<\infty$ & no & Proposition~\ref{p3:A'} & open & Section~\ref{sec:open}(1); yes under~\eqref{p7:var}, by Theorem~\ref{p7:t}\\
$\int^\infty\min(1,\ell)\dd\eta<\infty$ & no & Proposition~\ref{p3:A'} & open & Section~\ref{sec:open}(1)\\
the same, if $\varrho$ satisfies~\eqref{p7:var} & open & Section~\ref{sec:open}(1) & yes & Theorem~\ref{p7:t}\\
\addlinespace[6pt]
$\sum_js_j^2<\infty$ & open & Section~\ref{sec:open}(2) & no & Proposition~\ref{prop:squares}\\
$\sup_js_j<\infty$ & yes & Corollary~\ref{cor:steps} & no & $a=t$, end of Section~\ref{sec:whenlist}\\
$\liminf V/\cV>0$ & yes & Theorem~\ref{p1:t} & no & $a=t$, Section~\ref{sec:slow}\\
\bottomrule
\end{tabular}
\tabnotes{Here $s_j$ is the comoving distance that light travels while $V$ grows from $e^j$ to $e^{j+1}$, and $\cV$ is the volume of the past of a point. The condition~\eqref{p7:var} bounds the total variation of $\varrho$ by $V^{1+o(1)}$, for $\varrho$ locally Lipschitz.}
\end{table}

Three results hold without monotonicity. We state them in a short form; the complete statements are in the sections named.
\begin{recalled}{Theorem~\ref{p1:t}, in short}
Let causal pasts have finite volume, and let there be no horizon. If along a sequence of late times the elapsed volume $V$ becomes negligible compared with the volume of the causal past of a point at the same time, then almost surely $X$ has no list.
\end{recalled}
\noindent This is not the negative half of Theorem~\ref{thm:list}, and it is not necessary: for $a=t$ the hypothesis fails, and there is no list. A consequence is that without a horizon a list requires that $V$ grow at least exponentially in conformal time (Corollary~\ref{cor:exp}). The mechanism, that first births escape to infinity, is that of~\cite[Proposition~3.1]{I}; the condition is explicit.
\begin{recalled}{Theorem~\ref{thm:tori}, in short}
Let causal pasts have finite volume, let $V\to\infty$, and let there be no horizon. On a flat torus of side $L$ give the events with $V\le\Theta$ random times in $(0,\Theta)$, uniform among those that increase along the causal order. As $L\to\infty$ and $\Theta\to\infty$, in any manner, these times converge locally in law to a homogeneous Gibbs birth of rate one in infinite space.
\end{recalled}
\noindent When there are many homogeneous births of rate one, large tori thus select one of them. The birth is unique for expanding universes of infinite blur, by Theorem~\ref{thm:unique}, and also for universes without a horizon in which $V$ tends to infinity very slowly, in the precise sense of~\eqref{eq:slowvol}, as for $a=t^{-1/d}$ from a positive time on (Theorem~\ref{thm:slowvol}). Such universes contract at arbitrarily late times.
\begin{recalled}{Theorem~\ref{p7:t}, in short}
Let causal pasts have finite volume, and let $V\to\infty$. If $\int^{\eta_+}\min(1,V/\varrho)\dd\eta<\infty$, and if the total variation of $\varrho$ from some fixed height up to the height $\eta$ is at most $V(\eta)^{1+o(1)}$, then almost surely $X$ has a list in which every event is born.
\end{recalled}
\noindent So $\varrho$ may fall as deeply and as suddenly as it likes, if it does so neither too often nor for too long in conformal time. In the examples of Section~\ref{sec:general} one starts from a density that satisfies the hypotheses, and the falls may take away volume as long as $V$ remains at least a fixed fraction of what it was; the comments after the theorem give the full conditions.

\begin{figure}[!ht]
\centering
\includegraphics{figures/fig4.pdf}
\caption{Waits in which the volume hardly grows, relative to what is already there, can destroy a list if they recur forever; a sufficiently fine redistribution of the volume does not. The level $v=\log V$ against conformal time, with the same scales in the four panels. (a)~A staircase with plateaus $\delta_j=1/j$ (open bars) and $\varrho_j=e^{j^2/2}$: the volume grows throughout each plateau (Corollary~\ref{p4:stair}). (b)~Universe~II of Figure~\ref{fig:first}, whose volume is redistributed within cells too short to be seen. One of them is enlarged: during its first half (filled bar) little is added. The list remains (Theorem~\ref{p3:A}). (c)~Bursts separated by waits $\delta_j=1/j$ (filled bars), in which almost nothing is added (Theorem~\ref{p2:T}). (d)~Waits whose lengths tend to infinity, each after an addition so large that $V$ at most doubles during the wait (Theorem~\ref{p1:t}, Proposition~\ref{prop:both}); the drawing shows the first four. Bottom: the answers for $\delta_j=j^{-p}$; open circles are values that do not belong to the ray on their right. In the gray range $\frac12<p\le1$ a staircase has a list, bursts have none, and neither has a horizon. Panels (a) and~(b) are computed, with rises of duration zero in~(a); (c) and~(d) are schematic, with bursts of duration zero, and the conditions~\eqref{p2:B}, which concern large $j$, fail at all the bursts shown. The hypotheses of the theorems concern arbitrarily late times, which no panel can show, and durations alone give no criterion.}\label{fig:four}
\end{figure}

\subsection{What was known, and what is added}\label{sec:known}
Order-invariant measures were introduced under this name by Brightwell and \L{}uczak~\cite{BLgeneral,BLfixed}. They proved general facts on them, gave conditions for existence~\cite[Theorem~7.1 and Corollary~7.2]{BLfixed}, and showed that for a class of trees such a measure exists if and only if a series converges, and is then unique~\cite[Proposition~9.3]{BLfixed}. They asked for the ordered sets that carry one, and for those that carry exactly one~\cite[Section~11]{BLfixed}. They also asked whether the sprinkling in a quadrant of the plane carries one~\cite[Section~11, Problem~3]{BLfixed}, which is the case $d=1$, $a=t$ here, and whether, in a uniformly random order of the events of the square $[0,n]^2$ at its corner, the probability that the event with the smallest sum of coordinates comes first almost surely tends to zero as $n\to\infty$~\cite[Section~11, Problem~4]{BLfixed}. It carries none~\cite[Theorem~B]{VignaliA}, and the probability tends to zero~\cite[Corollary~13.16]{VignaliA}. The same question for the future light cone of a point is discussed in~\cite[Section~4]{BLsurvey}, for random processes that are defined together with the sprinkling; for almost every fixed sprinkling of it there is no such measure~\cite[Theorem~B and Remark~14.20]{VignaliA}. A causal set that grows by the birth of one element at a time, in an order that carries no information, goes back to Rideout and Sorkin~\cite{RS}; there the causal set itself is random and is made by the growth, while here it is given, and only the order of the births is random. For sprinklings in infinite space we build on~\cite{I}; the literature on diffusion in expanding media is discussed in~\cite[Section~1.7]{I}.

\emph{Theorem~\ref{thm:list}} proves \cite[Conjecture~21.1]{I}; the form of Corollary~\ref{cor:steps} was expected there too~\cite[Section~21, Problem~(7)]{I}. It was known in the following cases: with a horizon there is a list~\cite[Theorem~B(2)]{I}; if $t$ ranges over $(0,\infty)$ and $\dot a$ is bounded at late times there is none~\cite[Theorem~A]{I}, and if $\ell$ is unbounded there is none either, under the hypotheses of~\cite[Proposition~3.3]{I}; and the criterion holds for expansions that are \phantomsection\label{ix:nl}\emph{nearly linear}, that is, with $V\to\infty$ and $\abs{\dd\log\ell/\dd v}\le C/v$ at almost every late level, or belong to a class~\textup{(W)}, in which $\log\ell$ is a Lipschitz function of $v$ and $\ell$ decreases more slowly than every negative power of $V$, uniformly in the level from which one starts, in the precise sense of~\cite[Definition~1.5]{I}; see~\cite[Theorem~B(1) and Corollary~15.4]{I}. We prove it for all expansions with $a$ nondecreasing at late times.

\emph{Theorem~\ref{thm:shape}.} For nearly linear expansions of finite blur without a horizon every probability measure on $\R^d$ is the limiting distribution of the births for a faithful extremal measure; the convergence is almost sure, and one set of sprinklings of full probability serves all probability measures~\cite[Theorem~C]{I}. For the class~\textup{(W)} and the densities of the class $\mathcal P$ of Section~\ref{sec:regular} such measures are constructed in~\cite[Section~H.17]{I}, where the approximation~\eqref{eq:shape} holds along all integers~\cite[Proposition~H.17]{I}. That an approximation of this kind singles out a measure is used in~\cite[Proposition~7.2(1) and Theorem~8.8(2)]{I}. We add all other expanding universes of finite blur without a horizon, but only for measures with a density, one density at a time, and with convergence in probability.

\emph{Theorem~\ref{thm:unique}}, together with Theorem~\ref{thm:list}, proves \cite[Conjecture~21.2]{I}. Existence was known~\cite[Theorem~11.1]{I}, and so was uniqueness in the class~\textup{(W)}~\cite[Theorem~D(1)]{I}.

\emph{Theorem~\ref{thm:limits}} is a partial and negative answer to \cite[Section~21, Problem~(7)]{I}, which asks for a condition that is necessary and sufficient for every expansion. Such a condition on the scale factor is still not known.

\emph{The other results.} Theorem~\ref{thm:tori} answers \cite[Section~21, Problem~(4)]{I} for expansions without a horizon, if the side of the torus and the volume elapsed per unit of comoving space both tend to infinity, in any manner; if this volume tends to infinity first, the times are close to the same limit, up to an error that vanishes as the side tends to infinity. Theorem~\ref{thm:slowvol} answers a case of Problem~(3) there, which includes $a=t^{-1/d}$.

\needspace{4\baselineskip}
An integral of the same form as in~\eqref{eq:tdta} decides, by March's criterion~\cite{March} in dimension three, whether a rotationally symmetric manifold carries nonconstant bounded harmonic functions. We know of no direct connection of the two problems~\cite[Section~4.2]{I}.

For general expansions we have not found in the literature a criterion for the existence of an order-invariant measure on a sprinkling, a uniqueness theorem for births in parallel, or a statement like Theorem~\ref{thm:limits}; and Theorems~\ref{thm:shape}, \ref{p1:t}, \ref{p2:T} and~\ref{p7:t} answer no question that we have found stated outside~\cite{I}.

\subsection{The ideas of the proofs, and what can be reused}\label{sec:ideas}
\emph{Going down.} The lists constructed here are limits of uniform random orders of finite down-sets. We start from a very large finite set of events that contains its pasts, and go down: given the set of the first births, their order is again uniform. This can be repeated through all scales, because a relative error made at a large scale is not amplified at the smaller ones: if two finite down-sets differ by a small proportion of their elements, their first births at a smaller scale can be coupled so as to differ, in mean, by no larger a proportion (Section~\ref{sec:setting}). When the volume is divided by $e$ at the level $v$, births may move by a distance of order $\ell(v)$, and heuristically, on the scale of many steps, this is a diffusion. The proof compares the region that they fill with one described by a profile. For infinite blur the profile solves the heat equation $u_v=-\ell^2\Delta u$, read from late levels down to early ones, whose total running time is the blur. If the blur is finite, a profile chosen at infinity is still visible in the first births, and there is a list. If it is infinite, the profiles that occur in the proof are flattened, any two homogeneous births of the same rate follow the volume along a common sequence of times, and there is only one law.

Under regularity conditions on the expansion this was carried out in~\cite{I}. A \emph{labeling} of a finite set of events gives each of them a number in $[0,1]$, increasing along the causal order; the order of uniformly random labels is a uniform linear extension. Labelings are points of a cube, volumes of sets of them are estimated by a variational integral, and births are kept below a \emph{barrier}, a region that shrinks from step to step and that few births leave. Both tools need $\log\varrho$ to vary moderately. Now only monotonicity is left: by~\eqref{eq:mono} $\ell$ cannot rise quickly, though it can fall as fast as it likes.

\emph{Finite blur.} The barrier is close to $\{V\le np\}$ when $n$ births remain. At suitable sizes $n$ it has almost the same volume, and few births are outside it in mean, so the births nearly fill it. The barriers used here, whose shape is given by a fixed density $p$, give way a little at each level, by a proportion at least of order $\ell^2$. These proportions can be chosen with a finite sum because the blur is finite, and this is where its finiteness is used. \emph{The hard spot} is that nothing bounds the rate of expansion. When $\ell$ is smaller than a small power of $1/V$, there may be fewer than one event in a cell of size $\ell$, and the hypotheses of the volume estimates, which use continuous profiles, are no longer guaranteed. The levels where this happens are grouped into \emph{zones}, and each zone is crossed in one step: by counting if $\ell$ decreases slowly at its entrance (Proposition~\ref{p5:cross}), and by separating two very different scales if $\ell$ falls suddenly (Proposition~\ref{p6:drop}).

\emph{Infinite blur.} Now a loss of order $\ell^2$ at each level is too much, and the barrier must diffuse. We follow the front of a birth, the volume up to which the births have come over each place at a given time, divided by this time. An entropy, the mean of a convex function of the front, shows that at some late times the front, cut off at large and small values, is in mean nearly flat over distances much larger than those over which births can shift during the whole earlier history. If on a positive part of space the front stayed behind the elapsed volume, this deficit would persist down to early times, and the births would then be too few. The barrier that shows this has a shape that solves the heat equation, and its losses are of second order. \emph{The hard spots} are two. At a sudden fall of $\ell$ the profile has to be nearly constant on the scale that $\ell$ had before the fall; from many starting levels the history above each fall is long enough to flatten it (Lemma~\ref{lem:start}). And the entropy sees bounded observables only, so that the missing births could hide in high and rare peaks of the front. That they do not is the main step (Proposition~\ref{prop:mass}).

\emph{What can be reused.} Theorem~\ref{p1:t} is quantitative. Like the criterion for two births to have the same law (Proposition~\ref{prop:criterion}) and the convergence on tori, it needs only a locally integrable density. Lemma~\ref{p6:lift} is an inequality for all finite partial orders. Lemma~\ref{lem:localize} compares a random order with one in a small region, and the proof of Theorem~\ref{p2:T} uses the Brunn--Minkowski inequality to show that births must spread.

Figure~\ref{fig:map} shows how the steps of the two proofs depend on each other.

\subsection{Where to go, and what to skip}\label{sec:guide}
Parts and sections are numbered separately.

\emph{If you want to know what this says about cosmological models,} read the foreword, Table~\ref{tab:cases}, Corollary~\ref{cor:answer}, Section~\ref{sec:staircase} and the comments after Theorems~\ref{thm:list} to~\ref{thm:limits}. If you have a scale factor in mind, check first that it does not decrease at late times and that causal pasts have finite volume; then use~\eqref{eq:tdta} if $t$ is unbounded above, and Corollary~\ref{cor:answer} if it is not. If it decreases at arbitrarily late times, see Table~\ref{tab:tests}. For sudden additions of volume go on to the statement of Theorem~\ref{p2:T} and the idea after it, and for what is not known to Section~\ref{sec:open}. Skip Parts~2 and~3 and the appendices: the statements of Part~1 do not need their notation.

\emph{If you come from probability or combinatorics,} begin with Definitions~\ref{def:list} and~\ref{def:gibbs}, and then read Section~\ref{sec:slow}. It contains a complete argument that excludes a list, by counting, from two facts on linear extensions quoted from~\cite{I}. Go on to the proof of Theorem~\ref{p2:T}, where births are forced to spread. For Theorem~\ref{thm:shape} read Sections~\ref{sec:setting} and~\ref{sec:fill}, together with the definitions in Section~\ref{sec:zones} and at the beginning of Section~\ref{p6:sec:step}, and take Lemmas~\ref{p5:arrive} and~\ref{p6:barrier} and Propositions~\ref{p5:cross}, \ref{p6:ord} and~\ref{p6:drop} for granted. For Theorem~\ref{thm:unique} begin with Section~\ref{sec:slowvol}, where the same mechanism appears in its shortest form, without barriers. Then read Sections~\ref{sec:overview} and~\ref{sec:conclusion}, together with the definitions in Sections~\ref{sec:good}, \ref{sec:entropyfront}, \ref{sec:constants}, \ref{sec:steep}, \ref{sec:obstacles}, \ref{sec:profiles}, \ref{sec:logcorr}, \ref{sec:adjusted}, \ref{sec:standing} and~\ref{sec:regions}, and take Lemmas~\ref{lem:uniform}(c), \ref{lem:entropy}, \ref{lem:goodobst} and~\ref{lem:clock} and Propositions~\ref{prop:flat}, \ref{prop:down} and~\ref{prop:mass} for granted. On a first reading of Sections~\ref{sec:zonesobst} to~\ref{sec:local} keep the definitions just listed and the statements of Lemmas~\ref{lem:goodobst} and~\ref{lem:clock}; then turn to Figure~\ref{fig:descent} and Section~\ref{sec:down}. The proofs of the local estimates can wait until you check a step of the descent.

\emph{If you check the proofs,} these are the last steps. Theorem~\ref{thm:list} is deduced in Section~\ref{sec:deduction} from Theorems~\ref{thm:shape} and~\ref{thm:unique} and three results of~\cite{I}: Theorem~B(2), Proposition~4.3(2) and Proposition~12.1. Theorem~\ref{thm:shape} is proved in Section~\ref{sec:shape}, from Proposition~\ref{p6:main} and its proof in Section~\ref{p6:sec:proof}. Theorem~\ref{thm:unique} is proved in Section~\ref{sec:endproof}, from Propositions~\ref{prop:criterion}, \ref{prop:flat}, \ref{prop:down}, \ref{prop:mass} and~\ref{prop:nodeficit}; the existence is \cite[Theorem~11.1]{I}. Corollary~\ref{cor:equiv} is proved in Section~\ref{sec:equivproof}, and Theorem~\ref{thm:limits} at the end of Section~\ref{sec:nolocal}, from Propositions~\ref{p3:A'} and~\ref{prop:both} and Theorem~\ref{thm:local}, which rest on Theorems~\ref{p1:t} and~\ref{p3:A}. In ten places a proof of~\cite{I} is followed and only the changes are written, so that this text is needed at hand; the first is Theorem~\ref{thm:escape}, and Section~\ref{sec:labels} lists them. Part~3 uses results of Sections~\ref{sec:setting} to~\ref{sec:existence}. Elsewhere~\cite{I} is used through its statements, and at a few points through one step of a proof there, whose result is then stated here; so a reader without it can follow the argument outside these ten places by taking the quoted statements for granted. The symbols of Part~3 are in Table~\ref{tab:notation}.

\emph{If you know~\cite{I},} read Section~\ref{sec:known}, and then Sections~\ref{sec:counting}, \ref{p6:sec:drop} and~\ref{sec:zonesobst}, where the regularity assumed there is given up, and Section~\ref{sec:contractions}, which shows that monotonicity cannot simply be dropped.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\fontsize{9}{11}\selectfont,>={Stealth[length=5pt]},line width=.8pt,
 b/.style={draw,fill=white,line width=.6pt,align=center,inner sep=4pt,minimum height=1.05cm,text width=#1},b/.default=3.3cm,
 g/.style={->,line width=1.7pt,draw=descente,>={Stealth[length=7pt]}},d/.style={text=descente,align=left,font=\fontsize{8}{10}\selectfont,inner sep=2pt}]
\newcommand{\s}[1]{{\fontsize{8}{10}\selectfont #1}}
\fill[liste!9] (0,-.95) rectangle (4.2,-10.5);\fill[lumiere!9] (4.5,-.95) rectangle (14,-10.5);
\node[right,text=liste] at (.05,-1.27) {\textbf{Finite blur}};\node[right,text=lumiere] at (4.55,-1.27) {\textbf{Infinite blur}};
\node[b=13.65cm,fill=pale!55] (T) at (7,0) {\textbf{Tools:} comparisons of random orders, volume estimates, crossing zones of fast expansion\\\s{Part~2, Sections~\ref{sec:setting} to~\ref{sec:existence}}};
\node[b] (R) at (2.1,-4.2) {Births fill the region\\below a barrier\\\s{Proposition~\ref{p6:main}, proved in Section~\ref{p6:sec:proof}}};
\node[b,draw=liste,line width=1.5pt] (B) at (2.1,-9.6) {\textbf{Theorem~\ref{thm:shape}}\\a list for every density\\\s{if there is no horizon}};
\node[b=3.6cm] (S) at (7.75,-2.4) {One step down\\\s{Sections~\ref{sec:zonesobst} to~\ref{sec:local}, Appendix~A}};
\node[b=3.6cm,draw=descente,line width=1.5pt] (D) at (7.75,-4.2) {\textbf{The descent}\\\s{Proposition~\ref{prop:down}}};
\node[b=3.6cm] (M) at (7.75,-6) {No mass escapes\\\s{Proposition~\ref{prop:mass}}};
\node[b=3.6cm] (N) at (7.75,-7.7) {No deficit of births\\at the common times\\\s{Proposition~\ref{prop:nodeficit}}};
\node[b=3.6cm,draw=lumiere,line width=1.5pt] (C) at (7.75,-9.65) {\textbf{Theorem~\ref{thm:unique}}\\one law at each rate\\\s{existence: \cite[Thm.~11.1]{I}}};
\node[b=2.9cm] (F) at (12.25,-2.4) {Late times with\\nearly flat fronts\\\s{Section~\ref{sec:dissipation}}};
\node[b=2.9cm] (U) at (12.25,-9.65) {When two births\\have the same law\\\s{Proposition~\ref{prop:criterion}}};
\node[b=13.65cm,line width=1.5pt] (A) at (7,-11.6) {\textbf{Theorem~\ref{thm:list}:} there is a list if and only if the blur is finite\\\s{with~\cite{I}: Theorem B(2), Propositions 4.3(2) and 12.1}};
\draw[->] ([xshift=6mm]T.south-|R)--([xshift=6mm]R.north);\draw[->] (R)--(B);\draw[->] (T.south-|S)--(S);\draw[->] (T.south-|F)--(F);\draw[->] (S)--(D);
\draw[g] (D)--node[d,right] {first use} (M);
\draw[g] (D.west)--++(-.62,0)|-(N.west);\node[d,rotate=90] at (4.88,-6) {second use};
\draw[->] (M)--(N);\draw[->] (N)--(C);\draw[->] (U)--(C);
\draw[->] (F.south)|-node[pos=.75,above,font=\fontsize{8}{10}\selectfont] {Lemma~\ref{lem:cell}} (M.east);\draw[->] (F.south)|-node[pos=.75,above,font=\fontsize{8}{10}\selectfont] {Prop.~\ref{prop:flat}} (N.east);
\draw[->] (B.south)--(B|-A.north);\draw[->] (C.south)--(C|-A.north);
\end{tikzpicture}
\caption{The proof of Theorem~\ref{thm:list} has two halves, and the harder one uses the same descent twice. Causal pasts have finite volume, $V\to\infty$, and $a$ is nondecreasing at late times. An arrow goes from what is used to what is proved. For a finite blur the births fill the region below a barrier. For an infinite blur a barrier is followed from late times down to early ones, by Proposition~\ref{prop:down}. Its first use shows that only a small proportion of the births can be hidden in rare high peaks (Sections~\ref{sec:toh} and~\ref{sec:endmass}). Its second use, with this result and at the times of Proposition~\ref{prop:flat}, shows that the births do not stay behind the elapsed volume (Proposition~\ref{prop:nodeficit}). Two homogeneous births of the same rate then have the same law, by Proposition~\ref{prop:criterion}. This is a map of the main steps and not of all references: the good levels of Section~\ref{sec:dissipation} are used throughout the infinite half, and some comparisons of Part~2 and Lemmas~\ref{lem:entropy}, \ref{lem:goodobst} and~\ref{lem:clock} are also used directly in the last steps.}\label{fig:map}
\end{figure}

\section{No list when causal pasts outgrow the elapsed volume}\label{sec:slow}
This section excludes a list under a condition that does not require $a$ to be monotone. It is not the negative half of Theorem~\ref{thm:list}, which is the subject of Part~3: for $a=t$, where there is no list, the condition fails. In this section $\varrho>0$ is only assumed to be locally integrable, with finite pasts, except where more is said. Monotonicity at late times is assumed in the last statement of Corollary~\ref{p1:c}, and at the end of the section in the proof of Corollary~\ref{cor:equiv}. \phantomsection\label{ix:calV}Besides $V$ we need the volume of the past of a point at height $y$ (Figure~\ref{fig:two}),
\[\cV(y)=\omega_d\int_{\eta<y}\vr(\eta)(y-\eta)^d\dd\eta<\infty\qquad(y<\eta_+).\]
\phantomsection\label{ix:sK}For a Borel set $B\subset\R^d$, $s_K(B)$ is the supremum of $p_D(B)$ over the finite down-sets $D$ of $X$ with at least $K$ elements, where $p_D(B)$ is the probability that the first element of a uniform linear extension of $D$ has its position in $B$; we also write $p_D(G)$ for the probability that this element belongs to a set $G$ of events.

\begin{figure}[htb]
\centering
\includegraphics{figures/fig5.pdf}
\caption{The volume of the past of an event can be much larger than the elapsed volume, because the past widens downwards: an old layer counts with a fixed width in $V$, and with the whole section of the cone in $\cV$. Here $d=1$, with the same unit on both axes. (a)~The column of width~$1$ below the height $y$ has mass $V(y)$. (b)~The past of the point $(y,0)$ has mass $\cV(y)$. The slanted lines are light rays. Green: one thin layer at the height $\eta$, of width $1$ in~(a) and $2(y-\eta)$ in~(b). The number $L>0$ is arbitrary: it is a conformal time, and hence also the distance that light travels in it. Dark gray: what is older than $y$ by at least $L$ in the column, and in the strip $\abs x\le L$, which there lies in the past; light gray: the rest of the past. Both regions continue below the drawing. In dimension~$d$ the same argument gives $\cV(y)\ge\omega_dL^d\,V(y-L)$. Schematic. Mass means the expected number of events, that is, area weighted with the density $\varrho$; the formulas on the gray areas are their masses, which the areas themselves do not show. The figure compares two volumes. That first births escape when $V$ becomes negligible compared with $\cV$ is Theorem~\ref{p1:t}.}\label{fig:two}
\end{figure}

\begin{theorem}[Pasts that outgrow the elapsed volume]\label{p1:t}
Let pasts be finite and $\eta_+=\infty$. If
\begin{equation}\label{p1:h}\liminf_{y\to\infty}\frac{V(y)}{\cV(y)}=0,\end{equation}
then almost surely $s_K(B)\to0$ as $K\to\infty$ for every bounded $B$, and $X$ carries no order-invariant measure. More precisely, there are $c,C>0$, depending on $d$ only, such that, if $y\ge1$, $\cV(y)>0$ and $V(y)\le c\,\cV(y)$, then for $K=\lceil\frac12\cV(y-1)\rceil$ and $B\subset[0,1]^d$
\begin{equation}\label{p1:q}\E\,s_K(B)\le C|B|\,\frac{V(y)}{\cV(y)}+|B|\,V(-y)+C\,y^d e^{-c\,\cV(y)} .\end{equation}
\end{theorem}

The term $|B|\,V(-y)$ is zero for large $y$ if conformal time has a beginning. No regularity and no monotonicity is assumed.

\emph{Idea.} The first element of a uniform order of $D$ lies in a set $F$ with probability at most $|{\uparrow}F|/|D|$, where ${\uparrow}F$ is the set of the elements above or equal to an element of $F$: they share the chances. Let $D$ have about $\frac12\cV(y-1)$ elements. Then, for most sprinklings, no element of $D$ above an event of height at least $-y$ near the origin can reach the height $y$, since it would have at least $|D|$ predecessors, all of them in $D$. So the elements of $D$ above such events are among the events below the height $y$ over a ball of radius $Cy$, in the mean about $y^dV(y)$ in number. They serve about $y^d$ unit cubes at once. Hence, in the mean over the sprinkling and up to the cost of the exceptions, the first birth is over a given cube with a probability of at most the order of $V(y)/\cV(y)$.
\begin{proof}[Proof of Theorem~\ref{p1:t}]
\emph{What is used.} Two facts of~\cite{I}. (a) Removing the last element of a uniform linear extension of $D$ shows that $s_K(B)$ is the supremum over the down-sets with exactly $K$ elements. (b) Lemma~2.5 there: let $Y,B\subset\R^d$ be Borel sets and $G\subset X$; for $y'\in Y$ let $\mathcal D_{y'}$ be a set of finite down-sets with at least $K$ elements, such that $\{y'\in Y:D\in\mathcal D_{y'}\}$ is a Borel set for each $D$, the union $U$ of all of them being finite (a supremum over the empty set is zero). If $F$ is the set of the $x\in U\cap G$ with position in $B+y'$ for some $y'\in Y$, and $\uparrow\! F$ the set of the elements above or equal to an element of $F$, then
\begin{equation}\label{p1:l}\int_Y\sup_{D\in\mathcal D_{y'}}p_D\{x\in G:\ x\text{ over }B+y'\}\dd y'\le\frac{|B|}K\,|{\uparrow}F\cap U|.\end{equation}

The reason for (b) is that first births at many places have to share the elements above them. For one finite $D$ and $F\subset D$ the first element lies in $F$ with probability at most $|{\uparrow}F|/|D|$~\cite[Lemma~2.4]{I}. That $D$ may depend on $y'$ is no gain, since $|D|\,p_D\{x\}$ does not decrease when $D$ grows~\cite[Lemma~2.1]{I}, so that all these sets can be compared with $U$.

\emph{Volumes.} The layer $y-2<\eta<y$ contributes at most $2^d\omega_dV(y)$ to $\cV(y)$, and $y-1-\eta\ge\frac12(y-\eta)$ for $\eta\le y-2$. So $\mu:=\cV(y-1)\ge2^{-d}\cV(y)-\omega_dV(y)\ge2^{-d-1}\cV(y)$ if $c\le2^{-d-1}/\omega_d$. Let $K=\lceil\mu/2\rceil$.

\emph{No desert.} Let $R=3y+2\sqrt d$, and choose at most $CR^d\le C'y^d$ points $q_i$ such that every point of the ball $B(0,R)$ is within distance one of some $q_i$. Let $\mathcal B$ be the event that for some $i$ the past of $(y-1,q_i)$ contains fewer than $K$ points of $X$. As $K-1<\mu/2$, Chernoff's bound gives $\Pb(\mathcal B)\le C'y^de^{-\mu/8}$.

\emph{Outside $\mathcal B$ the future of the low places stays low.} Let $D$ be a down-set with exactly $K$ elements. Let $w\preceq z$ be elements of $D$, where $w$ has height at least $-y$ and its position satisfies $|x_w|\le y+\sqrt d$. We claim that outside $\mathcal B$
\begin{equation}\label{p1:z}\eta_z<y\qquad\text{and}\qquad|x_z|\le R .\end{equation}
Suppose that $\eta_z\ge y$. If $\eta_w\le y$, let $(y,q)$ be the point of height $y$ on the segment from $w$ to $z$; then $|q-x_w|\le y-\eta_w\le2y$. If $\eta_w>y$, let $q=x_w$. In both cases $|q|\le R$ and $(y,q)\preceq z$. Choose $q_i$ with $|q-q_i|\le1$. Then $(y-1,q_i)\preceq(y,q)\preceq z$. So $z$ has at least $K$ predecessors in $X$, all of height at most $y-1$, hence different from $z$. They belong to $D$, and $|D|\ge K+1$, a contradiction. So $\eta_z<y$, and $|x_z-x_w|\le\eta_z-\eta_w\le2y$ gives the second part of \eqref{p1:z}.

\emph{Counting.} Let $\Lambda>0$ and $Y=\{|y'|\le y\}$. For $y'\in\R^d$ let $\mathcal D_{y'}$ be the set of the down-sets with exactly $K$ elements, all of height at most $\Lambda$ and at positions within $\Lambda$ of $y'$. For given $D$ the set of these $y'$ is an intersection of closed balls, or empty. For $y'\in Y$ they are all contained in a set of finite volume, so almost surely their union $U$ is finite. Let $G$ be the set of events of height at least $-y$, and put $p_D(B+y')=p'_D+p''_D$ according to whether the first element belongs to $G$ or not. The mean of $\sup_Dp''_D$ is at most the mean number of events over $B+y'$ below height $-y$, that is $|B|V(-y)$. For the first part the set $F$ of \eqref{p1:l} consists of events of height at least $-y$ and position at distance at most $y+\sqrt d$ from the origin. Outside $\mathcal B$, by \eqref{p1:z}, $\uparrow\! F\cap U$ is contained in the set of events of height less than $y$ over $B(0,R)$, whose mean number is $\omega_dR^dV(y)$. On $\mathcal B$ we bound the integrand by one. Hence
\[\E\int_Y\sup_{D\in\mathcal D_{y'}}p'_D\dd y'\le\frac{|B|}K\,\omega_dR^dV(y)+|Y|\,\Pb(\mathcal B).\]
The law of $\sup_{D\in\mathcal D_{y'}}p'_D$ does not depend on $y'$. Divide by $|Y|=\omega_dy^d$ and add the bound for $p''_D$: since $R\le Cy$ and $K\ge\mu/2\ge2^{-d-2}\cV(y)$,
\[\E\sup_{D\in\mathcal D_0}p_D(B)\le C|B|\frac{V(y)}{\cV(y)}+|B|V(-y)+C y^de^{-c\cV(y)} .\]
The right side does not depend on $\Lambda$. Let $\Lambda\to\infty$; by monotone convergence and (a) this is \eqref{p1:q}.

\emph{Conclusion.} Fix $y_0>\eta_-$ with $V(y_0)>0$. Then $\cV(y)\ge\omega_d(y-y_0)^dV(y_0)$, so $\cV(y)\to\infty$ and $y^de^{-c\cV(y)}\to0$ as $y\to\infty$. Also $V(-y)\to0$, because $V$ is finite. Along a sequence $y\to\infty$ that realizes \eqref{p1:h}, the right side of \eqref{p1:q} tends to zero and $K\to\infty$. As $s_K(B)$ decreases with $K$, it tends to zero almost surely, for each cube $B$ of side one with integer corners, by translation, hence for each bounded $B$, since $s_K(B\cup B')\le s_K(B)+s_K(B')$. If $X$ carried an order-invariant measure, conditioning on the set of its first $K$ elements would give $\Pb(x_1\in B)\le s_K(B)$ for all $K$, hence $\Pb(x_1\in B)=0$ for every bounded $B$, which is absurd.
\end{proof}
\emph{Comparison with~\cite{I}.} Let $m_K$ be the mean number of events with fewer than $K$ predecessors, per unit of space. The criterion for the absence of an order-invariant measure that follows from Proposition~3.1 of~\cite{I} needs $\liminf_Km_K/K=0$. This can fail under \eqref{p1:h}, because during a sudden addition of volume the rare places with few events below may receive a huge number of events. For instance, let $\vr$ start at a finite height and consist of very short intervals $j=1,2,\dots$ of large masses $N_j\ge1$, separated by times $M_j\to\infty$ in each of which $\vr$ has mass at most one. Let $\eta_j$ be the beginning of the interval $j$. There the volume of a past is $\cV(\eta_j)$, which depends only on what precedes, and $V/\cV\le2/(\omega_dM_{j-1}^d)\to0$, since at least half of $V$ comes from before the last gap. If the interval is short enough, this volume is at most $\cV(\eta_j)+1$ on it. If $N_j\ge e^{\cV(\eta_j)+1}$, the mean number of events of the interval $j$ without any predecessor, per unit of space, is at least $N_je^{-(\cV(\eta_j)+1)}\ge1$. So $m_K=\infty$ for all $K\ge1$. The proof above never counts these events.

\begin{corollary}[Light travels ever farther]\label{p1:c}
Let pasts be finite and $V\to\infty$. If $\sup_{j\ge0}s_j=\infty$, with the distances $s_j$ of Corollary~\ref{cor:steps}, then almost surely $X$ carries no order-invariant measure. If $a$ is nondecreasing at late times, this applies as soon as $\ell=V/\vr$ is unbounded near $\eta_+$.
\end{corollary}
\begin{proof}
If $\sup_js_j=\infty$, there is no horizon. Let $y$ be the height at which $V=e^{j+1}$. The volume $e^j$ per unit of space that has elapsed before the level $j$ is at conformal distance at least $s_j$ from this height, so the past of a point of height $y$ has a volume of at least $\omega_ds_j^de^j=\omega_ds_j^dV(y)/e$. By Theorem~\ref{p1:t} there is no list. If $a$ is nondecreasing at late times, then by~\eqref{eq:mono} $\ell(v)\le e\int_{v-1}^v\ell\dd v'\le e(s_{j-1}+s_j)$ for $v\in[j,j+1]$ and large $j$. So if $\ell$ is unbounded near $\eta_+$, then $\sup_js_j=\infty$.
\end{proof}
\paragraph{Remarks.} (1) If $\eta_+=\infty$ and $V$ is bounded, \eqref{p1:h} holds, since $\cV\ge cy^d$. (2) The condition \eqref{p1:h} holds as soon as, for some $c>0$, $V(y-L)\ge cV(y)$ for arbitrarily large $L$ and some $y=y(L)\ge y_*$, where $y_*$ is fixed and $V(y_*)>0$: indeed $\cV(y)\ge\omega_dL^dcV(y)$, and $y(L)\to\infty$ because $V(y-L)\to0$ as $L\to\infty$ uniformly for $y$ in a bounded interval on which $V$ is bounded below.

\begin{corollary}[A list needs exponential growth]\label{cor:exp}
Let pasts be finite and $\eta_+=\infty$. If $X$ carries an order-invariant measure with positive probability, then $V(\eta)\ge c\,e^{c\eta}$ at all late times, for some $c>0$.
\end{corollary}
\begin{proof}
By Theorem~\ref{p1:t} there are $c_0>0$ and $y_0$ with $V(y)\ge c_0\cV(y)$ for $y\ge y_0$. For every $L>0$ we have $\cV(y)\ge\omega_dL^dV(y-L)$. Choose $L$ with $c_0\omega_dL^d\ge e$. Then $V(y)\ge e\,V(y-L)$ for $y\ge y_0+L$. Iterate this, starting where $V>0$.
\end{proof}
So a universe in which the elapsed volume grows more slowly than every exponential of conformal time has no list, whether it contracts or not. For $a=t$, where there is no list, $V$ grows exponentially.

\subsection{Without a horizon: no list exactly when the first births escape}
For $K\ge k$ let \phantomsection\label{ix:sKk}$s_{K,k}(B)$ be the supremum, over the finite down-sets $D$ of $X$ with at least $K$ elements, of the probability that one of the first $k$ elements of a uniform linear extension of $D$ is over $B$; so $s_K=s_{K,1}$.
\begin{theorem}[No list exactly when the first births escape]\label{thm:escape}
Let $\varrho>0$ be locally integrable, with finite pasts and $\eta_+=\infty$. Almost surely, for all bounded Borel sets $B$,
\begin{equation}\label{eq:escape}
\lim_{K\to\infty}s_K(B)=\sup_m m(x_1\text{ is over }B),
\end{equation}
where $m$ runs over the order-invariant measures of $X$, and the right side is zero if there is none. In particular $X$ has a list if and only if $s_K(B)$ does not tend to zero as $K\to\infty$ for some bounded $B$. If there is none, then also $s_{K,k}(B)\to0$ for every $k$.
\end{theorem}
In words: there is a list if and only if, for some bounded $B$, there are arbitrarily large finite down-sets whose first birth is over $B$ with a probability that stays away from zero. The equality~\eqref{eq:escape} is~\cite[Lemma~18.7]{I} for finite sets of minimal elements; we only have to see that finite sets suffice. The idea of that lemma is compactness: take finite down-sets for which the first birth is in the finite set $F$ with nearly the largest probability, and a limit of their uniform orders, in which some births may be at infinity. The others, in their order, follow a mixture of order-invariant measures; and since the probability was nearly the largest, no birth can have been lost. This supposes that these largest probabilities have a positive limit; if the limit is zero, there is nothing to prove.
\begin{proof}
Almost surely, for all $x\in X$ and all $k$, only finitely many successors of $x$ have at most $k$ predecessors. For $V\to\infty$ this is shown in the proof of~\cite[Theorem~9.2]{I}, and the same proof applies here: a successor of $x$ at a height in $[j,j+1]$, for large $j$, has in its past the events below height $\frac34j$ over one of $C$ given cubes of side $cj$, whose number is a Poisson variable of mean at least $cj^dV(\frac34j)$; and the probability that one of these numbers is at most $k$ is summable in $j$, also when $V$ is bounded, because $V(\frac34j)$ is bounded below. Almost surely, for all bounded cubes $B$ with integer corners and all integers $h$ at once, the number of the events over $B$ below the height $h$ is finite, since its mean is $|B|V(h)$. Let $B$ be such a cube and $x\in X$. All events over $B$ above some integer height $h$ are successors of $x$. So only finitely many events over $B$ have at most $k$ predecessors.

For $k=0$ this says that the set $F$ of the minimal elements of $X$ over $B$ is finite. The first element of a linear extension of $D$ is minimal in $X$, so $p_D(B)$ is the probability that it belongs to $F$. The supremum $s_K(B)$ is attained on a down-set with exactly $K$ elements: the first $K$ elements of a uniform linear extension of a larger down-set form a down-set, on which the extension is uniform, and the probabilities $p_D(B)$ with $|D|=K$ are fractions with the denominators $1,\dots,K!$, so they have finitely many values. So~\cite[Lemma~18.7]{I}, whose hypothesis is the property of successors just shown, gives~\eqref{eq:escape}.

Suppose that there is no order-invariant measure. Let $F'$ be the set of the minimal elements of $X$ that are below or equal to an event over $B$ with fewer than $k$ predecessors. It is finite. If one of the first $k$ births of $D$ is over $B$, it has fewer than $k$ predecessors, and a minimal element below or equal to it, which is in $F'$, is also among the first $k$ births. For $|D|\ge k$ the probability that a given minimal element is among the first $k$ births is at most $k$ times the probability that it is the first~\cite[Proposition~6.13(1)]{I}. So $s_{K,k}(B)$ is at most $k$ times the supremum, over $|D|\ge K$, of the probability that the first birth is in $F'$, and this tends to zero by the same lemma. All this holds almost surely for all bounded $B$ at once: only the finiteness of the number of events with at most $k$ predecessors is a statement about probabilities, it suffices for cubes $B$ with integer corners, and the lemmas used after it concern a fixed realization.
\end{proof}
\subsection{For expanding universes: infinite blur, no list, and uniqueness in parallel are equivalent}\label{sec:equivproof}
Theorem~\ref{thm:list} is used in the next proof, and so is Theorem~\ref{thm:unique}; their proofs do not use the corollary.
\begin{proof}[Proof of Corollary~\ref{cor:equiv}]
If $\blur=\infty$, there is no list by Theorem~\ref{thm:list}, there is no horizon, so that the first births escape uniformly by Theorem~\ref{thm:escape}, and there is exactly one law for every $c$ by Theorem~\ref{thm:unique}. If there is exactly one law for some $c$, there is no list, by~\cite[Proposition~12.1]{I}. Let $m$ be an order-invariant measure. For some bounded $B$ we have $q:=m(x_1\text{ is over }B)>0$; given $\Xi_K$ the order of its elements is uniform, so for each $K$ some down-set with $K$ elements has its first birth over $B$ with probability at least $q$, and the first births do not escape uniformly. If there is no list, $\blur=\infty$ by Theorem~\ref{thm:list}.
\end{proof}

\part{Finite blur, no horizon: a list for every density of positions}
\section{Random orders of finite sets, compared without amplifying errors}\label{sec:setting}
In this part the blur is finite and there is no horizon, and we construct the measures $\nu_p$ of Theorem~\ref{thm:shape}. Section~\ref{sec:setting} compares random orders of finite sets. Sections~\ref{sec:counting} and~\ref{sec:existence} keep the births below a barrier, first across the levels where the expansion is very fast, then at ordinary levels. Section~\ref{sec:fill} concludes: births that stay below the barrier have to fill it.

\subsection{Uniform orders as uniform labels}\label{sec:labels}
For a finite ordered set $P$ let $\cO(P)$ be the set of the nondecreasing maps $\lambda:P\to[0,1]$, the \phantomsection\label{ix:lab}\emph{labelings} of $P$. We write $\lambda\sim\cO(P)$ if $\lambda$ is uniform on this set; probabilities and stochastic comparisons ``under $\cO(P)$'' are those for such a $\lambda$, and the order of the labels is then a uniform linear extension of $P$. For $0\le s\le1$ let $A_s(P)=\{x\in P:\lambda_x\le s\}$. The increasing rearrangement of the labels is that of $\abs P$ independent uniform variables, so $\abs{A_s(P)}$ is binomial with parameters $\abs P$ and $s$. Given $A_s(P)$, the labels in it, divided by $s$, are uniform on $\cO(A_s(P))$.
For a finite down-set $D$ of $X$ the symbols $\E_D$ and $\Pb_D$ refer to $\lambda\sim\cO(D)$, with $X$ fixed; for a finite ordered set $P$ the symbols $\E_P$ and $\Pb_P$ refer to $\lambda\sim\cO(P)$, with $P$ fixed. The symbols $\E$ and $\Pb$ without an index include the mean over $X$, and over the birth if there is one, except where $X$ or other data are said to be fixed.

\emph{References to the first article.} We cite~\cite{I} often. Most citations use a statement as it stands. In ten places a proof of~\cite{I} is followed and only the changes are written, so that the reader needs that text at hand. In the order of this article they are: Theorem~\ref{thm:escape} (from~\cite[Theorem~9.2]{I}); Lemma~\ref{lem:uniform} (Theorem~5.2 and Lemma~6.1 there); Proposition~\ref{p6:drop} (Lemma~6.1); Section~\ref{sec:fiber} (Lemma~H.9); Lemmas~\ref{lem:kernel}(1), \ref{lem:onestep} and~\ref{lem:stay} (Lemmas~H.14, 6.1 and~H.8); Theorem~\ref{thm:tori} (Section~13.5); Theorem~\ref{p3:A} (Lemma~6.9 and Section~7); and Proposition~\ref{p7:step} (Lemma~6.1 and Proposition~6.2). At a few other points one step of a proof there is used; we then name the step and state what it gives.

\subsection{Relative errors do not grow on the way down}
We use the following facts, which come from the FKG inequality.
\begin{lemma}[Comparison of random orders{~\cite[Lemma~2.3]{I}}]\label{lem:compare}Let $D$, $D'$ be finite down-sets of an ordered set with finite pasts.
\begin{enumerate}
\item If $E\subset D$ is a down-set, there is a coupling with $A_s(E)\subset A_s(D)$ for $0\le s\le1$, and $\E\abs{A_s(D)\setminus A_s(E)}=s\abs{D\setminus E}$.
\item There is a coupling with $\E\abs{A_s(D)\triangle A_s(D')}\le s\abs{D\triangle D'}$ for $0\le s\le1$.
\item The laws of the first $k$ elements of uniform linear extensions of $D$ and $D'$ are at distance at most $k\abs{D\triangle D'}/(\min(\abs D,\abs{D'})-k)$ in total variation, if the denominator is positive.
\item If $S\subset D$ is an up-set, the labels on $S$ are stochastically larger under $\cO(D)$ than under $\cO(S)$. In particular the mean number of points of $S$ with label at most $s$ is at most $s\abs S$.
\end{enumerate}
\end{lemma}
The error in (1) and (2) carries the factor $s$. So when we go down from one scale to the next, a relative error made at a large scale is not amplified; this is what makes a descent through infinitely many scales possible.

Three times below we have to replace a down-set $D$ of $X$, of which we know little, by the set of all points of $X$ in a small region. This is done as follows.
\begin{lemma}[Localization]\label{lem:localize}
Let $\cK$ be a past-closed subset of spacetime, $D\subset\cK$ a finite down-set of $X$, $E\subset\R^d$ closed, $h$ a height and $0<r_1<r_2$. Put $\beta(x)=h+\frac12\operatorname{dist}(x,E)$, and suppose that $\cK$ has no point of height $\eta>\beta(x)$ over a place $x$ with $r_1\le\operatorname{dist}(x,E)\le r_2$. Let $D'$ be the set of the $z\in D$ with $\eta_z>\beta(x_z)$ and $\operatorname{dist}(x_z,E)<r_1$, and let $P$ be a finite set with $D'\subset P\subset X\cap\{\eta>\beta,\ \operatorname{dist}(x,E)<r_1\}$. Then $D'$ is an up-set of $D$ and a down-set of $P$. Every decreasing function $f\ge0$ of the labels on $D'$ has under $\cO(D)$ at most the mean that it has under $\cO(P)$. In particular $\Pb_D(\lambda_z\le q)\le\Pb_P(\lambda_z\le q)$ for $z\in D'$ and $0\le q\le1$.
\end{lemma}
In words: seen from $D$, the points of the small region are not born earlier than they would be within $P$ alone.
\begin{proof}
Let $z\in D'$ and $z\preceq y\in D$. The segment from $z$ to $y$ is in $\cK$, and $\eta-\beta$ increases along it, because $\beta$ has slope at most $\frac12$. So it is in $\{\eta>\beta\}$, and it cannot reach a place with $\operatorname{dist}(x,E)=r_1$. Hence $y\in D'$. If $w\in P$ and $w\preceq z\in D'$, then $w\in D$, since $D$ is a down-set of $X$, and so $w\in D'$. By Lemma~\ref{lem:compare}(4) the labels on $D'$ are stochastically larger under $\cO(D)$ than under $\cO(D')$, and by Lemma~\ref{lem:compare}(1) they are larger under $\cO(D')$ than under $\cO(P)$.
\end{proof}
\subsection{Regular densities first: the statement and the plan}\label{sec:regular}
\emph{Setting.} In Sections~\ref{sec:setting} to~\ref{sec:fill} $\bar d=d+1$, $\vr=a^{\bar d}$ is locally Lipschitz and, at late times, nondecreasing; $V\to\infty$, pasts are finite; $v=\log V$ and $\ell=V/\vr=\dd\eta/\!\dd v$. By~\eqref{eq:mono} $(\log\ell)'\le1$ almost everywhere.
If there is a horizon, $X$ has almost surely a faithful order-invariant measure by~\cite[Theorem~B(2)]{I}, for every expansion with $V\to\infty$. So we suppose that there is none. \phantomsection\label{ix:P}Let $\mathcal P$ be the class of the probability densities $p$ on $\R^d$ of class $C^4$ that are comparable with $(1+|x|^2)^{-2d}$ and have bounded logarithmic derivatives, as in~\cite[Section~H.17]{I}.
\begin{proposition}[Regular densities]\label{p6:main}In this setting let $\int^\infty\ell^2\dd v<\infty$, and let there be no horizon. Then for each $p\in\mathcal P$ almost surely $X$ carries an order-invariant measure $\nu$ with $\E_\nu|\Xi_n\triangle(X\cap\{V\le np\})|=o(n)$ along a deterministic sequence $n\to\infty$, the same for all $p$; here $\Xi_n$ is the set of the first $n$ births.\end{proposition}
The mean is taken under $\nu$, with $X$ fixed. Theorem~\ref{thm:shape} extends this to all densities, by approximation in $L^1$ (Section~\ref{sec:shape}).

\emph{Plan.} The scheme is that of~\cite[Section~H.17]{I}: births are kept, in mean, below a barrier close to $\{V\le rp\}$, and since the barrier has the right volume they fill it. Three things have to be added. The volume estimates of~\cite{I} hold for irregular nondecreasing densities (Section~\ref{p6:sec:volume}). The barrier is explicit: a fixed profile times a function of $v$ (Section~\ref{p6:sec:barrier}). And a zone in which the expansion is too fast for these estimates is crossed in one step: by counting (Section~\ref{sec:counting}) if $\ell$ decreases slowly at its entrance, and otherwise by the argument of Section~\ref{p6:sec:drop}, which uses a gap between two scales.

\section{Zones of fast expansion that are entered slowly are crossed by counting}\label{sec:counting}
Where $\ell$ is much smaller than a small power of $1/V$, a cell of size $\ell$ may contain no event, and the hypotheses of the volume estimates of Section~\ref{p6:sec:volume} are no longer guaranteed. We group such levels into zones. If $\ell$ decreases slowly at the entrance of a zone, the zone is crossed in one step, by counting (Proposition~\ref{p5:cross}); if $\ell$ falls suddenly there, it is crossed by the argument of Section~\ref{p6:sec:drop}.

The setting is that of Section~\ref{sec:regular}, with or without a horizon, and only late times are considered. We fix $C_0>0$, which bounds the variation of the profile; then $C'>C_0+1$, which gives the margin $C'\log H$ above a zone; and $C_1\ge5$, which gives the window of length $2C_1\log b$ below it. Constants $C,c$, and the meaning of ``large'', depend on $d,\xi,C_0,C',C_1$. In Lemma~\ref{p5:arrive} ``large'' depends also on $\kappa$; from Proposition~\ref{p5:cross} on $\kappa=\xi/2$.
\subsection{A zone is entered slowly or by a sudden fall of $\ell$}\label{sec:zones}
Fix $0<\xi\le1/(8d)$ and put $F=-\log\ell$. If $F(v)\ge\xi v$ for all large $v$, then $\int\ell\dd v<\infty$, there is a horizon, and a list. If $F(v)\le2\xi v$ for all large $v$ there are no zones. Otherwise each large $v_*$ with $F(v_*)>2\xi v_*$ lies in a \phantomsection\label{ix:zone}\emph{zone} $[b,H]$ (Figure~\ref{fig:zones}; the level $b$ is not related to the blur $\blur$): here $b$ is the last level below $v_*$, and $H$ the first level above, with $F(v)=\xi v$. By \eqref{eq:mono}, $\xi H\ge2\xi v_*-(H-v_*)$, so
\begin{equation}\label{p5:zone}H-b\ge\tfrac12\xi b,\qquad \ell(b)=e^{-\xi b},\qquad \int_v^H\ell\le\xi^{-1}e^{-\xi v}\ \ (b\le v\le H).\end{equation}
Outside the zones $\ell\ge e^{-2\xi v}$. Above $H$, for $C'\log H$ levels, $\ell\le H^{C'}e^{-\xi H}$ by \eqref{eq:mono}. Put $H_+=H+C'\log H$. Then for large $b$
\begin{equation}\label{p5:tail}\int_b^{H_+}\ell\le C\ell(b).\end{equation}

\begin{figure}[!ht]
\centering
\includegraphics{figures/fig6.pdf}
\caption{A zone begins and ends at the low threshold, but only the high threshold triggers it. The line shows $F=-\log\ell$ against the level $v$; it goes up when $\ell$ becomes shorter, and it is thicker above the high threshold $2\xi v$ (dashed). It may rise as fast as it likes, but by~\eqref{eq:mono} it falls with slope at least~$-1$. On the left $F$ passes the low threshold $\xi v$ (thin line) but not the high one: no zone. Whenever it passes the high one there is a zone $[b,H]$ (gray), where $b$ is the last level before, and $H$ the first level after, at which $F=\xi v$ (circles). (A)~Slow entrance: the zone is crossed by counting (Proposition~\ref{p5:cross}). (B)~Sudden entrance: the proof separates two scales (Proposition~\ref{p6:drop}). Schematic: the line is chosen and comes from no particular universe. It satisfies~\eqref{eq:mono} and~\eqref{p5:zone} with $\xi=\frac18$, which is allowed for $d=1$; the windows of Lemma~\ref{p5:arrive} are not to scale.}\label{fig:zones}
\end{figure}

A level at which $F$ exceeds $\xi v$ but which is in no zone does no harm: there $F\le2\xi v$, so $\ell$ is still at least $e^{-2\xi v}$.

\begin{lemma}[A gap between two scales]\label{lem:twoscales}
Let $\kappa_1,C_2,C_6>0$ be given and let $n$ be large depending on them. Let $n\le y^+$ be levels with $\int_n^{y^+}\ell\le n^{C_2}\ell(n)$, and let $u\in[n-C_2\log n,n]$ with $\ell(u)\ge e^{\kappa_1n}\ell(n)$. Then there is $y\in[u,n]$ with
\[
\int_{y-s}^y\ell\ \ge\ e^{C_6n^{1/3}}\int_y^{y^+}\ell,\qquad s=n^{-1/2} .
\]
\end{lemma}
\begin{proof}
Let $\tau(y)=\int_y^{y^+}\ell$, and suppose that the inequality fails at $y=n$ and at all $y=u+ms\le n$, $m\ge0$. Then $\tau(y-s)\le(1+e^{C_6n^{1/3}})\tau(y)$ at these points, at most $C\sqrt n\log n$ in number, and so $\tau(u-s)\le\exp(Cn^{5/6}\log n)\,n^{C_2}\ell(n)$. But $\tau(u-s)\ge\int_{u-s}^u\ell\ge se^{-s}\ell(u)\ge se^{-s}e^{\kappa_1n}\ell(n)$ by~\eqref{eq:mono}, a contradiction.
\end{proof}
\begin{lemma}[Slow or sudden]\label{p5:arrive}Fix $\kappa>0$, and put $s=b^{-1/2}$. For every zone with $b\ge b_0(\kappa)$ one of the following holds.
\begin{enumerate}
\item[(A)] $\ell\le e^{\kappa b}\ell(b)$ on $[b-2C_1\log b,b]$.
\item[(B)] There is $y\in[b-2C_1\log b,b]$ with $\displaystyle\int_{y-s}^{y}\ell\ \ge\ e^{b^{1/3}}\int_y^{H_+}\ell$.
\end{enumerate}\end{lemma}
\begin{proof}If (A) fails, there is $u\in[b-2C_1\log b,b]$ with $\ell(u)>e^{\kappa b}\ell(b)$. By~\eqref{p5:tail} Lemma~\ref{lem:twoscales} applies with $n=b$, $y^+=H_+$ and $\kappa_1=\kappa$.\end{proof}
In case (A) $\ell$ stays, just before $b$, below a small power of $e^b$ times $\ell(b)$, and the zone is crossed by counting; this is done here. In case (B) it falls suddenly at the level $y$, and Section~\ref{p6:sec:drop} applies. Figure~\ref{fig:zones} shows both.

\subsection{In a layer of a torus few births run ahead of the volume}\label{sec:layer}
For the expansions treated in~\cite{I} one step of the descent can be made by counting alone. The estimate that we need concerns a single layer over a torus. In each cell of a mesh we count the points twice, once below a threshold for the label and once below a threshold for the volume. If a point far above the second threshold has a small label, then so has every point of the cell that is below that threshold. The translations by multiples of the mesh permute the cells and control the first count. The estimate is used here and again in Lemma~\ref{lem:entropy}. Put
\begin{equation}\label{eq:g}
g(K)=\min\bigl(1,K^{-1/4}\log^{3/4}(2+K)\bigr).
\end{equation}
\begin{lemma}[A layer of a torus]\label{lem:layer}
Let $X_\Lambda$ be the sprinkling over the torus of side $\Lambda$, let $0\le V_0<V_1<\infty$, and $\Sigma=\{V_0<V\le V_1\}$. Let $0<q\le1$, $0<\alpha\le1$, $s=q(V_1-V_0)$ and $s_+=V_0+s$, and let $\Delta$ be the distance traveled by light between $V=s_+$ and $V=(1+\alpha)s_+$. Let $w=\Lambda/m$ with the least integer $m\ge1$ such that $\sqrt d\,w\le\min(\Lambda,\Delta)$, and $K=sw^d$. Then, in the mean over $X_\Lambda$ and $\lambda\sim\cO(X_\Lambda\cap\Sigma)$,
\begin{equation}\label{eq:layer}
\E\,\#\{z\in X_\Lambda\cap\Sigma:\ \lambda_z\le q,\ V(z)>(1+\alpha)s_+\}\le C\,g(K)\,s\,\Lambda^d,
\end{equation}
where $C$ depends on $d$ only.
\end{lemma}
\begin{proof}
Divide the torus into $m^d$ half-open cubes $B$ of side $w$. Let $N$ be the number of points of $\Sigma$ over $B$ with label at most $q$, and $P$ the number of its points over $B$ with $V\le s_+$. Suppose that there is a point $z$ over $B$ as in~\eqref{eq:layer}. A point $y$ counted by $P$ satisfies $\eta_z-\eta_y\ge\Delta\ge\sqrt d\,w\ge\abs{x_z-x_y}$, so $y\prec z$ and $\lambda_y\le\lambda_z\le q$. So these $P$ points are counted by $N$, and at most $N-P$ others are. In all cases the number of the points $z$ over $B$ is at most $(N-P)^+\le\abs{N-K}+\abs{P-K}$. The variable $P$ is Poisson of mean $K$. By~\cite[Theorem~11.15]{I} $\E\abs{N-K}\le CK^{3/4}\log^{3/4}(2+K)$: the parts there are the cylinders over the cubes $B$, which are permuted by the translations by multiples of $w$, and these preserve the order and the law of the sprinkling. For $K\ge1$ sum over the $m^d$ cubes, with $Km^d=s\Lambda^d$. For $K<1$ the number is at most $N$, of mean $K$, and $g(K)$ is bounded below.
\end{proof}
The argument is that of~\cite[Proposition~13.7]{I}. The constant does not depend on $V_1$, which may be enormous compared with $s$.

\subsection{Through a slowly entered zone in one step}
In the next proposition $NM$ is the ceiling that the births obey before the step, and $qNM$, slightly enlarged, is the one that most of them obey after it.
\begin{proposition}[Through a zone]\label{p5:cross}Let $\kappa=\xi/2$, $C_7\ge C_0+1$ and $2C_1\ge C_7+C_0+4$. There is $c>0$ such that, for every zone $[b,H]$ with $b$ large in case (A) of Lemma~\ref{p5:arrive} and every number $N$ with $\log N\le H+2$, the following holds except on an event for $X$ of probability at most $\exp(-e^{cb})$. Put $\vs_b=e^{-\xi b/4}$, let $3\vs_b\le\rho\le e^{C_0b}$, and let $M>0$ satisfy, on $B(0,\rho)$, $|\log M|\le C_0\log b$ and $|\nabla\log M|\le b^{C_0}$. Let $\cK$ be a past-closed set with $V(z)\le NM(x_z)$ at its points over $B(0,\rho)$ of levels at least $b-2C_1\log b$. Let $D\subset\cK$ be a finite down-set of $X$, and let $0<q\le1$ with $b-C_7\log b\le\log(qN)\le b-(C_0+1)\log b$. Then
\begin{multline}\label{p5:lab}
\E_D\#\bigl\{z\in D\text{ over }B(0,\rho-\vs_b):\ \lambda_z\le q,\ V(z)>(1+3b^{-2})\,qNM(x_z)\bigr\}\\\le e^{-cb}\,qN\int_{B(0,\rho)}M\dd x .
\end{multline}
The event depends on $N$, but not on $M$, $\cK$, $D$, $q$ or $\rho$. It can be chosen for all balls contained in $B(0,e^{C_0b})$, in place of $B(0,\rho)$, and for $b^C$ numbers $N$ given in advance, at once.\end{proposition}
The numbers $N$ and $H$ may be enormous compared with $e^b$. The levels $b$ of successive zones grow at least geometrically, so the losses are summable.

\emph{Idea.} Between the entrance of the zone and the ceiling $NM$ light travels at most $e^{-\xi b/2}$, up to a power of $b$. Over a cube of a side $L$ that is somewhat larger, the order of the events in this layer is nearly that of a layer of a torus, and Lemma~\ref{lem:layer} applies. What happens in the zone is not looked at. The bound obtained in this way is a mean over $X$. The cubes form $2^d$ classes such that different cubes of one class do not see each other. So the sum over many of them is close to its mean, for almost all $X$.
\begin{proof}
\emph{Scales.} Let $\tau=b\,e^{-\xi b/2}$, $L=e^{-3\xi b/8}$ and $k=\lfloor e^{\xi b/16}\rfloor$. By (A) and~\eqref{p5:tail}, for large $b$ and every $a\ge b-2C_1\log b$,
\[\int_a^{H_+}\ell\dd v\le2C_1(\log b)\,e^{-\xi b/2}+Ce^{-\xi b}\le\tau .\]
Fix a grid of cubes $Q$ of side $L$, grouped into blocks $\mathsf B$ of $k^d$ cubes. The side of a block, at most $e^{-5\xi b/16}$, is small compared with $\vs_b$. We write $E^{+r}$ for the $r$-neighborhood of a set $E\subset\R^d$, and consider the blocks that meet $B(0,\rho-\vs_b)$. For them $\mathsf B^{+3\tau}\subset B(0,\rho)$.

\emph{Ceiling and threshold of a block.} Let $\bar H$ be the least multiple of $b^{-4}$ with $e^{\bar H}\ge N\sup_{\mathsf B^{+3\tau}}M$. On $\mathsf B^{+3\tau}$ $\log M$ varies by at most $Cb^{C_0}e^{-5\xi b/16}\le b^{-4}$, so $e^{\bar H}\le(1+3b^{-4})NM$ there; and $\bar H\le H+C_0\log b+3\le H_+$. Let $\tilde q\ge q$ be the least number with $\log\tilde q\in b^{-4}\Z$; then $\tilde q\le1$ and $\tilde q\le e^{b^{-4}}q$. For given $N$ there are at most $b^C$ pairs $(\tilde q,\bar H)$. Let $a=\log(\tilde qe^{\bar H})-4\log b$. Then $b-2C_1\log b\le b-(C_7+C_0+4)\log b\le a<\bar H$. If $z$ is a point over $\mathsf B$ with $\lambda_z\le q$ and $V(z)>(1+3b^{-2})qNM(x_z)$, then $\lambda_z\le\tilde q$ and $V(z)>(1+2b^{-2})\tilde qe^{\bar H}$. We call the points with these last two properties \emph{bad}.

\emph{One cube.} Let $Q\subset\mathsf B$ and $\beta(x)=\eta(a)+\frac12\operatorname{dist}(x,Q)$. If $2\tau\le\operatorname{dist}(x,Q)\le3\tau$, then $\beta(x)\ge\eta(a)+\tau\ge\eta(\bar H)$, while a point of $\cK$ over $x$ of height more than $\eta(a)$ satisfies $V\le NM\le e^{\bar H}$. So Lemma~\ref{lem:localize} applies with $E=\bar Q$, $h=\eta(a)$, $r_1=2\tau$, $r_2=3\tau$ and
\[P=P_Q:=X\cap\{\eta>\beta,\ v\le\bar H,\ \operatorname{dist}(x,Q)<2\tau\},\]
which contains $D'$. The bad points over $Q$ have $V>e^a$, so they are in $D'$, and their mean number under $\cO(D)$ is at most
\[Y_Q:=\E_{P_Q}\#\{z\text{ over }Q:\ \lambda_z\le\tilde q,\ V(z)>(1+2b^{-2})\tilde qe^{\bar H}\} .\]
For given $(\tilde q,\bar H)$ this is a function of $X$ over $Q^{+2\tau}$.

\emph{The mean of $Y_Q$.} Let $\Lambda=L+6\tau$, and let $\Sigma$ be the set of the events with $a<v\le\bar H$ of the sprinkling over the torus of side $\Lambda$, which we identify with $X$ over a cube of side $\Lambda$ that contains $Q^{+3\tau}$. This layer lasts at most $\tau$, and two points of $Q^{+2\tau}$ are at distance at least $2\tau$ through the boundary of the cube. So the torus adds no relation between points of $P_Q$, and $P_Q=\Sigma\cap\{\eta>\beta,\operatorname{dist}(x,Q)<2\tau\}$ is an up-set of $\Sigma$. Fix $X$ for the moment, and take means over the labels only. By Lemma~\ref{lem:compare}(4) there is a coupling with $A_{\tilde q}(\Sigma)\cap P_Q\subset A_{\tilde q}(P_Q)$, and
\[
\E\abs{A_{\tilde q}(P_Q)\setminus A_{\tilde q}(\Sigma)}=\tilde q\abs{P_Q}-\tilde q\abs\Sigma+\E\abs{A_{\tilde q}(\Sigma)\setminus P_Q}\le\E\abs{A_{\tilde q}(\Sigma)\setminus P_Q} .
\]
Over $Q$ we have $\beta=\eta(a)$, so $\Sigma\setminus P_Q$ is over the complement of $Q$. By stationarity the mean of the right side over $X$ is at most $\tilde qe^{\bar H}(\Lambda^d-L^d)\le C(\tau/L)\,\tilde qe^{\bar H}L^d$.

It remains to count the bad points of $A_{\tilde q}(\Sigma)$. We use Lemma~\ref{lem:layer} with $V_0=e^a=b^{-4}\tilde qe^{\bar H}$, $V_1=e^{\bar H}$, $q=\tilde q$ and $\alpha=b^{-2}$. Here $s\le\tilde qe^{\bar H}$ and $s_+\le(1+b^{-4})\tilde qe^{\bar H}$, so all bad points satisfy $V>(1+\alpha)s_+$. Moreover $\tilde qe^{\bar H}\le2qNb^{C_0}\le2b^{-1}e^b$, so $\log((1+\alpha)s_+)\le b$. By~\eqref{eq:mono} $\ell(u)\ge e^{-(b-u)}\ell(b)\ge b^{-C}e^{-\xi b}$ at the levels $u$ between $\log s_+$ and $b$. Hence $\Delta\ge b^{-C}e^{-\xi b}$, and $K\ge b^{-C}e^{(1-d\xi)b}\ge e^{b/2}$ as $\xi\le1/(8d)$. Since $\Lambda^d\le2L^d$,
\[\E Y_Q\le C\bigl(g(e^{b/2})+\tau/L\bigr)\tilde qe^{\bar H}L^d\le e^{-\xi b/9}\,\tilde qe^{\bar H}L^d .\]

\emph{Many cubes.} We have $Y_Q\le\tilde q\abs{P_Q}$, and $\abs{P_Q}\le4e^{\bar H}L^d$ except with probability at most $\exp(-e^{b/3})$, because the mean is at most $2e^{\bar H}L^d$ and $e^{\bar H}L^d\ge e^{b/2}$. Put $Y^*=4\tilde qe^{\bar H}L^d$. The cubes of a block form $2^d$ classes such that in each of them the sets $Q^{+2\tau}$ are disjoint, and so the $Y_Q$ are independent. Hoeffding's inequality for the variables $\min(Y_Q,Y^*)$, with the deviation $e^{-\xi b/64}k^dY^*$ of the sum, gives, except on an event of probability at most $\exp(-ce^{\xi b/32})$,
\[\sum_{Q\subset\mathsf B}Y_Q\le C\bigl(e^{-\xi b/9}+e^{-\xi b/64}\bigr)\tilde qe^{\bar H}\abs{\mathsf B}\le Ce^{-\xi b/64}\,qN\int_{\mathsf B}M\dd x .\]

\emph{Conclusion.} There are at most $e^{Cb}$ blocks that meet $B(0,e^{C_0b})$, and $b^C$ pairs $(\tilde q,\bar H)$ for each $N$. So the exceptional events have a total probability of at most $\exp(-e^{cb})$. We sum over the blocks that meet $B(0,\rho-\vs_b)$.
\end{proof}

\needspace{16\baselineskip}
\section{An explicit barrier that few births cross}\label{sec:existence}
\subsection{Why a barrier holds: the volume functional}\label{sec:functional}
A \phantomsection\label{ix:bar}\emph{barrier} is a function $W$ on a region of spacetime such that few births $z$ have a label smaller than $W(z)$, up to a small margin. Here is why such functions exist. Describe labelings by smooth functions $\psi$, the possible profiles of the labels: $\psi(z)$ stands for the label at the place $z$. Roughly, the logarithm of the volume of the labelings with the profile $\psi$ is the functional $S_R[\psi]$ below, the integral of $\log\abs{\nabla\psi}$ and of terms that do not depend on $\psi$. Let $Y_\psi$ be the derivative of $\log\abs{\nabla\psi}$ with respect to $\nabla\psi$. The functional is stationary, for changes of $\psi$ inside the region, if $\dv(\varrho Y_\psi)=0$. If instead $\dv(\varrho Y_W)<0$, then raising the labels that are below $W$, inside the region, gains volume, to first order. So labelings with many labels below $W$ are rare. What comes in through the lower face of the region is counted separately. We now make this precise.

In conformal coordinates let $\nabla\psi=(\psi_\eta,\nabla_x\psi)$; it is called timelike and future-directed if $\psi_\eta>\abs{\nabla_x\psi}$. For such a $\psi$ put $\abs{\nabla\psi}=(\psi_\eta^2-\abs{\nabla_x\psi}^2)^{1/2}$ and
\[
Y_\psi=\frac{(\psi_\eta,-\nabla_x\psi)}{\abs{\nabla\psi}^2},\qquad\text{so that }Y_\psi\cdot\nabla\psi=1 ,
\]
where the dot is the Euclidean product, and the subscripts of $Y_\psi$ denote its components;
$\abs{\,\cdot\,}_e$ is the Euclidean norm. Let $\mu=\varrho\dd\eta\dd x$. In a region $R$ of diameter at most $N^\delta$ on which the density is between $N^{1-\delta}$ and $N^{1+\delta}$, with a large $N$ and a small $\delta>0$, volumes of sets of labelings of $X\cap R$ are governed by the functional
\[
S_R[\psi]=\int_R\Bigl(\log\abs{\nabla\psi}-\tfrac1{\bar d}\log\varrho+\alpha_*\Bigr)\dd\mu
\]
with a number $\alpha_*=\alpha_*(N,\bar d)$ that is $O(\log N)$ and does not depend on $\psi$; it cancels in all comparisons below. The precise statement, with all conditions on $R$ and $\psi$, is~\cite[Theorem~5.2]{I}, extended in Lemma~\ref{lem:uniform}, and we use it in three ways. The volume of the labelings that lie below a given admissible function $\psi$ that is a little smaller than one, slightly raised, is at least $\exp(S_R[\psi]-o(N))$. There are only $e^{o(N)}$ \phantomsection\label{ix:code}\emph{codes}, pairs $(l,s)$ of functions between which a labeling lies; to each code belongs a smooth function $\theta$, and the volume of the labelings with this code is at most $\exp(S_R[\theta]+o(N))$. And for each of these labelings the integral of $\abs{\theta-\tau_\lambda}$ over $R$ is $o(N)$, \phantomsection\label{ix:tau}where $\tau_\lambda(z)$ is the largest label of a point of $X\cap R$ in the past of $z$, and zero if there is none.

\emph{The barrier inequality} is~\cite[Proposition~6.2]{I}. We state it in the form in which it is used, that of Lemma~\ref{lem:uniform}; tame regions and the number $\varepsilon$ are defined in Section~\ref{p6:sec:volume}. Let $\delta$ be small, $N$ large and $\alpha=N^{-10\varepsilon}$, and let $R$ be a tame region between the graphs of $\beta$ and $\gamma$, contained in an admissible box $\bx$ that is fixed in advance. Let $W$ be a nondecreasing function on the $10\alpha$-neighborhood of $R$, whose gradient is locally Lipschitz and satisfies $\abs{\nabla W}\ge N^{-\delta}$ and $\abs{\nabla W}_e\le N^\delta$ there, and let $W\le1$ on $R$. Let $\dv(\varrho Y_W)\le-e_1\varrho$ almost everywhere on $R$, with $e_1\ge N^{-\delta}$. Let $0<\varepsilon_1<1$, and let $\Phi$ be the integral of $(W-\varepsilon_1)^+\varrho\,\abs{Y_W\cdot\nu}$ over the lower face of $R$, that is, over the graph of $\beta$ above $\{\beta<\gamma\}$, with the unit normal $\nu$. Then, for $X$ outside the exceptional event of Lemma~\ref{lem:uniform}, which depends on $\bx$ but neither on $R$ nor on $W$, and for $\lambda\sim\cO(X\cap R)$,
\[
\Pb\Bigl(\int_R(W-\varepsilon_1-\tau_\lambda)^+\dd\mu>2e_1^{-1}\Phi+N^{1-\varepsilon/4}\Bigm|X\Bigr)\le\exp(-N^{1-\varepsilon}) .
\]
In our applications $\dv(\varrho Y_W)\le-e_1\varrho/W$, which is stronger as $W\le1$. If $\Phi/e_1$ and $N^{1-\varepsilon/4}$ are small compared with $N\varepsilon_1$, few births, in mean, lie outside $\{W\le\lambda+3\varepsilon_1\}$; the step from the integral to the number of points is made in each application, mostly by Lemma~\ref{lem:uniform}(d). The idea is that, by the concavity of the logarithm, a labeling that is too small somewhere could be raised to $W$ with a gain of volume.
\needspace{12\baselineskip}
\subsection{A barrier with a fixed profile, paid for by the finite blur}\label{p6:sec:barrier}
The barrier of this part keeps a fixed shape $q$. On the way down it gives way a little at each level: the region $\{W\le s\}$ is $\{V\le s\,\Theta q\}$, and $\Theta$ grows at the rate $\hk$. The next lemma says that this is enough as soon as $A\ell^2\le\hk\le\kappa_0$ and $\hk$ varies slowly. The total loss $\int\hk$ can be finite because the blur is finite; this is where the hypothesis $\blur<\infty$ is used.
\begin{lemma}[A fixed profile is a barrier at the cost $\ell^2$]\label{p6:barrier}Let $q>0$ be a function on $\R^d$ of class $C^2$ with $|D^iq|\le C_qq$, $i\le2$. There are $A$ and $\kappa_0>0$, depending on $d$ and $C_q$, as follows. Let $\hk>0$ be Lipschitz on an interval of late levels, with $A\ell^2\le\hk\le\kappa_0$ and $|\hk'|\le\frac14\hk$; let $\Theta'=-\hk\Theta$, $\Theta>0$, and
\[m(v,x)=\Theta(v)q(x),\qquad W=V/m(v,x),\ v=\log V(\eta).\]
Then $\nabla W$ is locally Lipschitz, $W_\eta=(1+\hk)W/\ell$, $|\nabla_xW|\le C_qW\le\frac12W_\eta$, and almost everywhere
\begin{equation}\label{p6:div}\dv(\vr Y_W)\le-\tfrac12\hk\,\frac{\vr}{W},\qquad \frac{m}{1+\hk}\le\vr\,(Y_W)_\eta\le2m .\end{equation}\end{lemma}
\begin{proof}Let $P=1+\hk$, $z=\ell^2|\nabla\log q|^2$ and $Q=P^2-z$. As $\partial_\eta=\ell^{-1}\partial_v$ and $\vr\ell=V=Wm$, we get $\nabla W=W(P/\ell,-\nabla\log q)$ and
\[\vr Y_W=\Big(\frac{mP}Q,\ \frac{\ell\nabla m}Q\Big),\qquad \frac{\ell}{m}\dv(\vr Y_W)=\frac1m\partial_v\frac{mP}Q+\frac{\ell^2}m\nabla\cdot\frac{\nabla m}Q .\]
Since $(\log\ell)'\le1$, $\partial_vz\le2z\le C\ell^2$. So the first term is
\[-\hk\frac PQ-\hk'\frac{P^2+z}{Q^2}+\frac{P\,\partial_vz}{Q^2}\le-\hk(1-C\kappa_0)+\tfrac14\hk(1+C\kappa_0)+C\ell^2,\]
and the second is $O(\ell^2)$. If $\kappa_0$ is small and then $A$ large, the sum is at most $-\frac12\hk$; and $m/\ell=\vr/W$.\end{proof}
Of $\ell$ only the inequality $(\log\ell)'\le1$ was used: it may fall as fast as it likes. But $\hk$ must not.
\subsection{Volume estimates without a bound on the rate of expansion}\label{p6:sec:volume}
Let $0<\varepsilon\le1/(1000\bar d^2)$ and $\alpha=N^{-10\varepsilon}$. A region $R=\{\beta(x)<\eta<\gamma(x)\}$, with $\beta,\gamma$ of slope at most one, \phantomsection\label{ix:tame}is called tame if its diameter is at most $N^\delta$ and if on its $N^{-5\varepsilon}$-neighborhood $\vr$ is nondecreasing, locally Lipschitz and $N^{1-\delta}\le\vr\le N^{1+\delta}$. So the bound $|(\log\vr)'|\le N^\delta$ of~\cite[Definition~5.1]{I} is dropped. If $\gamma$ is constant we ask for these bounds only at heights less than $\gamma$. Indeed neither $X\cap R$, nor $\mu$ on $R$, nor $S$ changes if $\vr(\eta)$ is replaced by $\vr(\gamma-)$ for $\eta\ge\gamma$, and then the bounds hold on the whole neighborhood; we always use this extension. Here $\delta>0$ is fixed and at most a $\delta_0(d,\varepsilon)$, and $N$ is large. Let $\mu=\vr\dd\eta\dd x$, $S[\psi]$, codes $(l,s)$ and functions $\theta$ be as in~\cite[Theorem~5.2 and Section~B.3]{I}, with neighborhoods of radius $12\alpha$ instead of $4\alpha$, also in the choice of the grid and of $\eta_0$ there; so $\theta$ is defined, with the bounds given there, on the $11\alpha$-neighborhood of $R$. Thus $l\le\tau_\lambda\le s$, $l$ is nondecreasing on the whole space, $\theta=(1-\alpha)k_\alpha*l+\alpha U_0$ with $0\le U_0\le1$, and there are at most $\exp(N^{0.15})$ codes.
As in~\cite[Definition~5.1]{I} a function $\psi$ is called \phantomsection\label{ix:admf}\emph{admissible} if on the $2\alpha$-neighborhood of $R$ it is nondecreasing, of class $C^{1,1}$, with values in $[0,1]$, and $\abs{\nabla\psi}_e\le N^{11\varepsilon}$, $\abs{D^2\psi}\le N^{21\varepsilon}$, $\abs{\nabla\psi}\ge N^{-11\varepsilon}$.

The box $\bx$ below is fixed before the sprinkling. The regions in it, and the functions to which labels are compared, will depend on the sprinkling and on later births. So the estimates are stated for all of them at once, outside a single exceptional event. In Lemma~\ref{lem:uniform}, parts (a) and (b) bound volumes of labelings, part (e) compares the smooth function of a code with $\tau_\lambda$, and parts (c) and (d) lead from integrals to numbers of points. A reader who does not have~\cite{I} at hand may take this lemma and the bound~\eqref{p6:shift} for granted: later sections use this one only through them and through the definitions above.

We call $\bx$ an \phantomsection\label{ix:admb}\emph{admissible box} if it is a box of diameter at most $N^\delta$ on whose $N^{-5\varepsilon}$-neighborhood $\vr$ satisfies the bounds in the definition of a tame region. If all regions considered are below a fixed height $h_1$, it is enough to have this below $h_1$.
\begin{lemma}[Volumes and counts]\label{p6:vol}\label{lem:uniform}There is $\delta_0>0$, depending on $d$ and $\varepsilon$, such that for $\delta\le\delta_0$ and large $N$ \textup{\cite[Theorem~5.2 and Proposition~6.2]{I}} hold for tame regions in this sense; in the latter the bound for $|D^2W|$ may be dropped, if $\nabla W$ is locally Lipschitz on the neighborhood of $R$. Moreover let $\varepsilon=1/(1000\bar d^2)$ and let $\bx$ be an admissible box. Outside an event for $X$ of probability at most $\exp(-N^{1/5})$, which depends on $\bx$ only, the following holds for all tame $R\subset\bx$ at once.
\begin{enumerate}
\item[(a)] For every code, the volume of the labelings of $X\cap R$ with this code is at most $\exp(S[\theta]+N^{1-\varepsilon})$.
\item[(b)] For every admissible $\psi\le1-3N^{-100\varepsilon}$, the volume of $\{\lambda\in\cO(X\cap R):\lambda\le\psi+3N^{-100\varepsilon}\}$ is at least $\exp(S[\psi]-N^{1-\varepsilon})$.
\item[(c)] $\bigl|\abs{X\cap G}-\mu(G)\bigr|\le N^{1-\varepsilon/4}$ for every $G$ with $\{\beta<\eta<g\}\subset G\subset\{\beta<\eta\le g\}\cap\{\beta<\eta\le\gamma\}$ for a function $g$ of slope at most one. Every past-closed subset of $R$ is of this form, and so is the trace on $R$ of a past-closed set. In particular, two such sets that contain the same points of $X$ satisfy $\mu(G\triangle G')\le4N^{1-\varepsilon/4}$.
\item[(d)] Let $U$ be nondecreasing and Borel, $N^{-\varepsilon/4}\le\varepsilon'\le1$, and $R'=R$ or $R'=R\cap\{\eta<h_1\}$. For all $\lambda\in\cO(X\cap R)$
\[
\#\{x\in X\cap R':\lambda_x\le U(x)-3\varepsilon'\}\le\frac1{\varepsilon'}\int_{R'}(U-\varepsilon'-\tau_\lambda)^+\dd\mu+N^{1-\varepsilon/4} .
\]
\item[(e)] $\int_R\abs{\theta(\lambda)-\tau_\lambda}\dd\mu\le N^{1-\varepsilon}$ for all $\lambda$, where $\theta(\lambda)$ belongs to the code of $\lambda$.
\end{enumerate}
Outside the same event the conclusion of \textup{\cite[Proposition~6.2]{I}} holds for all tame $R\subset\bx$ and all functions $W$ that satisfy its hypotheses, at once; $R$ and $W$ may depend on $X$.
\end{lemma}
The proof is in Appendix~\ref{sec:uniformproof}. One estimate from it is also used on its own: for every tame region $R$
\begin{equation}\label{p6:shift}\int_R\big(\vr(\eta+\alpha)-\vr(\eta-\alpha)\big)\dd\eta\dd x\le CN^{C\delta}\alpha\sup\vr\le N^{1-9\varepsilon},\end{equation}
since for a monotone function the integral telescopes on each vertical line. The same bound holds, with another $C$, for shifts by $C_0\alpha$ in place of $\alpha$.
\subsection{One step down at ordinary levels}\label{p6:sec:step}
\emph{Choice of $\hk$.} From now on $p\in\mathcal P$ is fixed. Let $v_1$ be a late level, and let $[b_k,H_k]$ be the zones of Section~\ref{sec:zones}, for a $\xi=\xi(d)$ that is small compared with $\varepsilon=1/(1000\bar d^2)$ and with $\delta_0$. We fix $C_5$, depending on $d$, $\xi$ and the constants of Section~\ref{sec:counting}, and take, with $\mathrm{dist}_k(v)$ the distance to $[b_k-C_5\log b_k,b_k]$,
\begin{equation}\label{p6:kap}\hk(v)=A_1\int_{v_1}^\infty\ell(v')^2e^{-|v-v'|/4}\dd v'+A_1v^{-2}+3\sum_kb_k^{-1/8}e^{-\mathrm{dist}_k(v)/4}.\end{equation}
As $\ell(v')\ge e^{-1}\ell(v)$ for $v-1\le v'\le v$, we have $\hk\ge A\ell^2$ at the levels $v\ge v_1+1$ if $A_1$ is large. The first term pays for the diffusion of the births, the second makes the barrier strict, and the third pays for the crossing of zones (Section~\ref{p6:sec:drop}). The constants of the zones are fixed before $\hk$, from $d$ and $\xi$ only and in this order: $C_0=1$, then $C_7\ge C_0+1$, $C_1>C_7+4d+1$, $C_4=2d+4$ and $C_5>2C_1+C_4+2$. Each of the three terms $f$ satisfies $|f'|\le\frac14f$ almost everywhere, the second one for $v\ge8$; so $|\hk'|\le\frac14\hk$. Also $\hk\ge v^{-2}$. Since $\int^\infty\ell^2<\infty$ and the $b_k$ grow at least geometrically, $\int^\infty\hk<\infty$, and $\hk\to0$. So $\ell\to0$, and we may take $\ell\le1$ from now on. The constant $A_1$ is chosen so large that Lemma~\ref{p6:barrier} applies to $q=p$, and also to the functions $q=\tilde p$ of Section~\ref{p6:sec:proof}, whose constants $C_q$ are bounded. Let $\Theta(v)=\exp\int_v^\infty\hk$, so $\Theta\downarrow1$.
Let $v_0\ge\max(8,v_1+1)$ be such that Lemma~\ref{p6:barrier} applies at levels $v\ge v_0$, for $q=p$. For $r>1$ and $\vs>0$ let $Y^{(r)}=\{|x|+\eta\le r^{1/(2d)}\}$ and
\[K(r,\vs)=Y^{(r)}\cap\big(\{v<v_0\}\cup\{v\ge v_0,\ V\le\vs\,\Theta(v)p(x)\}\big).\]
For large $r$ and $\frac1{10}r\le\vs\le3r$ the points of the second set without the restriction to $Y^{(r)}$ satisfy $|x|\le Cr^{1/(4d)}$ and $\eta\le C\log r$, hence are in $Y^{(r/e^2)}$; and $K(r,\vs)$ is down-closed because $V/(\Theta p)$ increases along causal curves. As pasts are finite, $\mu(Y^{(r)}\cap\{v<v_0\})\le Cr^{1/2}$~\cite[Section~H.17]{I}.
\begin{proposition}[One ordinary step]\label{p6:ord}There is an absolute constant $C_{\mathrm{ord}}$ such that the following holds. Let $r$ be large, $r\le\vs\le2r$, $j=\log r$, and suppose that $\ell\ge e^{-3\xi v}$ on $[j-15\log j,\,j+C_p]$, where $C_p=2+\log(4\max p+4)$. Let $e^{-2}\le q\le e^{-1}$ and $\vs'=(1+C_{\mathrm{ord}}j^{-2})q\vs$. Outside an event for $X$ of probability at most $j^{-2}$, which depends only on $r,\vs$ (and on $p$, $\hk$), for every down-set $D\subset K(r,\vs)$ of $X$
\[\E_D\#\{x\in D:\lambda_x\le q,\ x\notin K(qr,\vs')\}\le Cj^{-4}r.\]\end{proposition}
\begin{proof}Let $b_*=j-14\log j$, $J=\{v>b_*\}$ and $P=X\cap K(r,\vs)\cap J$. As $D\cap J$ is an up-set of $D$ and a down-set of $P$, $\Pb_D(\lambda_x\le t)\le\Pb_P(\lambda_x\le t)$ for $x\in D\cap J$ and all $t$, by Lemma~\ref{lem:compare}. So for these points we may replace $D$ by $P$.

Almost surely no point of $X$ is on a face of the regions below, which do not depend on $X$. So $P=X\cap R$, where $R$ is the region between $\{v=b_*\}$ and $\{V=\vs\Theta p\}$. Its base is $\{\vs\Theta(b_*)p>e^{b_*}\}$ (outside it the upper face is continued by the lower one), so $|x|\le Cj^4$ there, and the volume of the base is at most $C(r/e^{b_*})^{1/4}$. The levels in $R$ are between $j-14\log j$ and $j+C_p-1$. In the window of the hypothesis a level lasts at least $cr^{-3\xi}$, which is much more than $r^{-5\varepsilon}$. So the $r^{-5\varepsilon}$-neighborhood of $R$ lies in the window. There $crj^{-15}\le V\le Cr$, $\vr=V/\ell$ and $cr^{-3\xi}\le\ell\le1$, and the diameter of $R$ is at most $Cj^4$. So $R$ is tame for $N=r$ and $\delta=4\xi$. Let $\varepsilon_1=j^{-2}$ and $W=V/((1+\varepsilon_1)\vs\Theta p)$. Then $W<1$ on $R$. On the neighborhood $W\ge cj^{-15}$, and $\log W$ has a gradient of size at most $C/\ell\le Cr^{3\xi}$, so $W\le2$ on the $10\alpha$-neighborhood and $r^{-\delta}\le|\nabla W|\le|\nabla W|_e\le r^\delta$. By Lemma~\ref{p6:barrier}, with $\hk\ge v^{-2}$, all hypotheses of~\cite[Proposition~6.2]{I}, in the form of Lemma~\ref{p6:vol}, hold with $e_1=\frac14j^{-2}$. On the lower face, where $W>\varepsilon_1$ we have $\vr(Y_W)_\eta\le2V/W\le2e^{b_*}\varepsilon_1^{-1}$. Hence $\Phi\le Cj^2e^{b_*}(r/e^{b_*})^{1/4}\le Crj^{-8}$, and outside an event for $\lambda$ of probability $\exp(-r^{1-\varepsilon})$
\[\int_R(W-\varepsilon_1-\tau_\lambda)^+\dd\mu\le Cj^2\Phi+r^{1-\varepsilon/4}\le Crj^{-6}.\]
By Lemma~\ref{lem:uniform}(d) at most $Crj^{-4}$ points of $P$ have $\lambda_x\le W(x)-3\varepsilon_1$. If $\lambda_x\le q$ and $V(x)>\vs'\Theta p$ then $W(x)>(1+C_{\mathrm{ord}}j^{-2})q/(1+\varepsilon_1)\ge q+3\varepsilon_1$ if $C_{\mathrm{ord}}$ is large. On the exceptional event for $\lambda$ we count all points of $P$, at most $Cr$ outside an event for $X$; this adds at most $Cre^{-r^{1-\varepsilon}}$ to the mean. So this settles the points at levels above $b_*$.

The number of points of $X\cap K(r,\vs)$ with $v<v_0$ is at most $Cr^{1/2}\log r$, outside an event of probability $\le\frac12j^{-2}$ (use the second moment), and that of points with $v_0\le v\le b_*$ is at most twice $\int\min(e^{b_*},2\vs\Theta(v_0)p)\dd x\le Ce^{b_*}(r/e^{b_*})^{1/4}\le Crj^{-10}$, except with probability at most $\exp(-ce^{b_*})$.\end{proof}

\subsection{One step down across a sudden fall of $\ell$}\label{p6:sec:drop}
Let $[b,H]$ be a zone with $b$ large, $H_+=H+C'\log H$ as in Section~\ref{sec:zones}, $s=b^{-1/2}$, and suppose case (B) of Lemma~\ref{p5:arrive}: there is a level $y\in[b-2C_1\log b,b]$ with
\begin{equation}\label{p6:gap}\int_{y-s}^y\ell\dd v\ \ge\ e^{b^{1/3}}\int_y^{H_+}\ell\dd v.\end{equation}

\emph{Idea.} The part of spacetime above the level $y$ is so thin that it does not mix places at distance $L$, where $L$ is of the order of the left side of \eqref{p6:gap}; and the layer below $y$ in which $L$ is not small compared with durations contains only a fraction $s$ of the events. So over cells of side $L$ the upper part acts through its number of points only, and this effect is known up to a factor close to one.

\begin{lemma}[The price of raising labels on up-sets]\label{p6:lift}Let $T$ be a finite order and $a:T\to[0,1)$. For finitely many up-sets $S_q$ of $T$ let $a\ge a_q$ on $S_q$ and $a_q\le u_q<1$. Then
\begin{multline*}\vol\{\lambda\in\cO(T):\lambda\ge a,\ \lambda\ge u_q\text{ on }S_q\text{ for all }q\}\\ \ge\ \prod_q\Big(\frac{1-u_q}{1-a_q}\Big)^{|S_q|}\vol\{\lambda\in\cO(T):\lambda\ge a\}.\end{multline*}\end{lemma}
\begin{proof}For one $q$ replace $\lambda_x$ by $u_q+(1-u_q)\frac{\lambda_x-a_q}{1-a_q}$ on $S_q$. This map is injective on $\{\lambda\ge a\}$, with Jacobian $(\frac{1-u_q}{1-a_q})^{|S_q|}$. It raises labels, so it keeps $\lambda\ge a$ and the constraints obtained before, and it preserves the order because $S_q$ is an up-set. Compose these maps.\end{proof}

In words, the proposition below says that few births with a label of at most $q_0$ lie above the barrier $\{W=q_0\}$, up to a small margin. The ceiling $NM$ that the births obey above the fall is transported to the level $y-s$ below it. Suppose that some labels below the fall are smaller than $W$. Raising them to $W$ gains volume there, but labels above the fall have to be raised with them, which costs volume. By hypothesis~(ii) the flux of the barrier through its upper face pays for this cost.

\begin{proposition}[Across a sudden fall]\label{p6:drop}There is $c_0\in(0,\frac1{400}]$, depending on $d$, and for given $C_1,C_4,C$ there is $c>0$, such that the following holds for large $b$. Let \eqref{p6:gap} hold, $b_*=y-C_4\log b$, let $\ell\le1$ at the levels between $b_*-1$ and $y$, let $\rho\le b^{c_0}$ and $\int_{b_*}^{H_+}\ell\le\rho/8$, and let $N$ satisfy $N\ge b\,e^y$ and $\log N\le H+2$. Let $M:B(0,3\rho)\to[b^{-c_0},b^{c_0}]$ with $|\nabla\log M|\le C$, and $c_*=b^{2c_0}e^y/N$. Let $W>0$ be a function with locally Lipschitz gradient on $B(0,3\rho)$ at the levels between $b_*-1$ and $y+1$, such that there
\begin{enumerate}
\item[(i)] $W/(C\ell)\le W_\eta\le CW/\ell$ and $|\nabla_xW|\le\min(\frac12W_\eta,CW)$;
\item[(ii)] $\dv(\vr Y_W)\le-b^{-1/8}\vr/W$ almost everywhere, and $\vr(Y_W)_\eta\ge(1+b^{-1/16})NM$ at the level $y-s$ over $B(0,2\rho)$;
\item[(iii)] $W\le c_*$, and $W\le b^{-1/8}c_*$ over $\{|x|\ge\rho\}$ and at the levels $v\le b_*$.
\end{enumerate}
Let $K$ be a set in spacetime that contains the causal past of each of its points, with $V\le NM(x)$ at the points of $K$ over $B(0,3\rho)$ of levels at least $b_*$. Let $D\subset K$ be a finite down-set of $X$. Let $b^{-4c_0}c_*\le q_0\le\frac13W$ at the level $y-2$ over $B(0,\frac12\rho)$. Then outside an event for $X$ of probability at most $\exp(-e^{cb})$
\begin{multline*}\E_D\#\big\{z\in D:|x_z|\le\tfrac14\rho,\ v_z\ge b_*,\ \lambda_z\le q_0,\text{ and either }v_z\ge y-s,\\ \text{or }v_z<y-s\text{ and }W(z)>q_0+3b^{-1/16}c_*\big\}\le b^{-1/5}e^y.\end{multline*}
The event depends on $y,N,\rho$ and $M$, not on $W$, $K$ or $D$. It can be chosen for $\exp(e^{b/10})$ given functions $M$, $b^C$ numbers $N$ and $e^{Cb}$ positions of the ball at once.\end{proposition}
\begin{proof}Write $\Lambda$ for quantities bounded by $b^{Cc_0}$ (they may change; $C$ depends on $d$); $c_0$ is chosen at the end. Put $\varepsilon'=b^{-1/16}$, $U=W/c_*\le1$, and $\cN=e^b$ for the size in the volume estimates. The levels between $b_*-1$ and $b$ satisfy $\ell\ge b^{-C}e^{-\xi b}$, so on them $\cN^{1-\delta}\le\vr\le\cN^{1+\delta}$ with $\delta=2\xi$. Let $\eta_T=\eta(y)$, $\eta^\circ=\eta(y-s)$ and
\[L=\frac{\eta_T-\eta^\circ}{10\sqrt d},\qquad e^{-2\xi b}\le L\le s,\qquad \tau_T:=\int_y^{H_+}\ell\le10\sqrt d\,Le^{-b^{1/3}}.\]
In particular $L$ is much larger than $\alpha=\cN^{-10\varepsilon}$. (But $\alpha$ may be much larger than $\tau_T$; so nothing above $\eta_T$ may enter the volume estimates, and nothing does.)

\emph{The order.} Let $\beta(x)=\eta(b_*)+\frac12(|x|-\rho)^+$, and
\begin{gather*}P=X\cap\{|x|<3\rho,\ \eta>\beta(x),\,V\le NM(x)\},\\ R=\{\beta(x)<\eta<\eta_T\},\qquad T=P\cap\{\eta\ge\eta_T\}.\end{gather*}
Since $\int_{b_*}^{H_+}\ell\le\rho/8$, $\beta(x)$ exceeds $\eta(H_+)$ for $|x|\ge\frac32\rho$; and $NM<e^{H_+}$. So $P$ is over $B(0,\frac32\rho)$, and $P\setminus T=X\cap R$ because $e^y<NM$. For the same reason $K$ has no point above the graph of $\beta$ over the shell $\frac32\rho\le|x|\le3\rho$. So Lemma~\ref{lem:localize} applies with the closed ball $B(0,\rho)$ for $E$, $h=\eta(b_*)$, $r_1=\frac12\rho$ and $r_2=2\rho$. The set $D'$ there is contained in $P$, and it contains the points of $D$ that we count, because almost surely no point of $X$ is on the graph of $\beta$, on the graph of the ceiling or at one of the levels $b_*,y$, all of which are fixed before $X$. So we may replace $D$ by $P$. Let $\Pb^*$ be the law $\cO(P)$ conditioned on $\{\lambda<c_*\text{ on }X\cap R\}$. This event is decreasing. By the FKG inequality for the uniform law on the distributive lattice $\cO(P)$, means of decreasing functions of $\lambda$ are larger under $\Pb^*$ than under $\cO(P)$. Under $\Pb^*$ let $\tilde\lambda_x=\lambda_x/c_*$, $x\in X\cap R$, let $l$ be the lower function of its code and $\theta$ the function of the code. We show that outside a set of probability $\exp(-e^{b/2})$, with $w=(U-\varepsilon'-\theta)^+$ and $R^\circ=R\cap\{\eta<\eta^\circ\}$,
\begin{equation}\label{p6:goal}\int_{R^\circ}w\dd\mu\le b^{-3/8}\Lambda e^y .\end{equation}

\emph{Volume above, for a given code.} If $z\preceq x$, $x\in T$ and $\eta_z<\eta_T$ then $l(z)\le\tau_{\tilde\lambda}(z)\le\lambda_x/c_*$. So $\lambda\ge a$ on $T$, where $a(x)=c_*\sup\{l(z):z\preceq x,\ \eta_z<\eta_T\}$. With $n=|X\cap R|$ and $Z(f)$ the volume of $\{\lambda\in\cO(T):\lambda\ge f\}$, the labelings with the given code have, by Lemma~\ref{lem:uniform}(a), volume at most
\[c_*^n\exp(S[\theta]+\cN^{1-\varepsilon})\,Z(a).\]

\emph{A competitor.} Let $k$ be a fixed smooth probability density in the unit ball, $e$ the unit vector of time, $k^-(u)=\alpha^{-\bar d}k(u/\alpha-4e)$, and
\[\psi=(1-\cN^{-5\varepsilon})\int k^-(u)\max(\theta,U-\varepsilon')(\cdot-u)\dd u .\]
The use of lower points $\cdot-u$ will make $\psi$ compatible with $a$. These points are below $\eta_T$, and above the level $b_*-1$ for points of $R$, because the levels between $b_*-1$ and $b_*$ last more than $\cN^{-5\varepsilon}$. As in the proof of~\cite[Lemma~6.1]{I}, $\psi$ is admissible and, by \eqref{p6:shift},
\begin{equation}\label{p6:comp}S[\theta]-S[\psi]\le\int_{R\cap\{w>0\}}\log\frac{|\nabla\theta|}{|\nabla U|}\dd\mu+\cN^{1-3\varepsilon}.\end{equation}
By Lemma~\ref{lem:uniform}(b) the labelings of $X\cap R$ with $\lambda\le c_*(\psi+3\cN^{-100\varepsilon})$ have volume at least $c_*^n\exp(S[\psi]-\cN^{1-\varepsilon})$. We extend them to $T$. Divide space into cubes of side $L$; $q$ is always one of those that meet $B(0,2\rho)$. Let
\[\U_q=\sup\{(U-\varepsilon')^+(\eta_T,x'):\mathrm{dist}(x',q)\le L\}.\]
Let $x\in T$ be over $q$, $X\cap R\ni x_1\prec x$ and $u$ in the support of $k^-$. If $|u'|\le\alpha$ then $x_1-u-u'\preceq x_1\prec x$, so $\theta(x_1-u)\le a(x)/c_*+\alpha$. The segment from $x_1-u$ to $x$ meets $\{\eta=\eta_T\}$ over a point at distance at most $\tau_T\le L$ from $x$, so $(U-\varepsilon')(x_1-u)\le\U_q$. Hence $c_*(\psi(x_1)+3\cN^{-100\varepsilon})\le f(x):=\max(a(x),c_*\U_{q(x)})+2c_*\alpha$, and every labeling of $T$ with values at least $f$ extends the given one. The map $\lambda\mapsto(1-4c_*\alpha)\lambda+4c_*\alpha$ shows that
\[Z(f)\ge(1-4c_*\alpha)^{|T|}Z(\max(a,c_*\U_{q(\cdot)}))\ge e^{-\cN^{1-9\varepsilon}}Z(\max(a,c_*\U_{q(\cdot)})),\]
as $c_*\le b^{2c_0-1}\le\frac14$ and $c_*|T|\le\Lambda e^y$ outside an event for $X$.

\emph{The price of the upper part.} Let $S_q=\{z\in T:\mathrm{dist}(x_z,q)\le\eta_z-\eta_T\}$ be the part of $T$ in the future of $q$, an up-set of $T$ that contains the points over $q$. For $x\in S_q$ and $x'\in q$ we have $(\eta_T-3\sqrt dL,x')\preceq x$. So
\begin{equation}\label{p6:aq}a\ge a_q:=c_*\sup_{x'\in q}l(\eta_T-3\sqrt dL,x')\quad\text{on }S_q .\end{equation}
By Lemma~\ref{p6:lift} with $u_q=c_*\U_q$, for the $q$ with $a_q<c_*\U_q$,
\begin{align*}\log\frac{Z(a)}{Z(\max(a,c_*\U_{q(\cdot)}))}&\le\sum_q|S_q|\log\frac{1-a_q}{1-c_*\U_q}\one\{a_q<c_*\U_q\}\\&\le(1+2c_*)\sum_q|S_q|\,(c_*\U_q-a_q)^+.\end{align*}
Outside an event for $X$, for all $q$, $|S_q|\le(1+C\tau_T/L+CL+e^{-cb})N\int_qM\dd x\le(1+\frac14b^{-1/16})N\int_qM\dd x$: $S_q$ is contained in the set of all points of $X$ with $V\le NM$ over the $\tau_T$-neighborhood of $q$, whose mean number is at least $e^{b/2}$. Now let $x'\in q$. By \eqref{p6:aq} and the definition of $\theta$, $\theta(\eta^\circ,x')\le a_q/c_*+\alpha$. By (i) $U$ varies by at most $Cs+CL\le Cs$ between $(\eta^\circ,x')$ and the points that define $\U_q$. So $(\U_q-a_q/c_*)^+\le w(\eta^\circ,x')+Cs$. If $\U_q>0$, then $q\subset B(0,\rho+2\sqrt dL)$ by (iii), and there $\beta(x)<\eta^\circ$, because the levels from $y-1$ to $y-s$ last at least $cL/s$ by monotonicity. Altogether
\begin{equation}\label{p6:top}\log\frac{Z(a)}{Z(f)}\le(1+\tfrac12b^{-1/16})\,c_*N\int_{\beta(x)<\eta^\circ} M(x)\,w(\eta^\circ,x)\dd x+s\Lambda e^y .\end{equation}

\emph{Comparison.} If a code has probability more than $\exp(-\cN^{1-\varepsilon})$ under $\Pb^*$, then
\[-3\cN^{1-\varepsilon}\le S[\theta]-S[\psi]+\log Z(a)-\log Z(f).\]
The other codes have a total probability of at most $\exp(\cN^{0.15}-\cN^{1-\varepsilon})$. We bound the integral in \eqref{p6:comp}. \emph{Between the levels $y-s$ and $y$}: where $w>0$, $U>\varepsilon'$, so $|\nabla U|\ge c\varepsilon'/\ell$, and $|\nabla\theta|\le\theta_\eta=\theta_v/\ell$. As $\dd\mu=e^v\dd v\dd x$ and $\int\theta_vdv\le1$ on a vertical line, the concavity of $t\mapsto\log(1+t)$ gives for this part at most
\[e^y\int_{B(0,2\rho)}\dd x\int_{y-s}^y\log\Big(1+\frac{C\theta_v}{\varepsilon'}\Big)\dd v\le Ce^y\rho^ds\log\Big(1+\frac{C}{\varepsilon's}\Big)\le s\Lambda e^y .\]
(The factor $\log b$ is included in $\Lambda$.) \emph{In $R^\circ$}: as in~\cite[Lemma~6.1]{I}, the integral is at most
\[\int_{R^\circ}(\dd\theta-\dd U)(Y_U)\,\vr\,\one\{w>0\}=\int_{R^\circ}w\dv(\vr Y_U)-\int_{\partial R^\circ}w\,\vr\,Y_U\cdot\nu .\]
By (iii) $U\le b^{-1/8}<\varepsilon'$ on the graph of $\beta$, so $w=0$ there. By (ii) $\dv(\vr Y_U)\le-b^{-1/8}\vr/U\le-b^{-1/8}\vr$, and on the upper face $\vr(Y_U)_\eta=c_*\vr(Y_W)_\eta\ge(1+b^{-1/16})c_*NM$. So the flux through the upper face absorbs the integral in \eqref{p6:top}: this is the point of the whole construction. There remains $b^{-1/8}\int_{R^\circ}w\dd\mu\le s\Lambda e^y+4\cN^{1-\varepsilon}$, which is \eqref{p6:goal}, as $s=b^{-1/2}$. On the remaining set of probability $\exp(-e^{b/2})$ the number of points of $X\cap R$ is at most $\cN^2$, so this set does not matter in the means below.

\emph{Points below the level $y-s$.} By Lemma~\ref{lem:uniform}(e) we may replace $\theta$ by $\tau_{\tilde\lambda}$ in \eqref{p6:goal}. Lemma~\ref{lem:uniform}(d) with $R'=R^\circ$ gives, with $\mathcal E=\{x\in X\cap R^\circ:\lambda_x\le W(x)-3\varepsilon'c_*\}$,
\begin{equation}\label{p6:viol}\E_P|\mathcal E|\le\E^*|\mathcal E|\le b^{1/16-3/8}\Lambda e^y .\end{equation}
This contains the points of the proposition with $v_z<y-s$.

\emph{Points above.} The number of points of $X$ over $B(0,\rho)$ between the levels $y-s$ and $y$ is at most $2se^y(2\rho)^d$. Let $x\in T$ be over a cube $q$ that meets $B(0,\frac14\rho)$, with $\lambda_x\le q_0$. All points of $X$ over $q$ between the levels $y-2$ and $y-s$ are below $x$, so their labels are at most $q_0\le\frac13W\leq W-3\varepsilon'c_*$ at these points, because $W\ge3q_0\ge3b^{-4c_0}c_*$. So they are in $\mathcal E$, and their number is at least $ce^yL^d$, outside an event for $X$. Hence the mean number of such cubes is at most $C\,\E|\mathcal E|/(e^yL^d)$. For each cube the labels of $S_q$ under $\cO(P)$ are stochastically larger than under $\cO(S_q)$, for which the number of labels at most $q_0$ is binomial, of mean $q_0|S_q|\le m_0:=\Lambda e^yL^d$, where $m_0\ge e^{b/2}$. So the number $Z_q$ of labels at most $q_0$ in $S_q$ satisfies $\E\,Z_q\one\{Z_q>2m_0\}\le(m_0+m_0^2)^{1/2}e^{-cm_0}\le e^{-e^{b/3}}$; here we use a binomial variable that dominates $Z_q$, because $|S_q|$ itself is not bounded in terms of $b$. The mean number of points of $T$ over $B(0,\frac14\rho)$ with label at most $q_0$ is therefore at most $\Lambda\,\E|\mathcal E|+1$. If $c_0$ is small enough, all bounds are at most $\frac13b^{-1/5}e^y$.

\emph{The exceptional event.} It is the union of the event of Lemma~\ref{lem:uniform} for a box that contains $R$, which does not depend on $M$ or $W$, and of the following counts of points of $X$: over the neighborhoods of the cubes $q$ (at most the mean times $1+e^{-b/20}$), over each $q$ between the levels $y-2$ and $y-s$ (at least half the mean), in $R$, in $T$, and between the levels $y-s$ and $y$ (at most twice the mean). All these means are at least $e^{b/2}$, so each of the counts fails with probability at most $\exp(-e^{b/3})$. There are $e^{Cb}$ of them for each $(M,N)$, and so $\exp(e^{b/10})$ functions $M$ are permitted.\end{proof}

\section{The births fill the barrier, for every density}\label{sec:fill}
\subsection{Births stay below the barrier, and so they fill it}\label{p6:sec:proof}
We prove Proposition~\ref{p6:main}. As there is no horizon, zones, if any, are bounded intervals $[b_k,H_k]$, with $H_k-b_k\ge\frac12\xi b_k$ and $\ell\ge e^{-2\xi v}$ outside (Section~\ref{sec:zones}). We treat the case of infinitely many zones; the other one is contained in it.

We go down through a sequence of sizes that is fixed in advance, and lose a summable proportion of the births on the way. So the comparison at a given size is uniform in the size from which one starts, and this is why a limit exists.

\emph{Sizes.} For each $k$ let $a_k$ be the size at which the descent lands after the zone, $\log a_k=b_k-C_7\log b_k$ if case (A) holds for the zone. Otherwise case (B) holds; then we choose for $y_k$, once and for all, one of the levels as in \eqref{p6:gap}, and $\log a_k=y_k-\omega_k$, where
\begin{equation}\label{eq:omega}\omega_k=\min\Big(\tfrac14c_0\log b_k,\ \big(\sup_{v\ge b_k/2}\ell(v)\big)^{-1/2}\Big)\longrightarrow\infty .\end{equation}
The constants $C_1$, $C_7$ and $\kappa=\xi/2$ are those of Proposition~\ref{p5:cross} for $C_0=1$, and we take $C_1>C_7+4d+1$. There is a deterministic increasing sequence $r_i\to\infty$ that contains all $a_k$ (large $k$) and does not depend on $p$, such that for all large $i$, how large depending on $p$, from $r_i$ to the size $r_{i-1}$ below it there is
\begin{itemize}
\item either an \emph{ordinary step}: $e^{-2}\le r_{i-1}/r_i\le e^{-1}$, and Proposition~\ref{p6:ord} applies at $r_i$;
\item or the \emph{crossing} of a zone: $r_{i-1}=a_k$ and $b_k+\frac25\xi b_k\le\log r_i\le H_k+1$.
\end{itemize}
Indeed, note that $\log a_k+C_p<b_k$ for large $k$. If $\log a_{k+1}\ge H_k+1$ we divide $[H_k,\log a_{k+1}]$ into intervals of lengths between one and two. At sizes above $e^{H_k+1}$ and up to $a_{k+1}$ the levels between $j-15\log j$ and $j+C_p$ are outside zones, or at most $15\log j$ below $H_k$, where $\ell\ge j^{-15}\ell(H_k)$; so Proposition~\ref{p6:ord} applies. If $\log a_{k+1}<H_k+1$, we cross the zone $k$ from $a_{k+1}$ at once; as $b_{k+1}\ge H_k$, $\log a_{k+1}\ge H_k-C\log H_k\ge b_k+\frac25\xi b_k$.

\emph{Losses.} For an ordinary step let $\delta_i=C_{\mathrm{ord}}(\log r_i)^{-2}$, with the constant of Proposition~\ref{p6:ord}. For the crossing of the zone $k$ let
\[\delta_i=Cb_k^{-1/20}+C\int_{b_k-C_5\log b_k}^{b_k}\hk\dd v ,\]
where $C_5>2C_1+C_4+2$, for $C_1$ as in Section~\ref{sec:counting} and $C_4=2d+4$. (The integral bounds $\hk$ at the levels of the window, up to a constant.) As $\int^\infty\hk<\infty$ and the $b_k$ grow geometrically, $\sum\delta_i<\infty$. Put $\vs_i=r_i\prod_{l>i}(1+\delta_l)$, so $\vs_{i-1}=(1+\delta_i)(r_{i-1}/r_i)\vs_i$, and $K_i=K(r_i,\vs_i)$. All these sets are deterministic.

\emph{Claim.} \emph{There are numbers $\epsilon_i$ with $\sum\epsilon_i<\infty$ such that almost surely, for all large $i$ and every down-set $D\subset K_i$ of $X$, with $q_i=r_{i-1}/r_i$, $\E_D\#\{x\in D:\lambda_x\le q_i,\ x\notin K_{i-1}\}\le\epsilon_ir_{i-1}$.}

For ordinary steps this is Proposition~\ref{p6:ord}. Consider the crossing of a zone $[b,H]$, $r=r_i$, $\vs=\vs_i\in[r,2r]$, $r'=r_{i-1}$, $q_0=r'/r$. Let $\rho=\log^2b$ and $b_*=\log r'-(2d+3)\log b$; so $b_*\ge b-C_5\log b$. As $\eta(H_+)\le\eta(b)+C\ell(b)\le Cb$ and $\int_{b_*}^{H_+}\ell\le C\log b$, light moves sideways by at most $Cb$ from the level $v_0$ on, and by at most $C\log b$ from $b_*$ on.

\emph{Far points.} If $S$ is an up-set of $D$, the labels of $S$ are stochastically larger than under $\cO(S)$, so the mean number of points of $S$ with label at most $q_0$ is at most $q_0|S|$. Apply this to the future $S_1$ in $D$ of $\{z\in D:v_z\ge b_*,|x_z|\ge\frac14\rho\}$. It is over $\{|x|\ge\frac15\rho\}$, so $|S_1|\le C\vs\int_{|x|\ge\rho/5}p\le Cr\rho^{-3d}$ outside an event for $X$. This gives at most $Cr'(\log b)^{-6d}$. (Here and below the number of points of $X$ in a deterministic set that contains the set in question is compared with its mean, so the bound holds for all $D$ at once.) There are at most $Ce^{b_*}b^{2d}\le Cb^{-3}r'$ points of $X$ with $v_0\le v\le b_*$ and $|x|\le b^2$. Finally let $S_2$ be the future in $D$ of the points $z\in D$ with $v_0\le v_z\le b_*$ and $|x_z|>b^2$ and of those with $v_z<v_0$ and $|x_z|+\eta_z>r'^{1/(2d)}$. Here $\eta\le Cb$ on $D$, and $|x|+\eta$ increases along causal curves; so $S_2$ is over $\{|x|\ge\frac12b^2\}$, and $|S_2|\le Crb^{-6d}+Cr^{1/2}\log r$, which gives at most $Cr'b^{-3}$. Since $\sum_k(\log b_k)^{-6d}<\infty$, all this can be part of $\epsilon_i$. There remain the points $z\in D$ with $|x_z|\le\frac14\rho$, $v_z\ge b_*$, $\lambda_z\le q_0$ and $V(z)>\vs_{i-1}\Theta(v_z)p(x_z)$.

\emph{Case (A).} Let $N=r$ and $M(x)=(\vs/r)\Theta(b-C_1\log b)p(x)$. Every point $z$ of $K_i$ over $B(0,\rho)$ satisfies $V(z)\le NM(x_z)$: if $v_z\ge b-C_1\log b$ because $\Theta$ decreases, and otherwise because $NM\ge e^b$. We have $\log N\le H+1$, and $q_0N=r'=e^{b-C_7\log b}$. So by Proposition~\ref{p5:cross}, with $\cK=K_i$ and $q=q_0$, all $z\in D$ over $B(0,\frac14\rho)$ with $\lambda_z\le q_0$, except at most $e^{-cb}\,q_0N\int M\dd x\le Ce^{-cb}r'$ in mean, satisfy
\[V(z)\le(1+3b^{-2})q_0\vs\,\Theta(b-C_1\log b)p(x_z)\le e^b.\]
The exceptions are part of $\epsilon_i$. For the others, if $v_z\ge b-C_1\log b$, then $\Theta(b-C_1\log b)\le\Theta(v_z)\exp\int_{b-C_1\log b}^b\hk$, so $V(z)\le\vs_{i-1}\Theta(v_z)p(x_z)$; if $v_z$ is smaller, then $V(z)\le b^{-C_1}e^b$, which is less than $\vs_{i-1}p(x_z)$ as $C_1>C_7$ and $p\ge c(\log b)^{-8d}$ here. So no other point remains.

\emph{Case (B).} We apply Proposition~\ref{p6:drop} with $K=K_i$, $N=\vs$, $M=\Theta(y)p$ and $\rho=\log^2b$, for which $\int_{b_*}^{H_+}\ell\le C\log b\le\rho/8$, and
\[W=\frac{V}{(1+\varepsilon_1)\vs\,\Theta(v)\tilde p(x)},\qquad\tilde p(x)=p(x)+e^{(1+|x|^2)^{1/2}-\rho/2},\]
where $\varepsilon_1=2b^{-1/16}+3\hk(y-s)$.
The logarithmic derivatives of $\tilde p$ are bounded, so Lemma~\ref{p6:barrier} gives (i) and the first part of (ii), because $\hk\ge2b^{-1/8}$ on $[b-C_5\log b,b+1]$; and the flux at level $y-s$ is at least $(1+\varepsilon_1)\vs\Theta(y-s)p/(1+\hk(y-s))\ge(1+b^{-1/16})\vs\Theta(y)p$. On $\R^d$, $\tilde p\ge c(\log b)^{-8d}$, and $\tilde p\ge e^{\rho/2}$ for $|x|\ge\rho$; so (iii) holds with $C_4=2d+4$, for which the level $b_*$ of the proposition is below the present one, and above $b-C_5\log b+1$. Points of $K_i$ at levels at least $y$ satisfy $V\le\vs\Theta(y)p$, and so do the others over $B(0,3\rho)$, since $e^y$ is smaller. Over $B(0,\frac12\rho)$ we have $\tilde p\le\max p+e$, and $q_0=e^{y-\omega}/r$, where $\omega=\omega_k\to\infty$ and $e^\omega\le b^{c_0/4}$. So $q_0\le\frac13W$ at the level $y-2$ for large $b$, and $q_0/c_*=(\vs/r)b^{-2c_0}e^{-\omega}\ge b^{-4c_0}$. The proposition leaves, up to $b^{-1/5}e^y\le b^{-1/5+c_0/4}r'$ points in mean, only points with $v_z<y-s$ and $W(z)\le q_0+3b^{-1/16}c_*\le q_0(1+Cb^{-1/16+3c_0})$. For $|x_z|\le\frac14\rho$ this gives $V(z)\le(1+\varepsilon_1)(1+Cb^{-1/16+3c_0})(1+b^{-1})q_0\vs\Theta(v_z)p\le\vs_{i-1}\Theta(v_z)p$, as $c_0\leq1/400$. This proves the claim, as all exceptional events for $X$ have summable probabilities.

\emph{The births fill the barrier.} Fix $X$ as in the claim. Let $S_i=X\cap K_i$. We first show that
\begin{equation}\label{p6:vols}\mu\big(K_i\triangle\{V\le r_ip\}\big)=o(r_i),\qquad\mu(K_i)=r_i(1+o(1)).\end{equation}
The part of $K_i$ below the level $v_0$ has measure at most $C\int_{v<v_0}(r_i^{1/(2d)}+|\eta|)^d\vr\dd\eta\le Cr_i^{1/2}$, since pasts are finite. By the decay of $p$ the levels below $\frac12\log r_i$ contribute at most $\int\min(r_i^{1/2},Cr_ip)\dd x\le Cr_i^{5/8}$ to $\{V\le r_ip\}$, and those between $v_0$ and $\frac12\log r_i$ contribute at most as much to $K_i$. At higher levels $\vs_i\Theta=r_i(1+o(1))$, and both sets lie in $\{V\le Cr_ip\}$. Finally $\eta(v)\le C+\int_{v_0}^v\ell\le C+C\sqrt v$ by the Cauchy--Schwarz inequality, as $\int^\infty\ell^2\dd v<\infty$. So in $\{V\le Cr_ip\}$, at these levels, the condition $|x|+\eta\le r_i^{1/(2d)}$ removes only points with $|x|\ge\frac12r_i^{1/(2d)}$, of total measure at most $Cr_i\int_{|x|\ge\frac12r_i^{1/(2d)}}p\le Cr_i^{-1/2}$. This proves \eqref{p6:vols}. As the $r_i$ grow geometrically, almost surely $|S_i|=r_i(1+o(1))$, by Chebyshev's inequality. Let $n$ be large, let $\lambda$ be uniform on $\cO(S_n)$, and let $D_i=\{x\in S_n:\lambda_x\le r_i/r_n\}$ for $i\le n$. Given $D_i$ the labels in it, multiplied by $r_n/r_i$, are uniform on $\cO(D_i)$. By~Lemma~\ref{lem:compare}(1) $\{x\in D_i\cap K_i:\lambda_x\le q_i\}$ for the uniform labels of $D_i\cap K_i$ can be coupled so that it is contained in $D_{i-1}$, with a mean difference of $q_i|D_i\setminus K_i|$. So the claim gives $\E|D_{i-1}\setminus K_{i-1}|\le q_i\E|D_i\setminus K_i|+\epsilon_ir_{i-1}$, and as $D_n=S_n\subset K_n$,
\[\E|D_i\setminus K_i|\le r_i\sum_{l>i}\epsilon_l=o(r_i)\quad\text{uniformly in }n\ge i .\]
Since $\E|D_i|=(r_i/r_n)|S_n|=r_i(1+o(1))$,
\[\E|D_i\triangle S_i|=|S_i|-\E|D_i|+2\,\E|D_i\setminus K_i|=o(r_i)\quad\text{uniformly in }n\ge i .\]

\emph{The limit.} Given $D_i$, the first $k$ births are those of a uniform order of $D_i$, if $|D_i|\ge k$. Outside an event of probability at most $2\E|D_i\triangle S_i|/|S_i|$ we have $|D_i|\ge\frac12|S_i|$. By the last display and~Lemma~\ref{lem:compare}(3), applied when this holds, the laws of the first $k$ births for $\cO(S_n)$ and for $\cO(S_i)$ are at a distance that tends to zero as $i\to\infty$, uniformly in $n\ge i$. So they converge in total variation, no mass is lost, and by~\cite[Lemma~2.2(1)]{I} the limit is an order-invariant measure. Now let $n_i=\lfloor r_i\rfloor$, fix $i$, and write $m$ for the index of the terminal set $S_m$ and $D_i^{(m)}$ for $D_i$. As $|D_i^{(m)}|$ is binomial of mean $r_i(1+o(1))$, uniformly in $m\ge i$, and the first $n_i$ births and $D_i^{(m)}$ are nested, for all $m$ that are large enough (depending on $i$)
\[\E_{S_m}|\Xi_{n_i}\triangle S_i|\le\E\big||D_i^{(m)}|-n_i\big|+\E|D_i^{(m)}\triangle S_i|=o(r_i)\quad\text{uniformly in these }m .\]
The left side is the mean of a bounded function of the first $n_i$ births. So we may let $m\to\infty$, by the convergence in total variation, and the bound $o(r_i)$ holds for the limit measure. By \eqref{p6:vols} $K_i$ and $\{V\le n_ip\}$ differ by a set of $\mu$-measure $o(r_i)$, and almost surely it contains $o(r_i)$ points of $X$. So almost surely, for the limit measure $\nu$, \[\E_\nu|\Xi_{n_i}\triangle(X\cap\{V\le n_ip\})|=o(n_i).\]\qed
\subsection{From regular densities to all densities, with uniqueness}\label{sec:shape}
Proposition~\ref{p6:main} concerns the densities of the class $\mathcal P$. We now remove every regularity by a closure argument, which uses that uniform orders on two down-sets that differ by a small fraction can be coupled at each scale. Recall the order of the choices in Theorem~\ref{thm:shape}: the integers $n_i$ depend on the expansion only, the density $p$ is chosen before $X$, and then almost surely~\eqref{eq:shape} holds along the $n_i$, and~\eqref{eq:positions} along all integers.

Recall that $T_n(p)=X\cap\{V\le np\}$; this is a finite set with a Poisson number of elements of mean $n$. When births $x_1,\dots,x_n$ are given and we say that they get \emph{uniform labels in the order of the births}, we mean that $x_i$ gets the $i$-th smallest of $n$ independent uniform variables. As the order of the births is uniform, given the set $\{x_1,\dots,x_n\}$, these are uniform increasing labels. Two facts are used for all $n$, $m$ along the fixed sequences. Since $\dd\mu=\dd V\dd x$,
\begin{equation}\label{eq:Tn}
\mu(\{V\le np\}\triangle\{V\le nh\})=n\norm{p-h}_1 .
\end{equation}
And if the sizes $r_i$ grow geometrically and $\mu(E_i)\le Cr_i$ for deterministic sets $E_i$, then $|X\cap E_i|=\mu(E_i)+o(r_i)$ almost surely, by Chebyshev's inequality.
\begin{proof}[Proof of Theorem~\ref{thm:shape}]
\step{Step 1: one sequence for all $p\in\mathcal P$.} By the choice of sizes in Section~\ref{p6:sec:proof} the sequence $r_i$ is the same for all $p\in\mathcal P$; put $n_i=\lfloor r_i\rfloor$. For $p\in\mathcal P$ write $K_i(p)$ for the set $K_i$ and $S_i(p)=X\cap K_i(p)$. In that section it is shown that, almost surely, the laws $\cO(S_m(p))$, $m\to\infty$, converge on the first $k$ births, for every $k$, in total variation, to an order-invariant measure $\nu_p$ with~\eqref{eq:shape}. By~\eqref{p6:vols} and~\eqref{eq:Tn}, almost surely for all $p,h$ in a given countable part of $\mathcal P$
\begin{equation}\label{eq:SmSm}
|S_m(p)|=r_m(1+o(1)),\qquad |S_m(p)\triangle S_m(h)|=r_m\bigl(\norm{p-h}_1+o(1)\bigr).
\end{equation}

\step{Step 2: a comparison at every scale.} \emph{Let $p,h$ be as in~\eqref{eq:SmSm}, $n\ge1$, and let $f$ be a function on the finite subsets of $X$ with $|f(A)-f(B)|\le|A\triangle B|$. Then}
\begin{equation}\label{eq:lip}
\bigl|\E_{\nu_p}f(\Xi_n)-\E_{\nu_h}f(\Xi_n)\bigr|\le n\norm{p-h}_1+2\sqrt n .
\end{equation}
Let $m$ be large, $s=n/r_m$, $D=S_m(p)$ and $D'=S_m(h)$. Couple $\cO(D)$ and $\cO(D')$ such that $\E|A_s(D)\triangle A_s(D')|\le s|D\triangle D'|$. The set of the first $n$ elements of $D$ and $A_s(D)$ are nested, and $|A_s(D)|$ is binomial, so their symmetric difference has mean at most $\sqrt{s|D|}+\bigl|s|D|-n\bigr|$, and in the same way for $D'$. Hence the means of $f(\Xi_n)$ for $\cO(D)$ and $\cO(D')$ differ by at most $s|D\triangle D'|$ plus these two terms. Now $m\to\infty$. As $|f(\Xi_n)|\le|f(\emptyset)|+n$, the means converge, and~\eqref{eq:SmSm} gives~\eqref{eq:lip}.

\step{Step 3: all densities.} Let $\mathcal P_0\subset\mathcal P$ be countable and dense in the set of probability densities for the norm of $L^1$. For instance, mollify step functions with rational data, add $\epsilon(1+|x|^2)^{-2d}$ with a rational $\epsilon>0$, and normalize. We work on the event on which Step~1 holds for all $p\in\mathcal P_0$. By Lemma~\ref{lem:compare}(3) and~\eqref{eq:SmSm}, the laws of the first $k$ births under $\nu_p$ and $\nu_h$ are at distance at most $k\norm{p-h}_1$ in total variation. So for every density $p$ there are laws $\nu_p$ on the first $k$ births, for each $k$, which are the limits of those of $\nu_{p'}$ as $p'\to p$ in $\mathcal P_0$. They are consistent, and they define an order-invariant measure, since no mass is lost. For fixed $n$ the bound~\eqref{eq:lip} passes to the limit: it holds for this $\nu_p$ and $h\in\mathcal P_0$.

Now fix the density $p$. Almost surely $|T_{n_i}(p)\triangle T_{n_i}(h)|=n_i(\norm{p-h}_1+o(1))$ for all $h\in\mathcal P_0$. Take $f(A)=|A\triangle T_{n_i}(p)|$ in~\eqref{eq:lip}. By the triangle inequality and~\eqref{eq:shape} for $h$,
\begin{align*}
\E_{\nu_p}|\Xi_{n_i}\triangle T_{n_i}(p)|&\le\E_{\nu_h}|\Xi_{n_i}\triangle T_{n_i}(h)|+|T_{n_i}(p)\triangle T_{n_i}(h)|+n_i\norm{p-h}_1+2\sqrt{n_i}\\
&\le2n_i\norm{p-h}_1+o(n_i) .
\end{align*}
As $\norm{p-h}_1$ is arbitrarily small, this is~\eqref{eq:shape} for $p$.

\step{Step 4: uniqueness and extremality.} Let $\nu_1,\nu_2$ be order-invariant measures with~\eqref{eq:shape} for the same $p$. Draw their first $n_i$ births independently, and let $D_1,D_2$ be the two sets. Given these sets, both orders are uniform. By Lemma~\ref{lem:compare}(3) the laws of the first $k<n_i$ births are at distance at most
\[
\frac{k}{n_i-k}\,\E|D_1\triangle D_2|\le\frac k{n_i-k}\sum_{a=1}^2\E_{\nu_a}|\Xi_{n_i}\triangle T_{n_i}(p)|\longrightarrow0 .
\]
So $\nu_1=\nu_2$. If $\nu_p=\alpha\nu_1+(1-\alpha)\nu_2$ with $0<\alpha<1$ and order-invariant $\nu_1,\nu_2$, then both have the property~\eqref{eq:shape}, because the terms are nonnegative; so they are equal, and $\nu_p$ is extremal.

\step{Step 5: faithful, and different.} Let $B$ be a ball with $\alpha=\int_Bp>0$. Let $x\in X$. As there is no horizon, all events over $B$ above some height $\eta_x'$ are in the future of $x$. The number of those in $T_{n_i}(p)$ is almost surely $\alpha n_i+o(n_i)$, for all rational values of $\eta'_x$ at once. If $x$ is never born, none of them is. So the probability of this is zero by~\eqref{eq:shape}. If $\nu_p=\nu_h$, then $|T_{n_i}(p)\triangle T_{n_i}(h)|=o(n_i)$, so $p=h$ almost everywhere by~\eqref{eq:Tn}.

\step{Step 6: the positions.} The sizes $n_{i-1}$ and $n_i$ can be far apart, and we use both to control an integer $n$ between them. A comparison with the first $n_{i-1}$ births bounds the proportion of events at low levels. For the others we look up to $n_i$ and count their successors. This works because light travels a vanishing distance between the relevant levels, even if the ratio of the two sizes is large. Let $p$ be any density, $\nu_p$ the measure of Step~3, and $\mathsf m_n(F)=\frac1n\#\{l\le n:q_l\in F\}$. We show that almost surely, for every closed set $F$ of a given countable family,
\begin{equation}\label{eq:closed}
\limsup_{n\to\infty}\E_{\nu_p}\Bigl(\mathsf m_n(F)-\int_Fp\Bigr)^+=0 .
\end{equation}
This suffices. Use it for the closed cubes $Q$ with rational corners and for the closures $Q^*$ of their complements. As $\mathsf m_n(Q)+\mathsf m_n(Q^*)\ge1=\int_Qp+\int_{Q^*}p$, it gives $\E_{\nu_p}|\mathsf m_n(Q)-\int_Qp|\to0$ for all these $Q$. Since $p$ has mass one, this is~\eqref{eq:positions}.

Let $n_{i-1}\le n\le n_i$, $D=\Xi_{n_i}$, $\sigma=n/n_i$, and let $k\ge1$ be an integer. In the following ``$o(1)$'' refers to $i\to\infty$ for fixed $k$.

\emph{Low events.} Let $\mathsf L=\{v<\log n_{i-1}-k\}$, a past-closed set. Give uniform labels to $\Xi_n$, in the order of the births, and put $s=n_{i-1}/n$. As $\Xi_n\cap\mathsf L$ is a down-set of $\Xi_n$, Lemma~\ref{lem:compare}(1) gives $\E|A_s(\Xi_n)\cap\mathsf L|\ge\E|A_s(\Xi_n\cap\mathsf L)|=s\,\E|\Xi_n\cap\mathsf L|$. The sets $A_s(\Xi_n)$ and $\Xi_{n_{i-1}}$ are nested and differ by at most $\sqrt{n_{i-1}}$ elements in mean. With~\eqref{eq:shape} for $n_{i-1}$ we get
\[
\frac1n\,\E|\Xi_n\cap\mathsf L|\le\frac1{n_{i-1}}\E|\Xi_{n_{i-1}}\cap\mathsf L|+n_{i-1}^{-1/2}\le\int\min(p,e^{-k})\dd x+o(1).
\]

\emph{High events.} Let $U$ be the up-set of $D$ generated by its elements over $F$ of level at least $\log n_{i-1}-k$. Given $D$, give uniform labels to $D$, in the order of the births. Then $\Xi_n$ and $A_\sigma(D)$ are nested and differ by at most $\sqrt n$ elements in mean, and by Lemma~\ref{lem:compare}(4) the number of labels at most $\sigma$ in $U$ is dominated by a binomial variable with parameters $|U|$ and $\sigma$. So
\begin{equation}\label{eq:upset}
\E\bigl(|\Xi_n\cap U|-\sigma|U|\bigr)^+\le2\sqrt n .
\end{equation}
Let $\delta_{i,k}$ be the distance traveled by light between the levels $\log n_{i-1}-k$ and $\log n_i+k$, and $F^{+\delta}$ the closed $\delta$-neighborhood of $F$. An element of $U$ of level at most $\log n_i+k$ is over $F^{+\delta_{i,k}}$. Hence
\[
|U|\le|D\setminus T_{n_i}(p)|+\#\{z\in T_{n_i}(p):x_z\in F^{+\delta_{i,k}}\}+\#\{z\in T_{n_i}(p):v_z>\log n_i+k\}.
\]

\emph{Light does not travel far: $\delta_{i,k}\to0$ as $i\to\infty$, for fixed $k$.} In an ordinary step there are at most $2k+4$ levels, and $\ell\to0$. For the crossing of a zone $[b,H]$ in case~(A) there are at most $2C_1\log b$ levels below $b$, where $\ell\le e^{\kappa b}\ell(b)=e^{-(\xi-\kappa)b}$, and the levels from $b$ to $H_+$ last at most $C\ell(b)$ by~\eqref{p5:tail}. In case~(B) let $y$ be the level in~\eqref{p6:gap}. The levels from $y$ to $H_+$ last at most $e^{-b^{1/3}}$, since $\ell\le1$. Below $y$ there are at most $\omega+k+1$ levels, where $\omega$ is the number~\eqref{eq:omega} of this zone, and $\omega\sup_{v\ge b/2}\ell\to0$ by its choice.

\emph{Conclusion.} The elements of $\Xi_n$ over $F$ are in $\mathsf L$ or in $U$, and $\sigma/n=1/n_i$. By~\eqref{eq:shape} for $n_i$ and the law of large numbers for $T_{n_i}(p)$, for every rational $\delta>0$
\[
\limsup_{n\to\infty}\E_{\nu_p}\Bigl(\mathsf m_n(F)-\int_Fp\Bigr)^+\le\int\min(p,e^{-k})\dd x+\int_{F^{+\delta}\setminus F}p\dd x+\int(p-e^k)^+\dd x .
\]
Let $k\to\infty$ and $\delta\to0$. As $p$ is integrable and $F$ closed, the right side tends to zero.
\end{proof}

\emph{The integers $n_i$ cannot be all integers.} The reason is that births cannot follow $V$ where nearly all events of the current scale are incomparable.
\begin{proposition}[Not along all integers]\label{prop:otherintegers}
There is a staircase universe with finite blur and no horizon for which, $p$ being the uniform density on a unit cube, almost surely no order-invariant measure on $X$ satisfies~\eqref{eq:shape} with all integers in place of the $n_i$.
\end{proposition}
\begin{proof}
Suppose that for some integers $n\to\infty$ the levels between $\log(n/2)$ and $\log(2n)$ last $\tau_n$ with $n\tau_n^d\to0$. This is compatible with finite blur. An example is the staircase of Section~\ref{sec:staircase} with $\varrho_j=\exp(3^j)$, plateaus of durations $\delta_j=1/j$ and rises of durations $\varepsilon_{j-1}=\varrho_j^{-3}$, for $n=\lceil4V(\eta_j)\rceil$: on the $j$-th plateau, which begins at the height $\eta_j$ and has the density $\varrho_j$, $V$ grows from $n/2$ to $2n$ in the time $\tau_n=\frac32n/\varrho_j$, and $n\tau_n^d\to0$, as $n\le C\varrho_{j-1}$ and $\varrho_{j-1}^{d+1}/\varrho_j^d\to0$. Let $p$ be the indicator function of a unit cube $Q$. The mean number of comparable pairs among the points of $X$ over $Q$ with $n/2\le V\le2n$ is at most $Cn\cdot n\tau_n^d=o(n)$, so along a subsequence it is almost surely $o(n)$. Suppose that~\eqref{eq:shape} holds along these $n$ and along the $2n$. Let $D=\Xi_{2n}$, and let $U$ be the set of the points of $D$ above or equal to one of the points of $D$ over $Q$ with $n/2\le V\le n$. Then $|U|\le\frac n2+o(n)$ in mean. The set of the first $n$ births and $A_{1/2}(D)$, for uniform labels of $D$ in the order of the births, are nested and differ by at most $\sqrt n$ elements in mean. As $U$ is an up-set of $D$, Lemma~\ref{lem:compare}(4) shows that at most $\frac n4+o(n)$ of its points are, in mean, among the first $n$ births. But by~\eqref{eq:shape} these should contain $\frac n2+o(n)$ of them, a contradiction.
\end{proof}

\part{Infinite blur: one law of homogeneous births at each rate}
\section{Gibbs births that fill the same region at common times have the same law}\label{sec:overview}
From here to Section~\ref{sec:conclusion} we prove Theorem~\ref{thm:unique}, and with it the negative half of Theorem~\ref{thm:list}. The losses of Part~2, at least of order $\ell^2$ at each level, are no longer summable, and a new argument is needed. We assume that causal pasts have finite volume, that $V\to\infty$, that $\vr=a^{\bar d}$ is locally Lipschitz and nondecreasing at late times, and that $\blur=\infty$. We fix a late level $v_0$ and put $\blur(v)=\int_{v_0}^v\ell^2$, so that $\blur(v)\to\infty$. The inequality~\eqref{eq:mono} is used throughout. No upper bound on $\ell$ is assumed, and $\ell$ may fall as fast as it likes. By Section~\ref{sec:births} it suffices to show that two ergodic births of rate one have the same law. The mechanism of the proof, that a birth which stays behind the elapsed volume at a late time would have too few events at an earlier fixed time, in mean over a large region, can be seen in two pages and without barriers in Section~\ref{sec:slowvol}, which can be read right after this section.

In this part a fraktur $\blur$ always denotes a blur, $\blur(v)$ being the part of it between the levels $v_0$ and $v$, and an italic $b$ always a level, the beginning of a zone. The letter $\lambda$ always denotes a labeling. The symbols are collected in Table~\ref{tab:notation}, at the end of this section, and the terms in the index at the end of the article.

\subsection{Reduction to ergodic births of rate one}\label{sec:births}
Let $\blur=\infty$ or not, $V\to\infty$. By~\cite[Lemmas~10.6 and~10.7, Theorem~11.1]{I} there is a homogeneous Gibbs birth of rate one, the laws of the births of rate one are mixtures of ergodic ones (for the translations of space) of rate one, and rate $c$ is obtained by dividing all times by $c$. For a homogeneous random set of points, its \phantomsection\label{ix:dens}\emph{density} $\dens$ is its mean number per unit volume of space. The density of $A_t=\{x:T_x\le t\}$ is $t$ if $T$ has rate one~\cite[Theorem~10.5]{I}.

\emph{From a birth to a finite set and back.} Let $Y_R=\{\abs x+\eta\le R\}$. It is past-closed, and $D=A_t\cap Y_R$ is finite. By~\cite[Lemma~10.1]{I}, given $X$, $A_t$ and the times later than $t$, the times on $D$ can be coupled with $t\lambda$, $\lambda\sim\cO(D)$, so as to be at most the latter. So
\begin{equation}\label{eq:return}
A_{h/t}(D)\subset A_h\cap Y_R\qquad(h\le t),
\end{equation}
and the mean of the number of points of the difference is $o(R^d)$ as $R\to\infty$~\cite[Section~H.4]{I}. All labels below live on finite sets: densities are obtained by dividing by the volume of the ball $B_R=B(0,R)$ and letting $R\to\infty$ first.
\subsection{A criterion for two births to have the same law}\label{sec:twobirths}\label{sec:criterion}
In this subsection neither monotonicity nor $\blur=\infty$ is assumed: $\varrho>0$ is locally integrable, and pasts are finite.
For random times on $X$, jointly invariant with the sprinkling, let
\[
\delta(t)=t^{-1}\dens(A_t\triangle\{V\le t\})
\]
be their \phantomsection\label{ix:defect}\emph{defect}.
\begin{proposition}[A criterion for equality in law]\label{prop:criterion}
Let $T,T'$ be homogeneous Gibbs births of rate one, with $A_t=\{T\le t\}$ and $A'_t=\{T'\le t\}$. If along one sequence $t_j\to\infty$ the densities of $\{V\le t_j\}\setminus A_{t_j}$ and of $\{V\le t_j\}\setminus A'_{t_j}$ are $o(t_j)$, then $T$ and $T'$ have the same law.
\end{proposition}
The proof is that of~\cite[Proposition~13.3]{I}, along one common sequence of times.

\emph{Idea.} At the time $t_j$ both births fill nearly the same set. On the way down to a fixed time the relative difference does not grow. More precisely, over a large box both births are compared with one uniform labeling of the same finite down-set; the number $\theta$ below bounds the effect of the boundary of the box, and $J_\Lambda$ that of early events outside it.
\begin{proof}
The birth has rate one, so $\dens A_t=t$ for all $t$; as $A_t\subset X$, $V$ is unbounded and $\dens\{V\le t\}=t$. So the defect of $T$ is $2t^{-1}\dens(\{V\le t\}\setminus A_t)$, and the defects $\delta_j,\delta'_j$ of $T,T'$ at the time $t_j$ tend to zero. Fix a box $B$ and $s_1,\dots,s_m>0$, then $j$ with $t_j\ge\max(1,s_1,\dots,s_m)$, and $0<\theta<\frac18$. For $\Lambda\ge1$ at least as large as the sides of $B$ we apply~\cite[Lemma~13.2]{I} with $L=L'=\infty$, $t=t_j$ and the height $h=\eta[t_j]-\theta\Lambda$ in the place of the height $a$ there, where $\eta[t]$ is the height at which $V=t$ (if $h<\eta_-$, take $h=\eta_-$). It gives a coupling in which the sprinklings coincide over $B$ and the sets of births before $s_1,\dots,s_m$ over $B$ differ in mean by at most
\[
C|B|\sum_is_i\,\bigl(\theta+J_\Lambda(h,t_j)+\delta_j+\delta'_j\bigr),\qquad J_\Lambda(h,t)=\int_{\eta<h}\bigl(\Lambda+2(\eta[t]-\eta)\bigr)^d\varrho\dd\eta .
\]
For fixed $j$ and $\theta$ we have $J_\Lambda\to0$ as $\Lambda\to\infty$, since pasts are finite~\cite[(13.4)]{I}. Let first $\Lambda\to\infty$, then $\theta\to0$ and then $j\to\infty$. So the two laws over $B$ are equal.
\end{proof}
\subsection{The proof in four steps}\label{sec:foursteps}
Let $T$ be an ergodic birth of rate one, let $H_t(x)$ be the height below which the past-closed region generated by $A_t=\{T\le t\}$ reaches over $x$ (with $H_t(x)=\eta_-$, so that $V(H_t(x))=0$, if it does not reach over $x$), that is, $H_t(x)=\sup_{z\in A_t}(\eta_z-\abs{x-x_z})$ if this is a height above $\eta_-$, and put
\[
F_t(x)=\frac{V(H_t(x))}t .
\]
If the region that $A_t$ generates is $\{V\le t\}$, then $F_t=1$. The proof has four steps.
\begin{enumerate}
\item \emph{A criterion.} If, along one sequence of times, $A_t$ contains almost all events with $V\le t$, for two births, then these have the same law (Proposition~\ref{prop:criterion}).
\item \emph{Dissipation.} An entropy $I(t)$, the mean of a convex function of $F_t$, is bounded. The front $F_t$ itself is too rough for an estimate of its gradient. But on the windows of levels that end at a good level (Section~\ref{sec:good}) the uniform labels are, with rare exceptions, close to a smooth function, that of their code, whose level sets give a regularized profile. On the way up $I$ increases by at least a multiple of the mean of $\ell^2$ times the squared gradient of this profile, cut off at large and small values, up to an error with a bounded sum. As $\int\ell^2=\infty$, there is a sequence of times along which this gradient is small, and then the differences of $F_t$, cut off in the same way, are small on balls of a radius much larger than $\blur(y)^{1/2}$, where $y$ is a good level a little above $\log t$ (Section~\ref{sec:dissipation}). This is the scale on which a birth can move during the whole history that remains below.
\item \emph{A deficit would persist.} For such a $t$ cut $F_t$ off at large and small values, take a smooth weighted mean of it on a scale much larger than $\blur(y)^{1/2}$, and use this local mean as the profile of a barrier. As the heat equation hardly moves this profile, the births before a much earlier time $h$ stay, in mean, below $h$ times the same local mean. But $h$ events per unit volume are born before $h$. So the local mean cannot be smaller than one on a positive part of space (Section~\ref{sec:conclusion}).
\item \emph{No mass escapes.} In step (3) one has to know that births missing below are not hidden in high and rare peaks, which the bounded entropy does not see. This is Proposition~\ref{prop:mass}.
\end{enumerate}
To use the local mean in step~(3) one first needs step~(4), so the order of the proofs is (1), (2), (4), (3). Both (3) and~(4) use the same descent, Proposition~\ref{prop:down}. In Section~\ref{sec:mass} we start much later than the time of observation, build a profile from the first arrivals, and descend to bound the mass in high peaks at that time. In Section~\ref{sec:conclusion} we start at that time, with the local mean of the truncated front as the profile, and descend again, to see what a deficit would imply for much earlier births.

Steps (3) and (4) use barriers. A barrier is followed from late times to early ones, step by step, with local estimates (Sections~\ref{sec:barriers} to~\ref{sec:down}). Where the expansion does not change too fast, ordinary steps are possible. The levels at which it does are gathered into obstacles, which are few, though a single one may be long; they are listed in Section~\ref{sec:zonesobst}.
What has to be shown is therefore this: for two ergodic births of rate one there is one sequence $t_j\to\infty$ along which $\E(1-F_{t_j}(0))^+\to0$ for both. This is Proposition~\ref{prop:nodeficit}, and Theorem~\ref{thm:unique} follows from it by the criterion.

{\small\renewcommand{\arraystretch}{1.06}\setlength{\LTcapwidth}{\textwidth}
\begin{longtable}{@{}p{0.2\textwidth}p{0.58\textwidth}p{0.14\textwidth}@{}}
\caption{Notation of the proof of Theorem~\ref{thm:unique}.}\label{tab:notation}\\
\toprule
\emph{Symbol} & \emph{Meaning} & \emph{Defined in}\\
\midrule
\endfirsthead
\toprule
\emph{Symbol} & \emph{Meaning} & \emph{Defined in}\\
\midrule
\endhead
\midrule
\endfoot
\bottomrule
\endlastfoot
$v=\log V$; $n$, $m$ & level; other levels, that is, values of $v$ & Section~\ref{sec:intro}\\
$A_t=\{T\le t\}$, $\dens$ & events born by the time $t$; mean number of points per unit volume of space & Section~\ref{sec:births}\\
$Y_R$, $B_R$ & $\{\abs x+\eta\le R\}$; the ball $B(0,R)$ & Section~\ref{sec:births}\\
$H_t(x)$, $F_t(x)$ & height over $x$ of the region generated by $A_t$; $V(H_t(x))/t$, the front & Section~\ref{sec:foursteps}\\
$\varepsilon$, $\xi$ & $1/(1000\bar d^2)$; a small number depending on $d$ and $\varepsilon$ & Section~\ref{sec:dissipation}\\
good level $y$ & $\ell(y)^2\ge\blur(y)/y^2$ & Section~\ref{sec:good}\\
code $(l,s)$, $\theta$, $\tau_\lambda$ & two functions that enclose the labeling $\lambda$; smooth function of the code; largest label in the past of a point & Section~\ref{sec:functional}\\
$\cN$ & size in the volume estimates, chosen anew in each proof & Sections~\ref{sec:cells}, \ref{sec:local}\\
$c_Q$, $B'$ & cut-off function of a cell $Q$; ceiling given by the fixed labels & Section~\ref{sec:cells}\\
$M$, $\varphi_M$, $\bar\Lambda$, $I(t)$ & cut-off; the function that cuts off the front; the convex function in the entropy; the entropy & Sections~\ref{sec:entropyfront}, \ref{sec:thetabirth}\\
$J_c(t)$ & density of the events with $V\le ct$ not born by the time $t$, divided by $t$ & Section~\ref{sec:monotone}\\
zone $[b,H]$; steep level; cluster & where the expansion is too fast & Sections~\ref{sec:zones}, \ref{sec:steep}\\
$v_-<v_+$ & lowest and highest level of a profile & Section~\ref{sec:barriers}\\
$\blur(v)$ & part of the blur between the levels $v_0$ and $v$ & Section~\ref{sec:overview}\\
$y_k$, $f_k<y_k<g_k$ & level, floor and gate of the obstacle $k$ & Section~\ref{sec:obstacles}\\
$\rho_k$ & radius of the boxes at the obstacle $k$ & Section~\ref{sec:obstacles}\\
$J_k$, $\ell_k$, $\hat\ell_k$ & for type F only: window, largest $\ell$ in it, unit of length $\ell_k/c_1$ & Section~\ref{sec:obstacles}\\
$\spr_n$, $\spr_k=\spr_{y_k}$ & spread at the level $n$, and at the obstacle $k$ & Sections~\ref{sec:constants}, \ref{sec:obstacles}\\
$\uh$, $Z$, $\y=\ell^2Z$ & the profile is the pair $(\uh,Z)$; $Z^{-1/2}$ is a length in the bounds for the derivatives of $\uh$ & \eqref{eq:profile}\\
$\hk_1$, $\Theta$, $p=-\Theta_v/\Theta$ & loss near sudden falls, factor that carries the continuous losses and the jumps at the obstacles; the formula for $p$ holds between the jumps of $\Theta$ & Sections~\ref{sec:barriers}, \ref{sec:local}\\
$\Ee=\Yy+\hk_2$ & memory of $\y$, plus loss: the size of $\w$ & before \eqref{eq:clock}\\
$\w$, $P$ & log correction, and $P=\partial_v\log W$ between jumps & \eqref{eq:clock}, Lemma~\ref{lem:clock}\\
$W=Ve^{\w}/(N\Theta\uh)$ & barrier with the number $N$ & \eqref{eq:clock}\\
used obstacle; regular $n$; $I_n$, $\hat\ell_n$, $\rho_n$ & obstacles that the descent may meet; levels of an ordinary step, with their windows and boxes & Section~\ref{sec:adjusted}\\
(S1), (S2), (S3) & standing conditions on the profile & Section~\ref{sec:standing}\\
$n(x)$ & local level: the height of the barrier over $x$, as a level & Section~\ref{sec:local}\\
$N_i$, $W_i$, $n_i(x)$, $\cK_i$; $D_i$, $D_i^\circ$ & the same after $i$ steps down, and the region; the births that remain, and those of them that are retained & Section~\ref{sec:down}\\
$T_w$, $r=\ell^2/T_w$, $K_v$ & $L\ell(w)^2$ plus the running time of the heat equation from the level $w$, ratio, kernel & Section~\ref{sec:kernel}\\
\end{longtable}}

\section{At some late times the front of a birth is nearly flat}\label{sec:dissipation}
We show that along a sequence of times the front of a homogeneous birth, cut off at large and small values, is nearly flat over balls much larger than $\blur(y)^{1/2}$, where $y$ is a level a little above the logarithm of the time. The idea is that of~\cite[Sections~H.8 and~H.9]{I}. With rare exceptions, the smooth function of the code of a uniform labeling maximizes, up to a small error, the volume functional $S$ among suitable functions that are compatible with the later labels. If one perturbs it in the direction of a function of $F=V/(t\theta)$, the first variation is nearly nonpositive, and this inequality says that a bounded entropy grows on the way up by at least a gradient term. The perturbation has to respect the fixed labels above (Section~\ref{sec:cells}). This is easy if it lowers the labels, and we choose it so.
\emph{Constants.} From here to Section~\ref{sec:conclusion} $\varepsilon=1/(1000\bar d^2)$, and $\xi>0$ is a small number that depends on $d$ and on $\varepsilon$. The level $v_0$ and the function $\blur(v)=\int_{v_0}^v\ell^2$ are those of Section~\ref{sec:overview}.

\subsection{Good levels are frequent}\label{sec:good}
A level $y$ is \phantomsection\label{ix:good}\emph{good} if $\ell(y)^2\ge \blur(y)/y^2$. By~\eqref{eq:mono} $\ell(u)^2\le C\blur(u)$ for $u\ge v_0+1$. So if $y$ is good and large,
\begin{equation}\label{eq:good}
\ell(u)\le Cy\,\ell(y)\ \text{ and }\ \ell(u)\ge e^{-(y-u)}\ell(y)\quad(v_0\le u\le y),\qquad\ell(y)\ge c/y .
\end{equation}
\begin{lemma}[Good levels are frequent]\label{lem:goodsum}
The integral of $\ell^2/\blur$ over the good levels is infinite. If finitely many summable sequences $\gamma\ge0$ are given, there are good $y_j\to\infty$, $y_j\in[k_j,k_j+1]$, and $\omega_j\to\infty$ with $\gamma_{k_j}\le\omega_j^{-4}\ell(y_j)^2/\blur(y_j)$ for each of them.
\end{lemma}
\begin{proof}
From a level on where $\blur>0$ we have $\int\ell^2/\blur\dd v=\int\dd\blur/\blur=\infty$, and the levels that are not good contribute at most $\int\dd v/v^2$. Let $a_k$ be the supremum of $\ell^2/\blur$ over the good levels in $[k,k+1]$, zero if there is none. It is bounded for large $k$, since $\ell^2\le C\blur$, and the integral of $\ell^2/\blur$ over the good levels in $[k,k+1]$ is at most $a_k$. So $\sum a_k=\infty$.

Let $\gamma$ be the sum of the given sequences, and let $\epsilon>0$. There are arbitrarily large $k$ with $a_k>0$ and $\gamma_k\le\epsilon a_k$; otherwise $a_k\le\gamma_k/\epsilon$ for all large $k$, and $\sum a_k<\infty$. So there are $\epsilon_j>0$ with $\epsilon_j\to0$ and $k_j\to\infty$ with $a_{k_j}>0$ and $\gamma_{k_j}\le\epsilon_ja_{k_j}$. Choose a good $y_j\in[k_j,k_j+1]$ with $\ell(y_j)^2/\blur(y_j)\ge\frac12a_{k_j}$. The claim holds with $\omega_j=(2\epsilon_j)^{-1/4}$.
\end{proof}

\subsection{Random labels compared with a function inside one cell}\label{sec:cells}
\emph{What is compared.} Cut space into large cells. In one cell fix the labels of all points that are later or outside. They form a ceiling $B'$ for the labels inside, and below this ceiling the labels inside are uniform. The labelings with a given code have a volume of at most about $e^{S[\theta]}$, where $\theta$ is the function of the code. So, up to rare exceptions, the function $\theta$ of the code that occurs nearly maximizes $S$ among suitable competitors that respect the ceiling; this is Lemma~\ref{lem:cell}. In the construction of the labelings that belong to these competitors, the points at low levels, which are few, get tiny labels. The construction is used here with $w_c=y$, and in Section~\ref{sec:onestep} with $w_c=y-3$.

\emph{Parameters.} Let $M\ge2$ and $K\ge0$ be fixed; they are chosen later. Let $y$ be a good level and $w_c\in\{y-3,y\}$, $t=e^{y-K_1}$ with $0\le K_1\le C(M,K)$, $D=A_t\cap Y_R$ and $\lambda\sim\cO(D)$.

\step{Constants and units.} Let $\delta_1=\xi/6$, so that $\xi/8<\delta_1<\xi/5$ and $\delta_1\ll\varepsilon$; $\delta_3=\delta_1/(2(d+2))$; $0<\delta\ll\delta_3$. Let $y_1=(1-\delta_1)y$. The unit of length is $u_0=y^2\ell(y)$, and $\cN=e^yu_0^d$. By~\eqref{eq:good} $e^{(1-\xi)y}\le\cN\le e^{(d+3/2)y}$. Let $\eta_0=\eta(y_1)$, where $\eta(v)$ is the height of the level $v$. A point is \emph{low} if $v<y_1$ and \emph{middle} if $y_1\le v<w_c$. In this unit $\eta(y)-\eta_0\le C$, and $\ell\ge\cN^{-3\delta_1}$ at the middle levels. So Section~\ref{p6:sec:volume} applies, with $N=\cN$ and so $\alpha=\cN^{-10\varepsilon}$, to boxes of diameter $\cN^{C\delta}$ in the middle layer, with a parameter $C\delta_1$; above $w_c$ the density is replaced by its value at $w_c$.

\step{A cell.} Let $Q$ be a cube of side $r=\cN^\delta$ and
\[
c_Q(\eta,x)=\vartheta\Bigl(\frac{\dist(x,\partial Q)-(\eta-\eta_0)}r\Bigr),
\]
where $\dist(x,\partial Q)$ is here the signed distance, negative outside $Q$ and smoothed at the scale $1$ by a convolution, so that its Lipschitz constant remains one, and $\vartheta$ is smooth, nondecreasing, $0$ on $(-\infty,0]$ and $1$ on $[\frac14,\infty)$. The set $\{c_Q>0\}$ is past-closed, $-\nabla c_Q$ is future causal and $\abs{\nabla c_Q}_e\le C/r$, with the Euclidean norm. Fix $X$, $D$ and the labels of the points of $D$ outside
\[
I:=D\cap\{c_Q>0,\ v<w_c\},
\]
a finite down-set of $D$. Then the labels on $I$ are uniform on the nondecreasing maps that are at most $B'$, where $B'(z)=\min\{\lambda_p:p\in D\setminus I,\ p\succeq z\}$, and $B'(z)=1$ if there is no such $p$. This is a nondecreasing function on $\R^{d+1}$. (The couplings are constructed for fixed $X$ as in~\cite[Section~2.3]{I}, the codes are measurable functions of $(X,\lambda)$ by~\cite[Theorem~5.2(2) and Section~B.3]{I}, and the regions below are explicit functions of $(X,D)$; so there is no difficulty with measurability.)

\step{Good cells.} Let $\tau_0=\cN^{-(3d+5)\delta_1}$, $\delta'=\cN^{-(3d+7)\delta_1}$ and $a=\cN^{-\delta_3}$; so $a\tau_0\ge4\delta'$ and $\delta'\ge\alpha^{1/2}$. We call $Q$ \emph{good} if $X$ is outside the exceptional events near $Q$ and $B'\ge\tau_0$ at all middle points of $I$. This depends only on what is fixed. \emph{The probability that $Q$ is not good is at most $\cN^{-\delta_1}$.} If $B'(z)<\tau_0$, some $p\succeq z$ has $\lambda_p<\tau_0$, and so have all points of $X$ in the past of $z$. Let $\mathsf q$ be the cube of side $c\ell(y_1)$ over which $z$ is. The points of $X$ over $\mathsf q$ at the levels $[y_1-6,y_1-5]$ are in $A_{\tau_0}(D)\subset A_{\tau_0t}$, and unless $X$ is exceptional there are at least $ce^{y_1}\abs{\mathsf q}$ of them. As $A_{\tau_0t}$ has density $\tau_0t$, this has probability at most $C\tau_0e^{y-y_1}$ for one $\mathsf q$. There are at most $C(r\cN^{3\delta_1})^d$ cubes over $Q$, and $e^{\delta_1y}\le\cN^{2\delta_1}$.

\step{Low points.} Their number in $I$ is $n_{\mathrm{low}}\le\cN^{1-\delta_3}$, unless $X$ is exceptional. Indeed, it is at most the number of all points of $X$ in the region $\{v<y_1,\ c_Q>0\}$, which does not depend on $X$. This is a Poisson variable, whose mean is at most
\[
C(1+\eta_0+ru_0)^d+\int_{v_0}^{y_1}e^v(ru_0+\eta_0-\eta(v))^d\dd v\le C\cN^{C\delta}e^{y_1}u_0^d,
\]
where the first term counts the levels below $v_0$, with $\int_{v<v_0}\vr(1+\abs\eta)^d<\infty$; and $e^{-\delta_1y}\le\cN^{-\delta_1/(d+3/2)}$. As $\delta_3<\delta_1/(d+\frac32)$ and $\delta$ is small, the mean is at most $\frac12\cN^{1-\delta_3}$, and the variable exceeds $\cN^{1-\delta_3}$ with probability at most $\exp(-c\cN^{1-\delta_3})$. We count this among the exceptional events near $Q$.

\step{The region.} The set $\{z:z\preceq p\text{ for some }p\in D\}$ has an upper face of slope at most one that contains points of $D$. Raise it by the first $\zeta=2^{-j}$, $j\ge0$, for which no other point of $X$ near $Q$ gets below it, and let $\reg$ be the set of the points below this face with $y_1<v<w_c$ and $c_Q>0$. Then $\reg$ is tame, and $X\cap\reg$ is the set of the middle points of $I$. (If $D=\varnothing$, put $\reg=\varnothing$; all statements about $Q$ are then trivial.) Let $l$ and $\theta$ belong to the code of the middle labels. By its term $\alpha U_0$ the function $\theta$ satisfies
\begin{equation}\label{eq:gradtheta}
\cN^{-10\varepsilon-C\delta_1}\le\abs{\nabla\theta},\qquad\abs{\nabla\theta}_e\le C\cN^{10\varepsilon}.
\end{equation}
\begin{lemma}[Likely codes nearly maximize $S$]\label{lem:cell}
Let $Q$ be good. For each code let $\tilde\theta$ be a function on the $10\alpha$-neighborhood of $\reg$, locally Lipschitz with a future timelike gradient, such that $2\cN^{-11\varepsilon}\le\abs{\nabla\tilde\theta}$, $\abs{\nabla\tilde\theta}_e\le\cN^{10.5\varepsilon}$, $0\le\tilde\theta\le1$ and
\begin{equation}\label{eq:below}
\tilde\theta\le\max(\theta,\tfrac12B')\quad\text{on this neighborhood.}
\end{equation}
Then outside a set of conditional probability at most $\exp(-\cN^{1-2\varepsilon})$ the code satisfies $S_{\reg}[\tilde\theta]\le S_{\reg}[\theta]+\cN^{1-\delta_3/2}$.
\end{lemma}
\emph{Idea.} If $\tilde\theta$ had a much larger $S$, the labelings below a smoothed version of $\tilde\theta$ would have a much larger volume than those with the code of $\theta$, and this code would be improbable. The point is that the former labelings respect the fixed upper labels: by~\eqref{eq:below} they stay below the fixed labels after they are multiplied by a number slightly smaller than one, and the low points, which are few, can be given tiny labels.
\begin{proof}
\step{Neighborhoods.} Let $\reg^{(\rho)}$ be the set of the points at Euclidean distance less than $\rho$ from $\reg$. \emph{If $z\preceq z'$ are in $\reg^{(2\alpha)}$, the segment from $z$ to $z'$ is in $\reg^{(5\alpha)}$.} We have $\reg=\{\eta_0<\eta<\gamma(x)\}$ with $\gamma$ of slope at most one. Take $\alpha=1$, $\eta_0=0$, let $p$ be a point of the segment, $h_p$ its height, and $\mathsf a=(h,x_{\mathsf a})\in\reg$ with $\abs{\mathsf a-z'}<2$. If $h_p<0$, the height of $z$ is more than $-2$, so $\abs{p-z}\le2\sqrt2$, and $p$ is at distance less than $2+2\sqrt2<5$ from $\reg$. If $h_p\ge2$, then $p+(\mathsf a-z')$ has a positive height and is in the past of $\mathsf a$, so it is in $\reg$, at distance less than $2$ from $p$. If $0\le h_p<2$, then $\abs{x_p-x_{\mathsf a}}\le h-h_p+2\sqrt2$. For $h\ge h_p$ the past of $\mathsf a$ contains a point of height $h_p$, or of a positive height as small as we like if $h_p=0$, at distance at most $2\sqrt2+o(1)$ from $p$; for $h<h_p$ the point $\mathsf a$ itself is at distance at most $\sqrt{12}<5$ from $p$.

\step{Smoothing from below.} Let $k^-$ be the density used in the proof of Proposition~\ref{p6:drop}, centered at $+4\alpha e$, where $e$ is the unit vector of time, and $\Psi(z)=(1-\cN^{-5\varepsilon})\int k^-(u)\tilde\theta(z-u)\dd u$; only points below $z$ are used. The function $\Psi$ is admissible. It is nondecreasing on $\reg^{(2\alpha)}$, because for $z\preceq z'$ there all translates of the segment from $z$ to $z'$ by vectors of the support of $k^-$, of length at most $5\alpha$, are in $\reg^{(10\alpha)}$, where $\tilde\theta$ increases along them: along almost every translate, because the gradient is future timelike almost everywhere, and then along all, by continuity. We have $\abs{\nabla\Psi}\ge(1-\cN^{-5\varepsilon})2\cN^{-11\varepsilon}$ by the inverse triangle inequality in the future cone. The second derivatives are those of the convolution of a bounded function, at most $C\alpha^{-2}=C\cN^{20\varepsilon}\le\cN^{21\varepsilon}$, as admissibility requires; of $\tilde\theta$ itself only the bounds of first order are used. By the concavity of $\log\abs{\,\cdot\,}$ on the future cone and~\eqref{p6:shift}, $S[\tilde\theta]\le S[\Psi]+\cN^{1-3\varepsilon}$. For $z\in\reg$ we have $\theta(z-u)\le B'(z)+\alpha$, since $l$ at points below $z$ is at most the labels of points above $z$; so $\Psi\le B'+\alpha$.

\step{New labelings.} Give the middle points the labels $\lambda=\delta'+(1-a)\lambda^\circ$ with $\lambda^\circ\le\Psi+3\cN^{-100\varepsilon}$ nondecreasing. As $B'\ge\tau_0$, $\lambda\le\delta'+(1-a)(B'+2\alpha)\le B'-\frac12a\tau_0$. Give the low points $\delta'$ times a nondecreasing map that is at most $B'$. All together the labels are nondecreasing and at most $B'$. By Lemma~\ref{lem:uniform}(b) the volume of these labelings is at least
\[
\delta'^{\,n_{\mathrm{low}}}Z_{\mathrm{low}}(1-a)^{n_{\mathrm{mid}}}\exp\bigl(S[\Psi]-\cN^{1-\varepsilon}\bigr),
\]
where $n_{\mathrm{mid}}$ is the number of the middle points and $Z_{\mathrm{low}}$ the volume of the maps at most $B'$ on the low points. The labelings with the given code have a volume of at most $Z_{\mathrm{low}}\exp(S[\theta]+\cN^{1-\varepsilon})$ by Lemma~\ref{lem:uniform}(a). As $n_{\mathrm{low}}\log(1/\delta')+2an_{\mathrm{mid}}\le\cN^{1-\delta_3+C\delta}\log\cN$, a code with $S[\Psi]>S[\theta]+\frac12\cN^{1-\delta_3/2}$ has conditional probability at most $\exp(-\cN^{1-\delta_3})$, and there are at most $\exp(\cN^{0.15})$ codes.
\end{proof}
\subsection{The entropy of the front}\label{sec:entropyfront}
Let $M\ge2$. As in~\cite[Section~H.8]{I} let $\omega=\omega_M$ be a smooth function with values in $[0,1]$, equal to one on $[1/M,M]$ and to zero outside $[1/(2M),2M]$; let $\varphi=\varphi_M$ with $\varphi'=\omega$ and $\varphi(0)=0$, $\psi'(f)=\omega(f)/f$, and let $\chi\ge0$ be smooth with support in $(e^{-2},e^{-1})$ and $\int\chi=1$. Put $\bar\psi=\psi-\psi(2M)\le0$ and $\bar\Lambda=f\bar\psi-\varphi$. (Without the cut-off $\omega$ this would be $f\log f-f$, up to a multiple of $f$.) Then $\bar\Lambda'=\bar\psi$, $\bar\Lambda$ is convex and bounded, and
\begin{equation}\label{eq:Lambda}
\bar\Lambda(f)=-\varphi(2M)+\int_0^{2M}(c-f)^+\frac{\omega(c)}c\dd c;\qquad\bar\psi=0,\ \bar\Lambda=-\varphi(2M)\ \text{ for }f\ge2M .
\end{equation}
Let $y$ be a good level, $t=e^{y-K-1}$ with $e^K\ge2M$, $D=A_t\cap Y_R$ and $\lambda\sim\cO(D)$. (The function $\omega_M$ is not related to the numbers $\omega_j$ of Lemma~\ref{lem:goodsum}.) We use Section~\ref{sec:cells} with $w_c=y$ and $K_1=K+1$, in its unit of length $u_0$. Let $\tilde t=tu_0^d=e^{-K-1}\cN$. Constants $C_{M,K}$ may depend on $M$ and $K$, and $y$ is large depending on them.

\subsection{The first variation of the volume functional}\label{sec:fiber}
We lower the likely code $\theta$ a little, in the direction given by the entropy, and apply Lemma~\ref{lem:cell}. The outcome is~\eqref{eq:cellbalance}. Its left side is a weighted integral of the squared slope of the level sets of $\theta$, cut off at the faces of the region. Its right side becomes, when we return to births in Section~\ref{sec:thetabirth}, a combination of entropies at nearby times, with weights of mean zero. So a front that is not flat makes the entropy grow, up to small errors.

Let $Q$ be good, $\theta$ the function of a code, $F=V/(t\theta)$, $\bar\zeta=\theta\chi(\theta)\bar\psi(F)\le0$ (zero where $\theta=0$), $\kappa_{\cN}=\cN^{-\delta_3/4}$, and
\[
\tilde\theta=\theta+\kappa_{\cN}c_Q\,\bar\zeta\ \le\theta .
\]
Then
\begin{gather*}
\nabla\tilde\theta=(1+\kappa_{\cN}c_Q\,\mathsf a)\nabla\theta+\kappa_{\cN}c_Q\,\mathsf b\,\frac{\nabla V}t+\kappa_{\cN}\bar\zeta\,\nabla c_Q,\\
\mathsf a=(s\chi)'(\theta)\bar\psi(F)-\chi(\theta)\omega(F),\qquad\mathsf b=\chi(\theta)\frac{\omega(F)}F\ge0,
\end{gather*}
and $\bar\zeta\nabla c_Q=\abs{\bar\zeta}(-\nabla c_Q)$ is future causal or zero.

\step{Lemma~\ref{lem:cell} applies.} Condition~\eqref{eq:below} holds since $\tilde\theta\le\theta$, and $\tilde\theta\ge0$ since $\bar\zeta=0$ for $\theta\le e^{-2}$. We have $\mathsf b\ne0$ only where $V$ is comparable with $t\theta$. There $V\le2Me^{-1}t\le e^{y-2}$, and in the unit $u_0$ $\abs{\nabla V}_e/t=u_0V/(t\ell)\le C_{M,K}y^2$ by~\eqref{eq:good}. At the levels above $y-2$ where $\chi(\theta)\ne0$, $\bar\psi(F)=0$. With the bounds~\eqref{eq:gradtheta}, and as $\kappa_{\cN}C_M\to0$, $\tilde\theta$ satisfies the other hypotheses. Dividing by $\kappa_{\cN}$ we obtain, outside a set of conditional probability at most $\exp(-\cN^{1-2\varepsilon})$,
\[
\int_{\reg}\kappa_{\cN}^{-1}\log\frac{\abs{\nabla\tilde\theta}}{\abs{\nabla\theta}}\dd\mu\le\cN^{1-\delta_3/4} .
\]
Adding a future causal vector to a future timelike one does not decrease $\abs{\,\cdot\,}$. So the term with $\nabla c_Q$ may be dropped in this lower bound. With $\mathsf X=\theta_\eta V_\eta/(t\abs{\nabla\theta}^2)$ as in~\cite[Lemma~H.9]{I} (as $V$ does not depend on $x$, the numerator is the Lorentzian product of $\nabla\theta$ and $\nabla V$),
\begin{equation}\label{eq:variation}
\int_{\reg}c_Q\,(\mathsf a+\mathsf T)\dd\mu\le\cN^{1-\delta_3/4}+C_M\kappa_{\cN}\mu(\reg),\qquad\mathsf T=\frac1{2\kappa_{\cN}c_Q}\log\Bigl(1+\frac{2\kappa_{\cN}c_Q\,\mathsf b\mathsf X}{1+\kappa_{\cN}c_Q\,\mathsf a}\Bigr),
\end{equation}
with $\mathsf T=\mathsf b\mathsf X$ where $c_Q=0$.

\step{Fibers.} We now integrate over the vertical lines, with the value $s$ of $\theta$ as the variable. For $x$ such that $\reg$ is not empty over $x$ let
\[
h_s(x)=\sup\bigl(\{\eta_0\}\cup\{\eta:(\eta,x)\in\reg,\ \theta\le s\}\bigr),\]
\[
f_s=\frac{V(h_s)}{ts},\qquad q=\partial_s(sf_s),\qquad c_{Q,s}=c_Q(h_s(x),x).
\]
Over the other places put $h_s=\eta_0$. To see where the gradient term comes from, first consider the limit case $c_Q=0$, in which $\mathsf T=\mathsf b\mathsf X$; this calculation is given below. To keep the gradient term for the logarithm in~\eqref{eq:variation}, we use the argument for inequality (H.10) in the proof of~\cite[Lemma~H.9]{I}, with $\kappa_{\cN}c_Q$ in place of its $\kappa$. The argument uses the formulas for $\mathsf a,\mathsf b$ above, the inversion of $\theta$ on the fibers, and $\abs{\nabla_xh_s}\le1$. The latter hold because the upper height of $\reg$, cut where $c_Q=0$, is a minimum of functions of slope at most one, $\{\theta\le s\}$ is past-closed in $\reg$, and $\theta_\eta$ is bounded from below on $\reg$, so that $h_s$ is locally Lipschitz in $(s,x)$. The result is
\[
q(\mathsf a+\mathsf T)\ge\mathsf aq+\mathsf b(2f_sq-f_s^2)+\chi\omega f_s\abs{\nabla h_s}^2-C_M\kappa_{\cN}(\chi\omega f_s+q),
\]
where $\chi=\chi(s)$ and $\omega=\omega(f_s)$.
In the limit case $c_Q=0$ this is elementary. For $s$ in the range of $\theta$ on the fiber, $\partial_sh_s=1/\theta_\eta$ and $\nabla_xh_s=-\nabla_x\theta/\theta_\eta$. So $\abs{\nabla h_s}<1$ and $\mathsf X=q/(1-\abs{\nabla h_s}^2)$, and
\[
q\,\mathsf b\mathsf X=\frac{\mathsf bq^2}{1-\abs{\nabla h_s}^2}\ge\mathsf b\bigl(2f_sq-(1-\abs{\nabla h_s}^2)f_s^2\bigr)=\mathsf b(2f_sq-f_s^2)+\chi\omega f_s\abs{\nabla h_s}^2,
\]
since $\mathsf bf_s=\chi\omega$. This is useful also when $\abs{\nabla h_s}$ is close to one. The last term of the inequality accounts for the logarithm in $\mathsf T$.
The first two terms on its right side are total derivatives:
\[
\mathsf aq+\mathsf b(2f_sq-f_s^2)=(s\chi)'\,\partial_s\bigl(s\bar\Lambda(f_s)\bigr)+\partial_s\bigl(s\chi\varphi(f_s)\bigr),
\]
because $\varphi'=\omega=f\bar\psi'$ and $\bar\psi(f_s)q=\partial_s(s\bar\Lambda(f_s))+\varphi(f_s)$. Multiply by $c_{Q,s}$ and integrate over $s\in(0,1)$. The function $c_{Q,s}$ is monotone in $s$ and varies in total by at most $C(\eta(y)-\eta_0)/r\le C\cN^{-\delta}$, and $s\chi$ and $(s\chi)'$ vanish at the ends. As $\dd\mu=\tilde tq\dd s\dd x$ in the unit $u_0$, integration by parts gives
\begin{equation}\label{eq:cellbalance}
\int_Q\!\int c_{Q,s}\,\chi\,\omega(f_s)f_s\abs{\nabla h_s}^2\dd s\dd x\le\int_Q\!\int c_{Q,s}\,s(s\chi)''\,\bar\Lambda(f_s)\dd s\dd x+C_{M,K}\cN^{-c\delta}\abs Q,
\end{equation}
outside a set of conditional probability at most $\exp(-\cN^{1-2\varepsilon})$. Here $sf_s$ is absolutely continuous in $s$ for almost every $x$, and where $q=0$ we put $q\mathsf T=0$; in particular for $s$ outside the range of $\theta$ on the fiber the right side of the inequality for the fibers is at most zero. In the first term on the right of~\eqref{eq:cellbalance} we may replace $c_{Q,s}$ by $c_Q(\eta_0,x)$.

\subsection{A front that is not flat produces entropy}\label{sec:thetabirth}
Let $H^D_s(x)$ be the height over $x$ of the region generated by $A_s(D)$, and $F^D_s=V(H^D_s)/(ts)$.
\begin{lemma}[From the code to the births]\label{lem:thetabirth}
Let $Q$ be good. For all $s\in(e^{-2},e^{-1})$ outside a set of measure $\cN^{-\varepsilon/3}$
\begin{equation}\label{eq:thetabirth}
\int_Qc_Q(\eta_0,x)\bigl(\abs{\varphi(f_s)-\varphi(F^D_s)}+\abs{\bar\Lambda(f_s)-\bar\Lambda(F^D_s)}\bigr)\dd x\le C_{M,K}(\cN^{-c\delta_1}+\cN^{-\delta})\abs Q .
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:uniform}(e) $\int\mu(\{\theta\le s\}\triangle\{\tau_\lambda\le s\})\dd s\le\cN^{1-\varepsilon}$ on $\reg$, so for $s$ outside the exceptional set the difference has measure at most $\cN^{1-2\varepsilon/3}$. The sets $\{\tau_\lambda\le s\}\cap\reg$ and $\reg\cap\{z\preceq p\text{ for some }p\in A_s(D)\}$ are past-closed in $\reg$ and contain the same points of $X$, so they differ by at most $4\cN^{1-\varepsilon/4}$ by Lemma~\ref{lem:uniform}(c). The second set is, over $x$, the part of $\reg$ below $H^D_s(x)$, and $\reg$ is cut at the height $a_Q(x)$ at which $c_Q(\cdot,x)$ becomes zero.

If $a_Q(x)<\eta(y)$, then $c_Q(\eta_0,x)\le C(\eta(y)-\eta_0)/r\le C\cN^{-\delta}$, and as $\varphi$ and $\bar\Lambda$ are bounded this gives the second term. Over the set $Q'$ of the other places
\[
\int_{Q'}\abs{V(h_s)-V(H^D_s\wedge\eta(y))}\dd x\le C(\cN^{-\varepsilon/4}+e^{y_1-y})e^y\abs Q .
\]
The functions $\varphi$ and $\bar\Lambda$ have Lipschitz constants $C_M$ and are constant for $f\ge2M$, and $V(\eta(y))/(ts)\ge2M$.
\end{proof}
\begin{lemma}[Dissipation]\label{lem:dissipation}
For a homogeneous birth $T$ of rate one let $I(t)=\E\bar\Lambda(F_t(0))$. For $y$ good and large, $t=e^{y-K-1}$, put
\[
\bar\gamma(y)=C\int_0^1s(s\chi)''I(st)\dd s+C_{M,K}e^{-cy}.
\]
If $C$ and $C_{M,K}$ are large, then $\bar\gamma(y)\ge0$, and for $z\in\R^d$
\begin{equation}\label{eq:dissipation}
\int\chi(s)\,\E\abs{\varphi(F_{st}(z))-\varphi(F_{st}(0))}\dd s\le C_{M,K}\frac{\abs z}{\ell(y)}\bar\gamma(y)^{1/2}+C_{M,K}\Bigl(1+\frac{\abs z}{\ell(y)}\Bigr)e^{-cy}.
\end{equation}
\end{lemma}
Since $\int_0^1s(s\chi)''\dd s=0$, the number $\bar\gamma(y)$ is an increment of the entropy between nearby times, up to a small error.
\begin{proof}
We take the mean of~\eqref{eq:cellbalance} over all cubes of a grid that meet $B_R$, where the grid has a random shift that is independent of the rest. On cubes that are not good, and on exceptional sets of labels, all bounded quantities contribute at most $C_M\cN^{-\delta_1/2}$.

\step{From $A_s(D)$ to $A_{st}$.} Let $F^D_s$, $F^R_s$ and $F_{st}$ be the values $V(\text{height})/(ts)$ for the regions generated by
\[
A_s(D)\subset A_{st}\cap Y_R\subset A_{st},
\]
in the coupling of~\eqref{eq:return}. Let $\tilde\varphi$ be a function with Lipschitz constant $C_M$ that is constant for $f\ge2M$, as $\varphi$ and $\bar\Lambda$ are. We show that
\begin{equation}\label{eq:return2}
\int_{B_R}\E\abs{\tilde\varphi(F^D_s(x))-\tilde\varphi(F_{st}(x))}\dd x\le C_{M,K}e^{-cy}\abs{B_R}+o(R^d).
\end{equation}
So we pass from $f_s$, which comes from the code, to $F^D_s$ by Lemma~\ref{lem:thetabirth}, and from there to $F^R_s$ and to $F_{st}$ by~\eqref{eq:return2}.
Only the volumes of the regions below $\eta(y)$ matter, as $e^y/(st)\ge2M$, and below $\eta_0$ they contribute at most $C_{M,K}e^{y_1-y}$.

\emph{First pair.} In a cube $Q$ the two regions, cut to $y_1<v<y$, are past-closed and nested. By Lemma~\ref{lem:uniform}(c) the measure of their difference is at most the number of the points of $X$ in it, plus $2\cN^{1-\varepsilon/4}$. These points belong to $(A_{st}\cap Y_R)\setminus A_s(D)$, and their mean number over $B_R$ is $o(R^d)$. (For the lateral faces replace $Q$ by fixed cubes of side one in the unit $u_0$, where the points near the faces are counted by the cubes in the proof of Lemma~\ref{lem:uniform}(c); on the exceptional event use that $\tilde\varphi$ is bounded.)

\emph{Second pair.} If $x\in B_{R-l}$, then $x+Y_l\subset Y_R$. So the region generated by $A_{st}\cap Y_R$ is over $x$ at least as high as that generated by $A_{st}\cap(x+Y_l)$. By stationarity $\E\abs{\tilde\varphi(F^R_s(x))-\tilde\varphi(F_{st}(x))}$ is at most $C_M$ times the mean, over the place $0$, of the difference of $V(\text{height}\wedge\eta(y))/(ts)$ for $A_{st}$ and for $A_{st}\cap Y_l$. It tends to zero as $l\to\infty$ by dominated convergence. Let first $R\to\infty$, and then $l\to\infty$.

\step{The right side of~\eqref{eq:cellbalance}.} By Lemma~\ref{lem:thetabirth} and~\eqref{eq:return2} it becomes in mean
\[
\abs Q\,\beta_Q\Bigl(\int s(s\chi)''I(st)\dd s+O(C_{M,K}\cN^{-c\delta})\Bigr),\qquad\beta_Q=\frac1{\abs Q}\int_Qc_Q(\eta_0,x)\dd x\ge c_d,
\]
and it is at least $-C_{M,K}\cN^{-c\delta}\abs Q$ because the left side is nonnegative. This gives $\bar\gamma(y)\ge0$, and a bound for the mean of the left side.

\step{The left side.} We return to the original unit of length, in which $Q$ has the side $ru_0$. We have $\nabla_x\varphi(f_s)=\omega(f_s)f_s\nabla h_s/\ell(\log V(h_s))$. Where $\omega(f_s)\ne0$, $V(h_s)\ge ts/(2M)$, so $\ell\ge e^{-C_{M,K}}\ell(y)$ there by~\eqref{eq:good}. Let $Q^\circ$ be the concentric cube of $Q$ of side $ru_0/4$; over it $c_{Q,s}\ge\frac12$. By the Cauchy--Schwarz inequality the mean of $\sum_Q\int_{Q^\circ}\int\chi\abs{\nabla\varphi(f_s)}\dd s\dd x$, summed over the good cubes that meet $B_R$, is at most $C_{M,K}\ell(y)^{-1}\bar\gamma^{1/2}\abs{B_R}$.

Let $\abs z\le\cN^{\delta/2}u_0$, and let $\mathsf E_x$ be the event that $x$ and $x+z$ are in the same $Q^\circ$. It depends on the shift only. As $Q^\circ$ is convex and $\varphi(f_s)$ locally Lipschitz in $x$, for almost every $x$ with $\mathsf E_x$
\[
\abs{\varphi(f_s(x+z))-\varphi(f_s(x))}\le\abs z\int_0^1\abs{\nabla\varphi(f_s(x+\mathsf uz))}\dd\mathsf u .
\]
By Fubini's theorem the integral of the left side with respect to $\chi\dd s$ and over the $x$ with $\mathsf E_x$ that lie in good cubes, on the labelings that are not exceptional, is at most $\abs z\sum_Q\int_{Q^\circ}\int\chi\abs{\nabla\varphi(f_s)}\dd s\dd x$. The other $x$ are added at the cost of an error of at most $C_Me^{-cy}\abs{B_R}$, as $\varphi$ is bounded. Still under the integral over $x\in B_R$, replace $f_s$ by $F^D_s$ at both ends, by Lemma~\ref{lem:thetabirth} and $c_Q(\eta_0,x)\ge\frac12$ on $Q^\circ$, and then $F^D_s$ by $F_{st}$, by~\eqref{eq:return2}. Divide by $\abs{B_R}$ and let $R\to\infty$. As $F_{st}$ is stationary and the shift is independent of $T$, we obtain
\[
\Pb(\mathsf E_0)\int\chi\,\E\abs{\varphi(F_{st}(z))-\varphi(F_{st}(0))}\dd s\le C_{M,K}\frac{\abs z}{\ell(y)}\bar\gamma^{1/2}+C_{M,K}e^{-cy},
\]
and $\Pb(\mathsf E_0)\ge c_d$. If $\abs z$ is larger, then $\abs ze^{-cy}/\ell(y)\ge1$ for small $c$, and~\eqref{eq:dissipation} is trivial.
\end{proof}

\subsection{The entropy is almost monotone, so its production is summable}\label{sec:monotone}
The integral of $\bar\gamma$ should telescope, since $\int s(s\chi)''\dd s=0$. In~\cite[Section~H.10]{I} this follows from estimates at all sufficiently large levels. Here we have estimates only at good levels, and use instead that the entropy itself is almost monotone. For $c\in[1/(2M),2M]$ consider the events with $V\le ct$ that are not yet born at the time $t$. As $\dens\{V\le ct\}=ct$, their density divided by $t$ is
\[
J_c(t)=c-\frac1t\dens(A_t\cap\{V\le ct\}) .
\]
At times that are close to a good level as in part~(1) of the next lemma, the entropy is, up to a constant and a small error, an integral of the $J_c$ with nonnegative weights (proof of Lemma~\ref{lem:summation}). And $J_c$ is almost nondecreasing in $t$, by part~(2). This is a count, in one step from $t$ down to $t'<t$: by comparison with a layer of a torus and Lemma~\ref{lem:layer}, in a uniform labeling of the finite set $A_t\cap\{V\le ct\}\cap Y_R$, few of the points with labels at most $t'/t$ lie much higher than $\{V\le ct'\}$.
\begin{lemma}[Events that are not yet born]\label{lem:entropy}
\leavevmode
\begin{enumerate}
\item If $y$ is good and large, $\log(2Mt)\le y-C$ and $\log(t/2M)\ge(1-\xi/8)y$, then $\E(c-F_t(0))^+=J_c(t)+O_M(e^{-c'y})$.
\item Let $t'<t$, and let $y'$ be a good level, large depending on $M$, with $\log(2Mt')\le y'-C$ and $\log(t'/2M)\ge(1-\xi/8)y'$. Then $J_c(t')\le J_c(t)+C_Me^{-c'y'}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The number $(ct-V(H_t))^+$ is the volume over the place $0$ of the part of $\{V\le ct\}$ that is not in the region generated by $A_t$, and $\dens\{V\le ct\}=ct$. We compare measure and number by Lemma~\ref{lem:uniform}(c), in the boxes $R'$ that are described in Section~\ref{sec:frontmean}, with $y$ in place of $y_j$; they are fixed before $X$, and their description does not use this lemma. Let $Q$, $\mathsf u=y^2\ell(y)$ and $\cN=e^y\mathsf u^d$ be as there. At the levels of $R'$ the set $\{V\le ct\}$, which lies below the level $y$, and the region generated by $A_t$ are past-closed, and so is their intersection; its points in $X$ are those of $A_t\cap\{V\le ct\}$. Divide by $t\mathsf u^d\abs Q$. In mean, the part of $R'$ that is not over $Q$ contributes at most $C_M\cN^{-\delta}$, the comparison at most $C(e^y/t)\cN^{-\varepsilon/4}$, and the exceptional event, by the Cauchy--Schwarz inequality, at most $C(e^y/t)\exp(-\frac12\cN^{1/5})$. As $e^y/t\le C_Me^{\xi y/8}$, $\cN\ge e^{(1-\xi)y}$ and $\xi$ is small compared with $\varepsilon$, all this is $O_M(e^{-c'y})$. The levels below $(1-\xi/6)y$ contribute at most $Ce^{(1-\xi/6)y}/t\le C_Me^{-(\xi/6-\xi/8)y}$.

(2) Let $s_0=t'/t$ and $D_0=A_t\cap\{V\le ct\}\cap Y_R$, a finite down-set of $X$. By~\eqref{eq:return} and Lemma~\ref{lem:compare}(1) $A_{s_0}(D_0)\subset A_{t'}$ in a coupling. Let $\mathsf N$ be the number of the $z\in A_{s_0}(D_0)$ with $V(z)>ct'$. Then
\[
\dens(A_{t'}\cap\{V\le ct'\})\ge\frac{t'}t\dens(A_t\cap\{V\le ct\})-\limsup_{R\to\infty}\frac{\E\mathsf N}{\abs{B_R}},
\]
that is, $J_c(t')\le J_c(t)+\frac1{t'}\limsup_R\E\mathsf N/\abs{B_R}$.

\emph{Comparison with a layer of a torus.} Fix a height $\eta_*$ with $V_0:=V(\eta_*)\le1$. We have $ct'>1$. Let $P=X\cap\{V\le ct\}\cap Y_R$, $P^-=P\cap\{\eta>\eta_*\}$ and $\Sigma=\{V_0<V\le ct\}$. For large $R$ the points of $P^-$ are over $B(0,2R)$. The layer $\Sigma$ has a duration that does not depend on $R$, so the torus of side $8R$, with the points of $X$ over a cube of this side, adds no relation between points of $P^-$, and $P^-$ is a down-set of the sprinkling $X_{8R}\cap\Sigma$ in the layer of the torus. Moreover $D_0$ is a down-set and $P^-$ an up-set of $P$. By parts (1), (4) and~(1) of Lemma~\ref{lem:compare}, for $z\in D_0\cap P^-$
\[
\Pb_{D_0}(\lambda_z\le s_0)\le\Pb_P(\lambda_z\le s_0)\le\Pb_{P^-}(\lambda_z\le s_0)\le\Pb_{X_{8R}\cap\Sigma}(\lambda_z\le s_0).
\]
The last term does not depend on the birth. All points counted by $\mathsf N$ are in $P^-$, as $V(z)>ct'>V_0$.

\emph{Counting.} Apply Lemma~\ref{lem:layer} with $q=s_0$, $V_1=ct$ and $\alpha=e^{-y'/(8d)}$. Here $s_+=V_0+s_0(ct-V_0)\in[ct',ct'+1]$. The levels between $\log s_+$ and $\log((1+\alpha)s_+)$ are in $[(1-\xi/8)y',y']$, where $\ell\ge c''e^{-\xi y'/8}/y'$ by~\eqref{eq:good}, with a constant $c''>0$. So $\Delta\ge c''\alpha e^{-\xi y'/8}/y'$ for a smaller $c''$. As $s\ge\frac12ct'\ge e^{(1-\xi/8)y'-C}$ and $\frac\xi8+\frac18+\frac{d\xi}8<\frac12$, the parameter $K$ of that lemma is at least $e^{y'/2}$ for large $y'$. Hence the points with labels at most $s_0$ and $V>(1+\alpha)s_+$ have a density of at most $Cg(e^{y'/2})ct'$, and all points with $ct'<V\le(1+\alpha)s_+$ one of at most $C(\alpha ct'+1)$. Divide by $t'$.
\end{proof}
\begin{lemma}[The dissipation is summable]\label{lem:summation}
For every $M$ and $K\ge K(M)$, an empty supremum being zero,
\begin{equation}\label{eq:summation}
\sum_k\sup\{\bar\gamma(y):y\in[k,k+1]\text{ good}\}<\infty .
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathsf m_y=y-K-1$ and $\mathsf k(\sigma)=e^{2\sigma}(s\chi)''(e^\sigma)$. Then $\int s(s\chi)''I(e^{\mathsf m_y}s)\dd s=\int\mathsf k(\sigma)I(e^{\mathsf m_y+\sigma})\dd\sigma$, $\supp\mathsf k\subset[-2,-1]$ and $\int\mathsf k=0$~\cite[(H.16)]{I}. For $\log t=\mathsf m_y+\sigma$ we have $y-1-\log t=K-\sigma$. Let $\hat J=\int J_c\,\omega(c)c^{-1}\dd c$. By~\eqref{eq:Lambda} and Lemma~\ref{lem:entropy}(1), $I=-\varphi(2M)+\hat J+O(e^{-c'y})$ at the times with $\log t$ in the window $[\mathsf m_y-2,\mathsf m_y-1]$. By Lemma~\ref{lem:entropy}(2), used with $y'=y$, for all points of the window,
\[
\abs{\hat J(e^{\mathsf m_y+\sigma})-\hat J(e^{\mathsf m_y+\sigma'})}\le\hat J(e^{\mathsf m_y-1})-\hat J(e^{\mathsf m_y-2})+C_{M,K}e^{-cy}.
\]
So
\[
\bar\gamma(y)\le C\bigl[\hat J(e^{\mathsf m_y-1})-\hat J(e^{\mathsf m_y-2})\bigr]+C_{M,K}e^{-cy}.
\]
For each $k$ choose a good $y_k^*\in[k,k+1]$, if there is one, with $\bar\gamma(y_k^*)$ at least half of the supremum. For $k$ in a fixed class modulo $4$ the windows are disjoint and ordered. For two consecutive ones, with $\tau$ the top of the lower and $\tau'$ the bottom of the upper one, the same lemma for the good level $y_k^*$ of the lower window gives $\hat J(\tau)\le\hat J(\tau')+C_Me^{-cy_k^*}$. So the sum of the increments over the windows is at most the oscillation of $\hat J$, which is bounded by a constant $C_M$, plus the sum of these errors, which is finite.
\end{proof}

\needspace{12\baselineskip}
\subsection{Flat fronts over balls much larger than the spread of the births}
\begin{proposition}[Flat fronts at some times]\label{prop:flat}
Let $T,T'$ be homogeneous births of rate one. There are good levels $y_j\to\infty$, that is, levels with $\ell(y_j)^2\ge \blur(y_j)/y_j^2$, numbers $\omega_j\to\infty$ with $\omega_j\le y_j$, $K_j\to\infty$ with $K_j\le\log\omega_j$, and $s^{(j)}\in\supp\chi$, such that for $t_j=s^{(j)}e^{y_j-K_j-1}$ and $\blur_j=\blur(y_j)$, for both births and every fixed $M$,
\begin{equation}\label{eq:flat}
\frac1{\abs{\mathsf B_j}}\int_{\mathsf B_j}\E\abs{\varphi_M(F_{t_j}(z))-\varphi_M(F_{t_j}(0))}\dd z\longrightarrow0,\qquad\mathsf B_j=B(0,\omega_j\blur_j^{1/2}).
\end{equation}
\end{proposition}
\begin{proof}
For fixed $(M,K)$ apply Lemma~\ref{lem:goodsum} to the sequences of~\eqref{eq:summation} for $T$ and $T'$. It gives $\bar\gamma(y_j)\le\omega_j^{-4}\ell(y_j)^2/\blur(y_j)$, and by decreasing $\omega_j$ we may suppose that $\omega_j\le y_j$. For $\abs z\le\omega_j\blur_j^{1/2}$ the right side of~\eqref{eq:dissipation} is at most $C_{M,K}(\omega_j^{-1}+y_j^2e^{-cy_j})$, as $\blur_j^{1/2}\le y_j\ell(y_j)$. Choose $s^{(j)}$ by averaging the sum of the two expected differences, for $T$ and for $T'$, over $z$ and over $s$ with density $\chi$. Let $(M,K)=(M_j,K_j)\to\infty$ along a diagonal, with $K_j$ large enough for $M_j$, and so slowly that $K_j\le\log\omega_j$ and that the bounds still tend to zero. If~\eqref{eq:flat} holds with $M_j$, it holds for every fixed $M\le M_j/2$, because $\varphi_M$ is a Lipschitz function of $\varphi_{M_j}$.
\end{proof}
The divergence of the blur is decisive here: by Lemma~\ref{lem:goodsum} a summable sequence cannot stay above $\ell^2/\blur$.

\section{Obstacles: where the expansion changes too fast for an ordinary step}\label{sec:zonesobst}
We return to the hypotheses of Theorem~\ref{thm:unique}, with $\blur=\infty$. An ordinary step of the descent divides the number of births by $e$ in mean, and it uses the volume estimates of Section~\ref{p6:sec:volume}. To apply them in boxes of the size used here we ask $\ell$ to be at least a small negative power of $V$, and to vary by at most a small power of $V$ over about $\log v$ levels. This can fail in two ways: $\ell$ may be very small over a long interval of levels, a \emph{zone} (Section~\ref{sec:zones}); or it may fall suddenly outside the zones, at a \emph{steep level}. Steep levels close to each other form a \emph{cluster}. A zone, a cluster, or a zone at whose beginning $\ell$ falls suddenly, with the clusters just below it, is an \emph{obstacle}. The descent crosses an obstacle in one step, from its \emph{gate} above to its \phantomsection\label{ix:floor}\emph{floor} below. We show that obstacles are few and far apart (Lemma~\ref{lem:separation}), that between them $\ell$ varies little enough for ordinary steps (Lemma~\ref{lem:windows}), and that a good level has no obstacle close below it (Lemma~\ref{lem:goodobst}).

\subsection{Steep levels are few}\label{sec:steep}
The number $\xi$ is that of Section~\ref{sec:dissipation}. The \emph{zones} $[b,H]$ are those of Section~\ref{sec:zones}: $\ell=e^{-\xi v}$ at the two ends, $H-b\ge\frac12\xi b$, $\ell\le e^{-\xi v}$ inside, and $\ell\ge e^{-2\xi v}$ at late levels outside. They are bounded intervals, since $\blur=\infty$; their definition uses no upper bound on $\ell$. By~\eqref{eq:mono} and $\ell\le e^{-\xi v}$, $\int_b^{H+C\log H}\ell\le Ce^{-\xi b}$.

Let $C_2$ be the constant fixed in Section~\ref{sec:constants}. A level $n$ outside the zones is \phantomsection\label{ix:steep}\emph{steep} if
\[
\sup_{[n-C_2\log n,\,n]}\ell\ \ge\ e^{\xi n}\ell(n) .
\]
By continuity a limit of steep levels satisfies the same inequality, also if it is an end of a zone.
\begin{lemma}[Steep levels are few]\label{lem:steep}
The steep levels in $[B,2B]$ are covered by $C(\xi)$ intervals of length $2C_2\log B$.
\end{lemma}
\begin{proof}
Take disjoint windows $[n_j-C_2\log n_j,n_j]\subset[B,2B]$ that end at steep levels, in increasing order. Over each of them $\log\ell$ falls by at least $\xi B$ between two of its levels. By~\eqref{eq:mono} the total rise of $\log\ell$ over $[B,2B]$ is at most $B$. At the beginning $\log\ell\le CB$, and at the last steep level, which is outside the zones, $\log\ell\ge-4\xi B$. So there are at most $C(\xi)$ windows. Take now a maximal family of disjoint windows. Every other window meets one of them. So the steep levels are in the union of $[B,B+C_2\log 2B]$ and of the intervals of length at most $2C_2\log2B$ that follow the beginnings of the windows of the family. Cut these into pieces.
\end{proof}
\phantomsection\label{ix:cluster}\emph{Clusters} are the classes of the equivalence relation on the set of steep levels that is generated by the pairs $u<v$ with $v-u\le5C_2\log u$ and no zone between them. The first and the last level of a cluster are its infimum and supremum; they satisfy the inequality of steepness. An interval of the covering in Lemma~\ref{lem:steep} meets at most one class on each side of a zone, a chain jumps over at most $5C_2\log2B$, and there are at most $C(\xi)$ zones that meet $[B,2B]$. So a cluster has length at most $C$ times the logarithm of its first level, and $[B,2B]$ meets at most $C(\xi)$ clusters.

\subsection{The order in which the constants are chosen}\label{sec:constants}
The constant $c_0\in(0,\frac1{400}]$ depends on $d$; it is that of Proposition~\ref{p6:drop}, which holds for every smaller $c_0$ as well. The number $\xi$ is small, depending on $d$ and on $\varepsilon=1/(1000\bar d^2)$. The other constants are chosen in the following order:
\begin{gather*}
C_{\mathrm{low}}=2d+5;\quad C_*;\quad A_0,\ C_\Theta;\quad\KK;\quad c_1;\quad z_0\le c_1^4;\\
C_{\mathrm{win}}=C_{\mathrm{low}}+3;\quad C_8=8;\quad C_2\ge100+2C_{\mathrm{win}};\quad C_1\ge10C_2;
\end{gather*}
then $C_9=3C_1+100$, and $C_6$ large. Here $C_*$ is the constant in~\eqref{eq:profile}, $A_0$ and $C_\Theta$ occur in Section~\ref{sec:barriers}, where $A_0$ is chosen first, $\KK$ fixes the width of the boxes in Section~\ref{sec:local}, and $c_1$ is small depending on all the preceding ones. The constant $C_1$ is that of Lemma~\ref{p5:arrive} and Proposition~\ref{p5:cross}, the latter used with $C_0=7$, $C_7=10$ and $H_+=H+9\log H$. For the kernel of Section~\ref{sec:kernel} we choose a small number $\delta_*$, and then a large one, $L$. The constants $C_{\mathrm{jump}}$ and $C_{\mathrm{step}}$ are at least one and depend on all the constants before. The level $v_-$, from which on everything happens, is chosen last, and late. For $n>1$ we call
\[
\spr_n=\tfrac1{10}c_0\log n
\]
the \phantomsection\label{ix:spr}\emph{spread} at the level $n$: it is the variation of the logarithm of a profile that a local estimate tolerates.

\subsection{Obstacles are few and far apart}\label{sec:obstacles}
An \phantomsection\label{ix:obs}\emph{obstacle} $k$ has a type, \textup{Z} or \textup{F}, a level $y_k$, a \emph{floor} $f_k<y_k$, a \emph{gate} $g_k>y_k$ and a length $\rho_k$. We put $\spr_k=\spr_{y_k}$. The descent will reach an obstacle at its gate and leave it below its floor, in one step (Figure~\ref{fig:descent}). Only obstacles above $v_0$ are considered.

\leavevmode\phantomsection\label{ix:typeZ}\emph{Type \textup{Z}: a zone that is entered slowly.} This is a zone $[b,H]$ in case (A) of Lemma~\ref{p5:arrive}, with $\kappa=\xi/2$. By~\eqref{eq:mono} then $\ell(b)b^{-C}\le\ell\le e^{\kappa b}\ell(b)$ on $[b-C_1\log b,b]$, so this interval contains no steep level. Put
\[
y_k=b,\qquad f_k=b-9\log b,\qquad g_k=H-C_9\log H,\qquad\rho_k=3e^{-\xi b/4} .
\]
As $H-b\ge\frac12\xi b$, we have $g_k\ge b+\frac25\xi b$.

\leavevmode\phantomsection\label{ix:typeF}\emph{Type \textup{F}: a sudden fall.} This is either a cluster, or a zone for which (A) fails, so that case (B) of Lemma~\ref{p5:arrive} holds, together with all clusters at distance at most $(2C_1+3C_2)\log b$ below $b$. For a cluster with last level $\bar n$ let $y^+=\bar n+40\log\bar n$, and for a zone let $y^+=H+40\log H$.
\begin{lemma}[The gap at a sudden fall]\label{lem:gap}
Let $n$ be the first steep level of the obstacle, if it is a cluster or has a steep level below $b$. There is $y\in[n-C_2\log n,n]$ with
\begin{equation}\label{eq:gap}
\int_{y-s}^y\ell\ \ge\ e^{C_6y^{1/3}}\int_y^{y^+}\ell,\qquad s=n^{-1/2} .
\end{equation}
If the obstacle is a zone without steep levels in $[b-(2C_1+3C_2)\log b,b]$, this holds with $n=b$ for some $y\in[b-2C_1\log b,b]$.
\end{lemma}
\begin{proof}
By~\eqref{eq:mono} $\int_n^{y^+}\ell\le n^C\ell(n)$; for a zone we use here also $\int_b^{y^+}\ell\le Cb^C\ell(b)$. As $n$ is steep, there is $u\in[n-C_2\log n,n]$ with $\ell(u)\ge e^{\xi n}\ell(n)$, and Lemma~\ref{lem:twoscales} applies with $\kappa_1=\xi$ and with a sufficiently large constant in the place of $C_2$; it gives $y\in[u,n]$. In the second case (A) fails, so there is $u\in[b-2C_1\log b,b]$ with $\ell(u)>e^{\kappa b}\ell(b)$, and the lemma applies in the same way with $n=b$ and $\kappa_1=\kappa$.
\end{proof}
For type F put $y_k=y$ and $f_k=y-C_8$; let $g_k=\bar n+33\log\bar n$ for a cluster and $g_k=H-C_9\log H$ for a zone; and
\[
J_k=[y-C_{\mathrm{win}}\log y,\,y+1],\qquad\ell_k=\sup_{J_k}\ell,\qquad\hat\ell_k=\ell_k/c_1,\qquad\rho_k=\KK\hat\ell_k\log y .
\]
By~\eqref{eq:mono} $\ell(u)\le e\int_{u-1}^u\ell$. So~\eqref{eq:gap} gives, for $y+1\le u\le y^+$,
\begin{equation}\label{eq:gap2}
\ell(u)\le e^{-\frac12C_6y^{1/3}}\ell_k,\qquad\int_y^{y^+}\ell\le e^{-\frac12C_6y^{1/3}}\ell_k,\qquad\int_y^{y^+}\ell^2\le e^{-\frac14C_6y^{1/3}}\ell_k^2 ;
\end{equation}
for the last inequality note that $\ell\le e\ell_k$ on $[y,y^+]$. Above the level $y$, seen from the scale $\ell_k$, almost no conformal time passes up to the level $y^+$.

A zone and a cluster above it, even very near, are different obstacles, and so are two zones.
\begin{lemma}[Separation]\label{lem:separation}
Let $k<k'$ be consecutive obstacles. Then $g_k+2C_2\log g_k\le f_{k'}$. If $k'$ is of type \textup{F}, then $J_{k'}$ is above $g_k$. The number of obstacles with $y_k\in[B,2B]$ is at most $C(\xi)$; so $\sum_ky_k^{-a}\log y_k<\infty$ for $a>0$.
\end{lemma}
\begin{proof}
Let $k$ be a cluster. Two clusters are at distance more than $5C_2$ times the logarithm of the level, and $y_{k'}\ge n_{k'}-C_2\log n_{k'}-1$, where $n_{k'}$ is the first steep level of $k'$. A cluster that is not united with a zone of type F is at least $(2C_1+3C_2)\log b$ below its beginning $b$, and one below a zone of type Z is at least $C_1\log b$ below it. Let $k$ be, or contain, a zone $[b,H]$. Then $f_{k'}\ge H-(2C_1+5C_2)\log H$, while $g_k=H-C_9\log H$. As $C_9=3C_1+100$, the first two claims hold for zones since $C_1+100\ge7C_2$ and $C_1+100\ge5C_2+C_{\mathrm{win}}$, and for clusters since $C_2\ge100+2C_{\mathrm{win}}$ and $C_1\ge10C_2$. The last statement follows from Section~\ref{sec:steep}.
\end{proof}
\begin{lemma}[Regular windows]\label{lem:windows}
Let $n$ be a level with $g_k-4\le n\le f_{k'}$ for consecutive obstacles $k,k'$, and let $I\subset[n-30\log n,n+\log n]$ be an interval of levels below $y_{k'}$; if there is no obstacle before $n$, or none after $n$, the conditions on it are omitted. Then $\ell(u)\ge n^{-C}e^{-2\xi n}\sup_I\ell$ for $u\in I$. For $k$ of type \textup{F} the same holds on $J_k\cap\{v\le y_k\}$, with $y_k$ in place of $n$.
\end{lemma}
\begin{proof}
A level $u\in I$ outside the zones is not steep, which compares $\ell(u)$ with the lower levels of $I$; the higher ones are compared by~\eqref{eq:mono}. The levels of $I$ inside a zone are at most $C\log H$ below its top, where $\ell$ equals $e^{-\xi H}$ up to powers of $H$. For $J_k$ the same argument applies to $v<y_k$, and for $v=y_k$ the claim follows by continuity.
\end{proof}
\begin{lemma}[Good levels are far from obstacles]\label{lem:goodobst}
Let $y$ be good and large. Then $[(1-\xi/4)y,y]$ contains no steep level and meets no zone. Every obstacle satisfies either $g_k\le(1-\xi/5)y$, or $y_k\ge y-1$ and $f_k\ge y-C_8-1$.
\end{lemma}
\begin{proof}
By~\eqref{eq:good} $\ell(u)\ge e^{-\xi y/4}c/y>e^{-\xi u}$ on this interval, and $\sup_{v_0\le u'\le u}\ell(u')\le Cye^{\xi y/4}\ell(u)<e^{\xi u}\ell(u)$. This is the first claim. A zone that begins below $(1-\xi/4)y$ also ends below this level. Clusters have length $O(\log y)$ and do not meet the interval, and $y^+$ exceeds $\bar n$ or $H$ by $O(\log y)$ only. So if the first steep level or the zone of an obstacle is below $(1-\xi/4)y$, then $g_k\le(1-\xi/5)y$. Otherwise its steep levels and its zone are above $y$. For type Z, $\ell\le e^{-(\xi-\kappa)b}$ on $[b-C_1\log b,b]$, so $y<b-C_1\log b$ by~\eqref{eq:good}, and both claims hold. For type F suppose that $y_k<y-1$. Then $y_k\ge y-C\log y$ and $y^+\ge y$, so $\int_{y_k}^{y^+}\ell\ge\int_{y-1}^y\ell\ge e^{-1}\ell(y)$, while $\int_{y_k-s}^{y_k}\ell\le Cy\ell(y)$. This contradicts~\eqref{eq:gap}.
\end{proof}

\section{Barriers whose profile solves the heat equation}\label{sec:barriers}
A barrier is a function $W$ on spacetime, increasing along causal curves, such that $\dv(\vr Y_W)$ is negative. In Section~\ref{p6:sec:barrier} we took $W=V/(\Theta q)$ with a fixed profile $q$, and lost in $\Theta$ at least a multiple of $\ell^2$ at each level. This is affordable only if the blur is finite. Now the loss must be of second order, and the term of first order has to cancel. For $W=V/(Nm)$ the leading part of the flux through a horizontal face, divided by $N$, is $\mathsf g=m+m_v$, and that of the divergence, multiplied by $\ell/N$, is $\mathsf g_v+\ell^2\Delta m$ (Lemma~\ref{lem:flux}). If $m$ and $\mathsf g$ are replaced by the profile, the latter vanishes exactly when the profile solves the heat equation, read downwards. In~\cite[Lemma~H.15]{I} there is a barrier of this kind, $V/(Nm)$, where $m(v)$ is an exponentially weighted mean, over the levels below $v$, of $u-\ell^2\abs{\nabla u}^2/u$, and $u$ is a solution of the heat equation times a function of $v$. There a two-sided bound on the variation of $\ell$ is assumed. Here $\ell$ may fall as fast as it likes. We add to the mean one term of second order, which makes the flux of $\vr Y_W$ an increasing function of $\ell$. Then a fall of $\ell$ lowers the flux, which is the right direction, and a rise of $\ell$ is slow.

\subsection{Profiles that diffuse on the way down}\label{sec:profiles}
Let $v_-<v_+$ be late levels. A \phantomsection\label{ix:prof}\emph{profile} on $[v_-,v_+]$ is a function $\uh(v,x)>0$ that solves $\uh_v=-\ell^2\Delta\uh$, together with a function $Z(v)>0$, such that $\nabla^i\uh$, $i\le4$, are continuous in $(v,x)$ and
\begin{equation}\label{eq:profile}
\begin{gathered}
\abs{\nabla^i\uh}\le C_*Z^{i/2}\uh\ (i\le4),\qquad Z(v')\le e^{\abs{v-v'}/8}Z(v)\ \text{ for all }v,v',\\
\y:=\ell^2Z\le z_0,\qquad\int\y^2\dd v\le C_y .
\end{gathered}
\end{equation}
Two profiles are all that we need. In Section~\ref{sec:conclusion} $\uh(v,\cdot)=G_{\blur(v_+)-\blur(v)}*u^0$, where $G_\tau$ is the heat kernel, $\partial_\tau G=\Delta G$, and $u^0$ varies slowly, on a length $\Lambda$; then $Z=C\Lambda^{-2}$ is constant. In Section~\ref{sec:mass} $\uh(v,\cdot)=4+K_v*\nu$, with kernels $K_v$ and a measure $\nu$.

Here $\nabla$ and $\Delta$ act on $x$; only for $W$, whose gradient and $\abs{\nabla W}$ are those of Section~\ref{sec:existence}, does $\nabla$ include the conformal time. The equation for $\uh$ is meant in its integrated form, $\uh(v')-\uh(v)=-\int_v^{v'}\ell^2\Delta\uh$, and so are all equations with a $v$-derivative below; inequalities for derivatives of Lipschitz functions, and for divergences, are meant almost everywhere, and values at the ends of an interval are limits from inside. So $Z^{-1/2}$ is a length on which the profile varies, and $\y^{1/2}$ compares the reach of light with it. The constant $C_*$ depends on $d$ only, $z_0$ is small, and $C_y$ may depend on the constant $L$ of Section~\ref{sec:kernel}.

\subsection{A logarithmic correction makes the loss second-order}\label{sec:logcorr}
Let
\[
\hk_1(v)=3\sum_ky_k^{-1/8}e^{-\dist(v,J_k)/4},\qquad\hk_2(v)=C_\Theta v^{-2}+\hk_1(v),
\]
the sum being over the obstacles of type F. Then $\int\hk_1\le C\sum_ky_k^{-1/8}\log y_k<\infty$ by Lemma~\ref{lem:separation}, $\hk_1\to0$, and $\abs{\hk_i'}\le\frac14\hk_i$ for $i=1,2$ at late levels. Let $\Yy(v)=\int_{v_-}^ve^{-(v-u)/2}\y(u)\dd u$, and let $\Theta$ be decreasing in $v$ with
\begin{equation}\label{eq:Theta}
-\frac{\Theta_v}\Theta=p:=C_\Theta(\y^2+\y\Yy)+\hk_2 .
\end{equation}
As $\int\y\Yy\le2\int\y^2$, $\Theta$ varies by a bounded factor. (Small jumps of $\Theta$ will be added in Section~\ref{sec:local}.) Put $\Ee=\Yy+\hk_2$. With a constant $A_0$ let
\begin{equation}\label{eq:clock}
\mathsf g=\Theta\Bigl(\uh+A_0\y(\y+\Ee)\uh-\frac{\ell^2\abs{\nabla\uh}^2}{\uh}\Bigr),\qquad m_v+m=\mathsf g,\quad m(v_-)=\Theta(v_-)\uh(v_-,\cdot),
\end{equation}
so that $m(v)=e^{-(v-v_-)}m(v_-)+\int_{v_-}^ve^{-(v-v')}\mathsf g(v')\dd v'$, and for $N>0$ put
\[
W=\frac V{Nm}=\frac{Ve^{\w}}{N\Theta\uh},\qquad\w=-\log\frac m{\Theta\uh}.
\]
We call $\w$ the \phantomsection\label{ix:logc}\emph{log correction}. It will be small, so that $W$ is close to $V/(N\Theta\uh)$.
\begin{lemma}[Flux and divergence of $V/(Nm)$]\label{lem:flux}
Let $m(v,x)>0$ be such that $m_v$ and $\nabla m$ are locally Lipschitz, and let $W=V/(Nm)$, $\mathsf g_-=m-m_v$ and $\mathsf s=\ell^2\abs{\nabla m}^2$. Where $\mathsf g_->0$ and $\mathsf g_-^2>\mathsf s$, $W$ has a timelike future-directed gradient, $(\log W)_v=\mathsf g_-/m$, $\nabla_x\log W=-\nabla m/m$, and almost everywhere
\begin{equation}\label{eq:flux}
\vr(Y_W)_\eta=N\mathsf F,\qquad\dv(\vr Y_W)=\frac N\ell\,G,\qquad G=\mathsf F_v+\ell^2\nabla\cdot\Bigl(\frac{m^2\nabla m}{\mathsf g_-^2-\mathsf s}\Bigr),
\end{equation}
where, with $\mathsf g=m+m_v$,
\begin{equation}\label{eq:F}
\mathsf F=\frac{m^2\mathsf g_-}{\mathsf g_-^2-\mathsf s}=\mathsf g+\frac{m_v^2}{\mathsf g_-}+\frac{\mathsf s\,m^2}{\mathsf g_-(\mathsf g_-^2-\mathsf s)} .
\end{equation}
\end{lemma}
\begin{proof}
As $\log W=v-\log N-\log m$, the gradient of $W$ is $\frac Wm(\mathsf g_-/\ell,-\nabla m)$, and $\abs{\nabla W}^2=W^2\ell^{-2}(\mathsf g_-^2-\mathsf s)/m^2$. With $V=\vr\ell=WNm$,
\[
\vr(Y_W)_\eta=\frac{\vr\ell\,m\mathsf g_-}{W(\mathsf g_-^2-\mathsf s)}=\frac{Nm^2\mathsf g_-}{\mathsf g_-^2-\mathsf s},\qquad\vr(Y_W)_x=\frac{\vr\ell^2m\nabla m}{W(\mathsf g_-^2-\mathsf s)}=\frac{N\ell m^2\nabla m}{\mathsf g_-^2-\mathsf s} .
\]
Take the divergence, with $\partial_\eta=\ell^{-1}\partial_v$. For~\eqref{eq:F} insert $m=\mathsf g_-+m_v$ in $m^2/\mathsf g_-=\mathsf g_-+2m_v+m_v^2/\mathsf g_-$.
\end{proof}
This shows where the heat equation comes from. To first order in the derivatives of $m$ we have $\mathsf F=\mathsf g$ and $G=\mathsf g_v+\ell^2\Delta m$. Formally, with $m$ and $\mathsf g$ replaced by $\uh$, the last expression vanishes exactly when $\uh_v=-\ell^2\Delta\uh$, and the running time of this equation is the blur. It is also why $m$ is defined in~\eqref{eq:clock} by $m_v+m=\mathsf g$: the flux is then the given function $\mathsf g$, to first order.
\begin{lemma}[The barrier with a diffusing profile]\label{lem:clock}
If $A_0$ and then $C_\Theta$ are large, then $z_0$ small and then $v_-$ large, we have on $[v_-,v_+]$, for $\w$ and $W$ as in and after~\eqref{eq:clock} and with $P=(\log W)_v$,
\begin{gather*}
\abs{\nabla^i\w}\le CZ^{i/2}\Ee\ (i\le2),\qquad\abs\w\le\tfrac1{50},\qquad\tfrac12\le P\le2,\\
\ell\abs{\nabla_x\log W}\le C\y^{1/2}\le\tfrac1{10},\qquad N\Theta\uh\le\vr(Y_W)_\eta\le2N\Theta\uh,\\
\dv(\vr Y_W)\le-\tfrac12p\,\vr/W .
\end{gather*}
The gradient of $W$ is locally Lipschitz, timelike and future-directed, and $\Ee\le\frac1{200}$.
\end{lemma}
In words: $W$ is a barrier; its flux is $N\Theta\uh$ up to a factor two; and its loss, the integral of $p$, is at most a multiple of $\int\y^2\dd v$, up to the integrable term $\hk_2$. The lemma is proved together with the next one, in Appendix~\ref{sec:clockproof}.

\subsection{An auxiliary term isolates a box}
Local estimates take place in boxes. To forget what happens outside a box we add to $\uh$ a function that is large at its sides. (This correction acts in space. The jumps of $\Theta$ in Section~\ref{sec:adjusted} are another one: they pay for the crossing of an obstacle and leave the profile as it is.) Let $\mathfrak h(x)=\int_{S^{d-1}}e^{x\cdot\sigma}\dd\sigma$ (a sum over two points if $d=1$), so that $\Delta\mathfrak h=\mathfrak h$, $\abs{\nabla^i\mathfrak h}\le C\mathfrak h$ and $\log\mathfrak h(x)\sim\abs x$. Let $I=[n_1,n_2]\subset[v_-,v_+]$ with $n_1<n_2$, let $\hat\ell$ be a length with $\ell\le c_1\hat\ell$ on $I$, let $A_f>0$, and put
\[
f(v,x)=A_f\,\mathfrak h\Bigl(\frac{x-x_0}{\hat\ell}\Bigr)\exp\int_v^{n_2}\bigl(\ell^2\hat\ell^{-2}+c_1^2\bigr)\dd v',\qquad\text{so that }f_v=-\ell^2\Delta f-c_1^2f .
\]
Put $\pi=f/(\uh+f)$, $Z_*=Z+\hat\ell^{-2}$ and $\y_*=\ell^2Z_*\le z_0+c_1^2$.
For $v\in I$ let
\begin{equation}\label{eq:clockf}
\begin{gathered}
\mathsf g_f=\Theta\Bigl(u+A_0\y(\y+\Ee)\uh+A_0c_1^2\y_*f-\frac{\ell^2\abs{\nabla u}^2}u\Bigr),\qquad u=\uh+f,\\
(m_f)_v+m_f=\mathsf g_f,\qquad m_f(n_1)=m(n_1)+\Theta(n_1)f(n_1),
\end{gathered}
\end{equation}
and $W_f=V/(Nm_f)$. Let $P_f=(\log W_f)_v$ and $\w_f=-\log(m_f/(\Theta u))$.
\begin{lemma}[The same barrier in a box]\label{lem:clock2}
Let $A_0$ and $C_\Theta$ be as in Lemma~\ref{lem:clock}. There is $\bar c>0$, depending on them, on $d$ and on $C_*$, such that for $c_1\le\bar c$, $z_0\le c_1^4$ and $\sup_{v\ge v_-}\hk_2\le c_1^4$ we have on $I$:
\begin{enumerate}
\item[(a)] $\abs{\w_f}\le C(\Ee+c_1^2\pi)$; $\frac12\le P_f\le2$; $\abs{\nabla_x\log W_f}\le C(Z^{1/2}+Z_*^{1/2}\pi)$ and $\ell\abs{\nabla_x\log W_f}\le C\y_*^{1/2}\le\frac1{10}$; the gradient of $W_f$ is locally Lipschitz, timelike and future-directed;
\item[(b)] $\dv(\vr Y_{W_f})\le-\frac12(p+c_1^2\pi)\,\vr/W_f$, and $N\Theta(\uh+f)\le\vr(Y_{W_f})_\eta\le2N\Theta(\uh+f)$;
\item[(c)] $(1-2\pi)W\le W_f\le W$.
\end{enumerate}
\end{lemma}

\section{One step over a small ball: few births end above the barrier}\label{sec:local}
This section contains three estimates for one step of the descent, over a small ball: at an ordinary level (Lemma~\ref{lem:ordinary}), below a sudden fall of $\ell$ (Lemma~\ref{lem:fall}), and through a zone that is entered slowly (Lemma~\ref{lem:slowzone}). Each says that few births lie above the barrier after the step.

\subsection{The barrier is adjusted at each used obstacle}\label{sec:adjusted}
From now on $v_+$ is a good level and $\uh$ a profile on $[v_-,v_+]$. By Lemma~\ref{lem:goodobst} an obstacle has either $g_k\le(1-\xi/5)v_+$ or $y_k\ge v_+-1$. The \phantomsection\label{ix:used}\emph{used} obstacles are those of the first kind with $y_k\ge2v_-$. The function $\Theta$ decreases as in~\eqref{eq:Theta}, and in addition it is multiplied by $1+C_{\mathrm{jump}}y_k^{-1/20}$ when $v$ descends through $y_k+1$, for every used obstacle $k$. At the level $y_k+1$ itself it has its larger value. Let $\Theta(v_+)=1$; then $1\le\Theta\le C$, where $C$ depends also on $C_y$. In~\eqref{eq:clock} and~\eqref{eq:clockf} $\Theta$ stands for its continuous part, and a jump multiplies $N$ below it; so the log correction $\w$ is not changed. Between jumps $\log W$ increases with $v$ at a rate $P\in[\frac12,2]$, and along a causal curve, on which $\abs{\dd x/\dd v}\le\ell$, at a rate at least $\frac12-\frac1{10}$, by Lemma~\ref{lem:clock}. At a jump $\Theta$ falls as $v$ increases, so $W$ rises. Hence the function
\[
W=\frac{Ve^{\w}}{N\Theta\uh}
\]
\emph{increases along causal curves through all levels}.

The sets of births and the regions $\cK$ considered below are contained in $\{v<v_+-3\}$; the windows and the auxiliary boxes may reach up to $v_+-1$. Let $L_*$ be a level that is large compared with $v_-$, with the numbers $g_k+3\spr_k+20$ of the finitely many obstacles with $y_k<2v_-$, and with all constants; everything happens above $L_*-5$. For levels $n\ge(1-\xi/5)v_+$ the windows $I\subset[n-30\log n,v_+-1]$ are regular, in the sense of Lemma~\ref{lem:windows}, by~\eqref{eq:good}.

An integer $n\ge L_*-5$ is \phantomsection\label{ix:reg}\emph{regular} if $g_k-4\le n\le f_{k'}-2\spr_n-3$ for consecutive used obstacles $k,k'$. For the last used $k$ the condition is $g_k-4\le n\le v_+-3$, and below the first one the lower condition is absent. If no obstacle is used, the condition is $n\le v_+-3$. For regular $n$ let
\[
I_n=[n-30\log n,\ \min(n+\spr_n+3,v_+-1)],\qquad\hat\ell_n=\frac1{c_1}\sup_{I_n}\ell,\qquad\rho_n=\KK\hat\ell_n\log n .
\]
The window $I_n$ contains no jump of $\Theta$, by Lemma~\ref{lem:separation}.

\subsection{Standing conditions on the profile}\label{sec:standing}
These will be checked in each application. The number $c_\sharp$ is small, depending on $\KK,c_1,c_0,C_*$; $C_\sharp$ is a constant, on which the constants $C,c$ of this section and the next one may depend.
\begin{enumerate}
\item[(S1)] If $n$ is regular, $v\in I_n$ and $\abs{x-x'}\le10\rho_n$, then $\abs{\log\uh(v,x)-\log\uh(v,x')}\le\frac18\spr_n$.
\item[(S2)] If $k$ is used and of type F, $\ell_k^2Z(v)\le c_\sharp$ for $v\in[y_k-C_{\mathrm{win}}\log y_k,g_k+2\spr_k+6]$.
\item[(S3)] If $k$ is used and of type Z, $b=y_k$, then $Z(v)\le C_\sharp b^5$ for $v\in[b-2C_1\log b,g_k+2\spr_k+6]$.
\end{enumerate}
By~\eqref{eq:profile} $\abs{\nabla\log\uh}\le C_*Z^{1/2}$. So for small $c_\sharp$ the last two conditions imply, for used $k$, $v\in[f_k-2\spr_k-C_{\mathrm{low}}\log y_k,g_k+2\spr_k+6]$,
\begin{equation}\label{eq:S1k}
\abs{\log\uh(v,x)-\log\uh(v,x')}\le\begin{cases}\frac18\spr_k&\text{if }\abs{x-x'}\le10\rho_k,\\\frac1{20}&\text{if $k$ is of type \textup{F} and }\abs{x-x'}\le3\hat\ell_k.\end{cases}
\end{equation}
Indeed $\rho_k=\KK\hat\ell_k\log y_k$ and $\hat\ell_k=\ell_k/c_1$ for type F, and $\rho_k=3e^{-\xi b/4}$ for type Z; and $C_{\mathrm{win}}=C_{\mathrm{low}}+3$.

In words: over a ball the profile varies by less than the spread, and near an obstacle it varies slowly on the scale that $\ell$ had \emph{before} the obstacle. Note that~\eqref{eq:profile} bounds $\ell(v)^2Z(v)$ only at the same level. By (S2) $\abs{\nabla\log\uh}\le\hat\ell_k^{-1}$ near an obstacle of type F. With~\eqref{eq:gap} and~\eqref{eq:gap2} it gives, for $y=y_k$ and $s$ as in~\eqref{eq:gap},
\begin{equation}\label{eq:yfall}
\int_{y-s}^{g_k+2\spr_k+6}\y\dd v\le Cy^{-1/2},\qquad\ell^2Z\le e^{-y^{1/4}}\ \text{ on }[y+1,g_k+2\spr_k+6],
\end{equation}
since $\y\le z_0$ on $[y-s,y]$ and $\int\ell^2Z\le c_\sharp\ell_k^{-2}\int_y^{y^+}\ell^2$ above $y$. For type Z, as $\ell\le e^{-(\xi-\kappa)b}$ on $[b-2C_1\log b,b]$ and $\ell\le e^{-\xi v}$ above $b$, (S3) gives $\int\y\le e^{-\xi b/2}$ over $[b-2C_1\log b,g_k+2\spr_k+6]$, and $\rho_k\abs{\nabla\log\uh}\le Cb^{5/2}e^{-\xi b/4}$ there.
\begin{lemma}[Small boxes just above an obstacle]\label{lem:radii}
If $n$ is regular and $g_k-4\le n\le g_k+3\spr_n+20$, then $\rho_n\le\rho_k/20$.
\end{lemma}
\begin{proof}
If $k$ is a cluster, $I_n\subset[y_k+1,y^+]$, where $\ell\le e^{-\frac12C_6y_k^{1/3}}\ell_k$ by~\eqref{eq:gap2}, and $\log n\le2\log y_k$. If $k$ contains a zone $[b,H]$, then $\ell\le H^Ce^{-\xi H}$ on $I_n$, so $\rho_n\le H^Ce^{-\xi H}$. For type F $\rho_k\ge b^{-C}e^{-\xi b}$, because $\ell_k\ge\ell(y_k)\ge e^{y_k-b}\ell(b)$, and for type Z $\rho_k=3e^{-\xi b/4}$; and $H\ge(1+\xi/2)b$.
\end{proof}

\subsection{Labels in a box, isolated from the rest}
\emph{The auxiliary term.} In a box with center $x_0$, length $\hat\ell$, $\rho=\KK\hat\ell\log n$ and window $I$ we take $f$ as before Lemma~\ref{lem:clock2}, with $A_f=n^{-\KK/2}\uh(n,x_0)$. As $\log\mathfrak h(z)=\abs z(1+o(1))$ and $\int_I(\ell^2\hat\ell^{-2}+c_1^2)\le Cc_1^2\log n$, while $\log\uh$ varies by at most $\frac18\spr_n$ in $x$ (by (S1), or by (S2) if $I=J_k$) and by at most $C(c_1^2+z_0)\log n$ in $v\in I$, we have for $\KK$ large and $c_1$ small
\begin{equation}\label{eq:aux}
\begin{gathered}
f\le n^{-\KK/5}\uh\ \text{ on }B(x_0,\rho/4),\qquad f\ge n^{\KK/3}\uh(n,x_0)\ \text{ if }\abs{x-x_0}\ge\rho,\\
f\le n^{C_{\KK}}\uh(n,x_0)\ \text{ on }B(x_0,3\rho).
\end{gathered}
\end{equation}

\emph{Localization of labels.} Below, $D$ is a finite down-set of $X$, $\E_D$ is the mean for $\lambda\sim\cO(D)$, and $\cK$ is a past-closed set with $D\subset\cK$. For a level $b_*$ let
\[
\cF=\{\eta>\beta(x)\},\qquad\beta(x)=\eta(b_*)+\tfrac12(\abs{x-x_0}-\rho)^+ ;
\]
$\cF$ contains the causal future of its points. \emph{Suppose that over $B(x_0,3\rho)$ the set $\cK$ is below the level $n^+$, and that $\int_{b_*}^{n^+}\ell\le\rho/8$.} Then $\cK\cap\cF$ has no point over the shell $\frac32\rho\le\abs{x-x_0}\le3\rho$. Let $D'$ be the part of $D\cap\cF$ over $B(x_0,\frac32\rho)$. Let $\cK_1$ contain the part of $\cK$ over $B(x_0,3\rho)$, be past-closed over this ball and bounded above there by some level, and let $P$ be the set of all points of $X\cap\cF\cap\cK_1$ over $B(x_0,\frac32\rho)$, which is finite. By Lemma~\ref{lem:localize}, for the closed ball $B(x_0,\rho)$, $r_1=\frac12\rho$ and $r_2=2\rho$, $D'$ is an up-set of $D$ and a down-set of $P$, and the mean of a decreasing function of the labels on $D'$ is at most its mean for $\cO(P)$. The number of labels at most $q$ in $P$ is binomial. So the number $\mathsf n_q$ of the $x\in D'$ with $\lambda_x\le q$ satisfies
\begin{equation}\label{eq:binomial}
\E_D\mathsf n_q\le q\abs P,\qquad\E_D\mathsf n_q^2\le q\abs P+q^2\abs P^2 .
\end{equation}

\emph{Conventions.} We put $W(v,x)=0$ for $v<v_-$. The \phantomsection\label{ix:loc}\emph{local level} of the place $x$ is $n(x)=\sup\{v:W(v,x)\le1\}$. In Section~\ref{sec:down} the levels are cut at $v_+-3$, and if the local level is this number, or $v_+$ before the cut, we only know that $W\le1$ there. If $n(x)$ is none of these numbers and not $v_-$, then, as $W$ is increasing in $v$ and continuous above $v_-$ except at the jumps of $\Theta$, $W(n(x),x)=1$ unless $n(x)$ is one of the jumps. These are in the intervals $(f_k,g_k)$, and the equation is used only outside them.

\needspace{12\baselineskip}
\subsection{At an ordinary level}
\begin{lemma}[One ordinary step]\label{lem:ordinary}
Let $n$ be a regular integer, $x_0$ a place, $\abs{\log W(n,x_0)}\le\frac13\spr_n+1$ and $b_*=n-20\log n$. Outside an event for $X$ of probability at most $\exp(-e^{cn})$, which depends only on $n$, $x_0$ and $v_+$, the following holds for all $\uh$ as above, all $N$, all $D\subset\cK$ such that $W\le1$ and $v<v_+-3$ on $\cK$ over $B(x_0,3\rho_n)$ at levels at least $b_*$, and all $q\in[0,1]$:
\[
\E_D\#\{z\in D:\abs{x_z-x_0}\le\hat\ell_n,\ v_z\ge b_*,\ \lambda_z\le q,\ W(z)>q+4n^{-3}\}\le n^{-8}e^n\hat\ell_n^d .
\]
\end{lemma}
\emph{Idea.} In the box the density is regular enough for the volume estimates, and $W_f$ is a barrier whose divergence is negative. The auxiliary term makes $W_f$ small at the sides, so births cannot enter from there. This is the barrier inequality.
\begin{proof}
Write $\rho=\rho_n$.

\step{The box.} By (S1) $\abs{\log W(n,x)}\le\frac{11}{24}\spr_n+1.1$ on $B(x_0,8\rho)$. As $\log W$ increases at a rate at least $\frac12$, $W\le1$ implies $v\le n+\spr_n$ there. So we may take $n^+=\min(n+\spr_n,v_+-3)$ above, and $\int_{b_*}^{n^+}\ell\le21c_1\hat\ell_n\log n\le\rho/8$. We work in the deterministic box
$\bx$ of the points over the cube of center $x_0$ and side $4\rho$ with $n-21\log n\le v\le\min(n+\spr_n+1,v_+-2)$.
Take $\cK_1=\{W\le1,\ v<v_+-3\}$, and let $P$ be the corresponding set of points. In the unit of length $\hat\ell_n$ put $\cN=e^n\hat\ell_n^d$. This is at least $e^{(1-3d\xi)n}$: outside the zones $\ell(n)\ge e^{-2\xi n}$, and if the regular $n$ is in a zone, it is at most $C\log H$ below its top $H$, where $\ell(H)=e^{-\xi H}$, so that $\ell(n)\ge n^{-C}e^{-\xi n}$ by~\eqref{eq:mono}. The density becomes $\cN e^{v-n}\hat\ell_n/\ell(v)$, and as the window is regular this is $\cN^{1+O(\xi)}$ on $I_n$. For the same reason the time between two levels of $I_n$ at distance at least one is at least $\cN^{-C\xi}$. So the $\cN^{-5\varepsilon}$-neighborhood of $\bx$ is in $I_n$, as Section~\ref{p6:sec:volume} requires, since $\xi$ is small depending on $\varepsilon$.

\step{The region.} By Lemma~\ref{lem:clock} $5\ell\abs{\nabla_x\log W}\le\frac12\le(\log W)_v$. So $W$ is nondecreasing also along curves on which $\abs{\dd x/\dd\eta}\le5$, jumps of $\Theta$ included, and the upper boundary of $\cK_1$, as a height over $x$, has slope at most $\frac15$. Over $B(x_0,3\rho)$ it is at most $\eta(b_*)+\rho/8$. The slope of $\beta$ is $\frac12$ for $\abs{x-x_0}>\rho$. So $\beta$ exceeds the upper boundary by at least $\rho/8$ where $\abs{x-x_0}=\frac32\rho$, and by more farther out. Let $R$ be the region between $\beta$ and the upper boundary of $\cK_1$ raised by $\zeta\in(0,\rho/8)$; it is over $B(x_0,\frac32\rho)$. Almost surely no point of $X$ is on the graph of $\beta$ or at the level $v_+-3$, which are fixed before $X$. But $P$ may contain points with $W=1$, on the upper boundary of $\cK_1$; this is why it is raised. We take for $\zeta$ the largest number $2^{-i}\rho$, $i\ge4$, that is at most half the time between the levels $n^+$ and $n^++1$ and for which $R$ contains no point of $X$ outside $P$ and $W_f\le1+e^{-n}$ on $R$. By the first condition $R$ is below the level $n^++1$, the upper face of $\bx$. There is such a number: the closures of these regions are in the compact set $\overline{\bx}$, which contains finitely many points of $X$, and $W_f\le W$ is continuous there, since $I_n$ contains no jump. The faces of $R$ have slope at most one. So $R$ is tame, with $\delta=C\xi$, and $P=X\cap R$. The region depends on $X$, which does no harm because Lemma~\ref{lem:uniform} is uniform.

\step{The barrier.} Let $W_f$ be as in Lemma~\ref{lem:clock2} for the window $I_n$, divided by $1+e^{-n}$; this multiplies $N$ by $1+e^{-n}$. So $W_f\le W$ and $W_f\le1$ on $R$. Put $\varepsilon_1=n^{-3}$. By Lemma~\ref{lem:clock2}, and as $p\ge C_\Theta v^{-2}$ and $V/W_f=Nm_f$ with $m_f\ge\frac23\Theta(\uh+f)$,
\[
\dv(\vr Y_{W_f})\le-\tfrac12p\,\frac\vr{W_f}\le-n^{-2}\frac\vr{W_f},\qquad\vr(Y_{W_f})_\eta\le\frac{3V}{W_f} .
\]
By (S1), \eqref{eq:aux} and the hypothesis at $(n,x_0)$, $n^{-C_{\KK}}\le W_f$ over $B(x_0,2\rho)$ in the box, hence near $R$, which is over $B(x_0,\frac32\rho)$. With $(W_f)_\eta=P_fW_f/\ell$ and $\abs{\nabla_xW_f}\le\frac15(W_f)_\eta$, the gradient of $W_f$ there, in the unit $\hat\ell_n$, is between $\cN^{-C\xi}$ and $\cN^{C\xi}$, as~\cite[Proposition~6.2]{I} requires. For $\abs{x-x_0}\ge\rho$ we have $W_f\le Cn^{C-\KK/3}<\varepsilon_1$ by~\eqref{eq:aux}, as $\KK$ is large and $C$ absolute. So on the lower face $\{W_f>\varepsilon_1\}$ is contained in $\{v=b_*,\abs{x-x_0}<\rho\}$, where the flux density is at most $3e^{b_*}/\varepsilon_1$. The total flux through this part is at most $C(\rho/\hat\ell_n)^dn^{-17}\cN$. By~\cite[Proposition~6.2]{I}, in the form of Lemma~\ref{lem:uniform} and with the uniform event there, with probability at least $1-\exp(-\cN^{1-\varepsilon})$ for $\lambda\sim\cO(P)$
\[
\int_R(W_f-\varepsilon_1-\tau_\lambda)^+\dd\mu\le Cn^2\cdot C(\rho/\hat\ell_n)^dn^{-17}\cN+\cN^{1-\varepsilon/4}\le n^{-14}\cN .
\]

\step{Counting.} By Lemma~\ref{lem:uniform}(d) at most $n^{-10}\cN$ points of $P$ satisfy $\lambda_z\le W_f(z)-3\varepsilon_1$. On $B(x_0,\hat\ell_n)$ we have $W_f\ge(1-3n^{-\KK/5})W$, so a point as in the lemma satisfies $W_f(z)>q+3\varepsilon_1$. On the exceptional event for $\lambda$ we count $\abs P\le C\cN^2$ points. The number of the $z\in D'$ over $B(x_0,\hat\ell_n)$ with $\lambda_z\le q$ and $W(z)>q+4n^{-3}$ is a decreasing function of the labels. So its mean for $\E_D$ is at most the one for $\cO(P)$, by the comparison before~\eqref{eq:binomial}.
\end{proof}

\subsection{Below a sudden fall of $\ell$}
\begin{lemma}[One step across a sudden fall]\label{lem:fall}
Let $k$ be a used obstacle of type \textup{F}, $y=y_k$, $\rho=\rho_k$, $\spr=\spr_k$ and $b_*=y-C_{\mathrm{low}}\log y$. Outside an event for $X$ of probability at most $\exp(-e^{cy})$, which depends only on $k$ and $x_0$, the following holds. Let $g_k\le n(x)\le g_k+2\spr+6$ for $\abs{x-x_0}\le8\rho$, and let $D\subset\cK$ with $W\le1$ on $\cK$ over $B(x_0,3\rho)$ at levels at least $b_*$. Let $q\in(0,1)$ be such that the level $n'$ at which $W(n',x_0)=q$ satisfies $y-C_8-2\spr-7\le n'\le y-C_8+1$. Then
\[
\E_D\#\{z\in D:\abs{x_z-x_0}\le\hat\ell_k,\ v_z\ge b_*,\ \lambda_z\le q,\ W(z)>q\}\le y^{-1/5}e^y\hat\ell_k^d .
\]
\end{lemma}
\emph{Idea.} We adapt the proof of Proposition~\ref{p6:drop}, with $\hat\ell_k$ as the unit of length. Two things change. The points are taken under the actual ceiling $e^{n(x)}$, and a smoother upper bound serves for counting (step ``Ceiling''); and the condition on the threshold is checked only at the cubes that can contain a counted point (step ``Threshold''). The mechanism is the same. The ceiling that the births obey above the fall is transported to the level $y-s$ below it. As light travels almost no distance in between, the profile does not change, and the jump of $\Theta$ pays for the errors. The index~$\mathrm F$ marks the quantities that take the place of those of that proposition.
\begin{proof}
We give the data to which the proof of Proposition~\ref{p6:drop} is applied, and say what has to be changed there. The number $\cN=e^y\hat\ell_k^d$ replaces $e^b$ for the size. In the coordinates $x=x_0+\hat\ell_k x'$ the measure $\vr\dd\eta\dd x$ is $\hat\ell_k^de^v\dd v\dd x'$. So $N_{\mathrm F}M(x)$ below becomes $\hat\ell_k^dN_{\mathrm F}M(x_0+\hat\ell_k x')$ in the flux and in the counts, and $c_*$ does not change. The side $L$ of the small cubes of that proof, the time $\tau_T$ and $\alpha$ are lengths in the unit $\hat\ell_k$.

\step{Sizes.} In the unit $\hat\ell_k$ time intervals are given by $\ell/\hat\ell_k$, and $y^{-C}e^{-2\xi y}\le\ell/\hat\ell_k\le c_1$ on $[b_*-1,y]$ by Lemma~\ref{lem:windows}; also $e^{-3\xi y}\le\hat\ell_k\le e^{Cy}$, because $\ell\ge e^{-2\xi n}$ at the level $n$ of Lemma~\ref{lem:gap}, which is at most $C\log y$ above $y$, so that $\ell(y)\ge y^{-C}e^{-2\xi y}$ by~\eqref{eq:mono}. So $\cN\ge e^{(1-3d\xi)y}$, and the density is $\cN^{1+O(\xi)}$ on $[b_*-1,y]$. Above $y$, where the region has a horizontal upper face, it is replaced by its value at $y$. The side $L=(\eta(y)-\eta(y-s))/(10\sqrt d\hat\ell_k)$ and the time $\tau_T=\hat\ell_k^{-1}\int_y^{y^+}\ell$ satisfy $e^{-3\xi y}\le L\le Cs$ and, by~\eqref{eq:gap}, $\tau_T\le CLe^{-C_6y^{1/3}}$. As $\xi$ is small depending on $\varepsilon$, $\alpha=\cN^{-10\varepsilon}$ is much smaller than $L$, the parts of the $\cN^{-5\varepsilon}$-neighborhoods below the level $y$ are in the window, while above $y$ only the replaced density occurs, and the mean number of points of a layer of height one below $y-s$ over a small cube is at least $e^{cy}$.

\step{Ceiling.} Over $B(x_0,3\rho)$ we have $V\le e^{n(x)}$ on $\cK$, and $e^{n(x)}=N\Theta\uh e^{-\w}$ at $(n(x),x)$. By~\eqref{eq:profile} and~\eqref{eq:yfall} $\uh(y-s,x)\ge(1-Cy^{-1/2})\uh(n(x),x)$. At the levels in $[g_k,g_k+2\spr+6]$, among which is $n(x)$, we have $\abs\w\le C\Ee\le Cy^{-1/8}$: in $\Yy$, what comes from below $y-s$ has a factor $e^{-(g_k-y)/2}\le Cy^{-16}$, and the rest is at most $Cy^{-1/2}$ by~\eqref{eq:yfall}; and $\hk_1\le Cy^{-1/8}$ by Lemma~\ref{lem:separation}. Hence
\[
e^{n(x)}\le N_{\mathrm F}M(x):=(1+Cy^{-1/8})\,N\,\Theta(y+1+)\,\uh(y-s,x),
\]
where $\Theta(y+1+)$ is the value above the jump, and $\Theta(n(x))\le\Theta(y+1+)$ as $n(x)>y+1$. We choose $N_{\mathrm F}$ such that $M(x_0)=1$. Then $N_{\mathrm F}\ge e^{n(x_0)}\ge e^{g_k}\ge y^{33}e^y$, since $g_k\ge y+33\log y$, so $N_{\mathrm F}$ is large enough for Proposition~\ref{p6:drop}, and $c_*=y^{2c_0}e^y/N_{\mathrm F}\le y^{2c_0-33}$. In the unit $\hat\ell_k$ the radius $\rho_k/\hat\ell_k=\KK\log y$ is at most $y^{c_0}$, as required there. By~\eqref{eq:S1k} $y^{-c_0/2}\le M\le y^{c_0/2}$, and by (S2) $\abs{\nabla\log M}\le C$ in the unit $\hat\ell_k$. In Proposition~\ref{p6:drop} $P$ is the set of the points under the ceiling $NM$. We take for $P$ the points under the true ceiling $e^{n(x)}$, that is, $W\le1$. In that proof only upper bounds for the number of points of $P$ above $y$ are used, and $N_{\mathrm F}M$ gives them. It is needed only that $e^y\le e^{n(x)}$ and $n(x)<y^+$; then $P\setminus\{\eta\ge\eta(y)\}=X\cap\{\beta<\eta<\eta(y)\}$, a region with a horizontal upper face at a fixed level.

\step{Barrier.} Let $W_{\mathrm F}=(1+\frac12C_{\mathrm{jump}}y^{-1/20})W_f$, with $W_f$ from Lemma~\ref{lem:clock2} on the window $J_k$. We check the hypotheses (i) to (iii) of Proposition~\ref{p6:drop}. (i) In the unit $\hat\ell_k$ the derivative of $\log W_{\mathrm F}$ in time is $P_f\hat\ell_k/\ell$ with $\frac12\le P_f\le2$, $\abs{\nabla_xW_{\mathrm F}}\le\frac15(W_{\mathrm F})_\eta$ by Lemma~\ref{lem:clock2}, and $\abs{\nabla_x\log W_{\mathrm F}}\le C(Z^{1/2}+\hat\ell_k^{-1})\le C/\hat\ell_k$ by (S2), which is a bound by $C$ in the unit $\hat\ell_k$. (ii) The divergence is at most $-\frac12\hk_1\vr/W_{\mathrm F}\le-y^{-1/8}\vr/W_{\mathrm F}$, as $\hk_1\ge3y^{-1/8}$ on $J_k$. As $\Theta(y-s)\ge\Theta(y+1)=(1+C_{\mathrm{jump}}y^{-1/20})\Theta(y+1+)$, the flux at $y-s$ is by Lemma~\ref{lem:clock2}(b) at least
\begin{align*}
&\frac{1+C_{\mathrm{jump}}y^{-1/20}}{1+\frac12C_{\mathrm{jump}}y^{-1/20}}\,N\Theta(y+1+)\uh(y-s,x)\\
&\qquad=\frac{1+C_{\mathrm{jump}}y^{-1/20}}{(1+\frac12C_{\mathrm{jump}}y^{-1/20})(1+Cy^{-1/8})}\,N_{\mathrm F}M(x)\\
&\qquad\ge(1+y^{-1/16})N_{\mathrm F}M(x),
\end{align*}
because $C_{\mathrm{jump}}$ is large. (iii) Here $c_*=y^{2c_0}e^y/N_{\mathrm F}$. At the level $y+1$, $W_{\mathrm F}\le4e^{y+1}/(N_{\mathrm F}M)\le c_*$, and below it $\log W_{\mathrm F}$ falls at a rate at least $\frac12$. So $W_{\mathrm F}\le c_*$ at levels at most $y+1$; and $W_{\mathrm F}\le y^{-1/8}c_*$ at levels at most $b_*$ and, by~\eqref{eq:aux}, over $\abs{x-x_0}\ge\rho$.

\step{Threshold.} As $\abs{\partial_v\log\uh}\le C\y$ is small, $q=W(n',x_0)\ge ce^{n'}y^{-c_0/20}/N_{\mathrm F}\ge y^{-3c_0}c_*$. From $n'$ to $y-2$ there are at least $C_8-3$ levels, so $W(y-2,x_0)\ge e^{(C_8-3)/2}q$. For $\abs{x-x_0}\le2\hat\ell_k$, $\log\uh(y-2,\cdot)$ varies by at most $\frac1{20}$ by~\eqref{eq:S1k}, and $\w$ by at most $\frac1{25}$. So $W_{\mathrm F}(y-2,x)\ge e^{(C_8-3)/2-1/10}(1-2y^{-\KK/5})q\ge3q$. In Proposition~\ref{p6:drop} the hypothesis $q_0\le\frac13W$ is used only over the cubes that contain counted points. Here we count only over $B(x_0,\hat\ell_k)$, and for large $y$ these cubes, of side $L\le Cs$, are in $B(x_0,2\hat\ell_k)$.

\step{The exceptional event.} The volume bounds in that proof are those of Lemma~\ref{lem:uniform}(a), (b), (d) and (e), hence uniform. For a small cube $\mathsf q$, the number of points $S_{\mathsf q}$ above $y$ is bounded by the number of points of $X$ with $V\le e^u$ over the $\hat\ell_k\tau_T$-neighborhood of $\mathsf q$, where $u\in y^{-1}\mathbb Z$ is minimal with $e^u\ge e^{n(x)}$ over this neighborhood. As $\abs{\nabla\log M}\le C/\hat\ell_k$ and $L\le Cs$, $N_{\mathrm F}M$ varies over the cube by a factor $1+Cs$. So this costs a factor $1+C/y+Cs$ instead of $1+e^{-cb}$, still at most $1+\frac14y^{-1/16}$. The points $\mathsf T$ of $P$ above $y$ are counted only from above: $\abs{S_{\mathsf q}}\le(1+\frac14y^{-1/16})N_{\mathrm F}\int_{\mathsf q}M\dd x$ and, summing over the cubes, $c_*\abs{\mathsf T}\le y^{Cc_0}\cN$, which is what the terms $c_*\alpha\abs{\mathsf T}$ of that proof need. The other counts are those of $X$ below $y$ and do not involve $M$ or $W$. As $n(x)\in[g_k,g_k+2\spr+6]$, there are at most $y^2$ values of $u$ and $e^{Cy}$ counts. The hypothesis $\int_{b_*}^{H_+}\ell\le\rho/8$ of Proposition~\ref{p6:drop} holds here, with $y^+$ for $H_+$, since $\KK$ is large and by~\eqref{eq:gap}.

\step{Conclusion.} By the proof of Proposition~\ref{p6:drop}, changed in this way, the mean number of $z\in D$ over $B(x_0,\hat\ell_k)$ with $v_z\ge b_*$, $\lambda_z\le q$ and either $v_z\ge y-s$ or $W_{\mathrm F}(z)>q+3y^{-1/16}c_*$ is at most $y^{-1/5}e^y\hat\ell_k^d$. If $W(z)>q$ and $v_z<y-s$, then $W_{\mathrm F}(z)\ge(1+\frac12C_{\mathrm{jump}}y^{-1/20})(1-2y^{-\KK/5})q\ge q+3y^{-1/16}c_*$, because $y^{-1/16}c_*\le y^{-1/16+3c_0}q\le y^{-1/20-1/200}q$.
\end{proof}

\needspace{16\baselineskip}
\subsection{Through a slowly entered zone}
\begin{lemma}\label{lem:slowzone}
Let $k$ be a used obstacle of type \textup{Z} and $b=y_k$. Outside an event for $X$ of probability at most $\exp(-e^{cb})$, which depends only on $k$ and $x_0$, the following holds. Let $g_k\le n(x)\le g_k+3$ for $\abs{x-x_0}\le\rho_k$, let $D\subset\cK$ with $W\le1$ on $\cK$ over $B(x_0,\rho_k)$, and let the level $n'$ with $W(n',x_0)=q$ be in $[f_k-2\spr_k-7,f_k+1]$. Then
\[
\E_D\#\{z\in D:\abs{x_z-x_0}\le\rho_k/6,\ v_z\ge b-C_1\log b,\ \lambda_z\le q,\ W(z)>q\}\le e^{-cb}\,q\,e^{g_k}\rho_k^d .
\]
\end{lemma}
\begin{proof}
\step{Data.} We use Proposition~\ref{p5:cross} with $C_0=7$ and $C_7=10$, for the ball $B(x_0,\rho_k)$, with $\rho=3\vs_b=\rho_k$, its number $N$ equal to $N_{\mathrm Z}:=e^{g_k}$ and $M(x)=e^{n(x)-g_k}\in[1,e^3]$. As $W\le1$ on $\cK$ over this ball, $V(z)\le N_{\mathrm Z}M(x_z)$ there. As $n(x)$ is given by $W(n(x),x)=1$ and $\partial_v\log W\ge\frac12$, (S3) gives $\abs{\nabla\log M}\le C(Z^{1/2}+1)\le b^7$. By (S3) $\int\y\le e^{-\xi b/2}$ over $[b-2C_1\log b,g_k+3]$. So on this interval $\uh$ changes in $v$ only by a factor $1+O(e^{-cb})$, and $\abs\w\le C\Ee\le Cb^{-1/8}$ at the levels in $[b-C_1\log b,b]$ and in $[g_k,g_k+3]$: what comes from below $b-2C_1\log b$ has the factor $b^{-C_1/2}$, and the terms $\hk_1$ of the obstacles contribute at most $Cb^{-1/8}$.

\step{Use of the proposition.} We have $b-10\log b\le\log(qN_{\mathrm Z})\le b-8\log b$. Indeed $q=W(n',x_0)$ and $W(n(x_0),x_0)=1$, so $q$ is $e^{n'-n(x_0)}$ up to a factor in $[\frac12,2]$. For $\uh$ and $\w$ this was just shown. And $\log\Theta$ varies on $[n',n(x_0)]$ by at most $C\int\y\dd v+C/b+\int_{n'}^\infty\hk_1$, as $\y,\Yy\le2z_0$, and by the jump at $b+1$, which together tend to zero as $b\to\infty$, whatever the length of the zone. Moreover $n'\in[b-9\log b-2\spr_k-7,b-9\log b+1]$, $g_k\le n(x_0)\le g_k+3$. So the mean number of the $z\in D$ over $B(x_0,\rho_k/6)$ with $\lambda_z\le q$ and $V(z)>(1+3b^{-2})\,q\,e^{n(x_z)}$ is at most $e^{-cb}qe^{g_k}\int_{B(x_0,\rho_k)}M\dd x$, which is the bound of the lemma, with a smaller $c$. Let $z$ be another point with $\lambda_z\le q$ and $v_z\ge b-C_1\log b$. Then $v_z\le b$. Put $n=n(x_z)$. As $W(n,x_z)=1$,
\begin{align*}
V(z)&\le(1+3b^{-2})\,q\,N\Theta(n)\uh(n,x_z)e^{-\w(n,x_z)}\\
&\le(1+Cb^{-1/8})(1+C_{\mathrm{jump}}b^{-1/20})^{-1}\,q\,N\Theta(v_z)\uh(v_z,x_z)e^{\,-\w(v_z,x_z)} ,
\end{align*}
as $\Theta$ jumps at $b+1$, between $v_z$ and $n$. So $W(z)\le q$ for large $C_{\mathrm{jump}}$ and $b$.
\end{proof}

\section{The way down: every lost birth is traced and counted}\label{sec:down}
We now follow a random labeling from a late set of births down to an early one, dividing the mean number of births by $e$ in each step. At every step $i$ there is a barrier $W_i$, which defines a region $\cK_i$, and we bound the mean number of the remaining births that are outside this region. In an ordinary step Lemma~\ref{lem:ordinary} bounds, near each place, the mean number of births above the new barrier; the choice of this barrier absorbs the small margin in the lemma. An obstacle is crossed differently: a place that has entered it keeps its old ceiling, the gate, until it has left at the floor. The births are then compared at once with those at the step at which the place was last above the gate. As $\uh$ depends on $x$, different places reach an obstacle at different times: at one and the same step a first place may still be above the gate, a second one may be inside the obstacle, with the gate as its ceiling, and a third one may already be below the floor. Figure~\ref{fig:descent} shows such a step. Most of the work consists in keeping this in order.
\begin{figure}[!ht]\centering
\includegraphics{figures/fig8.pdf}
\caption{On the way down, a place that enters an obstacle keeps the gate as its ceiling until it has left at the floor. The picture shows one step of the descent: births (dots) against the position $x$ and the level $v$. In our applications, all births that remain, up to a small proportion in mean, are below the ceiling (thick line). Outside the obstacle (gray), the ceiling is the local level, which in general goes down at each step. Inside, the local level (dotted) is not used as the ceiling. The circle is a lost birth just below the obstacle: it is outside the new region, also when causal pasts are included. The mean number of such births is bounded by one comparison with the last step at which the local level was at or above the gate everywhere near this place (dashed). This comparison spans several steps, so that the obstacle is crossed at once. Schematic: nothing is to scale, and the small enlargement of the region by causal pasts is not shown.}\label{fig:descent}
\end{figure}

\subsection{Regions that contain the births on the way down}\label{sec:regions}
Let $N_0$ be large and
\[
N_{i+1}=e^{-1}\bigl(1+C_{\mathrm{step}}(\log N_i)^{-2}\bigr)N_i,\qquad W_i=\frac{Ve^{\w}}{N_i\Theta\uh}\ \ (v\ge v_-),\quad W_i=0\ \ (v<v_-).
\]
The \emph{local level} at step $i$ is $n_i(x)=\sup\{v<v_+-3:W_i(v,x)\le1\}$. We assume $\uh\ge\delta_u$ with $0<\delta_u\le1$, and consider only the steps with $\log(\delta_uN_i)\ge L_*$. Then $n_i(x)\ge\log(\delta_uN_i)-1$ is well above $v_-$, unless it is cut by $v_+-3$. We have $\log N_i-\log N_{i+1}\in[\frac9{10},1]$, hence $\sum_{j\le m\le i}(\log N_m)^{-2}\le C/\log N_i$ and $N_i\le Ce^{-i}N_0$. As $\log W$ increases at a rate in $[\frac12,2]$ between jumps,
\[
n_i(x)-2\le n_{i+1}(x)\le n_i(x)-\tfrac13,
\]
except while $n_i(x)=v_+-3$, and at the level of a jump, where $n_i(x)$ stays for at most two steps. All levels of jumps are in intervals $(f_k,g_k)$. By (S1) and~\eqref{eq:S1k}, if $n_i$ is, at one point of a ball to which they apply, in the corresponding interval of levels, then it varies on the ball by at most $\frac12\spr+\frac15$.

\phantomsection\label{ix:Ki}For a used obstacle $k$ let $\cP_{i,k}$ be the causal past of $\{(v,x):v\le g_k,\ n_i(x)\ge f_k\}$, and put
\[
\cK_i=\bigl(\{W_i\le1\}\cap\{v<v_+-3\}\bigr)\cup\bigcup_{k\text{ used}}\cP_{i,k} .
\]
This set is past-closed and decreases with $i$. In words: a place that has entered the interval $[f_k,g_k)$ keeps the ceiling $g_k$ until it has left the interval. The causal past makes the region past-closed, and the next lemma says that it adds little.
\begin{lemma}[What the gates add]\label{lem:excess}
Let $z=(v,x)\in\cK_i$ and $W_i(z)>1$. Then for some used $k$ we have $f_k-\spr_k-1\le v\le g_k$, there is $x'$ with $\abs{x-x'}\le\rho_k/8$ and $f_k\le n_i(x')<g_k$, and $f_k-\spr_k\le n_i(x)<g_k$.
\end{lemma}
\begin{proof}
There are $k$ and $(v',x')\succeq z$ with $v'\le g_k$ and $n_i(x')\ge f_k$. If $v'\le f_k$ or $n_i(x')\ge g_k$, then $W_i(v',x')\le1$, and $W_i(z)\le1$ because $W_i$ increases along causal curves. So $v'>f_k$ and $n_i(x')<g_k$. Let $\spr=\spr_k$, and let $a_k=y_k-C_{\mathrm{low}}\log y_k$ for type F and $a_k=b-C_1\log b$ for type Z; then $a_k<f_k-\spr-2$.

Suppose first that $v\ge a_k$. Then $\abs{x-x'}\le\int_{a_k}^{g_k}\ell\le\rho_k/8$. By~\eqref{eq:S1k} $W_i(f_k,x)\le e^{\spr/8+1/25}W_i(f_k,x')\le e^{\spr/8+1/25}$. As $W_i(v,x)>1$, it follows that $v\ge f_k-\frac14\spr-1$. If $v<a_k$, let $z''$ be the point of the level $a_k$ on the causal segment from $z$ to $(v',x')$. Then $W_i(z'')\ge W_i(z)>1$ and $z''\in\cP_{i,k}$, so by the first case $a_k\ge f_k-\frac14\spr-1$, which is false. The last statement follows from~\eqref{eq:S1k} again, and from $n_i(x)<v\le g_k$.
\end{proof}

\needspace{14\baselineskip}
\subsection{The loss is bounded by a sum over levels and obstacles}
At step $i$ the set $D_i$ consists of the points of $D_0$ with label at most $e^{-i}$. We also keep a subset $D_i^\circ$, beginning with $D_0^\circ=D_0$: at each step we take the points of the retained set with new labels at most $1/e$, and discard those outside the next region. The mean loss carried over from the preceding step is then divided by $e$. So multiplication by $e^i$ puts the losses of different steps on the same scale, and the question is how often a given level or obstacle can be charged.
\needspace{9\baselineskip}
\begin{proposition}[Way down]\label{prop:down}
Let $\uh\ge\delta_u$ be a profile that satisfies the standing conditions of Section~\ref{sec:standing}. Let $D_0\subset Y_R\cap\{W_0\le1,\ v<v_+-3\}$ be a finite down-set of $X$, let $\lambda\sim\cO(D_0)$ given $X$, $D_0$ and the profile $(\uh,Z)$, and $D_i=A_{e^{-i}}(D_0)$. Suppose that no value of $n_0$ is in $[f_k-2\spr_k-6,\,g_k+2\spr_k+6)$, $k$ used. For $\log(\delta_uN_i)\ge L_*$, where $L_*\ge\log(1/\delta_u)$, there are in a coupling sets $D^\circ_i\subset D_i\cap\cK_i$ with
\begin{equation}\label{eq:down}
e^i\,\E\abs{D_i\setminus D^\circ_i}\le CN_0\,\E\Bigl[\sum_{m\in\cM_i}w_{i,m}\int_{B_{2R}}\uh(m,x)\dd x\Bigr]+Ce^iR^d\exp\bigl(-(\delta_uN_i)^c\bigr)+e^io(R^d),
\end{equation}
where $w_{i,m}=m^{-4}+\sum y_k^{-1/7}$, the sum being over the $k\in\cQ_i$ with $\abs{y_k-m}\le C\log y_k$. With $n_*=\min_{j\le i}\inf_xn_j(x)$, $\cM_i$ is the set of the integers $m<v_+$ with $n_*-3\le m\le\sup_xn_0(x)+1$ and $m\ge\log(\delta_uN_i)-C$, and $\cQ_i$ is the set of the used obstacles with $f_k>n_*$ and $g_k\le\sup_xn_0(x)$. In particular the bound holds with the sum over all integers $m$ with $\log(\delta_uN_i)-C\le m<v_+$ and the weights $w_m\ge w_{i,m}$, in which the sum is over all used $k$ with $\abs{y_k-m}\le C\log y_k$.
\end{proposition}
In words: after $i$ steps about $e^{-i}\abs{D_0}$ births remain, and we bound the mean number of those outside the region $\cK_i$, which ends at the barrier or, inside an obstacle, at its gate. Each level $m$ near which the barrier passes on the way costs, in mean and up to a constant, at most the weight $w_{i,m}$, times $N_0$ and the integral of the profile over $B_{2R}$. These weights are summable over $m$, by Lemma~\ref{lem:separation}. So, if the means of the integrals of the profile have a common bound, as in both applications, this part of the loss, multiplied by $e^i$, stays bounded whatever the number of steps. The other two terms of~\eqref{eq:down} come from exceptional sprinklings and from the boundary of $Y_R$.

The proposition is used twice. In Section~\ref{sec:mass} the profile is a constant plus a solution of the heat equation that starts from smoothed masses at the first arrivals; \textup{(S2)} and \textup{(S3)} hold there because of the choice of the starting level. In Section~\ref{sec:conclusion} it is a smooth weighted mean of $F_t$, cut off, on a very large scale $\Lambda$, and $Z=C\Lambda^{-2}$.

The sum counts only what is visited on the way. The sets $\cM_i,\cQ_i$ depend on $\uh$. In both applications $Z$ is a deterministic function. When $\uh$ is random we use the last form, with the weights $w_m$, so that the mean can be taken term by term. Two remarks will be used. By Lemma~\ref{lem:excess}, if $n_i(x)\notin[f_k-\spr_k,g_k)$ for all used $k$, then the points of $D^\circ_i$ over $x$ satisfy $W_i\le1$. And nothing is lost at a place with $n_{i+1}(x)=v_+-3$.

\subsection{Every lost birth is traced to an earlier step}
Let $D^\circ_0=D_0$ and $D^\circ_{i+1}=A_{1/e}(D^\circ_i)\cap\cK_{i+1}$. We argue conditionally on $(X,D_0,\uh,Z)$.

By Lemma~\ref{lem:compare}(1) $A_{1/e}(D^\circ_i)\subset D_{i+1}$, and the difference has mean $e^{-1}\abs{D_i\setminus D^\circ_i}$. So
\[
e^{i+1}\E\abs{D_{i+1}\setminus D^\circ_{i+1}}\le e^i\E\abs{D_i\setminus D^\circ_i}+e^{i+1}\E\abs{A_{1/e}(D^\circ_i)\setminus\cK_{i+1}},
\]
and we have to bound the last number. Let $z$ be a point of this set, $x$ its place and $\hat n=n_{i+1}(x)$. So $z\in\cK_i$, $W_{i+1}(z)>1$, $v_z>\hat n$ and $\hat n<v_+-3$.

\step{Comparison with an earlier step.} For $j\le i$, given $D^\circ_j$, Lemma~\ref{lem:compare}(1), iterated, gives a coupling with $A_{1/e}(D^\circ_i)\subset A_q(D^\circ_j)$, $q=e^{-(i+1-j)}$. So the mean number of the lost points in a set that is fixed, given $X,D_0,\uh$, is at most the mean number of the points of $A_q(D^\circ_j)$ in this set. Moreover
\begin{equation}\label{eq:margin}
W_j(z)=\frac{N_{i+1}}{N_j}W_{i+1}(z)>q\bigl(1+C_{\mathrm{step}}(\log N_i)^{-2}\bigr),\qquad1\le\frac{N_{i+1}}{qN_j}\le1+\frac C{\log N_i},
\end{equation}
whatever the number of steps.

\step{The step $j$.} Let $k$ be used, $\spr=\spr_k$ and $\hat n\in[f_k-2\spr-6,g_k+2\spr+6)$. Let $j=j(i,x)$ be the last step $\le i$ at which $n_j\ge g_k$ on $B(x,9\rho_k)$. It exists: $n_0(x)\ge\hat n$, so $n_0(x)\ge g_k+2\spr+6$ by hypothesis, and by~\eqref{eq:S1k} at the level $g_k+2\spr+5$ we have $n_0\ge g_k+2\spr+5-\frac12\spr-1\ge g_k$ on the ball.

\emph{On $B(x,9\rho_k)$ we have $n_j\le g_k+3\spr+15$, and $n_j\le g_k+\spr+3$ if $j<i$.} If $j<i$, there is $x'$ in the ball with $n_{j+1}(x')<g_k$. So $n_j(x')<g_k+2$ and $W_j(g_k+2,x')>1$, and by~\eqref{eq:S1k}, used twice, $W_j(g_k+2,\cdot)\ge e^{-\spr/4-1/10}$ on the ball. If $j=i$, then $n_i(x)\le\hat n+2<g_k+2\spr+8$, so $W_i(g_k+2\spr+5,x)\ge e^{-6}$ and $W_i(g_k+2\spr+5,\cdot)\ge e^{-6-\spr/8-1/25}$. In both cases $\log W_j$ increases at a rate at least $\frac12$.

\emph{Over $B(x,4\rho_k)$ we have $\cK_j=\{W_j\le1,\ v<v_+-3\}$.} Otherwise Lemma~\ref{lem:excess} gives $x_1$ in this ball and a used $k'$ with $f_{k'}-\spr_{k'}\le n_j(x_1)<g_{k'}$. As $n_j(x_1)\ge g_k$, $k'>k$; but $n_j(x_1)\le g_k+3\spr+15<f_{k'}-\spr_{k'}$ by Lemma~\ref{lem:separation}.

If moreover $\hat n\ge g_k-2$, then $i+1-j\le3\spr+15$. This is clear if $j=i$. If $j<i$, then $n_j(x)-\hat n\le\spr+5$, and each step lowers $n$ by at least $\frac13$, as there is no jump near $g_k$. So $q=e^{-(i+1-j)}\ge n^{-c_0}$ for all $n\ge y_k$.

\step{Four cases.} Given $X$, $D_0$ and the profile, the step $i$ and the place $x$ decide which case occurs; the labels do not matter. In the cases (1), (2) and~(4) we use Lemma~\ref{lem:ordinary}, and in case~(3) Lemma~\ref{lem:fall} or Lemma~\ref{lem:slowzone}.
\begin{enumerate}
\item[(1)] $\hat n\in[f_k,g_k)$. As $z\notin\cP_{i+1,k}$, $v_z>g_k$. We claim that $W_i(z)\le1$. Otherwise, by Lemma~\ref{lem:excess}, there is $k'$ with $v_z\le g_{k'}$ and $f_{k'}-\spr_{k'}\le n_i(x)<g_{k'}$. But $k'<k$ is excluded by $n_i(x)\ge\hat n\ge f_k>g_{k'}$, $k'=k$ by $v_z>g_k$, and $k'>k$ by $n_i(x)\le\hat n+2<g_k+2$. So $n_i(x)\ge v_z>g_k$ and $\hat n\ge g_k-2$.
\item[(2)] $\hat n\in[g_k,g_k+2\spr+6)$. In the cases (1) and (2) put $\nu=n_j(x)$ and $n=\lfloor\nu\rfloor$. Then $g_k\le\nu\le g_k+3\spr+15$, so $n$ is regular, $\spr\le\spr_n$, and $4\rho_n\le\rho_k$ by Lemma~\ref{lem:radii}. We use Lemma~\ref{lem:ordinary} at step $j$.
\item[(3)] $\hat n\in[f_k-2\spr-6,f_k)$. Then $n_i(x)\le\hat n+2<g_k$, so $j<i$ and $g_k\le n_j\le g_k+\spr+3$ on $B(x,9\rho_k)$. We use Lemma~\ref{lem:fall} or Lemma~\ref{lem:slowzone} at step $j$. By~\eqref{eq:margin} the level $n'$ with $W_j(n',x)=q$ satisfies $\hat n-\frac12\le n'\le\hat n$. As $W_j(z)>q=W_j(n',x)$, we have $v_z>n'$, which is above the levels $b_*$ of Lemma~\ref{lem:fall} and $b-C_1\log b$ of Lemma~\ref{lem:slowzone}. For type Z we also need $n_j\in[g_k,g_k+3]$ on $B(x,4\rho_k)$. There is $x'\in B(x,9\rho_k)$ with $n_j(x')<g_k+2$, and by (S3) $n_j$ varies by at most $\frac12$ on this ball, as $\log\uh$ varies by $o(1)$ and $\w$ by at most $\frac1{25}$.
\item[(4)] $\hat n\notin[f_k-2\spr_k-6,g_k+2\spr_k+6)$ for all used $k$. Put $j=i$, $q=e^{-1}$, $\nu=n_i(x)\le\hat n+2$ and $n=\lfloor\nu\rfloor$. For every used $k$ either $\nu<f_k-2\spr_k-4$ or $\nu\ge g_k+2\spr_k+6$. So $n$ is regular, and we use Lemma~\ref{lem:ordinary} at step $i$.
\end{enumerate}
In case (4) we have to check that $\cK_i=\{W_i\le1,\ v<v_+-3\}$ over $B(x,4\rho_n)$. Otherwise Lemma~\ref{lem:excess} gives $x_1$ in this ball and a used $k$ with $f_k-\spr_k\le n_i(x_1)<g_k$. We know that $W_i(\nu,x)\le1$, with equality if $\nu<v_+-3$.
\begin{itemize}
\item If $\nu<f_k-2\spr_k-4$, then (S1) for $n$ gives $W_i(\nu,x_1)\ge e^{-\spr_n/8-1/25}$ and $n_i(x_1)\le\nu+\frac14\spr_n+1<f_k-\spr_k$, as $\spr_n\le\spr_k$.
\item If $\nu\ge g_k+\spr_n$, it gives $n_i(x_1)\ge\nu-\frac14\spr_n-1\ge g_k$.
\item If $g_k+2\spr_k+6\le\nu<g_k+\spr_n$, then $\abs{x-x_1}\le4\rho_n\le\rho_k$ by Lemma~\ref{lem:radii} and $W_i(g_k+2\spr_k+5,x)\le1$. So~\eqref{eq:S1k} gives $W_i(g_k+2\spr_k+5,x_1)\le e^{\spr_k/8+1/25}$ and $n_i(x_1)\ge g_k+2\spr_k+5-\frac14\spr_k-1\ge g_k$.
\end{itemize}
All three contradict the choice of $k$.

\step{The margin in Lemma~\ref{lem:ordinary}.} In the cases (1), (2), (4) $W_j(\nu,x)\le1$. If $\nu=v_+-3$, which happens only in case (4), then $W_i(\nu,x)>e^{-1}$, because $W_i(z)>e^{-1}$ and $v_z<v_+-3$. So $-3\le\log W_j(n,x)\le0$. As $W_{i+1}$ reaches one at $(\hat n,x)$, $\log(\delta_uN_i)\le\hat n+C\le n+C$, and $\log(1/\delta_u)\le L_*\le n+C$; so $\log N_i\le3n$. As $q\ge n^{-c_0}$ and $C_{\mathrm{step}}$ is large, $W_j(z)>q(1+C_{\mathrm{step}}(\log N_i)^{-2})\ge q+4n^{-3}$. Finally $v_z\ge n-20\log n$, because $W_j(z)>n^{-c_0}$ and $W_j(n,x)\le1$.

\subsection{The losses of all steps are added}
Fix $X$, $D_0$ and the profile, that is, $\uh$ and $Z$. Then all functions $W_j,n_j$ are fixed, and so are, for every $i$ and every place $x$, the case, the step $j(i,x)$, the obstacle $k$ in the cases (1) to (3), and $n=\lfloor n_j(x)\rfloor$ in the cases (1), (2), (4). For every regular $n$ divide space into the cubes of a fixed grid, of diameter $\hat\ell_n$. For every $k$ take a fixed grid of cubes of diameter $\hat\ell_k$ for type F, and $\rho_k/20$ for type Z. The center of a cube is called $x_0$.

\step{Cases (1), (2), (4).} Let a cube of the $n$-grid contain a place $x$ of these cases for $i$, with given $j$ and $n$. Then the hypotheses of Lemma~\ref{lem:ordinary} hold at step $j$ with center $x_0$: $\abs{\log W_j(n,x_0)}\le3+\frac18\spr_n+\frac1{25}$, and $B(x_0,3\rho_n)$ is in the balls above. So, unless $X$ is in the exceptional event of $(n,x_0)$, the mean number of points lost over the cube at step $i$ with this $(j,n)$ is at most $n^{-8}e^n\hat\ell_n^d$. As $W_j(n,\cdot)\le n^{c_0}$ on the cube, $e^n\le Cn^{c_0}N_j\uh(n,x'')$ for all $x''$ in the cube, and $N_j\le N_{i+1}/q\le n^{c_0}N_{i+1}$. So this number is at most
\[
n^{-7}N_{i+1}\int_{\text{cube}}\uh(n,x'')\dd x'' .
\]
For a place $x''$ and a level $n$, the pairs $(i,j)$ that occur for the cube of $x''$ satisfy $\abs{\log W_j(n,x'')}\le\spr_n$ and $i-j\le3\spr_n+15$. As $\log N_j$ decreases by at least $\frac9{10}$ in each step, there are at most $C\log^2n$ of them. As $e^{i+1}N_{i+1}\le CN_0$, the sum over $i$ of $e^{i+1}$ times these numbers is at most $CN_0\sum_nn^{-7}\log^2n\int\uh(n,x)\dd x$.

\step{Case (3), type \textup{F}.} Let a cube of the $k$-grid contain a place $x$ of case (3) for $i$, with given $j$. By~\eqref{eq:S1k} and $\abs\w\le\frac1{50}$ the level at which $W_j(\cdot,x_0)=q$ differs from $n'$ by at most $\frac15$, so it is in the interval of Lemma~\ref{lem:fall}; and $g_k\le n_j\le g_k+\spr+3$ on $B(x_0,8\rho_k)$. So, unless $X$ is exceptional, the mean number of points lost over the cube with this $j$ is at most $y^{-1/5}e^y\hat\ell_k^d$, $y=y_k$. Let $m=\lfloor n'\rfloor$. We have $e^y\le e^{2\spr+15}e^{n'}$, and $W_{i+1}(n',x)\le1$ gives $e^{n'}\le CN_{i+1}\uh(n',x)\le CN_{i+1}\uh(m,x'')$ on the cube, by~\eqref{eq:S1k} and $\abs{\partial_v\log\uh}\le C$. So the number is at most $Cy^{-1/5+c_0/5}N_{i+1}\int_{\text{cube}}\uh(m,x'')\dd x''$. For a given place $x''$ there are at most $C\log^2y$ pairs $(i,j)$, since $n_{i+1}(x'')$ and $n_j(x'')$ are each in an interval of length $C\log y$, the second of which contains no jump. As $y^{-1/5+c_0/5}\log^2y\le y^{-1/7}$, the sum over $i$ is at most
\[
CN_0\sum_{\abs{m-y}\le C\log y}y^{-1/7}\int\uh(m,x)\dd x .
\]

\step{Case (3), type \textup{Z}.} In the same way Lemma~\ref{lem:slowzone} applies with center $x_0$, as the level of $q$ at $x_0$ differs from $n'$ by at most $\frac12$. Let $b=y_k$ and $m=\lfloor n'\rfloor$. As before $qe^{g_k}\le Ce^{n'}\le CN_{i+1}\uh(m,x'')$ on the cube, whose volume is at least $c\rho_k^d$. So, unless $X$ is exceptional, the mean number of points lost over the cube is at most $e^{-c'b}N_{i+1}\int_{\text{cube}}\uh(m,x'')\dd x''$. There are again at most $C\log^2b$ pairs $(i,j)$ for a given place, and $e^{-c'b}\log^2b\le b^{-1/7}$. So the sum over $i$ has the same bound as for type F.

\step{Which levels are charged.} If a point is lost over $x$ in the step from $j$ to $j+1\le i$, then $\hat n=n_{j+1}(x)<v_+-3$, so $W_{j+1}(\hat n,x)=1$ and $\log(\delta_uN_{j+1})\le\hat n+C$. Only levels $m\ge\hat n-C$ are charged for it. So the condition $m\ge\log(\delta_uN_i)-C$ in $\cM_i$ costs nothing. For the other bounds, note that in the cases (1), (2), (4) the level that is charged is $m=\lfloor n_j(x)\rfloor$ for some $j\le i$, and in case~(3) it is $m=\lfloor n'\rfloor$ with $\hat n-\frac12\le n'\le\hat n$; both are between $n_*-2$ and $\sup_xn_0(x)$. Only case~(3) charges an obstacle $k$, and there $n_*\le\hat n<f_k$ and $g_k\le n_j(x)\le\sup_xn_0(x)$. The term $o(R^d)$ in~\eqref{eq:down} bounds the points of $Y_R$ that are not over $B_{3R/2}$.

\subsection{Exceptional sprinklings cost little}
They have to be bounded without $\uh$.

\step{Lemma~\ref{lem:ordinary}.} The lost points over the cube are among the points of $X$ over $B(x_0,2\rho_n)$ at the levels of $I_n$. The second moment of their number is at most $e^{Cn}(1+\hat\ell_n)^C$, and $e^{-3\xi n}\le\hat\ell_n\le e^{Cn}$. So by the Cauchy--Schwarz inequality the mean of this number on the exceptional event is at most $\exp(-\frac13e^{cn})\hat\ell_n^d$.

\step{Lemmas~\ref{lem:fall} and~\ref{lem:slowzone}.} Let $P$ be the set of all points of $X\cap\cF$ over $B(x_0,\frac32\rho_k)$ with $V\le e^u$, $u=g_k+2\spr_k+7$. It does not depend on $\uh$, and $\E\abs P\le Ce^u\rho_k^d$, $\E\abs P^2\le\E\abs P+(\E\abs P)^2$. Here $u-y_k$ may be very large, so one has to use that $q$ is then very small. If the cube contains a place $x$ of case (3) for $(i,j)$, then $W_j(n',x)=q$ and $W_j(n_j(x),x)=1$ give $qe^{n_j(x)}\le y_k^Ce^{n'}$. Indeed $\uh(n',x)\ge y_k^{-C}\uh(n_j(x),x)$, as $\int\y\le C\log y_k$ over the levels between, by~\eqref{eq:yfall}, $\y\le z_0$ and (S3); and $\Theta(n')\ge\Theta(n_j(x))$. So $q\le\bar q_k:=y_k^Ce^{y_k-g_k}$. In the same way $q\ge y_k^{-C}e^{y_k-g_k}$, so $i+1-j=\log(1/q)$ is one of at most $C\log y_k$ numbers that do not depend on $\uh$. Here the floor of $\cF$ is the one of Lemma~\ref{lem:fall} for type F, and for type Z it is given by $b_*=b-C_1\log b$; then $\int_{b_*}^u\ell\le e^{-\xi b/3}\le\rho_k/8$. The lost points are above the floor of $\cF$, so they are among the points of $D'$, the part of $D^\circ_j$ in $\cF$ over $B(x_0,\frac32\rho_k)$, with label at most $q$. By~\eqref{eq:binomial} their number has mean at most $\bar q_k\abs P$ and second moment at most $\bar q_k\abs P+\bar q_k^2\abs P^2$. So its mean on the exceptional event of $X$ is at most
\[
\exp(-\tfrac12e^{cy_k})\cdot C\bigl(1+y_k^Ce^{y_k}\rho_k^d\bigr)\le\exp(-\tfrac13e^{cy_k})\cdot(\text{volume of the cube}).
\]
So a pair $(i,n)$, or $(i,k)$, has at most $C\log n$ values of $j$, or $C\log y_k$, whatever the profile is. Sum over the cubes in $B_{2R}$, over $n$ and $k$, and over the steps $i'<i$ with the weights $e^{i'+1}$. As $n,y_k\ge\log(\delta_uN_i)-C$, the sum is at most $Ce^iR^d\exp(-(\delta_uN_i)^c)$. This proves Proposition~\ref{prop:down}.\qed

\section{Almost no mass escapes to high levels}\label{sec:mass}
\begin{proposition}[No mass escapes]\label{prop:mass}
There are $M_0$ and $C$ such that the following holds. Let $T$ be an ergodic birth of rate one, $M\ge M_0$, $y$ a good level, that is, $\ell(y)^2\ge \blur(y)/y^2$, large depending on $M$, $\log(CM)+C\le K\le\xi y/8$ and $h=e^{y-K}$. Then
\[
\dens\{x\in A_h:V(x)>CMh\}\le C(\log h)^{-c}h .
\]
\end{proposition}
\emph{Idea.} The level $y$ is given. Go up to a much later level $w$, which we may choose, with $t=e^w$, and look at the first arrivals there: where in space are the first events of the levels near $w$ born, and how early? Around such a place the births may reach high. We put a mass at each of these places, larger if the first arrival is earlier, up to a maximal value, and let the heat equation spread these masses on the way down. A constant plus the sum is the profile $\uh$. By construction no birth at the levels near $w$ is above the barrier, unless the barrier is extremely low there (Lemma~\ref{lem:top}). The mass per unit volume of space is bounded in mean, since not many places can have early arrivals. On the way down, over the enormous time $\blur(w)-\blur(y)$, the profile becomes nearly constant around each place, and by its bounded mean it is at most a multiple of $M$ at most places. There, few births reach higher than $CMh$. By ergodicity the same holds everywhere, up to a small density.

\subsection{A starting level and a kernel that meet the standing conditions}\label{sec:kernel}
\step{Starting level.} For a constant $L$ and a level $w$ let
\[
T_w(v)=L\ell(w)^2+\blur(w)-\blur(v),\qquad r=\ell^2/T_w\qquad(v_0\le v\le w).
\]
At a sudden fall the profile must be nearly constant on the scale $\ell_k$ that $\ell$ had before the fall. The heat equation gives this if $x_k:=\ell_k^2/T_w(y_k)$ is small; this number is defined for the obstacles of type F, and sums that contain it are over these. We may choose $w$ arbitrarily far out. In the variable $\beta=\blur(v)$, a level $w$ at which $\ell(v)^2+\varsigma\beta$ is a record controls $r$ at all earlier levels. It need not control the scale just before each sudden fall. We try several slopes $\varsigma$ and select one for which enough records survive all these additional tests. Averaging over the surviving records gives the bounds in~\eqref{eq:start2}.
\begin{lemma}[Good starting levels]\label{lem:start}
Let $0<\delta_*\le\frac18$. There are $L=L(\delta_*)\ge1/\delta_*$, an absolute constant $C$ and a constant $C_L$ such that, for arbitrarily large good levels $w$,
\begin{align}
&\sup_{v_0\le v\le w}r\le\delta_*,\qquad x_k\le e^2\delta_*\ \text{ for all $k$ of type \textup{F} with }y_k\le w;\label{eq:start1}\\
&\int_{v_0}^wr^2\dd v\le C,\qquad\sum_{y_k\le w}x_k^2\le C,\qquad\int_{v_0}^wr^{3/2}\dd v\le C_L;\label{eq:start2}\\
&T_w(v)\ge cv^{-4}\ \text{ for }v_1\le v\le w,\text{ where $v_1$ does not depend on $w$.}\label{eq:start3}
\end{align}
\end{lemma}
\begin{proof}
We use $\beta=\blur(v)$ as the variable and write $f(\beta)=\ell(v)^2$. By~\eqref{eq:mono} $f'\le2$. The finitely many $k$ of type F with $y_k-C_{\mathrm{win}}\log y_k-1<v_0$ are left aside in what follows: for them $T_w(y_k)\ge \blur(w)-\blur(y_k)\to\infty$ as $w\to\infty$, so for large $w$ they satisfy $x_k\le e^2\delta_*$ and contribute at most one to the sum in~\eqref{eq:start2}. Let $k$ be another one of type F, let $\bar\ell_k$ be the maximum of $\ell$ over $J_k\cap\{v\le y_k\}$, attained at $u_k$, and put $\beta_k=\blur(y_k)$ and $m_k=\beta_k-\blur(u_k)\ge0$. Then $\ell_k\le e\bar\ell_k$. By Lemma~\ref{lem:separation} the intervals $J_k\cap\{v\le y_k\}$ are disjoint, also if they are prolonged by one downwards, and $\ell\ge e^{-1}\bar\ell_k$ on $[u_k-1,u_k]$. So for all $\mathsf B$
\begin{equation}\label{eq:sums}
\sum_{\beta_k\le\mathsf B}m_k\le\mathsf B,\qquad\sum_{\beta_k\le\mathsf B}\bar\ell_k^2\le e^2\mathsf B .
\end{equation}
Let $\mathsf I\ge32/\delta_*$ be an integer, $\varsigma_i=\frac14\delta_*4^{-i}$ for $1\le i\le\mathsf I$, and $L=1/\varsigma_{\mathsf I}$.

\step{Records.} Let $\mathsf R_i$ be the set of the $\beta$ with $f(\beta')+\varsigma_i\beta'\le f(\beta)+\varsigma_i\beta$ for all $\beta'\le\beta$. The running maximum of $f+\varsigma_i\beta$ is at least $\varsigma_i\mathsf B$ at $\mathsf B$, it is constant off $\mathsf R_i$, and its slope is at most $3$. So $\abs{\mathsf R_i\cap[0,\mathsf B]}\ge\frac13(\varsigma_i\mathsf B-f(0))$. Let $\blur(w)=\beta\in\mathsf R_i$. As $L\varsigma_i\ge1$, for $v\le w$ and $\beta'=\blur(v)$
\begin{equation}\label{eq:record}
\ell(v)^2\le f(\beta)+\varsigma_i(\beta-\beta')\le\varsigma_iT_w(v),
\end{equation}
which is more than the first part of~\eqref{eq:start1}.

\step{Records that are bad for an obstacle.} Let $\blur(w)=\beta\in\mathsf R_i$, and suppose that $\bar\ell_k^2>\delta_*T_w(y_k)$ for some $k$ with $y_k\le w$. Then $f(\beta)<\bar\ell_k^2/(\delta_*L)$ and $\beta-\beta_k<\bar\ell_k^2/\delta_*$. The record property, used at $\blur(u_k)$, gives
\[
\bar\ell_k^2\le f(\beta)+\varsigma_i(\beta-\beta_k)+\varsigma_im_k\le\frac{\varsigma_{\mathsf I}+\varsigma_i}{\delta_*}\,\bar\ell_k^2+\varsigma_im_k\le\tfrac18\bar\ell_k^2+\varsigma_im_k .
\]
So $k$ is in the set $\mathcal H_i$ of the $k$ with $\bar\ell_k^2\le2\varsigma_im_k$, and $\beta$ is in an interval of length $\bar\ell_k^2/\delta_*$ that begins at $\beta_k$. Hence these $\beta\le\mathsf B$ have measure at most $\Sigma_i/\delta_*$, where $\Sigma_i$ is the sum of $\bar\ell_k^2$ over the $k\in\mathcal H_i$ with $\beta_k\le\mathsf B$.

\step{A good $i$.} For fixed $k$ the sum of $\varsigma_i^{-1}$ over the $i$ with $k\in\mathcal H_i$ is geometric with ratio $4$, so it is at most $\frac83m_k/\bar\ell_k^2$. By~\eqref{eq:sums} $\sum_i\varsigma_i^{-1}\Sigma_i\le\frac83\mathsf B$. So there is an $i$ with $\Sigma_i\le\frac8{3\mathsf I}\varsigma_i\mathsf B$, and for it the bad records in $[0,\mathsf B]$ have measure at most $\frac1{12}\varsigma_i\mathsf B$. The set $\mathsf E$ of the other records in $[0,\mathsf B]$ has measure at least $\frac15\varsigma_i\mathsf B$ for large $\mathsf B$. If $\blur(w)\in\mathsf E$, then~\eqref{eq:start1} holds.

\step{Means over $\mathsf E$.} We have $\dd v=\dd\beta'/f$, and $T_w(v)\ge\max(f(\beta')/\varsigma_i,\beta-\beta')$ by~\eqref{eq:record}. So
\[
\int_{\mathsf E}\int r^2\dd v\,\dd\beta\le\int_0^{\mathsf B}f(\beta')\int_{\beta'}^\infty\frac{\dd\beta}{\max(f(\beta')/\varsigma_i,\beta-\beta')^2}\,\dd\beta'=2\varsigma_i\mathsf B,
\]
and in the same way $\int_{\mathsf E}\int r^{3/2}\dd v\,\dd\beta\le3\varsigma_i^{1/2}\mathsf B$. Let $\beta_k\le\mathsf B$ and $\mathsf E_k=\mathsf E\cap[\beta_k,\mathsf B]$; for $\beta=\blur(w)\in\mathsf E_k$ we have $y_k\le w$. If $k\notin\mathcal H_i$, then $\varsigma_im_k<\frac12\bar\ell_k^2$, and~\eqref{eq:record} at $u_k$ gives $\bar\ell_k^2\le\varsigma_iT_w(y_k)+\varsigma_im_k$, so $T_w(y_k)\ge\max(\bar\ell_k^2/(2\varsigma_i),\beta-\beta_k)$ and $\int_{\mathsf E_k}x_k^2\dd\beta\le C\varsigma_i\bar\ell_k^2$. If $k\in\mathcal H_i$, then $T_w(y_k)\ge\max(\bar\ell_k^2/\delta_*,\beta-\beta_k)$ on $\mathsf E_k$, and $\int_{\mathsf E_k}x_k^2\dd\beta\le C\delta_*\bar\ell_k^2$. By~\eqref{eq:sums} and the choice of $i$ the sum over $k$ is at most $C\varsigma_i\mathsf B$. Divide by $\abs{\mathsf E}$. By Markov's inequality~\eqref{eq:start2} holds for at least half of $\mathsf E$, a set of measure at least $\frac1{10}\varsigma_{\mathsf I}\mathsf B$.

\step{The other conditions.} The $w$ that are not good, or violate~\eqref{eq:start3}, have a $\blur$-measure $o(\mathsf B)$ in $\{\blur(w)\le\mathsf B\}$. For goodness this is $\int^w\blur/v^2\dd v=o(\blur(w))$. If~\eqref{eq:start3} fails for some $v\in[n,n+1]$, then $\blur(w)-\blur(v)$ and $\ell(w)^2$ are less than $Cn^{-4}$; if $w>n+2$, $\blur(w)$ is in $[\blur(n+1),\blur(n+1)+Cn^{-4}]$, and if $w\le n+2$, $\ell(w)^2\le Cw^{-4}$. Both sets have finite $\blur$-measure after summation over $n$. As $\mathsf B$ is arbitrary, the lemma follows.
\end{proof}
Let $w$ be such a level. By~\eqref{eq:start1} $T_w(u)\le e^{\delta_*(v-u)}T_w(v)$ for $u\le v$. On $[w-9,w]$ we have $\ell^2\le\delta_*T_w\le C_L\ell(w)^2$, and $\ell\ge e^{-9}\ell(w)$. Finally $\eta(w)\le C+Cw^2\ell(w)$ and $\ell(w)\ge c/w$ by~\eqref{eq:good}.

\step{The function $K$.} Let $T_0=L\ell(w)^2$, and $P_\tau(x)=c_d\,\tau^{-d/2}(1+\abs x^2/\tau)^{-1-d/2}$ for the kernels of~\cite[Section~H.13]{I}: positive, of mass one, with polynomial decay on the scale $\tau^{1/2}$. Cut $[v_-,w]$ into the \emph{blocks} $\{2^kT_0\le T_w<2^{k+1}T_0\}$, let $r_k$ be the supremum of $r$ over the $k$-th block and of the numbers $x_{k'}$ of the obstacles $k'$ of type F with $y_{k'}$ in this block, and $\tilde r_k=\max_j2^{-\abs{j-k}/4}r_j\le1$, where $j$ and $k$ run through the blocks that are met. On the $k$-th block we write $\tilde r=\tilde r_k$. Let
\[
K_v=G_{T_w(v)-T_0}*\Bigl(P_{T_0}+\sum_k\tilde r_k^2P_{2^kT_0}\Bigr),\]
\[A(v)=\frac{1+\abs{\log\tilde r}}{T_w(v)},\qquad Z(v)=\sup_{v_-\le v'\le w}e^{-\abs{v-v'}/8}A(v')\qquad(v_-\le v\le w).
\]
The first kernel spreads by the heat equation. The others are added in advance, to make up for the thinner tails of the heat kernel: they cost a bounded mass, because $\sum\tilde r_k^2$ is bounded.
\begin{lemma}[The kernel meets the standing conditions]\label{lem:kernel}
For $\delta_*$ small, with constants $C$ that do not depend on $\delta_*$ and $L$:
\begin{enumerate}
\item $K_v$ solves $u_v=-\ell^2\Delta u$, $\int K_v\le C$, and $\abs{\nabla^iK_v}\le CA^{i/2}K_v$ for $i\le4$;
\item $Z(v')\le e^{\abs{v-v'}/8}Z(v)$ and $A\le Z\le CA$;
\item $\y=\ell^2Z\le Cr(1+\abs{\log r})\le C\delta_*(1+\abs{\log\delta_*})$ and $\int\y^2\le C\int r^{3/2}\le C_L$;
\item if $k$ is used and of type \textup{F}, $y=y_k$ and $u=g_k+2\spr_k+6\le w$, then
\begin{equation}\label{eq:ZatF}
\ell_k^2Z(v)\le C\delta_*(1+\abs{\log\delta_*})\qquad(y-C_{\mathrm{win}}\log y\le v\le u);
\end{equation}
so \textup{(S2)} holds for this $Z$ if $\delta_*$ is small, and \textup{(S3)} holds.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The equation holds because $T_w'=-\ell^2$, and the bound for the derivatives is proved as in~\cite[Lemma~H.14]{I}, with $\tilde r$ in the place of $r$. Let $v$ be in the $k$-th block, $T_w=T_w(v)$ and $\tau=T_w-T_0$. In the terms with $2^jT_0\ge T_w/4$ differentiate $P_{2^jT_0}$. If $T_w\le4T_0$, these are all terms. Otherwise $\tau\ge\frac34T_w$, and for $\mathsf H\ge1$
\[
\abs{\nabla^iG_\tau}\le C(\mathsf H/\tau)^{i/2}G_\tau+Ce^{-\mathsf H/2}\tau^{-i/2}G_{4\tau} .
\]
Take $\mathsf H=4(1+\abs{\log\tilde r})$. The first part gives the claim. For $2^jT_0\le T_w/4$ we have $G_{4\tau}*P_{2^jT_0}\le CP_{T_w}$, the sum of the weights is bounded, and $K_v\ge\tilde r_k^2G_\tau*P_{2^kT_0}\ge c\tilde r^2P_{T_w}$. As $e^{-\mathsf H/2}\le\tilde r^2$, the second part is at most $CT_w^{-i/2}K_v$, with $C$ independent of $\delta_*$ and $L$. For the mass, $\sum\tilde r_k^2\le C\sum r_k^2$. In the $k$-th block choose a level $v$ at which $r$ is at least half of its supremum there. If $v\ge v_-+1$, then on $[v-1,v]$ we have $\ell\ge e^{-1}\ell(v)$ and $T_w\le eT_w(v)$, so $r\ge cr(v)$ there. These unit intervals have bounded multiplicity, since each meets at most two blocks. The blocks with $v<v_-+1$, at most two in number, contribute a constant. With~\eqref{eq:start2} $\sum r_k^2\le C\int r^2\dd v+\sum x_{k'}^2+C\le C$. Here $k'$ runs over the obstacles of type \textup{F}. Besides~\eqref{eq:start1} and~\eqref{eq:start2} only~\eqref{eq:mono} is used.

(2) Between $v$ and $v'$ $T_w$ changes by a factor at most $e^{\delta_*\abs{v-v'}}$, the number of the block by at most $\delta_*\abs{v-v'}/\log2+1$, and $\abs{\log\tilde r}$ by at most $\frac14\log2$ per block.

(3) follows from $r\le\tilde r\le1$ and~\eqref{eq:start1}.

(4) Let $k$ be used and of type F. If $v\le y$, let $j$ be the number of blocks between $v$ and $y$. Then $T_w(v)\ge2^{j-1}T_w(y)$ and $\tilde r(v)\ge2^{-j/4}x_k$, so
\[
A(v)\le C(1+\abs{\log x_k}+j)2^{-j}/T_w(y)\le C(1+\abs{\log x_k})/T_w(y).
\]
If $v>y$, then $\int_y^u\ell^2\le e^{-\frac14C_6y^{1/3}}\ell_k^2\le\frac12T_w(y)$ by~\eqref{eq:gap2}, where $u\le y^+$, whatever the length of a zone. So $\frac12T_w(y)\le T_w(v)\le T_w(y)$, and the same bound holds. As $Z\le CA$, $\ell_k^2Z(v)\le Cx_k(1+\abs{\log x_k})$, and $x_k\le e^2\delta_*$.

Let $k$ be used and of type Z, with zone $[b,H]$. As $\ell\le e^{-\xi v}$ in the zone, $T_w(b)-T_w(v)\le Ce^{-2\xi b}$ for $b\le v\le H$, and $T_w(b)\ge cb^{-4}$ by~\eqref{eq:start3}. So $T_w(v)\ge\frac12T_w(b)$ for $b\le v\le g_k+2\spr_k+6$, a level below $H$, whatever the length of the zone. For $b-2C_1\log b\le v\le b$ we have $T_w(b)\le T_w(v)\le b^{C\delta_*}T_w(b)$. So all these $v$ are within $C\log b$ blocks of $b$, and $\tilde r(v)\ge b^{-C}r(b)=b^{-C}e^{-2\xi b}/T_w(b)$. Hence $A(v)\le C(b+\abs{\log T_w(b)})/T_w(b)\le Cb^5$, as $\abs{\log T_w}/T_w\le C$ for $T_w\ge1$; and $Z\le CA$.
\end{proof}
For a finite positive measure $\nu$ on $\R^d$ let
\[
\uh(v,\cdot)=4+K_v*\nu .
\]
By Lemma~\ref{lem:kernel} it is a profile with this $Z$, since the derivatives of the constant $4$ vanish. The constant $C_*$ does not depend on $\delta_*$, and $z_0$ and $c_\sharp$ are as small as we like for small $\delta_*$. As $K_v$ has a bounded mass,
\begin{equation}\label{eq:meanprofile}
\int_{B_{2R}}\uh(v,x)\dd x\le C\bigl(R^d+\nu(\R^d)\bigr).
\end{equation}

\step{\textup{(S1)} at regular levels.} Let $R_n=\sup_{I_n}r$ and $\abs{x-x'}\le10\rho_n$, where $\rho_n^2=(\KK/c_1)^2(\log n)^2\sup_{I_n}\ell^2$.

\emph{If $T_w$ changes by a factor at most $2$ on $I_n$}, then $I_n$ meets at most two blocks, $\tilde r\ge cR_n$ on $I_n$, $\abs{\nabla\log\uh}\le C((1+\abs{\log R_n})/T_w)^{1/2}$ and $\sup_{I_n}\ell^2\le2R_nT_w$ on $I_n$. So $\log\uh$ varies by at most $C(\KK/c_1)(R_n(1+\abs{\log R_n}))^{1/2}\log n$, which is at most $\frac18\spr_n$ for small $\delta_*$.

\emph{If $T_w$ changes by more}, then $\int_{I_n}r\ge\log2$, so $R_n\ge c/\log n$. As $T_w$ changes at most by the factor $n^{C\delta_*}$, $\tilde r\ge cn^{-C\delta_*}/\log n$ and $\abs{x-x'}^2/T_w\le C_{\KK}n^{C\delta_*}(\log n)^2$. We use the kernels directly. The terms of $K_v$ with $2^jT_0\ge T_w/4$ are bounded above and below by multiples of kernels of the type $P_\sigma$ with $\sigma\ge cT_w$, for which $P_\sigma(z)\le C(1+\abs{z-z'}^2/T_w)^{1+d/2}P_\sigma(z')$. The sum of the other terms is at most $CP_{T_w}(z)\le C(1+\abs{z-z'}^2/T_w)^{1+d/2}P_{T_w}(z')$, and $K_v(z')\ge c\tilde r^2P_{T_w}(z')$. So $\log\uh$ varies by at most $C\delta_*\log n+C_{\KK}\log\log n$, which is at most $\frac18\spr_n$ again.

So $\uh$ satisfies all the standing conditions.

\subsection{First arrivals as the masses of the profile}\label{sec:arrivals}
Let $w$ be as in Lemma~\ref{lem:start}, $t=e^w$, $s=t^{-\kappa'}$ with a small $\kappa'>0$, $D=A_t\cap Y_R$, and $\lambda$ uniform on $\cO(D)$. As in the application after~\cite[Lemma~H.12]{I} divide space into cubes $\mathsf q$ of side $c_0'\ell(w)$, with centers $x_{\mathsf q}$ and a small constant $c_0'$. Let $\mathsf B_{\mathsf q}$ and $\mathsf C_{\mathsf q}$ be the sets of the events of $X$ over $\mathsf q$ with $w-6\le v\le w-5$ and with $w-3\le v\le w$. Call $\mathsf q$ \emph{defective} if $\mathsf B_{\mathsf q}$ has less than half of its mean number of points, or if a box of $\mathsf q\times[w-3,w]$ contains no event; here $\mathsf q\times[w-3,w]$ is divided into at most $C_L$ boxes whose sides, in conformal time and in space, are between $\frac12(c_0')^2\ell(w)$ and $(c_0')^2\ell(w)$. This has probability at most $\exp(-e^{cw})$; recall that $\ell(w)/C\le\ell\le C_L\ell(w)$ on $[w-9,w]$. Let
\[
U_{\mathsf q}=\begin{cases}1/s&\text{if $\mathsf q$ is defective,}\\0&\text{if $\mathsf q$ is not defective and }\mathsf C_{\mathsf q}\cap D=\varnothing,\\\min\bigl(1/s,\max_{\mathsf C_{\mathsf q}\cap D}1/\lambda_y\bigr)&\text{otherwise.}\end{cases}
\]
If an event of $\mathsf C_{\mathsf q}$ has a small label, so do all the events of $\mathsf B_{\mathsf q}$, which are in its past, and there are about $t\ell(w)^d$ of them. This is why there are few such cubes. In fact, if $\mathsf q$ is not defective and $\mathsf C_{\mathsf q}\cap D\ne\varnothing$, then $\mathsf B_{\mathsf q}\subset D$. If an event of $\mathsf B_{\mathsf q}$ is comparable to one of $\mathsf B_{\mathsf q'}$, the two cubes are at distance at most $\int_{w-6}^{w-5}\ell\le C_L\ell(w)$. So the cubes can be colored periodically with $C_L$ colors such that no event of $\mathsf B_{\mathsf q}$ is comparable to one of $\mathsf B_{\mathsf q'}$ if $\mathsf q\ne\mathsf q'$ have the same color. In a finite ordered set $D$ let every element of $B_i$ precede every element of $C_i$, let no element of $B_i$ be equal or comparable to one of $B_j$ for $i\ne j$, and let $\lambda_i$ be the smallest label in $C_i$ (one, if $C_i$ is empty). Then $\E\sum_i\abs{B_i}/\lambda_i\le\abs D$ by~\cite[Lemma~H.12]{I}: the sets $B_i$ have to share the elements of $D$. We apply this lemma, truncated as there, for each color, with $\ell(w)^d\le C_Lt^{-1}\abs{\mathsf B_{\mathsf q}}$, and add. For the sum over the cubes that meet $B_{2R}$ this gives
\[
\E\sum_{\mathsf q}U_{\mathsf q}\ell(w)^d\le C_L\,\frac{\E\abs D}t+R^de^{-e^{cw}/2}\le C_LR^d .
\]
Let $\nu=C_L'\sum_{\mathsf q}U_{\mathsf q}\ell(w)^d\delta_{x_{\mathsf q}}$, the sum being over these cubes. So the mean of~\eqref{eq:meanprofile} is at most $C_LR^d$. Because of the truncation at $1/s$, $U$ depends on $\lambda$ only through $\max(\lambda,s)$, and on $X,D$. So the profile is known when the labels above $s$ and the set $A_s(D)$ are known.

Let $v_+=w$ and $W=Ve^{\w}/(t\Theta\uh)$ for $v_-\le v\le w-1$, $W=0$ for $v<v_-$; for a point $z$ of a level above $w-1$ let $W(z)$ be the supremum of $W$ over the points of levels at most $w-1$ in its past. So $W$ is nondecreasing.
\begin{lemma}[The top levels respect the barrier]\label{lem:top}
Let $R$ be large, depending on $w$. All $p\in D$ with $v_p\ge w-3$ and $W(p)>s/2$ satisfy $\lambda_p\ge2W(p)$.
\end{lemma}
\begin{proof}
At the levels in $[w-3,w]$ we have $\uh(v,x)\ge16U_{\mathsf q}$ if $\dist(x,\mathsf q)\le C_L\ell(w)$ and $\mathsf q$ meets $B_{2R}$, for $C_L'$ large. For large $R$ this is so for all cells used below, since they are at distance at most $C_L\ell(w)$ from a place of $Y_R$ of a level in $[w-3,w]$, and such places are over $B_R$ if $w$ is late. This place is $p$ itself, or, if $v_p>w$, the point $p_1$ below, which is in $Y_R$ because $Y_R$ is past-closed. Indeed $T_w(v)-T_0\le C_L\ell(w)^2$ at these levels. The kernel $K_v$ dominates $G_{T_w(v)-T_0}*P_{T_0}$, a function of mass one on the scale $T_0^{1/2}$, so that $K_v(x)\ge c_LT_0^{-d/2}$ for $\abs x\le C_L\ell(w)$. As $V\le t$ at these levels, $W\le1/(8U_{\mathsf q})$ there if $U_{\mathsf q}>0$.

Let $v_p\le w-1$, with $p$ over $\mathsf q$. If $U_{\mathsf q}=1/s$, then $W(p)\le s/8$. Otherwise $U_{\mathsf q}\ge1/\lambda_p$ and $W(p)\le\lambda_p/8$.

Let $v_p>w-1$, and let $z'\preceq p$ with $v_{z'}\le w-1$ nearly attain the supremum. We may suppose $v_{z'}\ge w-2$, or replace $z'$ by the point of the level $w-1$ on the segment to $p$. If $v_p\le w$, then $p$ itself is in $\mathsf C_{\mathsf q}$ with $\dist(x_{z'},\mathsf q)\le C_L\ell(w)$, and we argue as before. If $v_p>w$, let $p_1$ be the point of the segment at the level $w$. One of the boxes above, of levels in $[w-1,w]$, over a cube $\mathsf q''$ at distance at most $C_L\ell(w)$ from $x_{z'}$, is in the past of $p_1$. If $\mathsf q''$ is defective, $W(z')\le s/8$. Otherwise the box contains some $y\in X$. As $y\preceq p$, we have $y\in D$ and $\lambda_y\le\lambda_p$, so $W(z')\le\max(s,\lambda_y)/8$.
\end{proof}
\subsection{One long step down}\label{sec:onestep}
We go in one step from $t=e^w$ to $st=t^{1-\kappa'}$, with Section~\ref{sec:cells} for $y=w$, $w_c=w-3$ and $K_1=0$. The objects $\nu,\uh,W$ of Section~\ref{sec:arrivals} are fixed by the labels of the points of levels at least $w-3$, which are not in $I$. Let $\kappa'\ll\delta$. By Lemma~\ref{lem:goodobst} no jump of $\Theta$ is between the levels $y_1=(1-\delta_1)w$ and $w-3$.
\begin{lemma}[One long step respects the barrier]\label{lem:onestep}
The mean number, per unit volume, of the $x\in D$ with $v_x<w-3$ and $W(x)\ge\lambda_x+6s$ is at most $e^{-c\delta w}t$.
\end{lemma}
\begin{proof}
The low points have density at most $Ce^{y_1}$. Let $Q$ be good.

\step{The comparison function.} Let $F=(1-\cN^{-5\varepsilon})W$ and
\[
\tilde\theta=\max\bigl(\theta,\ F-2(1-c_Q)-s\bigr).
\]
The function $\theta$ of a code satisfies~\eqref{eq:gradtheta}. On $\reg$ $W\le e^{-2}$. The $10\alpha$-neighborhood of $\reg$ is between the levels $y_1-1$ and $w-2$, since $\alpha$ is much smaller than the time between two levels at distance $\frac12$ there; on it $W\le e^{-1}$.

\emph{Condition~\eqref{eq:below}.} Let $F-2(1-c_Q)-s>0$ at a point $z$ of the neighborhood. So $c_Q(z)>\frac12$ and $W(z)>s$. Let $p\in D\setminus I$, $p\succeq z$. If $v_p\ge w-3$, then $W(p)\ge W(z)>s$, and $\lambda_p\ge2W(z)$ by Lemma~\ref{lem:top}. If $v_p<w-3$, then $c_Q(p)=0$; but $c_Q$ falls from $\frac12$ to $0$ along a causal segment only in a time at least $c_\vartheta r$, while the levels from $y_1-1$ to $w-2$ last at most $C$ in all, so this is impossible. Hence $F-2(1-c_Q)-s\le\frac12B'$ at $z$.

\emph{Gradient.} Where $W>s$, $\abs{\nabla W}\ge cs/\ell\ge\cN^{-C\kappa'}$, $\abs{\nabla_xW}\le\frac15W_\eta$ and $\abs{\nabla c_Q}_e\le C\cN^{-\delta}$. So $\tilde\theta$ is as Lemma~\ref{lem:cell} requires.

\step{Gain of volume.} Let $\Omega=(F-2(1-c_Q)-s-\theta)^+$ on $\reg$. For future timelike vectors $\mathsf u,\mathsf v$ we have $\log\abs{\mathsf v}\le\log\abs{\mathsf u}+(\mathsf v-\mathsf u)\cdot Y_{\mathsf u}$, where $Y_{\mathsf u}=(\mathsf u_\eta,-\mathsf u_x)/\abs{\mathsf u}^2$. With $\mathsf u=\nabla F$ and an expansion of $\log\abs{\nabla F+2\nabla c_Q}$ to second order,
\begin{align*}
\cN^{1-\delta_3/2}\ge S[\tilde\theta]-S[\theta]&=\int_{\Omega>0}\log\frac{\abs{\nabla F+2\nabla c_Q}}{\abs{\nabla\theta}}\dd\mu\\
&\ge\int_{\reg}\nabla\Omega\cdot Y_F\dd\mu-C\int_{\Omega>0}\frac{\abs{\nabla c_Q}_e^2}{\abs{\nabla F}^2}\dd\mu .
\end{align*}
The last term is at most $\cN^{-2\delta+C\kappa'}\cN\abs Q$.

\step{Integration by parts.} We integrate on the vertical fibers and with the formula for graphs, as in the proof of~\cite[Lemma~6.1]{I}. The field $\vr Y_F$ is Lipschitz between the jumps of $\Theta$, and there is none above $y_1$; where the two faces of $\reg$ coincide, so do their gradients almost everywhere, and the fluxes cancel. So $\int\nabla\Omega\cdot Y_F\dd\mu=-\int\Omega\dv(\vr Y_F)$ plus boundary terms. The term of the upper face is nonnegative. Where $c_Q=0$, $\Omega=0$. On the lower face $W\le Ce^{y_1-w}=Ce^{-\delta_1w}<s$, as $\kappa'<\delta_1$, so $\Omega=0$. Finally $-\dv(\vr Y_F)\ge\frac12p\vr/((1-\cN^{-5\varepsilon})W)\ge w^{-2}\vr$, since $Y_F=Y_W/(1-\cN^{-5\varepsilon})$, $W\le1$ and $C_\Theta$ is large. Together
\[
\int_{\reg}\Omega\dd\mu\le w^2\bigl(\cN^{1-\delta_3/2}+C\cN^{-2\delta+C\kappa'}\cN\abs Q\bigr)\le\cN^{-\delta}\,\cN\abs Q .
\]

\step{Counting.} By Lemma~\ref{lem:uniform}(e) $\theta$ may be replaced by $\tau_\lambda$. The function $U=\max(F-2(1-c_Q),s)$ is nondecreasing, since $\nabla F+2\nabla c_Q$ is future timelike where $W>s$, and $(U-s-\tau_\lambda)^+=(F-2(1-c_Q)-s-\tau_\lambda)^+$. So Lemma~\ref{lem:uniform}(d) with $\varepsilon'=s$ shows that the number of $x\in\reg$ with $c_Q(x)=1$ and $\lambda_x\le W(x)-5s$ is at most $\cN^{-\delta/2}\cN\abs Q$. On the set of small conditional probability, and for cubes that are not good, we count the points of levels less than $w-3$; by the Cauchy--Schwarz inequality this contributes at most $\cN^{-\delta_1/3}e^w$ per unit volume. The sets $\{c_Q=1\}$ of a bounded number of shifted families of cubes cover the layer.
\end{proof}

\subsection{Few births stay at the top}\label{sec:stay}
\begin{lemma}[Few births stay at the top]\label{lem:stay}
Let $t'=st$. Then $\dens(A_{t'}\cap\{v\ge w-3\})=o_w(1)\,t'$.
\end{lemma}
\begin{proof}
Let $P$ be the set of the $x\in X$ with $x\preceq p$ for some $p\in A_{t'}$, $v_p\ge w-3$. Let $\rho_0>0$ and $x\in P$ with $\eta_x\ge-\rho_0$. If $v_x\ge w-4$ put $p_1=x$; otherwise let $p_1$ be the point of the level $w-4$ on the causal segment from $x$ to $p$. In both cases $p_1\preceq p$, $p_1$ is over a cube $\mathsf q$ of side $c_0'\ell(w)$ at distance at most $\eta(w)+\rho_0$ from $x$, and the points of $X$ over $\mathsf q$ at the levels $[w-8,w-7]$ are in the past of $p_1$, so in $A_{t'}$. Unless $\mathsf q$ is defective, now for these levels, there are at least $ce^w\ell(w)^d$ of them. So for a given $\mathsf q$ this happens with probability at most $Ct'e^{-w}+e^{-e^{cw}}$. For a unit cube $Q$ there are at most $C_{\rho_0}w^C$ cubes $\mathsf q$ within this distance. So $P$ has a point over $Q$ with $\eta\ge-\rho_0$ with probability at most $C_{\rho_0}w^C(e^{-\kappa'w}+e^{-e^{cw}})\to0$.

We conclude as at the end of the proof of~\cite[Lemma~H.8]{I}. The set $P$ is past-closed in $X$. The density of the elements of $P$ born before the time one is at least $\dens(A_{t'}\cap P)/t'$, which is at least $\dens(A_{t'}\cap\{v\ge w-3\})/t'$. With $N_1(Q)$ the number of births before the time one over $Q$, it is at most
\[
\E\bigl[N_1(Q);\ P\text{ has a point over }Q\text{ with }\eta\ge-\rho_0\bigr]+\int_{\eta<-\rho_0}\vr\dd\eta,
\]
which tends to zero if first $w\to\infty$ and then $\rho_0\to\infty$.
\end{proof}

\subsection{Down to the given time}\label{sec:toh}
Let $D_0=\{x\in A_s(D):v_x<w-3,\ W(x)\le7s\}$, a down-set of $X$. By Lemmas~\ref{lem:onestep} and~\ref{lem:stay} and $A_s(D)\subset A_{t'}$, the mean of $\abs{A_s(D)\setminus D_0}$ is at most $o_w(1)t'\abs{B_R}$. Given $X$, $D$, $A_s(D)$ and the labels above $s$, the profile $\uh$ is fixed, so $D_0$ is, and the labels on $A_s(D)$, divided by $s$, are uniform. Take a new labeling $\lambda^\circ\sim\cO(D_0)$, coupled with them by Lemma~\ref{lem:compare}(1). Let $h'=e^{-i}t'$ be the number of this form in $[h,eh)$. So $A_{h'/t'}(D_0)$, formed with $\lambda^\circ$, is contained in $A_{h'/t}(D)$, and the mean of the difference is $(h'/t')\E\abs{A_s(D)\setminus D_0}=o_w(1)h\abs{B_R}$.

We apply Proposition~\ref{prop:down} to $\lambda^\circ$, with $v_+=w$ and $N_0=7t'$. Then $W_0=Wt/N_0\le1$ on $D_0$. As $\uh\ge4$, $W_0\le1$ for $v\le\log N_0$, so $n_0(x)\ge(1-\kappa')w\ge(1-\xi/8)w$, and by Lemma~\ref{lem:goodobst} no used obstacle is near. The standing conditions were checked in Section~\ref{sec:kernel}. We go down $i$ steps, to the time $h'$. In~\eqref{eq:down} the mean of $\int\uh$ is at most $C_LR^d$ by~\eqref{eq:meanprofile}, so the first term gives a loss of at most $C_L\sum_mw_m$ times $hR^d$. As $N_i\ge7h$, the second one is at most $CR^d\exp(-(ch)^c)$, which is less than $C(\log h)^{-c}hR^d$, and the last one is $o(R^d)$. By Lemma~\ref{lem:separation} $\sum y_k^{-1/7}\log y_k$ over the $k$ with $y_k\ge\frac12\log h$ is at most $C(\log h)^{-c}$. The result is: \emph{for large $R$ the mean number of births before $h'$ over $B_R$ that are not in $\cK=\cK_i$ is at most $[C(\log h)^{-c}+o_w(1)]h\abs{B_R}$, and $N_i\le C_{\mathrm f}h$ with an absolute constant $C_{\mathrm f}$.}

\subsection{From most places to all places}\label{sec:endmass}
Fix $M,y,K,h$. We let $R\to\infty$, and then $w\to\infty$ along the levels of Lemma~\ref{lem:start}. The levels below $y$ are now fixed.

\step{The profile becomes flat.} We have $T_w(v)\to\infty$ and $(1+\abs{\log\tilde r})/T_w\to0$ uniformly for $v\le y$, so $\abs{\nabla\log\uh(v,\cdot)}\to0$. As $\uh_v=-\ell^2\Delta\uh$, $\uh$ varies by a factor $1+o_w(1)$ in $v\in[v_-,y]$ too. All this is for $v\ge v_-$, where the profile is defined.

\step{Places with a low profile.} Let $\bar C$ be a bound for $e^{1/50}\sup\Theta$ that depends on $L$ but not on $w,M$; there is one, because the bounds for the integrals and for the sum of the jumps that give $\Theta$ are uniform in $w$. Let $\mathsf G$ be the random set of the places $x$ such that $\uh(v,x')\le M/(4C_{\mathrm f}\bar C)$ for $v_-\le v\le y$ and $\abs{x'-x}\le\rho'$. By~\eqref{eq:meanprofile}, Chebyshev's inequality and the flatness, the proportion of such places is in mean at least $\frac34-o_w(1)$, for every fixed $\rho'$, if $M\ge M_0=32C_{\mathrm f}\bar CC_L$.

Let $\abs{x-x''}\le\rho'$ for some $x''\in\mathsf G$. Then the bound for $\uh(v,x)$ holds, and this is all that is used of $x$. The final local level $n_i(x)$ is between $\log h$ and $\log(CMh)\le y-C$. It is not in $[f_k-1,g_k)$ for any used $k$, by Lemma~\ref{lem:goodobst} for the good level $y$: either $g_k\le(1-\xi/5)y<\log h-1$, as $\log h\ge(1-\xi/8)y$, or $f_k\ge y-C_8-1>\log(CMh)+1$. We claim that over $x$ the set $\cK$ is $\{W_i\le1\}$. As $\log\uh$ varies by $o_w(1)$ on balls of radius $\rho_k$ for the finitely many $k$ with $y_k\le2y$, the proof of Lemma~\ref{lem:excess} with $o_w(1)$ in place of $\frac18\spr$ shows that an excess for such a $k$ would need $n_i(x)\ge f_k-1-o(1)$. For $y_k>2y$ it would need $n_i(x)\ge f_k-\spr_k$, which is false since $n_i(x)<y$. So over $x$ all points of $\cK$ satisfy $V\le e^{n_i(x)}$, and by the equation $W_i(n_i(x),x)=1$ this is $N_i\Theta\uh e^{-\w}\le Mh$, taken at the level $n_i(x)$. This holds over the whole ball of radius $\rho'$ around every place of $\mathsf G$.

\step{From most places to all.} Let $Q_h$ be the density of $\{x\in A_h:V(x)>CMh\}$, and $\mathsf Z(x)$ the number of its points over $B(x,\rho')$ divided by $\abs{B(x,\rho')}$. By ergodicity $e_{\rho'}:=\E\abs{\mathsf Z(0)-Q_h}\to0$ as $\rho'\to\infty$. In $\int_{B_{R-\rho'}}\one_{\mathsf G}(x)\mathsf Z(x)\dd x$ only lost births are counted, each with a weight at most one, because $A_h\subset A_{h'}$, besides the births before $h'$ over $B_R$ outside $Y_R$, which are $o(R^d)$ in mean. As $\E[\one_{\mathsf G}(x)\mathsf Z(x)]\ge Q_h\Pb(x\in\mathsf G)-e_{\rho'}$, without any independence of $\mathsf G$ and $\mathsf Z$, the density of the lost births is at least $(\frac34-o_w(1))Q_h-e_{\rho'}$, where $o_w(1)$ depends on $\rho'$. Let first $w\to\infty$ for fixed $\rho'$, and then $\rho'\to\infty$. So $Q_h\le2C(\log h)^{-c}h$.\qed

\section{A deficit would leave too few births, so there is only one law}\label{sec:conclusion}
Let $T,T'$ be ergodic births of rate one, and let $y_j,\omega_j,K_j,s^{(j)},t_j,\blur_j$ be as in Proposition~\ref{prop:flat}.
\begin{proposition}[No deficit at the common times]\label{prop:nodeficit}
For $T$ and for $T'$, as $j\to\infty$,
\begin{equation}\label{eq:nodeficit}
\E(1-F_{t_j}(0))^+\longrightarrow0 .
\end{equation}
In particular the densities of $\{V\le t_j\}\setminus\{T\le t_j\}$ and of $\{V\le t_j\}\setminus\{T'\le t_j\}$ are $o(t_j)$.
\end{proposition}
So for large $j$ the points below $\{V=t_j\}$ are almost all born before $t_j$, and Proposition~\ref{prop:criterion} applies. The second statement follows from the first: by Lemma~\ref{lem:entropy}(1) with $c=1$ the density of $\{V\le t_j\}\setminus A_{t_j}$ is $t_j\E(1-F_{t_j}(0))^++o(t_j)$. We prove~\eqref{eq:nodeficit} for $T$; the argument for $T'$ is the same.

\emph{Idea.} By flatness $F_{t_j}$, cut off at $1/M$ and $M$, is close to its own smooth weighted mean on a scale much larger than $\blur_j^{1/2}$. We take this local mean $u^0$ as the profile. Let $\Lambda$ be its smoothing length. Over the entire descent the heat equation changes this profile only by a factor $1+o(1)$, uniformly, since $\blur_j/\Lambda^2\to0$. So the way down shows that the births before a much earlier time $h'$ satisfy $V\le h'u^0$, up to a small relative error and a set of small relative density. Over a large cube the number of births before $h'$ per unit volume is close to $h'$ in $L^1$, and the number of events with $V\le c$ is close to $c$. So if $u^0$ stayed below one, by a fixed amount and with a probability bounded from below, there would be too few events for these births.

\subsection{The local mean of the front as a profile}\label{sec:frontmean}
Fix $M\ge2$, so large that Proposition~\ref{prop:mass} applies with a constant multiple of $M$ in place of $M$, and write $t=t_j$, $\omega=\omega_j$. Let $[F]_M=\min(\max(F,1/M),M)$. The function $\varphi_M$ is nondecreasing and has derivative one on $[1/M,M]$, so $\abs{[F]_M-[F']_M}\le\abs{\varphi_M(F)-\varphi_M(F')}$. Let $\mathsf D_j(z)=\E\abs{\varphi_M(F_t(z))-\varphi_M(F_t(0))}$. By stationarity $\mathsf D_j(z)\le\mathsf D_j(x)+\mathsf D_j(x-z)$. For $\abs z\le\frac12\omega \blur_j^{1/2}$ take the mean over $\abs x\le\frac12\omega \blur_j^{1/2}$. With~\eqref{eq:flat} this gives
\begin{equation}\label{eq:flatM}
\sup_{\abs z\le\frac12\omega \blur_j^{1/2}}\E\bigl|[F_t]_M(z)-[F_t]_M(0)\bigr|\longrightarrow0\qquad(j\to\infty).
\end{equation}
Let $\Lambda=(\omega \blur_j)^{1/2}$, let $k_1(x)=c_d\exp(-(1+\abs x^2)^{1/2})$ with integral one, and put
\[
u^0=\Lambda^{-d}k_1(\cdot/\Lambda)*[F_t]_M\in[1/M,M],\qquad v_+=y_j,\qquad\uh(v,\cdot)=G_{\blur(v_+)-\blur(v)}*u^0 .
\]
The derivatives of $\log k_1$ are bounded, so $\abs{\nabla^iu^0}\le C\Lambda^{-i}u^0$ for $i\le4$, and the same holds for $\uh$. As $\blur_j/\Lambda^2=1/\omega\to0$, we have $\uh=(1+o(1))u^0$ uniformly. Since $\omega \blur_j^{1/2}/\Lambda=\omega^{1/2}\to\infty$, \eqref{eq:flatM} and the decay of $k_1$ give
\begin{equation}\label{eq:localmean}
\E\bigl|[F_t]_M(0)-u^0(0)\bigr|\longrightarrow0 .
\end{equation}

\step{The conditions on the profile.} The function $\uh$ is a profile with the constant $Z=C\Lambda^{-2}$. Indeed $\ell^2\le C\blur_j$ at the levels at most $y_j$, so $\y\le C/\omega\to0$, and $\int\y^2\le C\Lambda^{-4}\blur_j^2\to0$. On a ball of radius $10\rho_n$ the function $\log\uh$ varies by at most $C(\KK/c_1)\omega^{-1/2}\log n$, which is at most $\frac18\spr_n$ for large $j$. This is (S1). Moreover $\ell_k^2Z\le C/\omega$, which gives (S2), and $Z\to0$, which gives (S3).

\step{The first set.} Let $D_0=A_t\cap\{V\le tu^0\}\cap Y_R$. It is a down-set of $X$. At the levels in $[\log(t/M),\log(Mt)]$ the function $V/u^0$ increases along causal curves, because $\abs{\nabla\log u^0}\le C\Lambda^{-1}$ and $\ell/\Lambda\to0$; every point of a lower level satisfies $V\le tu^0$, and no point of a higher level does.

\emph{The density of $A_t\setminus\{V\le tu^0\}$ is $o(t)$.} First, $\dens\{x\in A_t:V>Mt\}=o(t)$ by Proposition~\ref{prop:mass}, with $y=y_j$ and $K=K_j+1-\log s^{(j)}$. Second, Lemma~\ref{lem:entropy}(1) with $c=M$ gives $\dens(A_t\cap\{V\le Mt\})=t\,\E\min(F_t(0),M)+o(t)$, and
\[
\dens(A_t\cap\{V\le tu^0\})=t\,\E\min(F_t(0),u^0(0))+o(t)
\]
by the same comparison of measure and number, although $u^0$ depends on $X$ and $T$, because Lemma~\ref{lem:uniform}(c) is uniform over the past-closed sets in a box that is fixed before $X$. We take the following boxes. In the unit of length $\mathsf u=y_j^2\ell(y_j)$ of Section~\ref{sec:cells}, with $\cN=e^{y_j}\mathsf u^d$ and $\delta$ as there, let $Q$ be a cube of side $\cN^\delta$, and let $R'$ be the region between the heights
\[
\frac{\eta((1-\xi/6)y_j)}{\mathsf u}+\dist(x,Q)\qquad\text{and}\qquad\frac{\eta(y_j)}{\mathsf u} .
\]
Its upper face is horizontal, its duration is at most $C$ by~\eqref{eq:good}, and it is tame for the same reasons as in Section~\ref{sec:cells}. We compare on $R'$ the measure and the number of points of the intersection of $\{V\le tu^0\}$ with the past-closed region generated by $A_t$. At these levels both sets are past-closed, so the intersection has the form asked for in Lemma~\ref{lem:uniform}(c); its points in $X$ are those of $A_t\cap\{V\le tu^0\}$, and over a place $x$ the volume below it is $t\min(F_t(x),u^0(x))$. Divided by $t\mathsf u^d\abs Q$, the levels below $(1-\xi/6)y_j$ contribute at most $C\,e^{(1-\xi/6)y_j}/t$ in mean, the part of $R'$ that is not over $Q$ at most $C_M\cN^{-\delta}$, the comparison at most $C\,(e^{y_j}/t)\cN^{-\varepsilon/4}$, and the exceptional event, by the Cauchy--Schwarz inequality, at most $C\,(e^{y_j}/t)\exp(-\frac12\cN^{1/5})$. As $e^{y_j}/t=e^{K_j+1}/s^{(j)}\le e^3y_j$, all this tends to zero. As $1/M\le u^0\le M$, the difference of the two densities is at most $t\,\E([F_t]_M(0)-u^0(0))^++o(t)=o(t)$ by~\eqref{eq:localmean}.

\subsection{The local mean still bounds the births at an early time}\label{sec:second}
We apply Proposition~\ref{prop:down} with $\delta_u=1/(2M)$, given $X$, $D_0$ and $\uh$. As $M$ is fixed first, we may take $L_*$ large depending on $M$; the level $y'$ below is chosen after $L_*$. At the levels of $[\log(t/M),\log(Mt)]$ the log correction $\w$ is $o(1)$ by Lemma~\ref{lem:clock}, as $\Ee\to0$ there, and $\Theta$ varies by a factor $1+o(1)$. So $W_0\le1$ on $D_0$ for a suitable $N_0=(1+o(1))t/\Theta(\log t)$. The local levels at the start are in $[(1-\xi/8)y_j,y_j-C]$, so the hypothesis on $n_0$ holds by Lemma~\ref{lem:goodobst}. Let $h=e^{y'-K'}$ with a fixed good level $y'$ and $K'=C(M)$. The final time is the number $h'=e^{-i}t$ in $[h,eh)$; it depends on $j$. Let $y'$ be so large that the final local levels are in $[(1-\xi/8)y',y'-10]$. We let first $j\to\infty$, and $y'\to\infty$ at the end.

Over every place $\cK_i$ is $\{W_i\le1\}$ at the end. This is shown as in Section~\ref{sec:endmass}, with $y'$ in place of $y$, as $\abs{\nabla\log\uh}\to0$ when $j\to\infty$. Here all final local levels are at most $y'-10$, and $C_8=8$. So for the used $k$ with $f_k\ge y'-C_8-1$ no $x'$ has $n_i(x')\ge f_k$, and for those with $g_k\le(1-\xi/5)y'$ all $n_i(x')\ge g_k$.

\emph{Constants.} Over $x$ the points of $\{W_i\le1\}$ satisfy $V\le e^v=N_i\Theta(v)\uh(v,x)e^{-\w(v,x)}$, where $v=n_i(x)$ is the final local level. There the number $N_i\Theta(v)e^{-\w(v,x)}/h'$ is at most the product of $1+o_j(1)$, of the factors $1+C_{\mathrm{step}}(\log N_m)^{-2}$ of the steps, of $\Theta(v)/\Theta(\log t)$, and of $e^{-\w(v,x)}$. The logarithm of $\Theta(v)/\Theta(\log t)$ is the integral of $p$ over $[v,\log t]$ plus the sum of the jumps of $\log\Theta$ in this interval. By Lemma~\ref{lem:goodobst}, for the good levels $y'$ and $y_j$, these jumps belong to obstacles with $[f_k,g_k]\subset[v,\log t]$, and the jumps of such an obstacle add up to at most $Cy_k^{-1/20}$. Finally $\abs\w\le C\Ee$ at the level $v$, by Lemma~\ref{lem:clock}. Now $\log N_m$, $v$ and these $y_k$ are at least $\log h-C_M$. So all this is bounded by tails of convergent sums and integrals, those of $m^{-2}$, $\hk_1$ and $y_k^{-1/20}$, and by the values of $v^{-2}$ and $\hk_1$ at levels at least $\log h-C_M$, up to terms that contain $\y$ and tend to zero with $j$. So the product is at most $1+\epsilon_h+o_j(1)$, where $\epsilon_h$ depends on $h$ and $M$ only and $\epsilon_h\to0$ as $h\to\infty$. The loss in~\eqref{eq:down} is at most $C_M\sum w_m$ times $hR^d$, up to terms that vanish in the limit and the term $CR^d\exp(-(\delta_uN_i)^c)$, since $\uh\le2M$; as $N_i\ge ch$, this term is at most $\epsilon_hhR^d$ if $\epsilon_h$ is chosen accordingly. We obtain:
\begin{quote}
\emph{All births before $h'$, up to a set of density at most $(\epsilon_h+o_j(1))h'$, satisfy $V\le(1+\epsilon_h+o_j(1))\,h'\,u^0$.}
\end{quote}
The exceptional births are of three kinds: those lost on the way; those in $A_{h'/t}(A_t\cap Y_R)$ but not in $A_{h'/t}(D_0)$, whose density is $(h'/t)\,o(t)=o_j(1)h'$ by Lemma~\ref{lem:compare}(1); and those not in $A_{h'/t}(A_t\cap Y_R)$, whose density is zero by~\eqref{eq:return}.

\subsection{With a deficit, the early births would be too few}
Limits are taken in this order: first $R\to\infty$, then $j\to\infty$, then the side $\rho'$ of a cube, then the early time $h$, and at last the cut-off $M$.

Let $\mathsf q$ be the cube of side $\rho'$ centered at $x$. The number of births before a time $u$ over $\mathsf q$, divided by $\abs{\mathsf q}$, tends to $u$ in $L^1$ as $\rho'\to\infty$, because $T$ is ergodic of rate one, and uniformly for $u\in[h,eh]$, because this number and $u$ increase with $u$ and $h$ is fixed. Let $e(\rho')\to0$ bound the $L^1$-distance for all these $u$; so it does for $u=h'$, for every $j$. The number of the points of $X$ over $\mathsf q$ with $V\le c$, divided by $\abs{\mathsf q}$, tends to $c$ in $L^1$, uniformly for $0\le c\le12Mh$, by the law of large numbers and monotonicity in $c$; enlarge $e(\rho')$ so that it bounds this distance too, also for the supremum over $c$. Finally $u^0$ is constant over $\mathsf q$ up to a factor $1+O(\rho'/\Lambda)$. So, with the number $\mathsf L(x)$ of the exceptional births over $\mathsf q$ divided by $\abs{\mathsf q}$,
\[
\E\bigl(h'-(1+\epsilon_h+o_j(1))\,h'\,u^0(x)\bigr)^+\le2e(\rho')+\E\,\mathsf L(x).
\]
Take the mean over $x\in B_R$, let $R\to\infty$ and divide by $h'\ge h$. As $u^0$ is stationary and at most $M$,
\[
\E(1-u^0(0))^+\le M(\epsilon_h+o_j(1))+\frac{2e(\rho')}h+\epsilon_h+o_j(1).
\]
Let $j\to\infty$, then $\rho'\to\infty$, then $h\to\infty$. So $\E(1-u^0(0))^+\to0$ as $j\to\infty$, and by~\eqref{eq:localmean} $\E(1-[F_{t_j}]_M(0))^+\to0$. As $(1-F)^+\le(1-[F]_M)^++1/M$ and $M$ is arbitrarily large, this proves~\eqref{eq:nodeficit}, and with it Proposition~\ref{prop:nodeficit}.

\subsection{Two homogeneous births of the same rate have the same law}\label{sec:endproof}
\begin{proof}[Proof of Theorem~\ref{thm:unique}]
Existence is~\cite[Theorem~11.1]{I}. For uniqueness it suffices, by Section~\ref{sec:births}, to show that two ergodic births $T,T'$ of rate one have the same law. By Proposition~\ref{prop:nodeficit} the hypothesis of Proposition~\ref{prop:criterion} holds for them along the sequence $t_j$, which is the same for both. So $T$ and $T'$ have the same law.
\end{proof}
With Theorem~\ref{thm:shape} and Section~\ref{sec:deduction} this also completes the proof of Theorem~\ref{thm:list}.

\part{Any blur, no horizon: a homogeneous birth from finite tori}
\section{Births of large finite tori converge to one homogeneous birth}\label{sec:otherbirths}
In an expanding universe of infinite blur Theorem~\ref{thm:unique} leaves only one homogeneous birth of rate one. If there are many, can one of them be singled out? Large finite universes do this: if $V\to\infty$ and there is no horizon, uniform births on tori converge to one homogeneous birth as the side of the torus and the volume elapsed per unit of comoving space tend to infinity (Theorem~\ref{thm:tori}). This part also describes all homogeneous births when that of rate one is unique (Proposition~\ref{cor:all}), and it proves uniqueness, without monotonicity, when the volume grows very slowly (Theorem~\ref{thm:slowvol}). Here $\varrho>0$ is locally integrable and pasts are finite; neither monotonicity nor $\blur=\infty$ is assumed, except where it is said.

\subsection{One limit, however the torus and the volume grow}\label{sec:tori}
The comparison in the proof of Proposition~\ref{prop:criterion} also shows that finite universes determine a homogeneous birth in the limit, also when there are many. Let $X_L$ be the sprinkling over the torus $\R^d/L\Z^d$, where $(\eta,x)$ precedes $(\eta',x')$ if $\min_{m\in\Z^d}|x'-x+Lm|\le\eta'-\eta$. Let $T^{L,\Theta}$ be $\Theta$ times the uniform labels on the finite set $\{V\le\Theta\}$ of $X_L$, and $\infty$ on the other events. Their \emph{defect} $\delta_T(t)=t^{-1}\dens(\{T\le t\}\triangle\{V\le t\})$ is defined as for times on $X$ in Section~\ref{sec:criterion}. For $\alpha,t>0$ let $\Delta_\alpha(t)$ be the distance traveled by light while $V$ grows from $t$ to $(1+\alpha)t$, and let $g(K)=\min\bigl(1,K^{-1/4}\log^{3/4}(2+K)\bigr)$, as in~\eqref{eq:g}.
\begin{theorem}[Large tori select one birth]\label{thm:tori}
Let $\varrho>0$ be locally integrable, with finite pasts, $V\to\infty$ and no horizon. As $L\to\infty$ and $\Theta\to\infty$, in any manner, the times $T^{L,\Theta}$ converge to a homogeneous Gibbs birth $T^*$ of rate one: for every bounded box $B$ and all $s_1,\dots,s_m>0$ the law of the sprinkling over $B$ with the sets of its events born before $s_1,\dots,s_m$ converges in total variation. Moreover, with a constant $C$ that depends on $d$ only,
\begin{equation}\label{eq:defect}
\delta_{T^*}(t)\le\inf_{0<\alpha\le1}\bigl(2\alpha+C\,g(t\Delta_\alpha(t)^d)\bigr)\quad(t>0),\qquad\liminf_{t\to\infty}\delta_{T^*}(t)=0 .
\end{equation}
\end{theorem}
So $T^*$ follows the volume at least along a sequence of times. The whole limit is zero if and only if $t\Delta_\alpha(t)^d\to\infty$ for all $\alpha>0$~\cite[Theorem~13.6]{I}; this can fail even if $a$ is nondecreasing, as for the staircase in the proof of Proposition~\ref{prop:otherintegers}. Suppose now that $a$ is as in Theorems~\ref{thm:list} and~\ref{thm:unique}, that is, locally Lipschitz and nondecreasing at late times. If $\blur=\infty$, then $T^*$ is the only homogeneous birth of rate one, by Theorem~\ref{thm:unique}. If $\blur<\infty$, there is a list by Theorem~\ref{thm:list}, hence there are uncountably many homogeneous births of rate one~\cite[Proposition~12.1]{I}, and large tori select one of them. For expansions for which $t\Delta_\alpha(t)^d\to\infty$ for all $\alpha$, Theorem~\ref{thm:tori} is contained in~\cite[Theorem~13.6]{I}. For others the question was asked in~\cite[Section~21, Problem~(4)]{I}; for those among them that have a horizon it remains open.
\begin{proof}
\step{Times at which every torus follows the volume.} \emph{There are $t_j\to\infty$ with $t_j\Delta_\alpha(t_j)^d\to\infty$ for every $\alpha>0$.} (These are times at which the births are observed; they do not restrict the sizes $L$ and $\Theta$ of the tori.) Fix $\alpha$. If $t\Delta_\alpha(t)^d\le C$ for all large $t$, then $\Delta_\alpha((1+\alpha)^n)\le C'(1+\alpha)^{-n/d}$ for large $n$. These distances are consecutive, so their sum is finite and there is a horizon. Hence there is $t_j\ge j$ with $t_j\Delta_{1/j}(t_j)^d\ge j$. As $\Delta_\alpha(t)$ increases with $\alpha$, the sequence has the property.

Let $\delta_j$ be the supremum of the defects of $T^{L,\Theta}$ at the time $t_j$ over all $L\ge1$ and $\Theta\ge t_j$. By~\cite[Proposition~13.7]{I}, for $0<\alpha\le1$,
\[
\delta_j\le2\alpha+C\,g\bigl(\min(t_j,\,t_j\Delta_\alpha(t_j)^d)\bigr),
\]
where $g$ is nonincreasing. So $\limsup\delta_j\le2\alpha$ for every $\alpha$, that is, $\delta_j\to0$.

\step{A limit.} Let $L_i,\Theta_i\to\infty$. We follow~\cite[Section~13.5]{I}, where the defects tend to zero as $t\to\infty$ without restriction; we have to see that the sequence $t_j$ is enough. By~\cite[Proposition~11.6]{I} there are limits in law $T$ of $T^{L_i,\Theta_i}$ in bounded windows, along subsequences, since futures have infinite volume, $\{V\le\Theta_i\}$ is a finite down-set, and the mean number of births before $s$ over a bounded box is at most $s$ times its volume. Moreover $T$ is Gibbs if Condition~(3) of~\cite[Lemma~11.4]{I} holds and all times are finite. This condition, that high successors of a given event are born late, is~\cite[Lemma~11.16]{I}, as there is no horizon. The law of $(X,T)$ is invariant under translations. Almost surely no time of $T$ is equal to a given number. So in every bounded window the mean number of the points of $A_t\triangle\{V\le t\}$, cut off at a constant $m$, converges along the subsequence. If the window increases to the whole space over a unit cube, and $m\to\infty$, monotone convergence shows that the defect of $T$ at the time $t$ is at most the lower limit of those of $T^{L_i,\Theta_i}$. For $L_i\ge\Delta_\alpha(t)$ the side $L_i$ drops out of the bound of~\cite[Proposition~13.7]{I}, which gives the first part of~\eqref{eq:defect} for $T$. The bound $\delta_j\to0$ gives the second part, and $\delta_T(t_j)\to0$.

\emph{Every event is born.} Let $Q$ be a cube of diameter at most one, and let $q$ be the probability that some event over $Q$ of height at most $\eta_*$ has $T=\infty$. If there is one, no event over $Q$ of height at least $\eta_*+1$ is born. The number of events over $Q$ with $V\le t_j$, divided by $t_j$, tends to $|Q|$ in $L^1$. So at least $(q-o(1))t_j|Q|$ of them are not born at the time $t_j$, in mean, and $q=0$ since $\delta_T(t_j)\to0$.

So $T$ is a homogeneous Gibbs birth. Over the unit cube $C$ the number $N_{t}(C)$ of births before $t=t_j$ satisfies $\E|N_t(C)/t-1|\le\delta_T(t)+t^{-1/2}\to0$, and $T$ has rate one by~\cite[Lemma~10.8]{I}. Let $T^*$ be one of these limits.

\step{Convergence.} We compare $T^{L,\Theta}$ with $T^*$ as in the proof of Proposition~\ref{prop:criterion}, for $\Theta\ge t_j\ge\max(1,s_1,\dots,s_m)$, $0<\theta<\frac18$ and $L\ge1$ at least as large as the sides of $B$, now with $\Lambda=L$ and with the torus in the place of one of the two spaces. The coupling given by~\cite[Lemma~13.2]{I} shows that the sprinklings over $B$ coincide and that the sets of births before $s_1,\dots,s_m$ differ in mean by at most
\[
C|B|\sum_is_i\,\bigl(\theta+J_L(h,t_j)+\delta_j+\delta_{T^*}(t_j)\bigr),\qquad h=\max\{\eta_-,\eta[t_j]-\theta L\},
\]
with $J_L(\eta_-,t_j)=0$.
Let first $L,\Theta\to\infty$, in any manner, then $\theta\to0$ and then $j\to\infty$. So $T^{L,\Theta}$ converges in total variation to $T^*$, which therefore does not depend on the subsequence.
\end{proof}

\needspace{12\baselineskip}
\subsection{Uniqueness at rate one describes all homogeneous births}\label{sec:allbirths}
For the class~\textup{(W)} the next statement is part of~\cite[Theorem~D(1)]{I}, and the proof is the one given there, under ``Mixtures'' in~\cite[Section~15.3]{I}.
\begin{proposition}[All homogeneous births]\label{cor:all}
Suppose that $X$ has exactly one law of a homogeneous Gibbs birth of rate one, that of $T^*$. Then the homogeneous Gibbs births of $X$ are, in law, exactly the $T^*/\Gamma$, where $\Gamma>0$ is a random variable with $\E\Gamma<\infty$ that is independent of $(X,T^*)$. The law of $\Gamma$ is determined by the birth.
\end{proposition}
\begin{proof}
Let $T$ be a homogeneous birth. As $T^*$ has rate one, $V$ is unbounded. So by~\cite[Theorem~10.5]{I} there is $\Gamma\in(0,\infty)$ with $\E\Gamma<\infty$ such that the number of births before $t$ in a large ball, divided by its volume, tends to $\Gamma t$. So $\Gamma$ is a function of the birth. Let $I$ be a Borel set with $\Pb(\Gamma\in I)>0$. Conditionally on $\{\Gamma\in I\}$, $T$ is a homogeneous birth of $X$~\cite[Lemma~10.6(1)]{I}, with the same variable $\Gamma$. So $\Gamma T$ is a homogeneous birth under this conditional law~\cite[Lemma~10.6(2)]{I}. It has rate one, because the convergence to $\Gamma t$ holds almost surely for all $t$ at once and may be used at the time $t/\Gamma$. So the conditional law of $(X,\Gamma T)$ is that of $(X,T^*)$, for every $I$: thus $\Gamma T$ has the law of $T^*$, and $(X,\Gamma T)$ and $\Gamma$ are independent. Conversely, given $\Gamma=\gamma$, $T^*/\gamma$ is a homogeneous birth of rate $\gamma$. Mixing over $\gamma$ preserves the Gibbs property, because the definition concerns the conditional law given $X$ and other times, and it is the same for all $\gamma$; and $\E N_s(C)=s\,\E\Gamma<\infty$.
\end{proof}

\subsection{If the volume grows very slowly, the homogeneous birth of each rate is unique}\label{sec:slowvol}
In the contracting universe $a=t^{-1/d}$, $t\ge t_0>0$, the volume $V$ grows like $\log t$, and pasts outgrow it, so there is no list. Is the homogeneous birth of a given rate unique? This is a case of~\cite[Section~21, Problem~(3)]{I}. The answer is yes, and here an elementary argument replaces Sections~\ref{sec:dissipation} to~\ref{sec:conclusion}.
\begin{theorem}[Very slow growth: one law at each rate]\label{thm:slowvol}
Let $\varrho>0$ be locally integrable, with finite pasts, $\eta_+=\infty$ and $V\to\infty$. Suppose that there are heights $R_j\to\infty$ and $S_j$ with
\begin{equation}\label{eq:slowvol}
\frac{S_j}{R_j}\to\infty,\qquad\frac{V(S_j)}{V(R_j)}\to1 .
\end{equation}
Then almost surely $X$ has no list, and for every $c>0$ there is exactly one law of a homogeneous Gibbs birth of rate $c$.
\end{theorem}
The hypothesis~\eqref{eq:slowvol} holds if $V$ varies slowly, that is, if $V(2\eta)/V(\eta)\to1$ as $\eta\to\infty$. Examples are $a=t^{-1/d}(\log t)^p$ at late times with $pd\ge-1$. For $pd<-1$ the volume $V$ is bounded.

\emph{Idea.} If the events born before a time slightly larger than $V(R_j)$ did not cover the volume up to height $R_j$, then, as almost no volume is added up to the height $S_j\gg R_j$, one could find a ball at an intermediate scale over which, and around which, all births before this time are low. The births before time one over this ball would then be too few.
\begin{proof}
There is no list by Theorem~\ref{p1:t}, since $\cV(S_j)\ge\omega_d(S_j-R_j)^dV(R_j)$. A homogeneous birth of rate one exists by~\cite[Theorem~11.1]{I}. Let $T$ be one, $A_u=\{T\le u\}$, and $t_j=V(R_j)$. We show that for every $0<\varepsilon<1$
\begin{equation}\label{eq:cover}
\dens(\{V\le t_j\}\setminus A_{(1+\varepsilon)t_j})=o(t_j).
\end{equation}
As $\dens(A_{(1+\varepsilon)t_j}\setminus A_{t_j})=\varepsilon t_j$, this gives $\limsup t_j^{-1}\dens(\{V\le t_j\}\setminus A_{t_j})\le\varepsilon$ for every $\varepsilon$. So the hypothesis of Proposition~\ref{prop:criterion} holds, with the same sequence $t_j$ for all births of rate one, and the law is unique. The other rates follow by scaling the times.

\step{The height of the births.} Fix $\varepsilon$ and let $u=(1+\varepsilon)t_j$. For $x\in\R^d$ let
\[
H(x)=\sup_{z\in A_u}(\eta_z-|x-x_z|).
\]
(If this is less than $\eta_-$, put $H(x)=\eta_-$.) For this fixed $u$ it is the function $H_u$ of Section~\ref{sec:overview}, and it is stationary, with $|H(x)-H(x')|\le|x-x'|$. It is finite: otherwise every event would precede an element of $A_u$, so that $A_u=X$, although $A_u$ has the finite density $u$ and $X$ has infinite density. An event of height less than $H$ at its position precedes an element of $A_u$, hence belongs to $A_u$. We claim that
\begin{equation}\label{eq:Hlow}
\Pb(H(0)\le2R_j)\to0 .
\end{equation}
This gives~\eqref{eq:cover}: if $H(0)>2R_j$ and $R_j>\sqrt d$, all events with $V\le t_j$ over the unit cube are in $A_u$. On the complement their number has mean at most $(t_j+t_j^2)^{1/2}\,\Pb(H(0)\le2R_j)^{1/2}=o(t_j)$, by the Cauchy--Schwarz inequality.

\step{A scale that heights avoid.} Suppose that $\Pb(H(0)\le2R_j)\ge\gamma>0$ for infinitely many $j$; we consider only these. Fix $K$ with $(1+3/K)^d<1+\varepsilon$. Between $2R_j$ and $S_j$ there are $n_j\to\infty$ numbers $L$ with ratios $4(K+6)$. The intervals $[\frac12L,(K+6)L]$ are disjoint, so for one of these numbers, $L=L_j$,
\[
\Pb\bigl(\tfrac12L\le H(0)\le(K+6)L\bigr)\le1/n_j .
\]
Let $E$ be the event that $H\le L$ on the ball $B(0,(K+4)L)$. Cover this ball by $C_K$ balls of radius $L/4$ with centers in it. If $H(0)\le2R_j\le L$ and $E$ does not occur, then $H>\frac12L$ at one of the centers, and $H\le L+(K+4)L$ there. By stationarity
\begin{equation}\label{eq:Elow}
\Pb(E)\ge\gamma-C_K/n_j .
\end{equation}

\step{Too few births before time one.} Let $B=B(0,KL)$, and let $U$ be the up-set of $X$ generated by the events over $B$ of height at least $-L$. It is determined by $X$, and $U\cap A_u$ is almost surely finite. In fact, by~\cite[proof of Theorem~10.5, Step~2]{I} this is so for $A_t$ with a rational $t>u$ in the place of $A_u$, and for the larger up-set generated by all events over $B$; here no time $t$ has to be excluded, as $V\to\infty$. \emph{On $E$ the elements of $U\cap A_u$ are over $B(0,(K+3)L)$, at heights at most $L$.} Let $w\preceq z$, where $w$ is over $B$, $\eta_w\ge-L$ and $z\in A_u$. If $|x_z|\le(K+3)L$, then $\eta_z\le H(x_z)\le L$. Otherwise the segment from $w$ to $z$ contains a point over $\{|x|=(K+3)L\}$, whose height is at least $-L+3L=2L$. As it precedes $z$, $H\ge2L$ at its position. This contradicts $E$.

The event $E$ is determined by $X$ and $A_u$. By~\cite[Lemma~10.1]{I}, conditionally on $X$, $A_u$ and the times later than $u$, the number of elements of $U$ born before time one is at most $|U\cap A_u|/u$ in mean. Let $N_1(B)$ be the number of births over $B$ before time one, and $M$ the number of events over $B(0,(K+3)L)$ of height at most $L$. The events of height less than $-L$ over $B$ have mean number $V(-L)|B|$. So
\begin{equation}\label{eq:N1}
\E[N_1(B);E]\le V(-L)|B|+u^{-1}\,\E[M;E] .
\end{equation}
Divide by $|B|$ and let $j\to\infty$. As $T$ has rate one, $N_1(B)/|B|\to1$ in $L^1$~\cite[Theorem~10.5]{I}, so the left side is $\Pb(E)+o(1)$. The variable $M$ is Poisson, of mean $V(L)(1+3/K)^d|B|\to\infty$, so $M/\E M\to1$ in $L^1$. Finally $V(-L)\to0$ and $t_j\le V(L)\le V(S_j)=(1+o(1))t_j$. Hence
\[
\Pb(E)\le\frac{(1+3/K)^d}{1+\varepsilon}\,\Pb(E)+o(1),
\]
that is, $\Pb(E)\to0$. This contradicts~\eqref{eq:Elow} and proves~\eqref{eq:Hlow}.
\end{proof}

\part{Contractions: where the criterion fails, and what remains}
\section{If the volume comes in rapidly growing bursts, a list needs a horizon}\label{sec:bursts}
We now let $a$ decrease at arbitrarily late times. Then the criterion fails in both directions: neither a finite sum $\sum s_j^2$ nor a finite integral~\eqref{eq:tdta} gives a list (this section and Section~\ref{sec:contractions}), and a list may exist although the integral and the blur are infinite (Section~\ref{sec:contractions}). Section~\ref{sec:general} gives a sufficient condition that remains.

In this section $\vr>0$ is continuous and pasts are finite. The notations $p_D(I)$ and $s_K(I)$, for the position of the first birth, are those of Section~\ref{sec:slow}, and first births \emph{escape uniformly} if $s_K(I)\to0$ as $K\to\infty$ for bounded $I$. For $E\subset\R^d$ let $E^{+r}$ be the set of points at distance at most $r$ from $E$.

\emph{Definition.} A \phantomsection\label{ix:burst}\emph{universe with volume bursts} has disjoint intervals of heights $[\eta_j,\eta_j+\varepsilon_j]$, $j\ge0$, the bursts, separated by gaps of length $\delta_j=\eta_{j+1}-\eta_j-\varepsilon_j$, and $\eta_+=\lim\eta_j$ (Figure~\ref{fig:four}(c)). Let $N_j=\int\vr$ over burst $j$ and $\theta_j=\int\vr$ over gap $j$. For large $j$
\begin{equation}\label{p2:B}N_j\ge2,\quad N_{j+1}\ge N_j^2,\quad N_j^{-1/(16d)}\le\delta_j\le1,\quad\varepsilon_j\le N_j^{-3/d},\quad\theta_j\le1/N_{j+1}.\end{equation}
So $\log N_j\ge c2^j$, $V\to\infty$, and there is a horizon if and only if $\sum\delta_j<\infty$. Proper time is bounded above in such a universe, by H\"older's inequality for $\int\vr^{1/(d+1)}\dd\eta$, so that the integral~\eqref{eq:tdta} has no meaning for it.

\begin{theorem}[With bursts, a list needs a horizon]\label{p2:T}In a universe with volume bursts, almost surely: $X$ carries an order-invariant measure if and only if there is a horizon. Without a horizon first births escape uniformly.\end{theorem}
With a horizon this is Theorem~B(2) of~\cite{I}, which holds for continuous $\vr$ as well~\cite[proof of Theorem~9.2]{I}. From now on $\sum\delta_j=\infty$.

\emph{Idea.} Go down from late births to early ones. When the events of burst $j$ are to be born, each of them waits for its predecessors in burst $j-1$, which fill a ball of radius $\delta_{j-1}$. Integrate over the labels of the events of burst $j$: each of them gives a factor $1-M$, where $M$ is the largest label among its predecessors. Stretching the labels below costs a little in these factors, and gains volume for the labels of the predecessors. This comparison forces the births to spread as far as a displacement $\delta_{j-1}$ permits. If the density of births was at most that of a uniform law on a ball of radius $R$, it becomes at most that of a ball of radius about $R+\delta_{j-1}$, by the Brunn--Minkowski inequality and whatever the shape of the set of births. As $\sum\delta_j=\infty$, first births are diluted without limit.

\emph{Conventions.} The labelings of a finite order $P$, and probabilities under $\cO(P)$, are as in Section~\ref{sec:labels}. We use two facts: if $P$ is an up-set of $D$, then $\lambda|_P$ is stochastically larger under $\cO(D)$ than under $\cO(P)$ (Lemma~\ref{lem:compare}(4)); and for $F\subset D$ the first element of $D$ lies in $F$ with probability at most $|{\uparrow}F|/|D|$~\cite[Lemma~2.4]{I}. We also use that $r\mapsto r^{-d}|E^{+r}|$ is nonincreasing for finite $E$: in the Voronoi cell of $u\in E$ the set $E^{+r}$ is the intersection of the cell with $B(u,r)$, and the cell is star-shaped about $u$.

Put $e_j=j^{-2}$, $\sigma_j=N_j^{-1/(8d)}$, $\rho_j=(\log N_j)^3$, $K_j=\lfloor(N_{j-1}N_j)^{1/2}\rfloor$; cells of mesh $\sigma_j$ are those of the grid $\sigma_j\mathbb Z^d$. Let $L_j$ be the set of events in burst $j$. Let $j_0$ be large and $\cR=e^{j_0}$; all indices $j$ are at least $j_0$, and ``large'' refers to $j_0$. Let $E_j$ be the event that over $B(0,3\rho_j)$
\begin{itemize}\itemsep0pt
\item[(g1)] each cell $q$ of mesh $\sigma_j$ carries $(1\pm N_j^{-1/4})N_j|q|$ elements of $L_j$;
\item[(g2)] no two elements of $L_j$ are at horizontal distance at most $\varepsilon_j$, so they are incomparable;
\item[(g3)] there is no event in gap $j-1$.
\end{itemize}
Then $\Pb(E_j^c)\le C(\rho_j/\sigma_j)^de^{-cN_j^{3/8}}+C\rho_j^dN_j^2\varepsilon_j^d+C\rho_j^d\theta_{j-1}\le N_j^{-1/2}$, so the event $E=\bigcap_{j\ge j_0}E_j$ has probability tending to one as $j_0\to\infty$. We argue on $E$.

\textbf{State $\mathcal S_j$}, with parameters $1\le\Theta\le2$ and $0<R\le\cR$, for a finite down-set $D'$: $|D'|\le\Theta K_j$; no element of $D'$ over $B(0,\rho_j)$ is higher than burst $j$; and for every cell $q$ of mesh $\sigma_j$ that meets $B(0,\rho_j)$, $|D'\cap L_j\cap q|\le\Theta K_j|q|/(\omega_d R^d)$.

\begin{proposition}[One step]\label{p2:P}Let $j_0$ be large. On $E$ the following holds for every $j>j_0$ and every finite down-set $D'$. Let $D'$ be in the state $\mathcal S_j$ with parameters $\Theta,R$, where $(1+4e_j)\Theta\le2$. Let $\lambda\sim\cO(D')$, and $D''=\{\lambda\le t\}$, $t=K_{j-1}/K_j$. With probability at least $1-\exp(-N_{j-1}^{1/5})$, $D''$ is in the state $\mathcal S_{j-1}$ with parameters $(1+4e_j)\Theta$ and $R'=\min(R+\frac12\delta_{j-1},\cR)$.\end{proposition}
\begin{proof}
Write $N=N_{j-1}$, $\delta=\delta_{j-1}$, $\sigma=\sigma_{j-1}$, $\rho=\rho_{j-1}$, $L=L_{j-1}$, $K=K_j$, $\delta'=\delta-\sqrt d\,\sigma_j\ge\delta/2$. Note that $K\ge cN^{3/2}$, $K_{j-1}\le N^{3/4}$ and $\rho_j\ge8\rho$.

\emph{(a) Structure.} \emph{An element $w$ of $D'$ over the complement of $B(0,\rho_j)$ is not above an element $z$ of $D'\cap(L_{j-1}\cup L_j)$ over $B(0,\rho_j/2)$.} Otherwise the past of $w$ contains, within burst $j$, all events over a ball of radius $\rho_j/9$ inside $B(0,\rho_j)$, centered at the distance $\rho_j/9+2$ from $x_z$ toward $x_w$. Indeed $|x_w-x_z|\ge\rho_j/2$, and at the top of burst $j$ the past of $w$ has a radius at least $|x_w-x_z|-(\varepsilon_{j-1}+\delta_{j-1}+\varepsilon_j)\ge|x_w-x_z|-2$. These are at least $cN_j\rho_j^d>2K_j$ elements of $D'$. Let $P=\{z\in D':\eta_z\ge\eta_{j-1}\}$, an up-set of $D'$, and let $T$ be the set of elements of $D'\cap L_j$ over $B(0,\rho_j/2)$. By this remark, (g2), (g3) and $\mathcal S_j$:
\begin{itemize}\itemsep0pt
\item each $z\in T$ is maximal in $D'$; its predecessors in $P$ belong to $L$ and lie within $2\delta$ of it, and all elements of $L$ over $B(x_z,\delta)$ are among them;
\item each $x\in D'\cap L$ over $B(0,2\rho+4)$ is minimal in $P$, and its successors in $D'$ belong to $T$ and lie within $2\delta$ of it.
\end{itemize}
For $z\in T$ let $M_z$ be the largest label of a predecessor of $z$ in $P$ (zero if there is none). Under $\cO(P)$ the labels off $T$ have a density proportional to the indicator of compatibility times $\prod_{z\in T}(1-M_z)$; given them, the $\lambda_z$, $z\in T$, are independent and uniform on $[M_z,1]$.

\emph{Why a lower bound on $M_z$ is needed.} It keeps burst $j$ out of the early labels over the ball in question, since $\lambda_z\ge M_z$. It also gives the points of burst $j-1$ enough room: given all other labels, such a point has a uniform label on an interval $[0,g_x]$, as in part~(c), so if $g_x\ge c_0$ its label is at most $t$ with probability at most $t/c_0$. This will limit the number of early births in a cell.

\emph{(b) Claim.} Let $\gamma=(1-e_j)N\omega_d R'^d/(\Theta K)$ and $c_0=(1-\frac{e_j}8)\gamma$. \emph{Under $\cO(P)$, with probability at least $1-\exp(-N^{1/2})$, $M_z\ge c_0$ for all $z\in T$ over $B(0,\rho+4)$.} Note that $\gamma\le CN^{-1/2}\cR^d$ is much smaller than $e_j$.

Let $n=\lceil\frac{8d}{e_j}\log\frac{8(\cR+1)}\delta\rceil\le Cj^2\log N$, $\kappa=e_j/(8n)$, $c_i=c_0(1+\kappa)^i\le\gamma$ and $r_i=\rho+4+4\delta i\le2\rho$ for $0\le i\le n$, and
\[U_i=\{z\in T:|x_z|\le r_i,\ M_z\le c_i\},\qquad A_i=\{x_z:z\in U_i\}^{+\delta},\qquad |A_i|=\omega_d a_i^d .\]
The $U_i$ increase with $i$. Suppose that $U_0\ne\emptyset$. Let $\cQ_i$ be the set of cells of mesh $\sigma$ contained in $A_i$ and $S_i$ the set of elements of $L$ over these cells. Each $x\in S_i$ precedes some $z\in U_i$, so $x\in D'$ and $\lambda_x\le c_i$. As $\sigma/\delta\le N^{-1/(16d)}$, the monotonicity of $r^{-d}|E^{+r}|$ and (g1) give $|S_i|\ge(1-\frac{e_j}{16})N\omega_d a_i^d$.

\emph{Stretching.} Fix $i<n$ and a possible value $\cQ$ of $\cQ_i$; let $S\subset D'$ be the corresponding set of elements of $L$, and $\mathcal F$ the event that $U_i\neq\emptyset$, $\cQ_i=\cQ$ and $|S|\ge(1+\frac{e_j}4)c_i|U_{i+1}|$. Multiply the labels of all $x\in S$ by $1+\kappa$. The elements of $S$ are minimal in $P$ and their successors are in $T$, so the labels off $T$ stay compatible; the map is injective with Jacobian $(1+\kappa)^{|S|}$. If $M_z$ changes, $z$ lies within $2\delta$ of an element of $S$, so $|x_z|\le r_i+4\delta=r_{i+1}$; and the old value of $M_z$ was below $(1+\kappa)c_i=c_{i+1}$. So $z\in U_{i+1}$, and $M_z$ increases by at most $\kappa c_{i+1}$. The factor $1-M_z$ is multiplied by at least $1-\kappa c_{i+1}/(1-c_{i+1})$. As $c_{i+1}=(1+\kappa)c_i\le\gamma$ is much smaller than $e_j$, the density is multiplied by at least $\exp(-\kappa(1+\frac{e_j}8)c_i|U_{i+1}|)\ge\exp(-\kappa|S|\frac{1+e_j/8}{1+e_j/4})$. With $\log(1+\kappa)\ge\kappa(1-\frac{e_j}{16})$,
\[\Pb(\mathcal F)\le\exp\Big(-\kappa|S|\Big[1-\frac{e_j}{16}-\frac{1+e_j/8}{1+e_j/4}\Big]\Big)\le\exp(-\kappa e_j|S|/30)\le\exp(-N^{0.9}),\]
since $|S|\ge\frac12N\omega_d\delta^d\ge cN^{15/16}$ and $\kappa e_j\ge cj^{-6}/\log N$. There are at most $\exp(C(\rho/\sigma)^d)\le\exp(N^{1/7})$ values of $\cQ$. So with probability at least $1-\exp(-N^{1/2})$, if $U_0\ne\emptyset$, then for all $i<n$
\begin{equation}\label{p2:s}(1-\tfrac{e_j}{16})N\omega_d a_i^d\le(1+\tfrac{e_j}4)\,c_i\,|U_{i+1}| .\end{equation}

\emph{Brunn--Minkowski.} Let $\tilde U$ be the union of the cells of mesh $\sigma_j$ that meet the set of positions of $U_{i+1}$. Then $\tilde U^{+\delta'}\subset A_{i+1}$, so $|\tilde U|\le\omega_d(a_{i+1}-\delta')^d$, and $\mathcal S_j$ gives $|U_{i+1}|\le\Theta K\min\big(1,(a_{i+1}-\delta')/R\big)^d$. With $c_i\le\gamma$, \eqref{p2:s} yields
\[a_i^d\le(1-\tfrac{e_j}2)\big[R'\min\big(1,(a_{i+1}-\delta')/R\big)\big]^d .\]
Since $R'\le R+\delta'$, we have $R'\min(1,(a-\delta')/R)\le a$ for all $a\ge\delta'$: if $a\ge R+\delta'$ the left side is at most $R'\le a$; if $a\le R+\delta'$, then $(a-\delta')(R+\delta')\le aR$. Hence $a_i\le R'\le\cR$ and $a_{i+1}\ge\exp(\frac{e_j}{2d})\,a_i$ for $i<n$. As $a_0\ge\delta$, this gives $\cR\ge a_{n-1}\ge\delta\exp(\frac{e_j(n-1)}{2d})>\cR$ by the choice of $n$, which is absurd. So $U_0=\emptyset$, which is the claim.

\emph{(c) End of the step.} \emph{Size.} The number $|D''|$ is binomial with parameters $|D'|$ and $t$, so $|D''|\le(1+e_j)\Theta K_{j-1}$ except with probability $\exp(-N^{1/4})$. \emph{High elements.} The set $D''$ has no element over $B(0,\rho)$ in gap $j-1$ by (g3), nor above burst $j$ by $\mathcal S_j$. We have $t\le c_0/2$, since $tK\le N^{3/4}$ and $c_0K\ge cN\delta^d\ge cN^{15/16}$. The event that some $z\in T$ over $B(0,\rho)$ has $\lambda_z\le t$ is decreasing in $\lambda|_P$, so its probability under $\cO(D')$ is at most that under $\cO(P)$, hence at most $\exp(-N^{1/2})$ by (b), as $\lambda_z\ge M_z$. \emph{Cells.} Let $q$ be a cell of mesh $\sigma$ that meets $B(0,\rho)$. The number of $x\in D'\cap L\cap q$ with $\lambda_x\le t$ is decreasing in $\lambda|_P$, and we may again argue under $\cO(P)$. Given all other labels, these $\lambda_x$ are independent and uniform on $[0,g_x]$, where $g_x$ is the smallest label of a successor, or one. Let $\mathcal H$ be the event that $\lambda_z\ge c_0$ for all $z\in T$ over $B(0,\rho+4)$. It contains the event in (b), it depends on the other labels only, and on it $g_x\ge c_0$. We condition on the other labels, on $\mathcal H$. So, up to the probability in (b), the number is dominated by a binomial variable with parameters $|L\cap q|$ and $t/c_0$, of mean at most $(1+2e_j)\Theta K_{j-1}|q|/(\omega_d R'^d)$. This last number is at least $N^{1/4}$, because $K_{j-1}\ge\frac12N^{1/2}$, $|q|=N^{-1/8}$ and $\cR$ is at most a power of $\log N$. By Chernoff's bound the number exceeds $(1+4e_j)\Theta K_{j-1}|q|/(\omega_d R'^d)$ with probability at most $\exp(-cj^{-4}N^{1/4})$. Sum over the cells.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p2:T} without a horizon]
\emph{Departure.} Let $D$ be a down-set with $K_k$ elements, $k>j_0$. An element over $B(0,\rho_k)$ higher than burst $k$ is above gap $k$ by (g3) of $E_{k+1}$, and has at least $cN_k\delta_k^d>K_k$ predecessors in $L_k$; so there is none. Hence $D$ is in the state $\mathcal S_k$ with $\Theta=1$ and $\omega_d R^d=\sigma_k^d$.

\emph{Descent.} Apply Proposition~\ref{p2:P} from $k$ down to $j_0$. This is possible because, given the set $D''$, the labels $\lambda/t$ are uniform on $\cO(D'')$. The parameters $\Theta$ stay below $\exp(4\sum_{i>j_0}i^{-2})\le2$. As $\sum\delta_j=\infty$, for large $k$ the last radius is $\cR$. So for each such $D$, with a bound that does not depend on $D$, $\mathcal D=\{\lambda\le K_{j_0}/K_k\}$ is in the state $\mathcal S_{j_0}$ with $R=\cR=e^{j_0}$, except with probability at most $\pi_1(j_0)=\sum_{i\ge j_0}\exp(-N_i^{1/5})$ under $\cO(D)$. Also $|\mathcal D|\ge\frac12K_{j_0}$ except with probability $\pi_2(j_0)\to0$, being binomial of mean $K_{j_0}$. If $\mathcal D\ne\emptyset$, its first element is that of $D$, and given the set $\mathcal D$ its order is uniform.

\emph{Counting.} Let $I=[0,1]^d$, $H>0$, and let $F$ be the set of elements of $\mathcal D$ over $I$ of height at least $-H$. Let $\mathcal D$ be in the state $\mathcal S_{j_0}$, and $j_0$ large compared with $H$. All heights in question are at most $\eta_0+2j_0+C$ up to burst $j_0$. The elements of ${\uparrow}F$ in $\mathcal D$ are of two kinds: those in burst $j_0$, over $B(0,Cj_0)$, at most $CK_{j_0}(j_0/\cR)^d$ in number; and those below it, at most the number $Z$ of all events of height in $[-H,\eta_{j_0}]$ over $B(0,Cj_0)$, for which $\E Z\le Cj_0^dV(\eta_{j_0})\le C'j_0^dN_{j_0-1}$. There is none above burst $j_0$: over $B(0,\rho_{j_0})$ by $\mathcal S_{j_0}$, and elsewhere because its past would contain, in burst $j_0$, all events over a ball of radius $\rho_{j_0}/9$ inside $B(0,\rho_{j_0})$, more than $2K_{j_0}$ (the difference of heights to be absorbed is at most $H+Cj_0$, much less than $\rho_{j_0}$). By Lemma~2.4 of~\cite{I}, the first element of $\mathcal D$ is in $F$ with probability at most $|{\uparrow}F|/|\mathcal D|$. So on $E$, for every down-set $D$ with $K_k$ elements and $k\ge k(j_0)$,
\[p_D(I)\le\pi_1(j_0)+\pi_2(j_0)+Cj_0^de^{-dj_0}+\frac{2Z}{K_{j_0}}+\mathbf 1\{X\text{ has an event over }I\text{ below }-H\}.\]
The mean of the last term is at most $V(-H)$, and $\E Z/K_{j_0}\le Cj_0^dN_{j_0-1}^{-1/2}$, because $K_{j_0}\ge cN_{j_0-1}^{3/2}$. The supremum $s_K(I)$ of $p_D(I)$ over the down-sets with at least $K$ elements decreases with $K$ and equals the supremum over those with exactly $K$ (remove last elements). Let $k\to\infty$, then $j_0\to\infty$, then $H\to\infty$: $\E s_K(I)\to0$ as $K\to\infty$. By translation first births escape uniformly, and $X$ carries no order-invariant measure.
\end{proof}

\paragraph{The sum of the squares of the distances.} For universes that expand at late times $\sum s_j^2<\infty$ is necessary and sufficient for a list (Corollary~\ref{cor:steps}). In general it is not sufficient.
\begin{proposition}[$\sum s_j^2<\infty$ does not suffice]\label{prop:squares}
There is an expansion with $\varrho$ continuous, finite pasts, $V\to\infty$ and no horizon, for which $\sum s_j^2<\infty$ and almost surely $X$ has no list.
\end{proposition}
\begin{proof}
Take a universe with volume bursts for which $\sum\delta_j=\infty$ and $\sum\delta_j^2<\infty$, for example $\delta_j=1/(j+1)$ and $N_j=\exp(C2^j)$ with a large $C$. There is no list, by Theorem~\ref{p2:T}. During a late burst $\log V$ grows by more than one, so each $s_j$ is at most the sum of the lengths of a part of one gap and of parts of bursts; as the bursts have a finite total length, $\sum s_j^2<\infty$.
\end{proof}

\section{Fine-scale redistribution keeps the list and can make the integral diverge}\label{sec:contractions}
In this section $\vr>0$ is continuous and pasts are finite. \phantomsection\label{ix:R}The class (R) of~\cite[Definition~1.3]{I} consists of the nearly linear expansions (Section~\ref{sec:known}) with bounded $\ell$: $a$ is locally Lipschitz, $V\to\infty$, $\ell$ is bounded, and $\abs{\dd\log\ell/\dd v}\le C/v$ for almost every large $v$.

\subsection{The integral fails in both directions}\label{sec:integralfails}
\begin{definition}[Fine-scale redistribution]\label{def:fine}
Let $\bvr$ belong to the class (R), without a horizon, with $\bV=\int\bvr$. A continuous $\vr>0$ is a \emph{fine-scale redistribution} of $\bvr$ if there are $s_0<s_1<\cdots\to\infty$ with $\bV(s_0)\ge1$, $\vr=\bvr$ below $s_0$, $V(s_i)=\bV(s_i)$ and $s_{i+1}-s_i\le\bV(s_{i+1})^{-3}$ for all $i$.
\end{definition}
Figure~\ref{fig:four}(b) shows an example.
\begin{theorem}[The list remains]\label{p3:A}Let $\bvr$ belong to the class (R), without a horizon and with finite blur, and let $\vr$ be a fine-scale redistribution of $\bvr$. Then almost surely $X$ carries a faithful order-invariant measure.\end{theorem}
\emph{Idea.} The time scale of the oscillations, $V^{-3}$, is much shorter than the typical distance of an event from its neighbors, which is $V^{-1/(d+1)}$ up to powers of $\log V$. On the levels and at the positions where births are decided at a given scale, the oscillations change no causal relation at all, and the conclusion of the barrier lemma can be transferred. This lemma is \cite[Lemma~6.9]{I}. It says that if a finite down-set lies under a suitable barrier at one scale, then, with overwhelming probability, so do its first births at the next smaller scale. Once the first births of the large finite down-sets that are built under the barrier are confined in this way at every scale, up to a small proportion, \cite[Lemma~D.1]{I} gives an order-invariant measure as a limit of uniform orders.

\emph{What is used from~\cite{I}.} We recall five statements, for a density $\bvr$ of the class (R) with finite blur, $\bar\ell=\bV/\bvr$ and a finite down-set $D$ of its sprinkling $\bar X$; for a point $z$ of $\bar X$, $V(z)$ stands here for $\bV$ at the height of $z$.
\begin{enumerate}
\item \emph{A barrier}~\cite[Lemma~6.7]{I}. For suitable constants $B$ and $v_0$ the functions
\begin{equation}\label{p3:bar}
\varphi_v(x)=e^{E(v)}\Bigl(G_{\sigma(v)}(x)+\frac{\psi(x)}{v^2}\Bigr),\qquad\sigma(v)=\int_v^\infty\bar\ell^2\dd s,
\end{equation}
with the heat kernel $G$, $E(v)=B\int_v^\infty(\log s)^2s^{-2}\dd s$ and $\psi(x)=c_d(1+\abs x^2)^{-(d+3)/2}$ of integral one, form a barrier at the levels $v\ge\frac12v_0$. (This is the case $\beta=\delta_0$, $\lambda=1$ of the lemma.)
\item \emph{Under the barrier}~\cite[Definition~6.8]{I}. We say that $D$ is under $\varphi$ at scale $v$ if every $z\in D$ satisfies (i)~$V(z)<e^{1/v}e^v\varphi_v(x_z)$ if $\abs{x_z}\le v^4$, and (ii)~$\log V(z)\le\abs{x_z}^{1/3}$ if $\abs{x_z}>v^4$. For large $v$ the set of all points $z$ of $\bar X$ with $V(z)\le e^v\varphi_v(x_z)$ is itself a finite down-set, under $\varphi$ at scale $v$~\cite[Section~7.1]{I}.
\item \emph{One step}~\cite[Lemma~6.9]{I}. There are events $\mathcal B_n$ for $\bar X$ with $\Pb(\mathcal B_n)\le\exp(-e^{0.2n})$ such that, outside $\mathcal B_n$ and for large $n$: if $y\in[n,n+1]$, $h\in[\frac12,1]$ and $D$ is under $\varphi$ at scale $y$, then the set of the points of $D$ with label at most $e^{-h}$, for $\lambda\sim\cO(D)$, is under $\varphi$ at scale $y-h$ with probability at least $1-\exp(-e^{y/4})$.
\item \emph{Counts}~\cite[Lemma~7.3]{I}. For almost every sprinkling and all large $n$: (N1)~below the graphs over $\{\abs x\le2(n+1)^4\}$ of slope at most $\frac12$ along which $\bV$ stays between $e^nn^{-C'}$ and $e^nn^{C'}$, and over sets in this ball that are cubes, balls or rings centered at the origin, or intersections of a cube with one of these, the numbers of points above the level $(1-\delta')n$ are equal to their means up to an error $e^{(1-c)n}$; the constant $C'$ is so large that the graphs of the barriers over $\{\abs x\le n^4\}$ are of this kind; (N2)~at most $n^Ce^{(1-\delta')n}$ points over $\{\abs x\le2(n+1)^4\}$ are below this level; (N3)~at most $Ce^nn^{-3}$ points have $\abs x>n^4$ and $V\le C'e^n\psi(x)/n^2$; (N4)~no point has $\abs x\ge n$ and height less than $-\abs x/4$, and none has $\abs x\le2(n+1)^4$ and height less than $-C'n$.
\item \emph{Limits}~\cite[Lemma~D.1]{I}. Let $D_K$ be finite down-sets and $F_j$ finite sets such that, for $K\ge K(j)$ and $\lambda\sim\cO(D_K)$, at most $\varepsilon_j\tau_{j,K}\abs{D_K}$ points outside $F_j$ have a label at most $\tau_{j,K}$, with probability at least $1-\varepsilon_j$, where $0<\tau_{j,K}\le1$. If $\varepsilon_j\to0$ and $\tau_{j,K}\abs{D_K}\ge n_j\to\infty$, then along a subsequence the uniform orders of the $D_K$ converge to an order-invariant measure.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{p3:A}]
\emph{Transport.} $\Phi=V^{-1}\circ\bV$ is increasing, fixes the $s_i$, and is the identity below $s_0$. So $|\Phi(\eta)-\eta|\le g(\eta)$, where $g(\eta)=0$ for $\eta<s_0$ and $g(\eta)=\bV(\eta)^{-3}\le1$ for $\eta\ge s_0$. Let $\bar X$ be the sprinkling of $\bvr$. Then $\{(\Phi(\eta),x):(\eta,x)\in\bar X\}$ is a Poisson process of intensity $\vr\dd\eta\dd x$, and we take it as $X$. We identify the points. Thus one set of points carries two orders, $\bar\prec$ from $\bar X$ and $\prec$ from $X$; a point $z$ has the position $x_z$, the height $\bh_z$ in $\bar X$ and the height $\eta_z=\Phi(\bh_z)$ in $X$, and $V(\eta_z)=\bV(\bh_z)$. The orders of the heights $\bh$ and $\eta$ agree. So the transport preserves every level. But a causal comparison also involves a distance in space, and may change. We first show that, almost surely, all sufficiently late windows contain the same causal pairs in both orders. Then we check the boundary condition that is needed to localize a down-set of the new order. Finally we trim the old finite down-sets, and control the births far from the origin. The level of $z$ is $v_z=\log\bV(\bh_z)$.

\emph{No relation changes near level $n$.} Let $\delta_1=\frac1{20}$. Let $G_n$ be the event that two points with $|x|\le3(n+1)^4$ and levels in $[(1-\delta_1)n,(1+\delta_1)n]$ are related differently in the two orders. If $z$ is the earlier one, then $\big||x_w-x_z|-(\bh_w-\bh_z)\big|\le2\bV(\bh_z)^{-3}\le2e^{-3(1-\delta_1)n}$. By the Mecke formula, as heights at these levels are at most $Cn$, the mean number of such pairs is at most $n^Ce^{2(1+\delta_1)n}e^{-3(1-\delta_1)n}\le n^Ce^{-3n/4}$. Hence $\sum\Pb(G_n)<\infty$. We fix the barrier, its constants and those of \cite[Lemmas~6.7, 6.9 and~7.3]{I} as below. Then we fix a realization and a large $n_X$, larger than the thresholds of these lemmas and than those needed below to compare the domains, such that for $n\ge n_X$ none of the events $G_n$, nor $\mathcal B_n$ of \cite[Lemma~6.9]{I}, nor the exceptional events of \cite[Lemma~7.3]{I}, occurs for $\bar X$.

\emph{The barrier lemma for $\prec$.} \emph{For $y\ge n_X+1$ the conclusion of \cite[Lemma~6.9]{I} holds for the finite down-sets $D$ of $\prec$, uniformly ordered with respect to $\prec$, where \cite[Definition~6.8]{I} is read with $\bV(\bh_z)$.} We follow its proof, with its notation $R,H$ and the lower face $\underline\eta$, which has slope at most $\frac14$. All these are defined with $\bvr$ and the heights $\bh$. The set $R$ lies over $\{|x|\le2(y+1)^4\}$ and in levels $|v-y|\le C\log y$. So the two orders agree on $X\cap R$, and what is said there about the uniform order of $X\cap R$ is true for $\prec$. The proof that $D\cap H\subset R$ uses only that $D$ is under the barrier. The order enters once more, through \cite[Lemma~6.3]{I}, that is, through two facts: $D\cap H$ is a down-set of $X\cap R$, which is clear since $D$ is a down-set, and $D\cap H$ is an up-set of $D$. For the second let $z\in D\cap H$, $w\in D$, $z\prec w$, and suppose that $w\notin H$. Then
\begin{gather*}0\le\bh_w-\bh_z\le\underline\eta(x_w)-\underline\eta(x_z)\le\tfrac14|x_w-x_z|,\\|x_w-x_z|\le\eta_w-\eta_z\le\bh_w-\bh_z+2\bV(\bh_z)^{-3}.\end{gather*}
So $|x_w-x_z|\le3\bV(\bh_z)^{-3}$, and $w$ is over $\{|x|\le2(y+1)^4+1\}$. The level of $w$ differs from that of $z$ by at most $y^C\bV(\bh_z)^{-3}$, as $\bar\ell=\bV/\bvr\ge v^{-C}$ in (R). There the orders agree (outside $G_n$, $n=\lfloor y\rfloor$), so $z\mathbin{\bar\prec}w$. As $H$ is an up-set for $\bar\prec$, $w\in H$, a contradiction. The rest of the proof, which translates labels into levels, does not involve the order.

\emph{The sets.} Let $\varphi_v$, $v\ge\frac12v_0$, be the barrier~\eqref{p3:bar}; so $\varphi_v\ge v^{-C}$ for $|x|\le3v^4$. Let $\bD_Y=\{z:\bV(\bh_z)\le e^Y\varphi_Y(x_z)\}$, and let $\cD_Y$ be the set of the $z\in\bD_Y$ all of whose $\prec$-predecessors belong to $\bD_Y$. It is a finite down-set of $\prec$, under $\varphi$ at scale $Y$. \emph{For large $Y$ it contains every $z\in\bD_Y$ with $|x_z|\le Y^4$.} Indeed, let $w\prec z$ with $w\notin\bD_Y$. If $|x_w|\le2Y^4$, then $v_z\ge v_w\ge Y-C\log Y$; the orders agree on $\{z,w\}$, so $w\mathbin{\bar\prec}z$, and $w\in\bD_Y$ because $\bD_Y$ is a down-set of $\bar\prec$: a contradiction. If $|x_w|>2Y^4$, then $\bh_w\le\bh_z+2-|x_w-x_z|\le CY-\frac12|x_w|<-\frac14|x_w|$, which (N4) of \cite[Lemma~7.3]{I} excludes. By the counts of \cite[Lemma~7.3]{I}, as in \cite[(7.2)]{I}, $|\cD_Y|=(1+o(1))e^Y$.

\emph{Few births far away.} Let $\lambda$ be uniform on the increasing labelings of $(\cD_Y,\prec)$ and $A_w=\{\lambda\le e^{w-Y}\}$. Go down from $w=Y$ to $w=v$ with steps $h\in[\frac12,1]$. By the barrier lemma and \cite[(6.12)]{I} all $A_w$ are under $\varphi$ at their scales, except with probability at most $Ce^{-cv}$. Let $F_w=\{z:|x_z|+\eta_z\ge\frac12w^4\}$, an up-set of $\prec$. As in \cite[(7.3)]{I}, \cite[Lemma~2.4]{I} gives for $h_w=e^{-w}|A_w\cap F_w|$
\[\E[h_{w-h}\mid A_{w'},w'\ge w]\le h_w+e^{-w}|A_w\cap(F_{w-h}\setminus F_w)| .\]
The estimate of the last term after \cite[(7.3)]{I} uses only that $A_w$ is under the barrier, (N1) to (N4) for $\bar X$, and heights up to an additive constant; since $|\eta_z-\bh_z|\le1$, it holds here. For $\beta=\delta_0$ it gives at most $Cw^{-4}$. The same counts give $h_Y\le CY^{-3}$. Summing, stopped at the first exit, we get
\begin{equation}\label{p3:f}\E|A_v\cap F_v|\,\mathbf 1\{\text{no exit}\}\le Cv^{-3}e^v .\end{equation}
Without exit, a point of $A_v\setminus F_v$ has $|x|\le v^4$, by (N4), and level at most $v+C\log v$ by (i) of \cite[Definition~6.8]{I}. So it belongs to a finite set $\mathcal A_v$ of points, which does not depend on $Y$.

\emph{Passage to the limit.} By \eqref{p3:f} and Markov's inequality there are $\varepsilon_v\to0$ such that $|A_v\setminus\mathcal A_v|\le\varepsilon_v\,e^{v-Y}|\cD_Y|$ with probability at least $1-\varepsilon_v$, for all large $Y$. This is the hypothesis of \cite[Lemma~D.1]{I} for the order $\prec$, with integers $Y=K$ and $v=j$, $D_K=\cD_Y$, $\tau=e^{v-Y}$, $\tau|\cD_Y|\ge\frac12e^v$ and $Y$ large depending on $v$. So $(X,\prec)$ carries an order-invariant measure. By \cite[Theorem~9.2]{I} it carries a faithful one.
\end{proof}

\begin{proposition}[A list, and a divergent integral]\label{p3:A'}There is an expansion with a scale factor $a>0$ of class $C^\infty$ on $t\in(0,\infty)$, without a horizon, with finite pasts, $V\to\infty$, $\int^\infty t\,a^{-2}\dd t=\infty$ and even $\int^\infty\min(1,V/\vr)\dd\eta=\infty$, so that $\mathfrak b=\infty$, for which almost surely $X$ carries a faithful order-invariant measure.\end{proposition}
\begin{proof}
Let $\bvr$ come from $a=t\log(e+t)$. It belongs to (R), with $\bV/\bvr\le t/a\le1$. As $\int^\infty\dd t/a=\infty$ there is no horizon, and $\mathfrak b(\bvr)<\infty$ because $\int^\infty t\dd t/a^2=\int^\infty\dd t/(t\log^2(e+t))<\infty$. Choose $s_{i+1}$ by $(s_{i+1}-s_i)\bV(s_{i+1})^3=1$; then $s_i\to\infty$, since otherwise the steps would not tend to zero. Here $\bvr\ge\bV\ge1$. For $i\ge1$ let $\vr=\frac12$ on the first half of $[s_i,s_{i+1}]$ and near $s_{i+1}$, and complete the mass, which is at least $s_{i+1}-s_i$, by a bump of class $C^\infty$ inside the second half. On $[s_0,s_1]$ take a smooth $\vr>0$ that is $\bvr$ near $s_0$ and $\frac12$ near $s_1$, with the right mass. Where $\vr\le1\le V$ the integrand $\min(1,V/\vr)$ is one, so its integral is infinite. On the first halves, whose total length is infinite, $a$ is a constant $a_1>0$. As $\dd t=a\dd\eta$, $t$ is unbounded, and $\int^\infty ta^{-2}\dd t=\int^\infty(t/a)\dd\eta=\infty$. By Theorem~\ref{p3:A} almost surely $X$ carries a faithful order-invariant measure.
\end{proof}

So for the integral $\int^\infty t\,a^{-2}\dd t$ of Theorem~\ref{thm:list} one direction fails. The other direction fails too:
\begin{proposition}[A convergent integral, and no list]\label{prop:both}
There is a scale factor $a>0$ of class $C^\infty$ on $(0,\infty)$, with finite pasts, $V\to\infty$ and no horizon, for which $\int^\infty t\,a^{-2}\dd t<\infty$ and almost surely $X$ has no list.
\end{proposition}
\begin{proof}
Let $a_0(t)=t\log(e+t)$, $V_0(t)=\int_0^ta_0^d$, and for $n\ge1$ let $t_{\mathrm{end}}(n)$ be the time with $\int_{n+1}^{t_{\mathrm{end}}(n)}\dd t/a_0=n$. Choose integers $n_1<n_2<\cdots$ with $n_{j+1}\ge t_{\mathrm{end}}(n_j)$, and let $a\ge a_0$ be smooth with $a=a_0$ outside the intervals $[n_j,n_j+1]$, and with $\int_{n_j}^{n_j+1}(a^d-a_0^d)\dd t=H_j$, where $H_j\ge V_0(t_{\mathrm{end}}(n_j))+\sum_{i<j}H_i$. Pasts are finite, there is no horizon because of the intervals $[n_j+1,t_{\mathrm{end}}(n_j)]$, and $\int^\infty ta^{-2}\dd t\le\int^\infty ta_0^{-2}\dd t<\infty$. At the time $t_{\mathrm{end}}(n_j)$ the elapsed volume is $V\le2H_j$. A part $H_j$ of it is at conformal distance at least $n_j$, so the past of a point at this time has volume $\mathcal V\ge\omega_dn_j^dH_j$. So $V/\mathcal V\le2/(\omega_dn_j^d)\to0$, and there is no list by Theorem~\ref{p1:t}.
\end{proof}
The blur is infinite here: during $[n_j+1,t_{\mathrm{end}}(n_j)]$ the volume grows at most by the factor two while light travels the distance $n_j=\int\ell\dd v$, so that by the Cauchy--Schwarz inequality $\int\ell^2\dd v\ge n_j^2/\log2$. The example therefore says nothing against the sufficiency of $\mathfrak b<\infty$.

\subsection{No integral of a local rule is a criterion}\label{sec:nolocal}
A condition of the form ``$\int^\infty\Phi\dd t<\infty$'', where $\Phi$ is computed at each instant from the age $t$, the elapsed volume $V$, the scale factor $a$ and finitely many of its derivatives, and $\Phi\ge0$, cannot decide for all expansions. We take the elapsed volume $u=V$ as the variable. A universe is then described by the function $\kappa(u)=\dd\eta/\dd u=1/\varrho>0$, and
\begin{equation}\label{eq:uvar}
\dd\eta=\kappa\dd u,\qquad\dd t=a\dd\eta=\kappa^{\theta}\dd u,\qquad\theta=\tfrac d{d+1}\in[\tfrac12,1).
\end{equation}
In this section we consider the universes with $a>0$ of class $C^\infty$ on $t\in(0,\infty)$, finite pasts, $V\to\infty$ and no horizon. A \phantomsection\label{ix:rule}\emph{local rule} $F$ assigns to every universe of this kind a measurable function $F[\kappa,t]:(0,\infty)\to[0,\infty]$ of $u$, such that for two of them for which $\kappa(u)$ and $t(u)$ agree on an open interval, the two functions agree almost everywhere on this interval. For instance, $F[\kappa,t]\dd u=\Phi(t,V,a,\dot a,\dots,a^{(m)})\dd t$ with a Borel function $\Phi\ge0$. Not local are the conformal time measured from a fixed instant, the volume of the past of a point, and, in general, averages over an interval of time.
\begin{theorem}[No local rule is a criterion]\label{thm:local}
There is no local rule $F$ such that for all $a>0$ of class $C^\infty$ on $(0,\infty)$ with finite pasts, $V\to\infty$ and no horizon, $X$ almost surely carries an order-invariant measure if and only if $\int^\infty F[\kappa,t]\dd u<\infty$.
\end{theorem}
\emph{Idea.} By Theorem~\ref{p3:A} the elapsed volume may be redistributed within very short intervals of time without losing the list. We prescribe two durations in each cell of elapsed volume: the conformal duration, which controls the redistribution, and the proper duration, which fixes the age at the next cell boundary. If the criterion were right, the suprema of the contributions of the cells to its integral, taken over the allowed redistributions, would have a finite sum from some cell on. We then insert long waits, of conformal durations $j=1,2,\dots$, in suitable cells. So little volume is added during these waits that Theorem~\ref{p1:t} excludes a list. But each modified cell can be cut into pieces on which $\kappa$ and the age agree with those of an allowed redistribution, which may differ from piece to piece. A local rule sees nothing else. So the contribution of each piece is at most the supremum of the possible contributions of the cell, and the cells are chosen such that the sum converges even after counting all the pieces.

\begin{lemma}[Prescribing two durations]\label{lem:fill}
Let $I$ be a bounded interval of length $\lambda$, let $c>0$ and $0<\tau<\lambda^{1-\theta}c^\theta$, and let $k_-,k_+$ be positive smooth functions near the left and the right end of $I$. There is a smooth $\kappa>0$ on $I$, equal to $k_-$ and $k_+$ in some neighborhoods of the ends, with $\int_I\kappa=c$ and $\int_I\kappa^\theta=\tau$.
\end{lemma}
\begin{proof}
For $0<x<1$ let $\kappa_x$ be the constant $c/(x\lambda)$ on an interval $I_x\subset I$ of length $x\lambda$, and zero elsewhere. Then $\int\kappa_x=c$, and $\int\kappa_x^\theta=(x\lambda)^{1-\theta}c^\theta$ takes values smaller and larger than $\tau$ as $x$ varies between some $x_0<x_1$. Replace $\kappa_x$ by $e+m_xh_x$. Here $e>0$ is smooth, equal to $k_\pm$ near the ends and with $\int e$ and $\int e^\theta$ small; $h_x\ge0$ is the indicator function of $I_x$, where $I_x$ has the same center as $I$, smoothed at a small scale that does not depend on $x\in[x_0,x_1]$. So $h_x$ is supported in the interior of $I$, close to the indicator function in $L^1$, and continuous in $x$ in $L^1$; and the number $m_x>0$ is chosen such that the integral is $c$. Since $|\int f^\theta-\int g^\theta|\le\int|f-g|^\theta\le\lambda^{1-\theta}(\int|f-g|)^\theta$ for integrable $f,g\ge0$, the integral $\int(e+m_xh_x)^\theta$ is continuous in $x$, and at $x_0$ and $x_1$ it is still smaller and larger than $\tau$. So it equals $\tau$ for some $x$.
\end{proof}
By H\"older's inequality $\int_I\kappa^\theta\le\lambda^{1-\theta}(\int_I\kappa)^\theta$ always. The point of the lemma is that every pair of positive values with a strict inequality occurs. The integral of $\kappa$ is a duration in conformal time, and that of $\kappa^\theta$ one in proper time. Both have to be prescribed when a piece of an expansion is replaced, because a local rule may use the age $t$: after the piece the clock has to show the same age as before the change.

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Suppose that $F$ is such a rule. We write $F$ also for the function $F[\kappa,t]$ of the universe in question.

\step{Cells.} Let $\bar\kappa$ be the function $\kappa$ of the universe $\bar a=t\log(e+t)$, let $\bar V(s_i)=u_i$ be the values of the elapsed volume at the cuts $s_i$ in the proof of Proposition~\ref{p3:A'}, and $J_i=(u_i,u_{i+1})$, $i\ge0$. Then $c_i=\int_{J_i}\bar\kappa=s_{i+1}-s_i=u_{i+1}^{-3}\le1$ and $\sum c_i=\infty$. Put $\tau_i=\frac12\int_{J_i}\bar\kappa^\theta$, so that $\sum\tau_i=\infty$ and, by H\"older's inequality,
\begin{equation}\label{eq:room}
\tau_i\le\tfrac12\lambda_i^{1-\theta}c_i^\theta,\qquad\lambda_i=|J_i| .
\end{equation}
Let $\mathcal K_i$ be the set of the smooth $\kappa>0$ on $J_i$ that are equal to $\bar\kappa$ near the two ends, with $\int_{J_i}\kappa=c_i$ and $\int_{J_i}\kappa^\theta=\tau_i$. It is not empty by Lemma~\ref{lem:fill}. For any choice of $\kappa_i\in\mathcal K_i$, $i\ge0$, the function that is $\bar\kappa$ below $u_0$ and $\kappa_i$ on $J_i$ describes a universe of the kind considered; its age is infinite because $\sum\tau_i=\infty$. It is a fine-scale redistribution of $\bar\varrho$, since $V=\bar V$ at the times $s_i$. So it has a list by Theorem~\ref{p3:A}, and $\int^\infty F\dd u<\infty$. The age at which $V=u_i$ is a number $t_i$ that does not depend on the choices. Hence the \emph{contribution} of the cell $J_i$, the integral of $F$ over $J_i$, depends on $\kappa_i$ only. Let $C_i\in[0,\infty]$ be its supremum over $\mathcal K_i$. \emph{Then $\sum_{i\ge i_0}C_i<\infty$ for some $i_0$.} Otherwise all these sums are infinite, and choosing $\kappa_i$ with a contribution of at least $\min(1,\frac12C_i)$ in each cell, we would get a universe with $\int^\infty F\dd u=\infty$. Indeed $\sum_i\min(1,\frac12C_i)=\infty$ if infinitely many $C_i$ exceed one, and also if $C_i\le1$ from some index on, because the sum over these indices is infinite.

\step{A slow period inside a cell.} Let $j\ge1$ be an integer. \emph{There is a smooth $\kappa^*>0$ on $J_i$, equal to $\bar\kappa$ near the ends, with $\int_{J_i}(\kappa^*)^\theta=\tau_i$, which is constant on an interval $S\subset J_i$ with $\int_S\kappa^*=j$ and $|S|\le1$, such that the contribution of $J_i$ for $\kappa^*$, with the age $t_i$ at $u_i$, is at most $7jC_i/c_i$.} We omit the index $i$; so $C=C_i$ and $c=c_i$ in this step. Let $w$ be the midpoint of $J$ and $S=[w,w+j/K]$, with a constant $K$ that will be large; $\kappa^*=K$ on $S$. So $\int_S\kappa^*=j$ and $\sigma:=\int_S(\kappa^*)^\theta=jK^{\theta-1}$, which is small. On the part of $J$ to the left of $S$ let $\int\kappa^*=\frac14c$ and $\int(\kappa^*)^\theta=\frac12\tau$, and to the right $\int\kappa^*=\frac14c$ and $\int(\kappa^*)^\theta=\frac12\tau-\sigma$, with $\kappa^*=\bar\kappa$ near the ends of $J$ and $\kappa^*=K$ near $S$. This is possible by Lemma~\ref{lem:fill} if $K$ is large, because
\begin{equation}\label{eq:quarter}
\tfrac12\tau\le\tfrac14\lambda^{1-\theta}c^\theta<2^{-1-\theta}\lambda^{1-\theta}c^\theta=\bigl(\tfrac12\lambda\bigr)^{1-\theta}\bigl(\tfrac14c\bigr)^\theta ,
\end{equation}
and the length to the right of $S$ is close to $\frac12\lambda$.

Divide $S$ into $\lceil4j/c\rceil$ equal intervals. With the parts of $J$ to the left and to the right of $S$ this gives at most $4j/c+3\le7j/c$ intervals $P$. \emph{For each $P$ there is $\kappa_P\in\mathcal K$ that agrees with $\kappa^*$ on $P$ and for which the integral of $\kappa_P^\theta$ over the part of $J$ to the left of $P$ is the same as for $\kappa^*$.} For then the age agrees on $P$ too, so the contribution of $P$ for $\kappa^*$ is the one for $\kappa_P$, which is at most $C$; and we sum over $P$. If $P\subset S$, then $\int_P\kappa^*\le\frac14c$. To the left of $P$ we need an integral of $\kappa^\theta$ between $\frac12\tau$ and $\frac12\tau+\sigma$, on a length at least $\frac12\lambda$, and to the right one of at most $\frac12\tau$, on a length close to $\frac12\lambda$ or larger; and for $\int\kappa$ we may take half of $c-\int_P\kappa^*\ge\frac34c$ on each side. By Lemma~\ref{lem:fill} and~\eqref{eq:quarter} this is possible if $K$ is large. If $P$ is the part to the left of $S$, we need on the rest of $J$ the integrals $\frac34c$ and $\frac12\tau$, which is possible in the same way. If $P$ is the part to the right of $S$, we need on the rest of $J$, whose length is close to $\frac12\lambda$, the integrals $\frac34c$ and $\frac12\tau+\sigma$, which is possible for large $K$ because the inequality~\eqref{eq:quarter} is strict. In all cases the values near the ends of $P$ are those of $\kappa^*$, so that $\kappa_P$ is smooth. The conditions on $K$ are finitely many, and they do not depend on the number of the intervals.

\step{Conclusion.} Since $\sum_{i\ge i_0}C_i<\infty$ and $\sum c_i=\infty$, there are $i_1<i_2<\cdots$, all at least $i_0$, with $C_{i_j}\le2^{-j}c_{i_j}/j$. Take $\bar\kappa$ below $u_0$, the functions $\kappa^*$ with the number $j$ in the cells $J_{i_j}$, and any $\kappa_i\in\mathcal K_i$ in the other cells. This gives a universe of the kind considered: pasts are finite, since the beginning is that of $\bar a$, there is no horizon, and the age at $u_i$ is $t_i$ for all $i$, with $t_i\to\infty$. So
\[
\int_{u_{i_0}}^\infty F\dd u\le\sum_{i\ge i_0}C_i+\sum_j7j\,C_{i_j}/c_{i_j}\le\sum_{i\ge i_0}C_i+7<\infty .
\]
But at the end of the slow period in $J_{i_j}$ the elapsed volume is at most $w+1$, where $w$ is the midpoint of this cell, and a volume $w\ge1$ per unit of space is at conformal distance at least $j$. So $V/\mathcal V\le2/(\omega_dj^d)$ there, and by Theorem~\ref{p1:t} there is no list. This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:limits}]
The two statements of part~(1) are Propositions~\ref{p3:A'} and~\ref{prop:both}. Part~(2) is Theorem~\ref{thm:local}, because $F[\kappa,t]\dd u=\Phi\dd t$ defines a local rule.
\end{proof}

\section{A finite truncated blur suffices if the density does not oscillate too much}\label{sec:general}
Brief contractions made the integral of Theorem~\ref{thm:list} misleading. We now show that the convergence of the birth blur, with its integrand truncated at one, still gives a list if the expansion does not oscillate too wildly.

Nothing is assumed in this section on the monotonicity of $a$. For $\eta_*<\eta$ let $\operatorname{TV}(\vr;\eta_*,\eta)$ be the total variation of $\vr$ on $[\eta_*,\eta]$.
\begin{theorem}[A finite truncated blur suffices]\label{p7:t}
Let $\vr>0$ be locally Lipschitz, with finite pasts and $V\to\infty$. Let $\int^{\eta_+}\min(1,V/\vr)\dd\eta<\infty$, and suppose that for some $\eta_*$
\begin{equation}\label{p7:var}
\operatorname{TV}(\vr;\eta_*,\eta)\le V(\eta)^{1+o(1)}\qquad(\eta\to\eta_+).
\end{equation}
Then almost surely $X$ carries a faithful order-invariant measure.
\end{theorem}
As $\int\min(1,\ell)\dd\eta=\int\min(\ell,\ell^2)\dd v$, the integral is the birth blur with the integrand truncated where $\ell>1$. This truncation is proposed in~\cite[Section~4.3]{I}, where it is asked whether the convergence of the integral is the right condition in general. The theorem is a partial answer, in one direction. We make three comments.

\emph{What \eqref{p7:var} allows.} It contains $\vr\le V^{1+o(1)}$, that is, $\ell\ge V^{-o(1)}$, but it bounds neither $\vr$ from below nor its derivative. A fall of $\vr$ from $M$ to $10^{-1000}M$ and a return to $M$, both monotone, add less than $2M$ to the variation, however sudden they are. So let $\vr$ satisfy the hypotheses, and lower it on disjoint intervals of finite total duration in conformal time, so that on each of them it falls and then returns, both monotonically, as deep and as suddenly as we like. The hypotheses remain true if the new density is positive and locally Lipschitz, if the new volume $V$ is at least a fixed fraction of the old one and if the number of these intervals between the levels $j$ and $j+1$ is $e^{o(j)}$: outside the intervals $V/\vr$ has not increased, inside them the integral is at most their duration, and each interval adds to the variation at most twice the largest value of the old $\vr$ on it. The condition on the volume cannot be omitted: a long contraction followed by a return to the old density may violate~\eqref{p7:var}.

\emph{What was known.} With a horizon the integral converges, and the theorem is~\cite[Theorem~B(2)]{I}, where~\eqref{p7:var} is not needed. In the class (W) of~\cite[Definition~1.5]{I}, in which $\log\ell$ is Lipschitz in $v$ at late times and $\ell\ge V^{-o(1)}$, the hypotheses hold if and only if $\blur<\infty$ (if $\min(\ell,\ell^2)$ is integrable in $v$ and $\log\ell$ is Lipschitz, then $\ell\to0$), and the theorem is contained in~\cite[Theorems~15.3 and~9.2]{I}; this class contains some universes that contract. If $\vr$ is nondecreasing at late times, then $\dd\ell/\dd\eta\le1$, so the convergence of the integral forces $\ell$ to be bounded at late times, and $\blur<\infty$; so the conclusion is contained in Theorem~\ref{thm:list}, which does not need~\eqref{p7:var} either.

\emph{What is missing.} The expansion of Proposition~\ref{p3:A'} has a list although the integral diverges. It does not satisfy~\eqref{p7:var}: its variation is at least of the order of $V^4$. Indeed, let $u_i$ be the volume at the cut $s_i$. Between $s_i$ and $s_{i+1}$ the density begins and ends at $\frac12$, and its mean is $(u_{i+1}-u_i)u_{i+1}^3$, so its variation there is at least $u_{i+1}^3(u_{i+1}-u_i)$ for large $i$. The sum over $i$ is at least $\int u^3\dd u$, and $u_{i+1}/u_i\to1$. Whether under~\eqref{p7:var} the condition on the integral is necessary, and whether it is sufficient without~\eqref{p7:var}, is asked in Section~\ref{sec:open}.

\emph{Idea.} We compare the births with the function $F(\eta)e^{u\cdot x}$, $\abs u=1$, as with a barrier in~\cite[Section~6]{I}. By an exact formula its flux is an exponential times $(1,-ru)$ with $r\le\min(1,\ell)$, and no derivative of $\ell$ enters. That $r\le1$ says that the flux is never faster than light; that $r\le\ell$ says that it is slow where the expansion is fast. Per unit of $v$, the logarithm of $F/V$ changes by $\ell r+(v^2-1)^{-1}$. The first term is at most $\min(\ell,\ell^2)$, which is integrable by assumption; the second makes the barrier strict, and it is integrable for every expansion. The bound~\eqref{p7:var} on the variation serves to compare $X$ with the sprinkling of a smoothed density, to which the volume estimates apply; the two have most of their points in common.

If there is a horizon, there is nothing more to prove. Let $\eta_+=\infty$. It suffices to find an order-invariant measure, by~\cite[Theorem~9.2]{I}.

The barrier is a small change of the exact solutions of~\cite[(16.1) and Lemma~J.1]{I}, which correspond to $\gamma=1$ below.
\begin{lemma}[A strict barrier]\label{p7:bar}
Let $\vr>0$ be locally Lipschitz with $\int^\infty\min(\ell,\ell^2)\dd v<\infty$. For $v\ge4$ put
\begin{equation}\label{p7:p}
\gamma=1-v^{-2},\qquad p=\frac{1+\sqrt{1+4\gamma^2\ell^2}}{2\gamma},\qquad F=\exp\Bigl(v-\int_v^\infty(p-1)\dd s\Bigr).
\end{equation}
Then $0\le p-1\le(v^2-1)^{-1}+\min(\ell,\ell^2)$, so that $F$ is well defined, $F\le V$ and $F/V\to1$. As a function of $\eta$, $F$ is increasing, with locally Lipschitz derivative $F_\eta$, and with $r=F/F_\eta$
\begin{equation}\label{p7:r}
r=\frac\ell p\le\ell,\qquad r<1,\qquad \vr\,\frac{F_\eta}{F_\eta^2-F^2}=\gamma\,\frac VF .
\end{equation}
For every unit vector $u$ and $N>0$ the function $W_u=N^{-1}F(\eta)e^{u\cdot x}$ satisfies, almost everywhere,
\[
\dv(\vr Y_{W_u})=(\gamma+\gamma'-1)\,\frac\vr{W_u}\le-\frac1{2v^2}\,\frac\vr{W_u},\qquad\gamma'=\dd\gamma/\dd v.
\]
\end{lemma}
\begin{proof}
The number $p$ is the positive root of $\gamma(p^2-\ell^2)=p$. As $1\le\frac12(1+\sqrt{1+4z^2})\le1+\min(z,z^2)$ for $z=\gamma\ell\ge0$, we have $1\le\gamma^{-1}\le p\le\gamma^{-1}+\min(\ell,\ell^2)$, and $\gamma^{-1}-1=(v^2-1)^{-1}$. This gives the first claims. Since $\dd\eta=\ell\dd v$, $F_\eta=pF/\ell=\vr\,pF/V$, which is locally Lipschitz. So $r=\ell/p\le\ell$, and $r<1$ because $p^2>\ell^2$. Moreover
\[
\vr\,\frac{F_\eta}{F_\eta^2-F^2}=\frac{\vr\ell}F\,\frac p{p^2-\ell^2}=\gamma\,\frac VF .
\]
Hence $\vr Y_{W_u}=Ne^{-u\cdot x}\gamma\frac VF(1,-ru)$. The logarithm of $\gamma V/F$ has the derivative $\gamma'/\gamma+1-p$ in $v$, and $p-\ell^2/p=1/\gamma$. So
\[
\dv(\vr Y_{W_u})=Ne^{-u\cdot x}\,\frac{\gamma V}{F\ell}\Bigl(\frac{\gamma'}\gamma+1-p+\frac{\ell^2}p\Bigr)=\frac\vr{W_u}\,(\gamma'+\gamma-1),
\]
and $\gamma'+\gamma-1=2v^{-3}-v^{-2}\le-\frac12v^{-2}$ for $v\ge4$.
\end{proof}

\begin{lemma}[Smoothing]\label{p7:smooth}
Let $\eta_+=\infty$, let the hypotheses of Theorem~\ref{p7:t} hold and let $K\ge2$. There is a locally Lipschitz $\tilde\vr>0$, equal to $\vr$ below some height, with $\tilde V=\int\tilde\vr$, $\tilde\ell=\tilde V/\tilde\vr$, such that $\int^\infty\min(1,\tilde\ell)\dd\eta<\infty$ and, for $j\to\infty$, on $J_j=\{j\le v\le j+1\}$
\begin{equation}\label{p7:sm}
\tilde\vr=e^{j+o(j)},\qquad\abs{\partial_\eta\log\tilde\vr}\le e^{o(j)},\qquad\int_{J_j}\abs{\tilde\vr-\vr}\dd\eta\le j^{-K}e^j .
\end{equation}
In particular $\tilde V/V=1+O(v^{-K})$.
\end{lemma}
\begin{proof}
\emph{Durations.} Let $m=\min(\ell,\ell^2)$. The duration of $J_j$ is $\int_j^{j+1}\ell\dd v$. The part where $\ell>1$ and the square of the part where $\ell\le1$ are at most $\int_j^{j+1}m\dd v$. So it tends to zero.

\emph{Definition.} By~\eqref{p7:var} there are $M_j\ge1$, nondecreasing, with $\log M_j=o(j)$, such that $\vr\le M_je^j$ on the levels $[j-3,j+4]$ and its variation there is at most $M_je^j$. Let $\beta_j=j^{-2K}M_j^{-2}$, let $k_\beta$ be a smooth probability density on $[-\beta,\beta]$ with $\abs{k_\beta'}\le C\beta^{-2}$, and put $\vr_j=k_{\beta_j}*\vr+j^{-2K}e^j$. Let $(\chi_j)$ be a smooth partition of unity on the line of levels, with $\chi_j$ supported in $[j-1,j+2]$ and with bounded derivatives. Let $\tilde\vr=\sum_j\chi_j(v)\vr_j$ at levels above some $j_1$, joined to $\vr$ in one more term of the partition. As $\dd v/\dd\eta=1/\ell\le CM_j$, a shift by $\beta_j$ changes the level by less than one.

\emph{Bounds.} At the levels of $J_j$, $j^{-2K}e^{j-2}\le\tilde\vr\le CM_{j+2}e^j$. The derivatives of $k_\beta*\vr$ and of $\chi_j(v(\eta))$ are at most $C\beta_{j+1}^{-1}M_{j+1}e^j$ and $CM_{j+1}$ there, for the at most three indices that matter. This gives the first two parts of~\eqref{p7:sm}. Since the integral of $\abs{\vr(\eta-s)-\vr(\eta)}$ over an interval is at most $\abs s$ times the variation on the interval enlarged by $\abs s$, the integral of $\abs{\tilde\vr-\vr}$ over $J_j$ is at most $Cj^{-2K}e^j$ times one plus the duration of $J_j$. For large $j$ this is at most $j^{-K}e^j$, and summation over the levels gives $\abs{\tilde V-V}\le Cv^{-K}V$.

\emph{The integral.} Where $\tilde\vr\ge\vr/2$, $\min(1,\tilde\ell)\le3\min(1,\ell)$ at late times. Where $\tilde\vr<\vr/2$ and $\vr\le V$, $\min(1,\ell)=1$. The rest of $J_j$ is contained in $\{\abs{\tilde\vr-\vr}\ge V/2\}$, whose duration is at most $2j^{-K}$.
\end{proof}
\emph{Choices.} Let $k_1=4d+20$, $k_2=k_1+20$, and let $K$ be larger than $k_2+10d$. From now on $\tilde\vr$ is the density of Lemma~\ref{p7:smooth} for this $K$, and $\gamma$, $p$, $F$, $r$ are the functions of Lemma~\ref{p7:bar} for $\tilde\vr$. We write $\tilde v=\log\tilde V$ and $\tilde\mu=\tilde\vr\dd\eta\dd x$. Choose $v_0\ge4$ such that $F\ge\frac12\tilde V$ for $\tilde v\ge v_0$, and let $F_0$ be the value of $F$ at the level $v_0$. For $n>\log F_0$ let
\[
D_n^+=\{\tilde v\ge v_0,\ F(\eta)e^{\abs x}<e^n\},
\]
and let $D_n$ be the set of the points of $X$ that are in $D_n^+$ or in the past of its section at the level $\tilde v=v_0$, a ball of radius $n-\log F_0$. As $\partial_\eta\log F=1/r>1$, the function $\log F+\abs x$ increases along the causal order. So $D_n$ is a down-set of $X$. As pasts have finite volume, the past of a ball of radius $\rho$ at the level $v_0$ has volume at most $C(1+\rho^d)$. So $D_n$ is finite. Finally $D_{n-1}\subset D_n$.

\begin{proposition}[One step]\label{p7:step}
Almost surely, for large $n$, for $\lambda\sim\cO(D_n)$ and $s=e^{-1}$
\[
\E_{D_n}\abs{A_s(D_n)\setminus D_{n-1}}\le Cn^{-2}e^n .
\]
\end{proposition}
\emph{Idea.} First we make the probability of failure very small for the smoothed sprinkling. To transfer the estimate to $X$ we look at the order induced on the points common to the two sprinklings. A bound for the labels is not determined by this order; we replace it by a rank among the common points, compare the two laws of this order, and return to the labels. The first probability has to remain small when it is multiplied by the cost of comparing the two laws.
\begin{proof}
Let $N=e^n$. Put $W=N^{-1}F(\eta)e^{\abs x}=\max_uW_u$ and
\[
R=\{\tilde v>n-k_2\log n,\ W<1\}.
\]

\emph{The region.} On $R$ we have $\abs x\le k_2\log n+C$ and $\tilde v\le n+C$. As $\tilde v-v=O(v^{-K})$ and the duration of $J_j$ tends to zero, $R$ lasts $o(\log n)$. Its lower face is a level; its upper face is the graph of the function $c(x)=F^{-1}(Ne^{-\abs x})$, of slope $r<1$, which we continue by the height of the lower face where it would be below it. So $R$ is contained in a fixed box of diameter $C\log n$. By~\eqref{p7:sm}, a change of height by a negative power of $N$ changes $\tilde v$ by less than one there, and the bounds of~\cite[Definition~5.1]{I} hold for $\tilde\vr$ on the required neighborhood of $R$ with an arbitrarily small $\delta$, for large $n$. The same is true of the bounds required in~\cite[Proposition~6.2]{I} for $W_u$. Indeed, on this neighborhood $n^{-C}\le W_u\le2$, since $W_u=We^{u\cdot x-\abs x}$; the numbers $\tilde\ell$, $1/\tilde\ell$ and $p$ are $e^{o(n)}$; $F_\eta/F=p/\tilde\ell$ and $\abs{\nabla W_u}^2=W_u^2\,p/(\gamma\tilde\ell^2)$; and $F_\eta=\tilde\vr\,pF/\tilde V$ has a Lipschitz constant $e^{n+o(n)}$, because $\tilde\ell_\eta=1-\tilde\ell\,\partial_\eta\log\tilde\vr$ is $e^{o(n)}$. On $R$, $W_u\le W\le1$ and $\dv(\tilde\vr Y_{W_u})\le-e_1\tilde\vr$ with $e_1=cn^{-2}$.

\emph{Labels of the smoothed process.} Let $\tilde X$ be the Poisson process of intensity $\tilde\vr$, coupled with $X$ such that the points that are not common to both form a Poisson process of intensity $\abs{\tilde\vr-\vr}$. We use the notation of~\cite[Theorem~5.2]{I}: the functional $S$, the admissible functions, and the function $\theta=\theta(\lambda)$ attached to $\lambda\in\cO(\tilde X\cap R)$. Outside an event for $\tilde X$ of probability at most $\exp(-N^{0.3})$ we have, given $\tilde X$, for $\lambda\sim\cO(\tilde X\cap R)$ and every $a>0$,
\begin{equation}\label{p7:a}
\Pb\bigl(S[\theta(\lambda)]<\sup\nolimits_\psi S[\psi]-a\bigr)\le\exp(-a+2N^{1-\varepsilon}),
\end{equation}
where the supremum is over all admissible $\psi$. This follows from part (1) of the theorem and from part (2) for the set of the codes $\theta$ with $S[\theta]<\sup_\psi S[\psi]-a$. Take $a=Nn^{-k_1}$. Let $\lambda$ be outside the exceptional set in~\eqref{p7:a}. Then the hypothesis on $S$ in~\cite[Lemma~6.1]{I} holds with $a$ in the place of $4N^{1-\varepsilon}$, for every competitor $\psi$, which may depend on $\lambda$. The number $4N^{1-\varepsilon}$ enters the proofs of this lemma and of~\cite[Proposition~6.2]{I} only once, as a bound for $S[\psi]-S[\theta]$, and it is then added to the flux. So with this change they give, for all unit vectors $u$ at once and with $\varepsilon_1=n^{-3}$,
\[
\int_R(W_u-n^{-3}-\tau_\lambda)^+\dd\tilde\mu\le Ce_1^{-1}\bigl(\Phi+a+N^{1-\varepsilon/4}\bigr).
\]
The flux $\Phi$ through the lower face is at most
\[
\int W_u\,\tilde\vr\,(Y_{W_u})_\eta\dd x=\int\gamma\tilde V\dd x\le Cn^{-k_2}N(\log n)^d .
\]
So, given such an $\tilde X$, except with conditional probability $\exp(-\frac12Nn^{-k_1})$, for all $u$
\begin{equation}\label{p7:int}
\int_R(W_u-n^{-3}-\tau_\lambda)^+\dd\tilde\mu\le CNn^{2-k_1} .
\end{equation}

\emph{From integrals to points.} Divide spacetime into cubes of side $N^{-\varepsilon/2}$. To a cube $Q$ let $Q^-$ be the cube that is $k$ layers lower, with the least integer $k\ge1+\sqrt d$; all its points precede those of $Q$, and different $Q$ have different $Q^-$. The points of $\tilde X\cap R$ in cubes for which $Q$ or $Q^-$ is not contained in $R$ are near the faces of $R$, in a region of mass at most $N^{1-\varepsilon/2+o(1)}$. By Markov's inequality their number is at most $N^{1-\varepsilon/4}$, outside an event of summable probability. For the other cubes $\tilde\mu(Q)\le2\tilde\mu(Q^-)$, because $\log\tilde\vr$ varies by $N^{-\varepsilon/2+o(1)}$ between them; and since $\tilde\mu(Q)$ is at least a positive power of $N$ and there are at most $N$ cubes, $\abs{\tilde X\cap Q}\le2\tilde\mu(Q)$ for all of them, outside an event of summable probability.

If $u$ is at distance $\rho$ from $x/\abs x$, then $W_u=We^{-\abs x\rho^2/2}$. Let $\mathcal N$ be a set of at most $Cn^{2d}$ unit vectors such that every unit vector is within distance $n^{-2}$ of one of them. As $\abs x\le C\log n$ on $R$, $\max_{u\in\mathcal N}W_u\ge W-n^{-3}$ there. Suppose that $Q$ contains a point $z$ with $\lambda_z\le s$ and $W(z)>s+n^{-2}$. On $Q^-$ we have $\tau_\lambda\le\lambda_z\le s$, and there $W_u$ differs from $W_u(z)$ by a negative power of $N$. So for some $u\in\mathcal N$ we have $W_u-n^{-3}-\tau_\lambda\ge\frac12n^{-2}$ on $Q^-$. By~\eqref{p7:int}, summed over $u\in\mathcal N$, the number of these points is at most $Cn^{2d}\cdot n^2\cdot Nn^{2-k_1}+N^{1-\varepsilon/4}$, hence at most $Nn^{-10}$, as $k_1=4d+20$. The region $s\le W\le s+n^{-2}$ has mass at most $CNn^{-2}$: as $\dd\tilde V/\dd F=\tilde V/(pF)\le2$, its mass over the position $x$ is at most $2Nn^{-2}e^{-\abs x}$. So it contains at most $CNn^{-2}$ points, outside an event of summable probability. Altogether, except on an event for $\tilde X$ of summable probability,
\begin{equation}\label{p7:sml}
\Pb_{\tilde X\cap R}\bigl(\#\{z:\lambda_z\le s,\ W(z)\ge s\}>C_1Nn^{-2}\bigr)\le\exp(-\tfrac12Nn^{-k_1}) .
\end{equation}

\emph{Back to $X$.} Let $\mathsf m$ be the number of points of $R$ that are not common to $X$ and $\tilde X$. It is a Poisson variable, with mean at most $CNn^{-K}(\log n)^d$ by~\eqref{p7:sm}. So $\mathsf m\le Nn^{1-K}$ outside an event of summable probability. Similarly both processes have at most $\mathsf L=CN(\log n)^d$ points in $R$. Let $P_0=X\cap\tilde X\cap R$, and let $P$ be $\tilde X\cap R$ or $X\cap R$. Every linear extension of $P_0$ is the restriction of at least one and at most $\mathsf L^{\mathsf m}$ linear extensions of $P$. So the law of the restriction to $P_0$ of a uniform linear extension of $P$ has a density between $\mathsf L^{-\mathsf m}$ and $\mathsf L^{\mathsf m}$ with respect to the uniform law. Hence, if an event concerns only the order $\sigma$ of the labels of the points of $P_0$, its probabilities under $\cO(X\cap R)$ and under $\cO(\tilde X\cap R)$ differ at most by the factor $\mathsf L^{2\mathsf m}\le\exp(CNn^{2-K})$, which is much smaller than $\exp(\frac14Nn^{-k_1})$.

We replace the event in~\eqref{p7:sml} by such an event. Let $\mathsf Z$ be the number of points with $W\ge s$ among the first $\lfloor s\abs{P_0}\rfloor$ elements of $P_0$ in the order $\sigma$. The number of labels $\le s$ under $\cO(P)$ is binomial and independent of the order of the labels. Except with probability $\exp(-Nn^{-7})$ it is within $Nn^{-3}$ of $s\abs P$. Then the points of $P_0$ with labels $\le s$ are the first elements in the order $\sigma$, and their number differs from $s\abs{P_0}$ by at most $Nn^{-3}+2\mathsf m$. So $\#\{z\in P:\lambda_z\le s,\ W(z)\ge s\}$ and $\mathsf Z$ differ by at most $Nn^{-3}+3\mathsf m+1\le Nn^{-2}$. We use this for $\tilde X\cap R$, then the comparison of the two laws for the event $\mathsf Z>(C_1+1)Nn^{-2}$, then this again for $X\cap R$. As $k_1>7$, the bound~\eqref{p7:sml} holds for $X\cap R$ with $C_1+2$ in the place of $C_1$ and with the probability $\exp(-\frac18Nn^{-k_1})$. So
\[
\E_{X\cap R}\#\{z:\lambda_z\le s,\ W(z)\ge s\}\le CNn^{-2}.
\]

\emph{The rest of $D_n$.} The set $X\cap R$ is an up-set of $D_n$, up to an event of probability zero. By~Lemma~\ref{lem:compare}(4) its labels under $\cO(D_n)$ are stochastically at least those under $\cO(X\cap R)$. So the bound holds under $\cO(D_n)$. A point of $X\cap R$ that is not in $D_{n-1}$ has $W\ge s$. The other points of $D_n$ have $\tilde v\le n-k_2\log n$. At the level $\tilde v=n-k_2\log n-i$ the set $D_n^+$ has radius at most $k_2\log n+i+C$, so the mean number of its points below the lower face of $R$ is at most $C\sum_iNn^{-k_2}e^{-i}(k_2\log n+i+C)^d\le Nn^{-10}$. The past of the section at $v_0$ contains at most $C(1+n^d)$ points in mean. By Markov's inequality and the Borel--Cantelli lemma these numbers are at most $Nn^{-2}$ for large $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p7:t}]
The number $\abs{D_n}$ is a Poisson variable. Over the position $x$, $\abs x<n-\log F_0$, the region $D_n^+$ has the mass $V(F^{-1}(e^{n-\abs x}))-V(F^{-1}(F_0))$, where $V/F$ is between two positive constants, and the rest has mass $O(n^d)$. So the mean of $\abs{D_n}$ is between two positive multiples of $e^n$ for large $n$, and almost surely $\abs{D_n}\ge ce^n$ for large $n$. Fix such a realization of $X$ for which the bound of Proposition~\ref{p7:step} holds for all $n\ge j_0$.

Let $\lambda\sim\cO(D_n)$, and for $j\le n$ let $A_j=A_{e^{j-n}}(D_n)$ and $x_j=e^{-j}\,\E\abs{A_j\setminus D_j}$. Given $A_m$, $m>j_0$, the labels on $A_m$, multiplied by $e^{n-m}$, are uniform, and $A_{m-1}$ is formed with them at the level $s=e^{-1}$. The set $A_m\cap D_m$ is a down-set of $A_m$ and of $D_m$. By Lemma~\ref{lem:compare}(1), in a coupling, $A_s(A_m\cap D_m)$ is contained in $A_s(A_m)$, with a difference of mean $s\abs{A_m\setminus D_m}$, and it is contained in $A_s(D_m)$. So by Proposition~\ref{p7:step}
\[
\E\abs{A_{m-1}\setminus D_{m-1}}\le e^{-1}\,\E\abs{A_m\setminus D_m}+Cm^{-2}e^m,\qquad\text{that is,}\qquad x_{m-1}\le x_m+C'm^{-2}.
\]
As $x_n=0$, we have $x_j\le C''/j$ for all $n\ge j\ge j_0$. By Markov's inequality the hypothesis of~\cite[Lemma~D.1]{I} holds with $D_n$ for $D_K$, $F_j=D_j$, $\tau=e^{j-n}$, $n_j=ce^j$ and $\varepsilon_j=C'''j^{-1/2}$. So $X$ carries an order-invariant measure.
\end{proof}

\section{Five questions that remain open}\label{sec:open}
\begin{enumerate}
\item \emph{Is a truncated integral sufficient?} Suppose only that causal pasts have finite volume and $V\to\infty$. Does $\int^{\eta_+}\min(1,V/\varrho)\dd\eta<\infty$ imply that there is a list? By Theorem~\ref{p7:t} it does if the variation of $\varrho$ is not too large, and by Theorem~\ref{thm:limits}(1) it is not necessary. Is it necessary under the hypothesis~\eqref{p7:var} on the variation? Even the finiteness of the blur is not known to be sufficient without a hypothesis on $\varrho$; as $\min(1,\ell)\le\ell$, a positive answer to the first question would settle this too. In the proof of Theorem~\ref{p7:t} the truncation expresses that the flux of the barrier is never faster than light.
\item \emph{A criterion for all expansions.} Theorem~\ref{thm:local} excludes the integrals of nonnegative quantities that are computed at each instant. Is there a condition that is necessary and sufficient for every expansion, for example one that first averages $\varrho$ over an appropriate length of time? One candidate fails. Let $s_j$ be the distance that light travels while $V$ grows from $e^j$ to $e^{j+1}$. For expanding universes there is a list if and only if $\sum s_j^2<\infty$ (Corollary~\ref{cor:steps}), and the redistributions of Section~\ref{sec:contractions} do not change the convergence of this sum. But in general it is not sufficient, by Proposition~\ref{prop:squares}. Whether the condition is necessary we do not know. Theorem~\ref{thm:escape} gives a condition that is necessary and sufficient for every expansion without a horizon, but it is a condition on the sprinkling and not on $a$.
\item \emph{Lists and uniqueness in general.} Let causal pasts have finite volume, $V\to\infty$, and let the expansion be arbitrary. If there is exactly one law of a homogeneous Gibbs birth of rate one, there is no list~\cite[Proposition~12.1]{I}. Is the converse true? It is in the situations of Theorems~\ref{thm:unique} and~\ref{thm:slowvol} and in the class (W) of~\cite[Definition~1.5]{I}, by~\cite[Corollary~15.4]{I}. With a horizon there is always a list, so there is nothing to show.
\item \emph{All births.} Let causal pasts have finite volume and let $V\to\infty$. If $\blur<\infty$ and there is no horizon, describe all homogeneous Gibbs births of a given rate, and all extremal order-invariant measures. Do the positions of the births always have a limiting distribution, does every probability measure on $\R^d$ occur as one, and does it determine an extremal measure? If $a$ is nondecreasing at late times, every probability density occurs, by Theorem~\ref{thm:shape}. For nearly linear expansions without a horizon the answer to the first two questions is yes~\cite[Theorem~C]{I}. With a horizon these two are answered in~\cite[Proposition~8.11]{I}: there is always a limiting distribution, and the probability measures that occur for extremal measures are exactly those that are carried by the random set of the places $x$ for which the past cone of the boundary point $(\eta_+,x)$ contains infinitely many events. Whether the limiting distribution determines an extremal measure is not settled there.
\item \emph{How much monotonicity is needed?} In the proofs of Theorems~\ref{thm:shape} and~\ref{thm:unique} monotonicity enters mainly through~\eqref{eq:mono} and through the volume estimates of Section~\ref{p6:sec:volume}. Do the theorems remain true if $a(t)\ge c\,a(t')$ for all late $t\ge t'$, with a constant $c>0$?
\end{enumerate}

\appendix
\section{Proofs that the heat-equation barriers hold}\label{sec:clockproof}
We prove Lemmas~\ref{lem:clock} and~\ref{lem:clock2} at once. The flux and the divergence are those of Lemma~\ref{lem:flux}, and the main issue is the sign of the divergence. The derivative of $\ell^2$ can be arbitrarily negative, so we first show that the coefficient of this derivative is nonnegative, see~\eqref{eq:FL}. Then we keep $\ell^2$ fixed and estimate the remaining terms, see~\eqref{eq:sign}. There, in step~(2), a negative square is kept: with its absolute value the estimate would be lost after a sudden fall. For Lemma~\ref{lem:clock} read $f=0$, $\pi=0$, $Z_*=Z$, $\y_*=\y$, and $[v_-,v_+]$ for $I$; there $c_1$ is any small number, and $z_0$ and then $v_-$ are chosen such that $z_0\le c_1^4$ and $\sup\hk_2\le c_1^4$. We omit the index $f$ of $m$, $\mathsf g$, $\mathsf g_-$, $\mathsf s$ and $\mathsf F$, and write
\[
r=c_1^2,\quad H=m_v=\mathsf g-m,\quad\mathsf g_-=m-H=2m-\mathsf g,\quad \mathcal A_i=Z^{i/2}\uh,\quad \mathcal B_i=Z_*^{i/2}f .
\]
We write $X\lesssim Y$ if $X\le CY$ with a constant that depends neither on $A_0$ nor on $C_\Theta$, and $o(1)$ is a quantity that is small if $c_1$ is, given $A_0$ and $C_\Theta$. We have $\y,\Yy\le2z_0\le2r^2$, $\Ee\le3r^2$, $p=o(1)r$, $\y_*\le2r$ and $\abs{\nabla^if}\lesssim \mathcal B_i$.

\emph{Products.} Consider a product of $k\le4$ derivatives of $\uh$ or $f$, each of order at most four, of total order $j$, divided by $u^{k-1}$. It is $\lesssim \mathcal A_j$ if only $\uh$ occurs, and $\lesssim \mathcal B_j$ if $f$ occurs, since $Z\le Z_*$ and $\uh,f\le u$. In particular $\abs{\nabla^i(\abs{\nabla u}^2/u)}\lesssim \mathcal A_{i+2}+\mathcal B_{i+2}$ for $i\le2$. Note also $\ell^2\mathcal A_{i+2}=\y \mathcal A_i$ and $\ell^2\mathcal B_{i+2}=\y_*\mathcal B_i\le2r\mathcal B_i$.

With $\mathsf h=((\y+\Ee)\uh+rf)/u$ we shall also use
\begin{equation}\label{eq:cross}
\frac{(\mathcal A_1+\mathcal B_1)^2}u\,\mathsf h+\frac{\mathcal A_1+\mathcal B_1}u\bigl((\y+\Ee)\mathcal A_1+r\mathcal B_1\bigr)\lesssim(\y+\Ee)Z\uh+rZ_*f .
\end{equation}
Indeed $\mathcal A_1^2/u\le Z\uh$, while $\mathcal B_1^2/u$ and $\mathcal A_1\mathcal B_1/u$ are at most $Z_*f$, and $\y+\Ee\le5r^2\le r$. Multiplied by $\ell^2$ the right side is at most $\y(\y+\Ee)\uh+2r^2f$.

\step{Size of $m$ and $H$.} As $A_0(\y+\Ee)\le1$ and $A_0\y_*\le1$, for $i\le2$
\[
\abs{\nabla^i(\mathsf g-\Theta u)}\lesssim\Theta(\y \mathcal A_i+r\mathcal B_i),\qquad\abs{\nabla^i\partial_v(\Theta u)}\lesssim\Theta\bigl((\y+\hk_2)\mathcal A_i+r\mathcal B_i\bigr),
\]
the second because $\partial_v(\Theta u)=-p\Theta u-\Theta\ell^2\Delta u-r\Theta f$ and $p\le\y+\hk_2$, as $C_\Theta(\y+\Yy)\le1$. Let $v_\circ$ be the lower end of the interval. From $m_v+m=\mathsf g$,
\begin{equation}\label{eq:mean}
(m-\Theta u)(v)=e^{-(v-v_\circ)}(m-\Theta u)(v_\circ)+\int_{v_\circ}^ve^{-(v-v')}\bigl(\mathsf g-\Theta u-\partial_v(\Theta u)\bigr)(v')\dd v' .
\end{equation}
For $v'\le v$ and $i\le2$ we have $\Theta \mathcal A_i(v')\le e^{(1/8+o(1))(v-v')}\Theta \mathcal A_i(v)$ by~\eqref{eq:profile}, $\Theta \mathcal B_i(v')\le e^{(1/8+o(1))(v-v')}\Theta \mathcal B_i(v)$ and $\hk_2(v')\le e^{(v-v')/4}\hk_2(v)$. As $\frac78-o(1)>\frac12$, the integral of $\y$ with the remaining weight is at most $\Yy(v)$; for $\hk_2$ there remains the weight $e^{-(5/8-o(1))(v-v')}$, whose integral is bounded. So the derivatives of order $i$ of the integral in~\eqref{eq:mean} are $\lesssim\Theta(\Ee \mathcal A_i+r\mathcal B_i)$. The first term vanishes if $v_\circ=v_-$. If $v_\circ=n_1$ it is $e^{-(v-n_1)}(m-\Theta\uh)(n_1)$ with the function $m$ of Lemma~\ref{lem:clock}, for which the bound is already shown, and $\Ee(n_1)\le e^{(v-n_1)/2}\Ee(v)$. So, with $H=(\mathsf g-\Theta u)-(m-\Theta u)$,
\begin{equation}\label{eq:mH}
\abs{\nabla^i(m-\Theta u)}\lesssim\Theta(\Ee \mathcal A_i+r\mathcal B_i),\qquad\abs{\nabla^iH}\lesssim\Theta\bigl((\y+\Ee)\mathcal A_i+r\mathcal B_i\bigr)\qquad(i\le2).
\end{equation}
Hence $m$ and $\mathsf g_-$ are $(1+o(1))\Theta u$, and $\mathsf s\lesssim\Theta^2u(\y\uh+\y_*f)=o(1)\Theta^2u^2$. This gives the bounds in (a) and those of Lemma~\ref{lem:clock} for $\w$, $P=\mathsf g_-/m$ and $\nabla_x\log W=-\nabla m/m$. The functions $\ell$, $Z$, $\Yy$, $\hk_2$ and $\Theta$ are locally Lipschitz in $v$, and the derivatives of $\uh$ and $f$ in $x$ of order at most two are so in $(v,x)$; so $m_v$ and $\nabla m$ are locally Lipschitz, and so is the gradient of $W_f$.

\step{The flux increases with $\ell$.} Fix $(v,x)$ and the values of $m$, $\nabla m$, $\uh$, $\nabla\uh$, $f$, $\nabla f$, $Z$, $\Yy$, $\hk_2$ and $\Theta$ there, replace $\ell^2$ by a variable $L\in[0,\ell(v)^2]$ wherever it occurs in $\mathsf g$, $\mathsf g_-=2m-\mathsf g$, $\mathsf s$ and $\mathsf F$, also in $\y=LZ$ and $\y_*=LZ_*$, and denote $\partial_L$ the derivative. Then $H$ stands for $\mathsf g-m$, which is known to be $m_v$ at $L=\ell^2$; the identity~\eqref{eq:F} is algebraic and holds for all $L$ with this $H$ in place of $m_v$. The bounds just shown hold for all these $L$. From $\mathsf F=m^2\mathsf g_-/(\mathsf g_-^2-\mathsf s)$ and $\partial_L\mathsf g_-=-\partial_L\mathsf g$,
\begin{align*}
\partial_L\mathsf F&=\frac{m^2}{(\mathsf g_-^2-\mathsf s)^2}\Bigl((\mathsf g_-^2+\mathsf s)\,\partial_L\mathsf g+\mathsf g_-\abs{\nabla m}^2\Bigr),\\
\partial_L\mathsf g&=\Theta\Bigl(A_0Z(2\y+\Ee)\uh+A_0rZ_*f-\frac{\abs{\nabla u}^2}u\Bigr).
\end{align*}
The two terms with squares of gradients nearly cancel. By~\eqref{eq:mH} $\nabla m$ differs from $\Theta\nabla u$ by $\lesssim\Theta(\Ee\mathcal A_1+r\mathcal B_1)$, and $\mathsf g_-=(1+O(\mathsf h))\Theta u$. By~\eqref{eq:cross} both errors are as claimed in the next formula, and so is the term with $\mathsf s$, because $\mathsf s/\mathsf g_-^2\lesssim(\y\uh+\y_*f)/u$, $\abs{\nabla u}^2/u\lesssim Z\uh+Z_*f$ and $\y_*\le2r$:
\[
\Bigl|\frac{\abs{\nabla m}^2}{\mathsf g_-}-\Bigl(1+\frac{\mathsf s}{\mathsf g_-^2}\Bigr)\Theta\frac{\abs{\nabla u}^2}u\Bigr|\lesssim\Theta\bigl((\y+\Ee)Z\uh+rZ_*f\bigr).
\]
So $\partial_L\mathsf F\ge0$ if $A_0$ is large, and then, with a constant $C(A_0)$,
\begin{equation}\label{eq:FL}
0\le L\,\partial_L\mathsf F\le C(A_0)\Theta\bigl(\y(\y+\Ee)\uh+r^2f\bigr).
\end{equation}
At $L=0$ we have $\mathsf g=\Theta u$ and $\mathsf s=0$, so $\mathsf F\ge\Theta u$ by~\eqref{eq:F}, and this holds a fortiori at $L=\ell^2$. By~\eqref{eq:F} also $\mathsf F=(1+o(1))\Theta u\le2\Theta u$. This is the statement on the flux.

\step{The sign.} Call a quantity \emph{negligible} if its absolute value is at most $C(A_0)\Theta(\y(\y+\Ee)\uh+r^2f)+o(1)\Theta(pu+rf)$. We show that
\begin{equation}\label{eq:sign}
G\le-p\Theta u-r\Theta f+\text{negligible}.
\end{equation}
This suffices. Indeed $C(A_0)\y(\y+\Yy)\le\frac18p$ if $C_\Theta$ is large, $C(A_0)\y\hk_2=o(1)p$ and $C(A_0)r^2=o(1)r$. So $G\le-\frac12(p+r\pi)m$, as $m=(1+o(1))\Theta u$ and $\pi u=f$, and $Nm/\ell=\vr/W_f$.

Write $\partial_v\mathsf F=(\ell^2)_v\,\partial_L\mathsf F+\partial_v'\mathsf F$, where $\partial_v'$ is the derivative with $\ell^2$ kept fixed. Almost everywhere $(\ell^2)_v\le2\ell^2$ by~\eqref{eq:mono}. \emph{As $\partial_L\mathsf F\ge0$, the first term is at most $2\ell^2\partial_L\mathsf F$, however fast $\ell$ falls}, and this is negligible by~\eqref{eq:FL}, with $L=\ell^2$. We go through the other terms, with~\eqref{eq:F}.
\begin{enumerate}
\item $\partial_v'\mathsf g=-p\Theta u-\Theta\ell^2\Delta u-r\Theta f+{}$negligible. The first three terms are $\partial_v(\Theta u)$. In the others $\Theta_v=-p\Theta$, and $\Yy_v=\y-\frac12\Yy$, $\abs{Z_v}\le\frac18Z$, $\abs{\hk_2'}\le\frac14\hk_2$, $\abs{\nabla^i\uh_v}\lesssim\ell^2\mathcal A_{i+2}$ and $\abs{\nabla^if_v}\lesssim r\mathcal B_i$. In particular $\abs{\partial_v'\mathsf g}\lesssim\Theta((\y+p)\uh+rf)$ if $c_1$ is small.
\item As $\partial_v'H=\partial_v'\mathsf g-H$,
\[
\partial_v'\frac{H^2}{\mathsf g_-}=-\frac{2H^2}{\mathsf g_-}+\frac{2H\,\partial_v'\mathsf g}{\mathsf g_-}-\frac{H^2\,\partial_v'\mathsf g_-}{\mathsf g_-^2}.
\]
The last term is $o(1)H^2/\mathsf g_-$, and is absorbed by the first one, which is negative. The second is $\lesssim\Theta((\y+\Ee)\uh+rf)((\y+p)\uh+rf)/u$, which is negligible. \emph{Here a square $\Ee^2$, which after a fall of $\ell$ is not small compared with $p$, disappears by its sign.}
\item The last term of~\eqref{eq:F} is $\ell^2\abs{\nabla m}^2\Phi$ with $\Phi=m^2/(\mathsf g_-(\mathsf g_-^2-\mathsf s))$. As $\nabla m_v=\nabla H$, its derivative contains $2\ell^2\nabla m\cdot\nabla H\,\Phi\lesssim\Theta(\y(\y+\Ee)\uh+r^2f)$, and $\abs{\partial_v'\log\Phi}\lesssim((\y+\Ee+p)\uh+rf)/u$, while $\mathsf s\Phi\lesssim\Theta(\y\uh+\y_*f)$. By~\eqref{eq:cross} both are negligible.
\item With $\Psi=m^2/(\mathsf g_-^2-\mathsf s)$ the last term of $G$ is $\ell^2\Delta m+\ell^2\nabla\cdot((\Psi-1)\nabla m)$. By~\eqref{eq:mH} $\ell^2\Delta m=\Theta\ell^2\Delta u+{}$negligible, and this cancels the term in~(1). As $\Psi-1=(H(m+\mathsf g_-)+\mathsf s)/(\mathsf g_-^2-\mathsf s)$, we have $\abs{\Psi-1}\lesssim\mathsf h$ and
\[
\abs{\nabla\Psi}\lesssim\frac{\abs{\nabla H}+\mathsf h(\abs{\nabla m}+\abs{\nabla\mathsf g_-})}{\Theta u}+\frac{\ell^2\abs{D^2m}\abs{\nabla m}}{\Theta^2u^2}.
\]
Multiply by $\ell^2\abs{\nabla m}$, and $\Psi-1$ by $\ell^2\abs{\Delta m}$. By~\eqref{eq:mH}, \eqref{eq:cross} and the rule for products all terms are $\lesssim\Theta(\y(\y+\Ee)\uh+r^2f)$.
\end{enumerate}
This proves~\eqref{eq:sign}, and with it (b) and Lemma~\ref{lem:clock}.

\step{Comparison.} Let $m$ and $\mathsf g$ be again the functions without $f$. The function $(\mathsf a,\mathsf p)\mapsto\abs{\mathsf p}^2/\mathsf a$ is convex and homogeneous of degree one, hence subadditive, so that $\abs{\nabla u}^2/u\le\abs{\nabla\uh}^2/\uh+\abs{\nabla f}^2/f$ and
\[
\mathsf g_f-\mathsf g\ge\Theta f\bigl(1-\ell^2\abs{\nabla f}^2/f^2\bigr)\ge0 .
\]
As $m_f\ge m$ at $n_1$, $m_f\ge m$ on $I$, that is, $W_f\le W$. Conversely
\[
\frac{\abs{\nabla\uh}^2}{\uh}-\frac{\abs{\nabla u}^2}u\le\frac{\abs{\nabla\uh}^2}{\uh}\,\frac fu+\frac{2\abs{\nabla\uh}\abs{\nabla f}}u\lesssim Z_*f,
\]
so $\mathsf g_f-\mathsf g\le(1+\bar Cr)\Theta f$, where $\bar C$ depends neither on $c_1$ nor on $x$ and $v$. As $(\Theta f)_v\ge-\bar Cr\Theta f$ for large $\bar C$, the function $X=(1+3\bar Cr)\Theta f$ satisfies $X_v+X\ge\mathsf g_f-\mathsf g$, and $X\ge m_f-m$ at $n_1$. Hence $m_f-m\le(1+3\bar Cr)\Theta f$ on $I$, and
\[
\frac{W_f}W=1-\frac{m_f-m}{m_f}\ge1-(1+o(1))\pi\ge1-2\pi .
\]
This is (c). \qed

\section{Proof of the volume estimates for irregular densities}\label{sec:uniformproof}
We prove Lemma~\ref{lem:uniform}, in the notation of Section~\ref{p6:sec:volume}. The changes with respect to~\cite{I} are due to the missing bound on the derivative of $\log\varrho$.
\begin{proof}The proofs in~\cite[Appendix~B and Section~6.1]{I} use the value of $\varepsilon$ only through $\varepsilon\le1/(1000\bar d^2)$ and comparisons $N^{-a\varepsilon+C\delta}\le N^{-a'\varepsilon}$ with $a>a'$ from a finite list. They use the bound for $(\log\vr)'$ in three places.

\emph{Oscillation in small cubes} (Sections B.2 and B.4). The cubes have side $b_0=N^{-120\varepsilon}$, and $\log\vr$ should vary by at most $N^{-60\varepsilon}$ in each. As $\log\vr$ is nondecreasing and increases by at most $2\delta\log N$ in all, this fails in at most $N^{61\varepsilon}$ layers of cubes, of total mass at most $N^{1+C\delta+61\varepsilon-120\varepsilon}\le N^{1-50\varepsilon}$. These cubes are discarded. In the lower bound their points are deleted, at a mean cost of at most $C\log N$ times their mass~\cite[Section~B.1]{I}; in the upper bound their points are forgotten, which does not lower the volume; and their part in $S$ is at most $C\log N$ times their mass.

\emph{Thinning} (Section B.4). Here $\vr_-(\eta)=\vr(\eta-\alpha)$. The estimate $\vr_-\ge(1-N^{-9\varepsilon})\vr$ is replaced by \eqref{p6:shift} and the remark after it. The function $r\mapsto r(\log|\nabla\theta|-\frac1{\bar d}\log r+\alpha_*)$ has derivative $O(\log N)$, so replacing $\vr_-$ by $\vr$ in the sum costs $C\log N$ times \eqref{p6:shift}. Cubes in which $\log\vr_-$ oscillates by more than $N^{-60\varepsilon}$ are discarded as before.

\emph{Mollification} (proof of~\cite[Lemma~6.1]{I}). A change of variables $z\mapsto z+u$, $|u|\le C\alpha$, in $\int_R\log|\nabla\psi_0|\dd\mu$ costs $C\log N$ times the mass near $\partial R$ and \eqref{p6:shift}. The second derivatives of $U$ are used there only in the integration by parts for the field $w\vr Y_U$, $w=(U-\varepsilon_1-\theta)^+$, up to the two faces of $R$. For this it is enough that this field is Lipschitz on the closure of $R$. It is, because this closure is compact, $\nabla U$ is locally Lipschitz near it, and $|\nabla U|$ is bounded below there. The Lipschitz constant may be large, but it does not enter the result.

(a) The labelings with a given code are among those between the two functions of the code. Section B.4 of~\cite{I} bounds from above the mean of the logarithm of the volume of the latter set. By Section B.5 these logarithms are close to their means, for all codes and all tame regions of the box at once, outside an exceptional event. Part (e) is~\cite[Theorem~5.2(3)]{I}. The last statement is part of~\cite[Proposition~6.2]{I}: its proof compares, for each code, $S[\theta]$ with $S[\psi]$ for a function $\psi$ made of $\theta$ and $W$, by a deterministic lemma, and uses $X$ only through (a), (b) and~(e).

(b) \emph{Rounding the ceiling.} Let $r_0$ be the mesh of the codes of~\cite[Section~B.1]{I}, which is $N^{-(230+10\bar d)\varepsilon}$ up to a bounded factor, with $1/r_0$ an integer. The function $\psi$ is given only near $R$. Let $\mathcal C$ be a compact neighborhood of $R$ in its domain that contains the points of the grid used over $R$, and extend $\psi$ by $z\mapsto\sup(\{0\}\cup\{\psi(w):w\in\mathcal C,\ w\preceq z\})$. This function is nondecreasing and equals $\psi$ on $\mathcal C$. Its code $(l,s)$ satisfies $l\le\psi\le s\le\psi+CN^{11\varepsilon}r_0$ on $R$. Put $s_1=\min(1,s+2N^{-100\varepsilon})$ and $s_2=r_0\lfloor s_1/r_0\rfloor$, a ceiling with values in the mesh, as~\cite[(B.2)]{I} requires. As $\psi\le1-3N^{-100\varepsilon}$, we have $\psi+N^{-100\varepsilon}\le s_2\le\psi+3N^{-100\varepsilon}$ and $s_2\ge r_0$. There are at most $\exp(N^{0.15})$ functions $s_2$, fixed in advance.

\emph{One event for all.} For a fixed $s_2$, \cite[Section~B.2]{I} bounds from below the mean of the logarithm of the volume of $\{\lambda\le s_2\}$ by $S[\psi]-\frac12N^{1-\varepsilon}$, and the deviation bound of~\cite[Section~B.5]{I} holds for this logarithm as for those of the codes. We take the union over the functions $s_2$ and over the $\exp(N^{0.15})$ rounded regions of Section~B.5 there; the probability of failure is at most $\exp(2N^{0.15}-N^{0.35})$. We pass from a region to its rounding, for the logarithm and for its mean, by the cost of adding points under the same ceiling $s_2$.

(c) \emph{The form of past-closed sets.} A segment between causally related points of $R$ stays in $R$. So a past-closed $G\subset R$ is the trace on $R$ of its past in $\R^{d+1}$, which is bounded by the graph of a function $g$ of slope at most one, whatever part of the graph belongs to it. \emph{The count.} Take the cubes of side $N^{-\varepsilon}$ of a grid that are contained in $\bx$. Outside an event of the stated kind each contains its mean number of points up to a relative error $N^{-\varepsilon}$. Those that meet the graph of a function of slope at most one, or of $\beta$ or $\gamma$, have mass and number at most $N^{1+C\delta-\varepsilon}$ in all. The rest of $\bx$ is a fixed layer of width $CN^{-\varepsilon}$ at its boundary, of mass at most $CN^{1+C\delta-\varepsilon}$, and outside such an event it contains at most $CN^{1+C\delta-\varepsilon}$ points. So the error is even at most $E_0:=CN^{1+C\delta-\varepsilon}$, for all $G$ at once, and for the differences of two such sets.

(d) Let $a=\varepsilon'$ and $S_j=R'\cap\{\tau_\lambda\le ja\}\cap\{U\ge(j+2)a\}$ for $0\le j\le\lceil1/a\rceil$. This is the difference of the past-closed subsets $R'\cap\{\tau_\lambda\le ja\}$ and $R'\cap\{\tau_\lambda\le ja\}\cap\{U<(j+2)a\}$ of $R'$, so $\abs{X\cap S_j}\le\mu(S_j)+2E_0$. A point $x$ with $\lambda_x\le U(x)-3a$ is in $S_j$ for $j=\lceil\lambda_x/a\rceil$, and a point $z$ is in at most $(U(z)-\tau_\lambda(z)-a)^+/a$ of the sets $S_j$. The sum over $j$ is the claim, as $(1+1/a)E_0\le CN^{1+C\delta-3\varepsilon/4}$.
\end{proof}

\section*{Index of terms and symbols}\label{sec:index}
\addcontentsline{toc}{section}{Index of terms and symbols}
Each page number is that of the definition. The symbols of Part~3 are explained in Table~\ref{tab:notation}.
\begin{multicols}{3}
\footnotesize\raggedright\setlength{\parindent}{0pt}\setlength{\parskip}{1pt}
admissible function~~\pageref{ix:admf}\par
admissible box~~\pageref{ix:admb}\par
barrier~~\pageref{ix:bar}\par
birth, birth in parallel~~\pageref{ix:birth}\par
birth blur $\blur$~~\pageref{ix:blur}\par
$\blur(v)$~~\pageref{sec:overview}\par
bursts, volume bursts~~\pageref{ix:burst}\par
cell $Q$, good cell~~\pageref{sec:cells}\par
class (R)~~\pageref{ix:R}\par
class (W)~~\pageref{sec:known}\par
class $\mathcal P$~~\pageref{ix:P}\par
cluster~~\pageref{ix:cluster}\par
code~~\pageref{ix:code}\par
comoving position, conformal time $\eta$~~\pageref{ix:eta}\par
defect~~\pageref{ix:defect}\par
$\dens$~~\pageref{ix:dens}\par
density~~\pageref{ix:density}\par
down-set, up-set~~\pageref{ix:down}\par
entropy $I(t)$~~\pageref{sec:thetabirth}\par
escape uniformly~~\pageref{ix:esc}\par
event~~\pageref{ix:event}\par
expanding~~\pageref{ix:exp}\par
extremal~~\pageref{ix:ext}\par
faithful~~\pageref{ix:faith}\par
fine-scale redistribution~~\pageref{def:fine}\par
floor, gate~~\pageref{ix:obs}\par
front $F_t$~~\pageref{sec:foursteps}\par
Gibbs birth~~\pageref{ix:gibbs}\par
good level~~\pageref{ix:good}\par
height~~\pageref{ix:height}\par
homogeneous~~\pageref{ix:hom}\par
horizon~~\pageref{ix:hor}\par
$J_c$~~\pageref{sec:monotone}\par
$\cK_i$~~\pageref{ix:Ki}\par
labeling, $\cO(P)$, $A_s(P)$~~\pageref{ix:lab}\par
$\ell$~~\pageref{ix:V}\par
late~~\pageref{ix:late}\par
level~~\pageref{ix:level}\par
list~~\pageref{ix:list}\par
local level~~\pageref{ix:loc}\par
local rule~~\pageref{ix:rule}\par
log correction $\w$~~\pageref{ix:logc}\par
nearly linear~~\pageref{ix:nl}\par
obstacle~~\pageref{ix:obs}\par
order-invariant measure~~\pageref{ix:oim}\par
past-closed~~\pageref{ix:pc}\par
profile~~\pageref{ix:prof}\par
rate~~\pageref{ix:rate}\par
regular integer~~\pageref{ix:reg}\par
$\varrho$, $\bar d$~~\pageref{ix:rho}\par
$s_j$~~\pageref{ix:sj}\par
$s_K(B)$, $p_D(B)$~~\pageref{ix:sK}\par
$s_{K,k}(B)$~~\pageref{ix:sKk}\par
$S_R$, $Y_\psi$~~\pageref{sec:functional}\par
spread $\spr_n$~~\pageref{ix:spr}\par
sprinkling $X$~~\pageref{ix:spk}\par
staircase universe~~\pageref{ix:stair}\par
standing conditions~~\pageref{sec:standing}\par
steep level~~\pageref{ix:steep}\par
tame region~~\pageref{ix:tame}\par
$\tau_\lambda$~~\pageref{ix:tau}\par
$\Theta$~~\pageref{p6:sec:barrier}, \pageref{eq:Theta}\par
$T_n(p)$~~\pageref{ix:Tn}\par
type F, sudden fall~~\pageref{ix:typeF}\par
type Z~~\pageref{ix:typeZ}\par
uniform linear extension~~\pageref{ix:ule}\par
used obstacle~~\pageref{ix:used}\par
$V$~~\pageref{ix:V}\par
$\cV$~~\pageref{ix:calV}\par
$Y_R$~~\pageref{sec:births}\par
zone $[b,H]$~~\pageref{ix:zone}\par
\end{multicols}

\section*{Use of AI tools}
The results, the proofs and the text were produced with an AI system (Claude Opus~5.6, Anthropic) under the direction and responsibility of the author. A second AI system (ChatGPT, OpenAI) was used to check proofs, and proposed several of the statements and arguments. The Lean code was written with Claude. The article has not been reviewed by a human specialist.

\end{document}